\documentclass[11pt,reqno]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\DeclareFontFamily{U}{rsfs}{}
\DeclareFontShape{U}{rsfs}{m}{n}{<-6> rsfs5 <6-8> rsfs7 <8-> rsfs10}{}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{newtxtext,newtxmath,microtype,array,booktabs,needspace,xcolor}
\usepackage[colorlinks=true,urlcolor=blue!55!black,linkcolor=blue!55!black,citecolor=blue!55!black]{hyperref}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\PP}{\mathbb P}
\newcommand{\A}{\mathbb A}
\newcommand{\G}{\mathbb G}
\newcommand{\Z}{\mathbb Z}
\newcommand{\End}{\operatorname{End}}

\newcommand{\rad}{\operatorname{rad}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Gr}{\operatorname{Gr}}

\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\one}{\mathbf 1}
\newcommand{\LL}{\mathbb L}
\newcommand{\JJ}{\mathrm J}
\newcommand{\CC}{C_c}
\newcommand{\EE}{\mathcal E}
\newcommand{\BB}{\mathcal B}
\newcommand{\KK}{\mathcal K}
\newcommand{\OO}{\mathcal O}
\newcommand{\ext}{\bigwedge}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{headline}{Theorem}

\theoremstyle{remark}
\newtheorem{exmp}[thm]{Example}
\newtheorem{rem}[thm]{Remark}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\Sp}{\mathrm{Sp}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\CH}{\operatorname{CH}}
\newcommand{\sgn}{\operatorname{sgn}}

\newcommand{\SL}{\mathrm{SL}}
\newcommand{\pr}{H^1_{\rm par}}
\newcommand{\MC}{\operatorname{MC}}

\newcommand{\cL}{\mathcal L}

\newcommand{\Gm}{\mathbb G_m}
\newcommand{\id}{\operatorname{id}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Tr}{\operatorname{Tr}}

\allowdisplaybreaks[1]
\title{Determinant cycles and the Hodge conjecture\\
for certain Calabi--Yau families and sparse complete intersections}
\author{Dongzhe Zheng}
\hypersetup{pdfauthor={Dongzhe Zheng},
  pdftitle={Determinant cycles and the Hodge conjecture for certain Calabi--Yau families and sparse complete intersections}}
\date{Research manuscript}
\begin{document}
\begingroup
\makeatletter
\begin{center}
{\fontsize{15.5}{18.5}\selectfont\@title\par}
\vspace{.9em}
{\large\@author\par}
\vspace{.35em}
{\small\@date\par}
\end{center}
\makeatother
\endgroup
\begin{abstract}
For each even $d\geq4$ we exhibit at least $d^2/4+2$ projective
deformation classes of Calabi--Yau $d$-folds for which the
rational Hodge conjecture holds on every power of a very
general member of each full polarized component. It also
holds on mixed products of jointly very general members.
We obtain seven classes of fourfolds and eleven of sixfolds.
They include crepant models of the double covers associated
with traintrack Feynman integrals in two dimensions.

The middle cohomology of a very general member is not of
abelian type. On every smooth projective deformation we
construct cycles representing two determinants, that of the
varying part left open by Arapura's criterion and that of the
whole middle cohomology considered by Voisin. For a very general
member the rank of the varying part equals the least number of
factors needed to generate all Hodge classes on all powers,
even when contractions are allowed. On the traintrack sixfold
a generator of codimension $507$ first occurs on the $169$th power.

The calculation for a path gives a product formula for the
determinant of parabolic cohomology with coefficients in the
tensor product of two rigid local systems. The results on full
components do not use the Hodge conjecture for abelian varieties
with complex multiplication (CM).

We also prove the rational Hodge conjecture for products of very
general sparse complete intersections, including smooth hypersurfaces
of any degree in $\PP^a$ with at most $a+2$ monomials. We extend
the generalized Hodge conjecture for mixed powers of very general
Dwork hypersurfaces from degrees three through six to degrees
seven and eight. The products may include the toroidal mirror
models considered here in every degree. The proof for arbitrary
octic powers uses the CM theorem. For products of octics at
distinct, jointly very general parameters we give a proof
independent of this theorem.
\end{abstract}
\setcounter{tocdepth}{1}
\begingroup
\small
\setlength{\baselineskip}{11.8pt}
\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{1.8em}{1.8em}}
\renewcommand*\l@part[2]{\addvspace{2.5pt}{\bfseries\@dottedtocline{0}{0em}{1.8em}{#1}{#2}}}
\makeatother
\tableofcontents
\endgroup
\clearpage

\section{Introduction}

A family of sixfolds arising in a Feynman integral illustrates
the question of this paper. Let $A_1,\ldots,A_6$ be disjoint sets
of points of the complex affine line, three at either end and
two at each intermediate position. Consider the double cover of
$(\PP^1)^6$ with affine equation
\begin{equation}\label{intro:traintrack}
 y^2=\prod_{i=1}^{6}\prod_{a\in A_i}(x_i-a)
             \prod_{i=1}^{5}(x_i-x_{i+1}).
\end{equation}
The absolute value of the polynomial on the right is the
denominator in the integral for the six-loop traintrack graph
in two-dimensional fishnet theory
\cite[eqs.~(3), (4) and~(7)]{Fish}. The holomorphic
form on the cover is $dx_1\wedge\cdots\wedge dx_6/y$.
Sending one mark to infinity by the same projective change
in all six coordinates puts the branch divisor in the form
of Proposition~\ref{cy:tree-geometry}. Let $X$ be the smooth
projective crepant model constructed there. Moving the fourteen points
modulo simultaneous projective transformations gives eleven
parameters. They account for \emph{all} infinitesimal deformations
of $X$.

Write $H^j(X)=H^j(X,\Q)$ for Betti cohomology and let
$W\subset H^6(X)$ be the negative eigenspace of the covering
involution. It has dimension $169$. Its highest exterior power
is a line of Hodge classes
\[
  \det W=\ext^{169}W\ \subset\ H^{1014}(X^{169}).
\]
We construct a cycle of codimension $507$ spanning this line
in cohomology. For very general branch points this class, together
with the classes of algebraic cycles on $X$ and $X^2$, generates
the Hodge classes on \emph{every} power of $X$. Conversely, no
combination of Hodge classes on the first $168$ powers by
products and integration over common factors gives this class
(Example~\ref{cy:six}).

\subsection{The determinant class in even dimension}

Throughout, varieties are over $\C$ and cohomology has rational
coefficients unless otherwise indicated. A property holds
\emph{very generally} if it holds outside a countable union of
proper closed algebraic subsets of the parameter space.
For a tuple of parameters, \emph{jointly very general} refers to
the product of the parameter spaces. When several factors
share a parameter, that parameter occurs only once in the tuple.
On a smooth projective variety $X$,
the rational Hodge conjecture asks that every rational class
of type $(c,c)$ belong to the image of the cycle class map
\[
  \mathrm{cl}\colon\CH^c(X)_{\Q}\longrightarrow H^{2c}(X).
\]
Here $\CH^c(X)_{\Q}$ denotes codimension-$c$ cycles with rational
coefficients modulo rational equivalence. We call classes in the
image algebraic. A Tate twist $M(c)$ of a Hodge structure $M$
subtracts $c$ from both Hodge indices.

Suppose that $X$ has dimension $d$ and that
$W\subset H^d(X)$ is a Hodge substructure on which the
intersection form is nondegenerate. Suppose its orthogonal
complement in $H^d(X)$ and all other cohomology groups have
algebraic bases. Subtracting the terms for that basis and its dual from
the diagonal leaves the inverse pairing on $W$. The Hodge group
of $W$ is the smallest algebraic group over $\Q$ containing
the Hodge circle, which acts by $z^{p-q}$ on $W^{p,q}$ for
$|z|=1$. If $d$ is odd and this group is the full symplectic
group, Weyl's first fundamental theorem \cite{Weyl} gives all
invariants by pairing the factors. Arapura used this argument
to prove the Hodge conjecture on all powers, in particular for
a very general quintic threefold in the full moduli space
\cite[Theorem~3.15 and Corollary~3.20]{Arapura}.

In even dimension, when the Hodge group is the special orthogonal
group $\SO(W)$, Arapura's criterion \cite[Theorem~3.16]{Arapura}
leaves one further class to construct. For
$N=\dim W$ it is any generator of
\[
       \det W=\ext^N W\ \subset\ W^{\otimes N}
                              \ \subset\ H^{dN}(X^N).
\]
The first inclusion is antisymmetrization and the second is
the K\"unneth inclusion. A reflection fixes the pairing and
reverses the sign of a generator $\omega$ of this line. Thus
$\omega\otimes\omega$ can be written as a determinant of pairings
up to a scalar, while $\omega$ itself requires a new cycle.

A closely related example appears in Voisin's survey
\cite[Example~1]{Voisin}. For any smooth projective $X$ the
determinant of the \emph{whole} group $H^{2k}(X)$ is absolute
Hodge. Voisin discusses the question of motivatedness in the
sense of Andr\'e \cite{Andre} and observes that specialization
to a Fermat member gives motivatedness for smooth hypersurfaces.
For the deformation classes below we prove the algebraicity of
this determinant in middle degree. Wedging $\omega$ with an
algebraic basis of the orthogonal complement of $W$ gives a
generator of the full determinant. Contraction with the dual
basis recovers $\omega$. In particular
the two lines require exactly the same number of factors to
generate them, even when they occur on different powers of $X$.

\subsection{Full Calabi--Yau deformation components}

A Calabi--Yau $d$-fold here is a connected smooth projective
variety of dimension $d$ with trivial canonical bundle and
$H^i(X,\mathcal O_X)=0$ for $0<i<d$. Projective deformation
equivalence allows chains of smooth projective families over
smooth connected complex algebraic bases, with changes of
polarization at common fibres. A full
polarized component allows every local deformation of the
polarized variety.

Call a Hodge class \emph{persistent} if its flat continuation
remains Hodge throughout a full neighbourhood in the deformation
space. In even dimension let $W$ denote the orthogonal complement
of the persistent middle classes for the intersection pairing,
and put $N=\dim W$. We call $W$ the \emph{varying part} of
$H^d(X)$. A rational Hodge structure is of \emph{abelian
type} if it belongs to the tensor category generated by the
$H^1$ of abelian varieties and Tate structures, allowing duals,
finite direct sums and direct summands.

To count factors, let $\mathcal R_m(X)$ be the collection of
rational classes on all powers of $X$ generated by the Hodge
classes on $X^j$ for $1\le j\le m$. We allow linear combinations,
cup and external products, permutations, and pullback and
pushforward along projections and partial diagonals. In
particular one may multiply over common factors and integrate
them out. Only the initial classes are subject to the bound $m$.

\begin{headline}[Powers of Calabi--Yau varieties]\label{intro:cy}
In each even dimension $d\geq4$ there are at least $d^2/4+2$
distinct projective deformation classes of Calabi--Yau
$d$-folds with the following properties.
\begin{enumerate}\setlength{\itemsep}{2pt}
\item On every full polarized component in such a class the
rational Hodge conjecture holds on every power of a very general
member $X$. Its middle cohomology is not of abelian type.
The conjecture also holds on all finite mixed products of
jointly very general members, with arbitrary repetitions.
\item On \emph{every} smooth projective deformation $X$ in the
class, both $\det W$ on $X^N$ and $\det H^d(X)$ on $X^{b_d}$
are algebraic, where $b_d=\dim H^d(X)$.
\item For a very general $X$, the least $m$ for which
$\mathcal R_m(X)$ contains all Hodge classes on all powers is
$N$. The same minimum holds for either determinant alone.
\end{enumerate}
\end{headline}

On these components the cycle required in Arapura's criterion
also settles the middle-degree case of Voisin's question.
Both determinants remain algebraic on every smooth projective
deformation. The assertion about all Hodge classes in part~(1)
concerns very general fibres, since special fibres may acquire
additional classes (Theorem~\ref{cy:components-all} and
Corollaries~\ref{cy:voisin} and~\ref{cy:mixed}).
The determinant defines a relative Chow summand on which
monodromy acts through a sign (Corollary~\ref{cy:chowsplit}).

\paragraph{Beyond Hodge structures of abelian type.}
The Kuga--Satake construction places a polarized Hodge structure
of K3 type in a tensor construction on $H^1$ of an abelian
variety \cite[Proposition~6.3]{vanGeemen}. Algebraicity of that
embedding is a separate question. Deligne gave a criterion
that can exclude such an embedding already at the level of
Hodge structures
\cite[Proposition~7.3 and \S7.6]{DeligneK3}. The Lie algebra
of the Hodge group of a structure of abelian type has first
Hodge indices only $-1,0,1$, as one sees in the endomorphisms
of a weight-one structure. In our case
\[
  \mathfrak{so}(W)\simeq(\ext^2 W)(d),\qquad
  \dim\mathfrak{so}(W)^{d-1,1-d}=h^{d-1,1}(X)>0 .
\]
The indicated summand is the product of the holomorphic volume
line with $W^{d-1,1}$, followed by the twist
(Proposition~\ref{cy:nonab}). The very general quintic threefold
also lies outside abelian type. In that odd-dimensional example
the symplectic pairing suffices. In our even-dimensional examples the
special orthogonal group also fixes the determinant, and we
need a cycle representing a single copy of it.

\paragraph{From a pencil to a component.}
The Dwork pencil of degree $n\geq3$ is the family
\begin{equation}\label{intro:dwork}
 X_{n,\psi}=\left\{\sum_{i=1}^{n} x_i^n=n\psi\prod_{i=1}^{n}x_i\right\}
          \ \subset\ \PP^{n-1},\qquad \psi^n\ne1 .
\end{equation}
For even $d=n-2$ the primitive middle cohomology fixed by
the diagonal symmetries has rank $d+1$
\cite[Theorems~8.4 and~8.6]{KatzDwork}. The theorem on powers
in \cite[Theorem~C]{ZhengDwork} concerns a very general member
of this pencil.

For the families in Theorem~\ref{intro:cy}, the passage to
a full deformation component rests on the Kodaira--Spencer
map. For each double cover we prove that varying the branch configuration
modulo changes of coordinates gives an isomorphism onto the
space of first-order deformations. The locus of the construction
therefore contains an open set in a full local deformation space.
The determinant cycle spreads over a Hilbert chart, after a
finite cover accounting for its sign. When the polarization
changes, the two complete charts have overlapping local
deformation spaces. This transports the assertion to deformations
on which no covering map has been specified
(Lemma~\ref{cy:spread}).

\paragraph{The deformation classes.}
In dimension four we obtain seven classes distinguished by
\[
 (h^{3,1},N)=(2,8),(4,16),(5,20),(6,24),(6,25),(7,28),(7,29).
\]
For example, the second is represented by a crepant model of
\[
 y^2=(x_1-a)(x_1-b)(x_2-c)(x_3-e)(x_4-f)(x_4-g)
                         \prod_{i=1}^3(x_i-x_{i+1}),
\]
with six distinct finite marks $a,b,c,e,f,g$. Normalizing two
of the marks leaves four parameters. To construct the determinant
of the rank-sixteen negative eigenspace we order the successive
modifications giving a quotient of length sixteen of a bundle
of rank eight on the line. The last two fourfolds have the same
number of moduli. They differ in the power on which the
determinant first occurs, the $28$th for the three-arm star
$K_{1,3}$ and the $29$th for the path.

In dimension $d$ the path construction gives $1+d^2/4$ distinct
classes. A double cover branched over two smooth fibres of a
simplex pencil gives one more. In dimension four the three-arm
star gives the additional seventh class. The counts and their
deformation invariance are proved in Corollary~\ref{cy:count}.
The largest rank for paths is the $(d+1)$st Pell number
\[
 R_d=\frac{(1+\sqrt2)^{d+1}-(1-\sqrt2)^{d+1}}{2\sqrt2}.
\]
It occurs for the $d$-loop traintrack configuration of Duhr,
Klemm, Loebbert, Nega and Porkert \cite{Fish}, with $2d+2$
distinct external points. For $d=6$ this gives
\eqref{intro:traintrack}, one of eleven deformation classes.

The conclusion about mixed products does not follow formally
from the individual power statements if the families share a
parameter. We also give an instance in which one may use a
\emph{single} parameter in all dimensions. Choose one family for
each entry of Corollary~\ref{cy:count}. Vary one finite mark on
a leaf of each tree and one regular branch value in each
simplex pencil, keeping the other marks fixed and admissible.
Use the same coordinate $t$ throughout. Outside a countable
subset of the line every finite mixed product of these varieties,
with repetitions, satisfies the Hodge conjecture
(Theorem~\ref{cy:onepoint}).

\subsection{A product formula for the determinant}

Cutting the path in \eqref{intro:traintrack} at an interior
vertex separates the variables into two sets whose only
common coordinate is that of the cut vertex. Taking cohomology on
the two sides gives local systems $\mathcal V_1,\mathcal V_2$
on the same punctured projective line $C$. What remains is
the parabolic cohomology of their tensor product, with a
rank-one twist. For any local system $\mathcal F$ on $C$ we write
\[
 \pr(C,\mathcal F)=
 \im\bigl(H_c^1(C,\mathcal F)\longrightarrow H^1(C,\mathcal F)\bigr),
\]
where the subscript $c$ denotes compact supports. A local
system is physically rigid if the conjugacy classes of its local
monodromies determine it up to isomorphism. The tensor product
can lose this property even when both factors have it.

For irreducible rigid systems with quasi-unipotent local
monodromies (all eigenvalues roots of unity), we use the
geometric realizations obtained by Katz's algorithm of twists
by rank-one local systems of finite order and middle convolutions \cite{Katz}. We call
a one-dimensional character summand in the middle cohomology
of a Fermat hypersurface a \emph{Fermat line}, and a tensor
product of such lines, their duals and Tate twists a
\emph{Fermat product}. We allow cyclotomic coefficients.
An algebraic isomorphism means an isomorphism induced in both
directions by algebraic correspondences modulo Betti homological
equivalence, unless rational equivalence is explicitly indicated.
We also call a line a Fermat product when it is algebraically
isomorphic to one.

\begin{headline}[Comparison and product formula]\label{intro:pair}
Let $\mathcal V_1,\mathcal V_2$ be irreducible physically rigid
local systems on $C$ with quasi-unipotent local monodromies,
in their Katz realizations.
\begin{enumerate}
\item If the two complex local systems are isomorphic, there
is a constant Fermat product $F$ and an algebraic isomorphism
$\mathcal V_1\otimes F\simeq\mathcal V_2$ on the fibres.
The Betti isomorphisms may be chosen flat.
\item For every finite-order rank-one local system $L$ on $C$,
\[
     \det\pr(C,\mathcal V_1\otimes\mathcal V_2\otimes L)
\]
is algebraically isomorphic to a Fermat product. The parabolic
cohomology itself is cut out by an algebraic projector on any
smooth projective compactification of the relative product of
the two path models with the cyclic cover for the parameter
characters. The two sets of singularities may intersect.
\end{enumerate}
\end{headline}

Both statements depend on the geometric realizations
(Theorems~\ref{path:intertwiner} and~\ref{path:parpair}).
An isomorphism of local systems alone gives no algebraic
correspondence between arbitrary varieties realizing them.
For the determinant, nilpotence on a product of curves
representing the line also gives a splitting modulo rational
equivalence (Corollary~\ref{path:chowsplit}).

In rank one the symmetric product of the base curve already
gives the construction of Schoen \cite{Schoen}
(Proposition~\ref{parabolic:rank-one}). Saito and Terasoma
\cite{SaitoTerasoma} obtained a product formula for determinants
of periods. To realize a product formula by cycles, we order
successive elementary modifications of the bundles in
\cite[\S\S3--6]{ZhengDwork}. At an unmarked point, cutting
the flag at an intermediate lattice expresses a contraction of
the determinant through a Grassmannian
(Proposition~\ref{flag:contraction}). When a modification meets
a marked point, the maps on the initial graded pieces of the
two flags must stay invertible to transport the character.
This gives the same shift at both ends in \eqref{mk:two}.

The determinant of the compactly supported complex specializes
when two marked points come together. To recover the pure
middle cohomology one also needs the neighbouring weights.
Integrating on either side of an interior vertex identifies
the group one degree below the middle with the space of
intertwiners of the two local systems. The comparison in
part~(1) thus determines a factor in the formula of part~(2).
The correction from the boundary sections
is given by \eqref{path:lineidentity}.

For the paths of Theorem~\ref{intro:cy} the integral is over
the branch complement. Passing from the affine line back to the
projective line requires us to restore the unramified coordinate fibres omitted in the
calculation on the punctured line. The complementary strata are
products of shorter paths (Corollary~\ref{abs:full}). All branch
characters are quadratic, so the two families of maximal linear
spaces on quadrics give the requisite Fermat classes over $\Q$
(Corollary~\ref{abs:sign}). For the parabolic determinant in
Theorem~\ref{intro:pair}, Corollary~\ref{path:smallorders} also
treats products of type $(p,p)$ with a common denominator
dividing four or six.

For the simplex pencil one varies the terminal flags and
interpolates to obtain a map to the pencil. For the three-arm
star one modifies three bundles at the same point. An excess
intersection with coefficient $-1$ gives a Clifford relation.
The trace on one parity summand yields the determinant class.
All three constructions in Theorem~\ref{intro:cy} are
independent of the Hodge conjecture for abelian varieties
with complex multiplication (CM). We refer to this result
as the \emph{CM theorem} and use the proof of van Hoften
and Sempliner \cite[Theorem~I]{vHS}, following \cite{OpenAICM}.

\subsection{Hypersurfaces of arbitrary degree and sparse complete intersections}

We next add a single monomial to a Delsarte equation.
For a hypersurface in $\PP^a$ given by $a+1$
monomials with invertible exponent matrix, a monomial map
from a Fermat hypersurface accounts for the geometry on the
dense torus. Shioda used such maps to compute Picard numbers
of surfaces \cite{Shioda}. Kloosterman used related maps to
study zeta functions under deformation by a monomial
\cite[\S2]{Kloosterman}. The question here is about algebraic
cycles on products, so one must also account for the coordinate
strata and for relations between the varying cohomology groups.

In the Dwork pencil \eqref{intro:dwork}, for $\psi\ne0$ the
$n+1$ exponent vectors have one primitive
affine relation up to sign, with coefficients $(1,\ldots,1,-n)$.
The quotient of the coefficients attached to this relation,
with the normalization of Section~\ref{sec:sparse}, is
$\psi^{-n}$. This description makes sense for monomials of any
degree. It leads to a bound involving only the ambient dimension.

\begin{headline}[Sparse equations]\label{intro:products}
Fix a finite list of monomial supports admitting smooth varieties
of the following kinds, allowing the dimension and degrees to
vary along the list.
\begin{enumerate}
\item A hypersurface of any positive degree in $\PP^a$ defined
by at most $a+2$ monomials.
\item A positive-dimensional complete intersection in $\PP^a$
of $r$ equations of degrees at least two, with at most $a+r+1$
monomials in total.
\end{enumerate}
For jointly very general coefficients on these supports the
rational Hodge conjecture holds on every finite mixed product
of the resulting varieties, with arbitrary repetitions.
\end{headline}

In degree at least three, smoothness at the coordinate vertices
forces $a+1$ affinely independent terms. The extra monomial in
the bound $a+2$ can therefore introduce at most one affine
relation. For a system of equations we append to each exponent
vector the standard basis vector indexing its equation. This
gives the Cayley configuration of the system.
Theorem~\ref{thm:sparse} allows several independent relations
on disjoint sets of terms, even in a smooth projective toric
variety. Corollary~\ref{cor:sparse:terms} gives
Theorem~\ref{intro:products}. In this argument the constant
Fermat summands use the CM theorem through \cite[Theorem~22.1]{ZhengDwork}.

\subsection{The generalized Hodge conjecture in dimensions five and six}

Grothendieck's 1969 formulation of the generalized Hodge
conjecture \cite[pp.~300--301]{Grothendieck} asks how small
an algebraic subset can support a given Hodge substructure.
For $M\subset H^j(X)$ and $c\geq0$, the Hodge coniveau of $M$
is at least $c$ if $M(c)$ is effective, that is, every type
$(p,q)$ of $M$ has $p,q\geq c$. Equivalently, its \emph{level},
the largest $|p-q|$ occurring in $M$, is at most $j-2c$.
Geometric coniveau is the filtration
\[
 N^cH^j(X)=\sum_{\operatorname{codim}_X Z\geq c}
 \ker\bigl(H^j(X)\longrightarrow H^j(X\setminus Z)\bigr),
\]
where $Z$ ranges over closed algebraic subsets. The conjecture
asserts that this is the largest rational Hodge substructure
of Hodge coniveau at least $c$. In degree $2c$ this is the
ordinary Hodge conjecture. In degree $2c+1$ it asks for the
entire part of level at most one.

Let $\mu_n$ be the group of $n$th roots of unity. The group
\[
 G_n=\ker\bigl(\mu_n^n\xrightarrow{\ \prod\ }\mu_n\bigr)
                 \big/\mu_n^{\rm diag}
\]
acts on \eqref{intro:dwork} by diagonal changes of coordinates.
By a toroidal mirror we mean the smooth projective model of
the quotient of the nonzero-coordinate locus by $G_n$ specified
in \cite[Theorems~C and~24.1]{ZhengDwork}. This choice matters for
statements about the cohomology of the whole compactification.

\begin{headline}[Geometric coniveau on Dwork products]\label{intro:supports}
In each assertion the factors may be grouped, with a common
parameter $\psi$ within each group and the tuple of parameters
jointly very general. All repetitions are allowed.
\begin{enumerate}
\item The generalized Hodge conjecture holds on every finite
product of Dwork hypersurfaces of degrees three through eight
and of the above toroidal mirrors of arbitrary degrees $n\geq3$.
\item On a product $X$ of Dwork hypersurfaces of arbitrary prime
degrees $n\geq3$, the largest rational Hodge substructure of
$H^{2c+1}(X)$ of level at most one equals $N^cH^{2c+1}(X)$
for every $c\geq0$.
\end{enumerate}
\end{headline}

The new dimensions in part~(1) are five and six, including
products in which these dimensions occur together. The case
of degrees three through six and the mirror comparison are
from \cite[Theorems~C and~24.1]{ZhengDwork}. Theorems~\ref{dwse:o:hp25:main}
and~\ref{dwse:o:ax25:osquare} treat the septic and the octic,
and Corollary~\ref{dwse:o:hp25:eight} combines them.

There are two distinct support questions, already visible on
a sixfold and its square. For every smooth Dwork hypersurface,
Chatzistamatiou \cite[Theorem~2.3]{Chatz} showed that the complement
of the $G_n$-invariants in its Chow motive is a Lefschetz twist
of an effective motive. This accounts for the first step of
geometric coniveau. On the octic sixfold the second step alone
involves most of the primitive middle cohomology, the kernel
of multiplication by the hyperplane class on $H^6$. Of the
$49$ orbits of diagonal characters under Galois conjugacy and
coordinate permutation, $28$ have Hodge coniveau exactly two.
They account for $571{,}270$ of the $720{,}601$ dimensions
(Section~\ref{octic:intervals}). For these summands the problem
is to construct correspondences from surfaces.

On a product the Hodge coniveau of a summand can exceed the
sum of the coniveaux supplied by the factors. For example, at
the two real places of $\Q(\sqrt2)$ the second exterior power
of the rank-five summand in row~12 of Table~\ref{tab:octic-flags} has
widths $6$ and $2$. Here width means the difference
between largest and smallest first Hodge index at one place.
Tensoring with the conjugate interchanges the widths in the
second factor. The resulting level is $6+2=8$. Taking the largest width
on each factor separately would give $6+6=12$. Theorem~\ref{dwse:o:ho:spin} realizes the exterior square,
up to twist, in $\End(U)$ by algebraic Clifford multiplication.
The rank-four variation $U$ has weight three and widths $3$
and $1$, as computed in the proof of
Theorem~\ref{dwse:o:ax25:osquare}. These two widths allow
the construction to retain the distinction between the places
under tensor products.

Through degree seven the constant summands are treated by
pairing inverse characters and by the Lefschetz $(1,1)$ theorem.
The same is true for a product of octics with each parameter
used once (Theorem~\ref{dwse:o:ax25:octindep}). For arbitrary
powers of an octic, the algebraicity of the projectors separating
the two halves of a middle exterior power and the treatment
of multiplicity spaces use \cite[Corollary~22.2]{ZhengDwork}
and hence the CM theorem.

In prime degrees the ordinary Hodge conjecture on products
requires only inverse pairs on the constant factors
(Lemma~\ref{am24:primetate}). Part~(2) of
Theorem~\ref{intro:supports} asks for more. After a Tate twist,
the constant summands of level one must be realized by curves.
The proof of Theorem~\ref{am24:levelone} uses the CM theorem
to realize the required Hodge maps by correspondences.

\paragraph{Organization of the proof.}
The geometric step common to Theorems~\ref{intro:cy}
and~\ref{intro:pair} is the trace from ordered modifications
in Lemma~\ref{mk:survive}. Section~\ref{mk:section} evaluates
the trace for distinct marks. Section~\ref{abs:section}
separates the weights after two marks come together. Its
Corollary~\ref{abs:sign} gives the determinant for the paths
of Theorem~\ref{intro:cy}. Section~\ref{sec:pathjoin} uses
the same weight calculation to prove Theorem~\ref{intro:pair}.
The three geometric constructions for Theorem~\ref{intro:cy}
meet in Proposition~\ref{cy:seed}, and Lemma~\ref{cy:spread}
passes from the Kodaira--Spencer isomorphism to full deformation classes.

Theorem~\ref{intro:products} has a separate proof in
Section~\ref{sec:sparse}. For Theorem~\ref{intro:supports}
the difference between a single octic and its powers is
illustrated by row~12 of Table~\ref{tab:octic-flags}.
Its exterior square motivates the Clifford correspondence
of Section~\ref{dwse:o:summary}.

\Needspace{16\baselineskip}
\part{Ordered modifications and determinant cycles}
\section{Determinants in parabolic cohomology}
\label{sec:parabolic-det}

\paragraph{Coefficients and motives.}
For a regular function $f$ and $\alpha\in\Q/\Z$, write
$[f]^\alpha$ for the pullback to $\{f\ne0\}$ of the rank-one
Kummer local system on $\G_m$ with monodromy
$\exp(2\pi i\alpha)$ around a positive loop about zero.
We extend this pullback by zero. Thus $[f]^0$ still excludes
the zero locus of $f$. Omitting the factor also removes that
condition. Products of such systems denote tensor products.
For a common denominator $M$ we take the corresponding
character summands of the covers $y^M=f$ over $\Q(\mu_M)$.
Put $\zeta_M=\exp(2\pi i/M)$ and let
$g(y)=\zeta_M y$. The exponent $\alpha$ selects the eigenspace
of $(g^{-1})^*$ with eigenvalue $\zeta_M^{M\alpha}$.
We use the same notation for the corresponding motivic summands.
Choosing roots of fixed nonzero complex constants trivializes
their character lines.

For an open immersion $j$ we call a coefficient $\mathcal F$
\emph{clean} along the boundary if
$j_!\mathcal F\to Rj_*\mathcal F$ is an isomorphism.
A character summand is clean when its coefficient is clean.
In that case the natural map from compactly supported to
ordinary cohomology is an isomorphism if the ambient variety
is proper.

We use the six operations on constructible rational \'etale
motives with cyclotomic coefficients, together with their Betti
and mixed Hodge realizations \cite{CD,Tub}. For $a_Z:Z\to B$
write $\CC(Z,\KK)=a_{Z,!}\KK$. We often leave the base $B$
implicit and write ${\CC}_x$ for integration with compact
supports in a variable $x$. With $\one$ the tensor unit, set
\[
   \LL=\CC(\A^1,\one)=\one(-1)[-2].
\]
Thus $[-m]$ moves a class from degree $i$ to degree $i+m$,
and tensoring by $\LL$ raises both weight and degree by two.

The determinant of a cohomology group $V$ is the line
$\det V=\ext^{\dim V}V$, with $\det 0=\one$.
We form the exterior power using the usual action on tensors.
In odd degree the permutation of the factors of a variety
introduces a further sign under the K\"unneth isomorphism.
The symmetric product in the next proof uses precisely this sign.

\begin{prop}[Rank-one coefficients]\label{parabolic:rank-one}
Let $L_1,L_2$ be rank-one local systems of finite order on a
nonempty open $C\subset\PP^1$. If $\pr(C,L_1\otimes L_2)$ is
nonzero, its determinant is algebraically isomorphic to a
Fermat line.
\end{prop}

\begin{proof}
We use the symmetric-product construction for cyclic covers
of \cite{Schoen}. Put $L=L_1\otimes L_2$ and delete only its
actual ramification points $a_1,\ldots,a_m$. Deleting points where $L$ extends
to a local system does not affect parabolic cohomology. For
$m\le2$ that group vanishes. Otherwise let $r=m-2$ and let $U$
be the complement of the $a_i$. At each puncture the
monodromy has neither invariants nor coinvariants. Thus cohomology
with compact supports agrees with ordinary cohomology. Both vanish outside degree one,
where the Euler characteristic of $U$ gives dimension $r$.

Write $\alpha_i$ for the exponent at $a_i$. On
$\operatorname{Sym}^r U$ a divisor is represented by a degree-$r$
binary form $F$ up to scalar. The coefficient
$\prod_i[F(a_i)]^{\alpha_i}$ descends under scaling since
$\sum_i\alpha_i=0$. Factoring $F$ into linear forms identifies
its pullback to $U^r$ with $L^{\boxtimes r}$. Finite trace and
K\"unneth identify middle cohomology of the quotient with the
invariants on $U^r$. The symmetric group acts on the middle
K\"unneth term by signed permutations, so the invariants are
$\bigwedge^r H^1(U,L)=\det\pr(C,L)$.

The deleted hyperplanes in $\operatorname{Sym}^r\PP^1=\PP^r$
are the $r+2$ hyperplanes of evaluation. Any $r+1$ evaluations
are independent by interpolation. The arrangement is
projectively equivalent to the coordinate hyperplanes on
$\sum_{i=1}^{r+2}y_i=0$ in $\PP^{r+1}$. If $M$ is a common
denominator for the exponents, the Fermat variety
$\sum z_i^M=0$ maps to the latter hyperplane by $y_i=z_i^M$.
The coordinate hyperplanes have normal crossings and the
exponents are nonzero. On the projective cover the cohomology
of the boundary in this character vanishes, since the
stabilizer of each coordinate stratum acts nontrivially.

Match the product roots on the ordered product of the cyclic
curves with the evaluation roots on the Fermat cover. The
closure of this finite correspondence and its transpose, with
the character and permutation projections, induce the two maps
on projective cohomology. By finite trace and the agreement
of compactly supported and ordinary cohomology, their composites
are nonzero multiples of the identity on the two lines.
After normalization the two correspondences are mutually inverse.
\end{proof}

\begin{prop}[A splitting cover of genus zero]
\label{parabolic:finite}
Let $C\subset\PP^1$ be a nonempty open. Suppose a finite Galois
cover $\widetilde C\to C$, with group $\Gamma$, has a smooth
projective completion isomorphic to $\PP^1$. Let $M$ be a
local system trivialized by $\widetilde C$ and let $L$ be a
rank-one local system of finite order on $C$. Over a common
cyclotomic splitting field, $\det\pr(C,M\otimes L)$ is
algebraically isomorphic to a tensor product of Fermat lines
and their duals. In particular $M$ may be
a tensor product of two systems split by the same cover.
\end{prop}

\begin{proof}
First suppose the representation of $M$ is induced from a
character of a subgroup $H\subset\Gamma$. On the intermediate
cover $C_H=\widetilde C/H$ tensor the corresponding rank-one
local system with the pullback of $L$. Its direct image on $C$
is $M\otimes L$. Since finite pushforward commutes with the map
from compactly supported to ordinary cohomology, the two
parabolic cohomology groups agree. The completion of $C_H$ is
rational by Riemann--Hurwitz. Proposition~\ref{parabolic:rank-one}
computes the determinant on this intermediate curve.

For general $M$, use integral Brauer induction \cite{SerreFinite}.
After moving the negative terms to the other side, the character
identity gives an isomorphism
\[
       M\oplus\bigoplus_i M_i^-\ \simeq\ \bigoplus_i M_i^+,
\]
where each $M_i^\pm$ is induced from a rank-one character of a
subgroup. This identity can be applied by correspondences.
Take the smooth completion of the fibre product of $\widetilde C$
with a cyclic cover for $L$. The deck transformations of the
two covers give commuting actions on it, also when the
fibre product is disconnected. Cohomology with a coefficient
representation is obtained as a multiplicity space on its
$H^1$, cut out on a finite direct sum of copies by the averaging
idempotent. Here parabolic cohomology agrees with the indicated
multiplicity space on the compactification by finite
pushforward and the middle extension on the base curve.
Intertwiners of the coefficient representations induce
correspondences between the multiplicity spaces, since the
actions and the idempotents are linear combinations of deck
graphs and scalar matrices. For an induced representation this
agrees with the intermediate-cover description by Frobenius
reciprocity, using finite trace along the subgroup quotient
and the rank-one character projector.

Take determinants of the resulting isomorphism of homological
motives and cancel the factors on the left against their duals.
Since the coefficients in Brauer induction are integers, only
integral powers of lines occur.
\end{proof}

For example, restrict the icosahedral quotient
$\PP^1\to\PP^1/A_5$ to its unramified locus. One may take
the four-dimensional standard representation of $A_5$, the
augmentation submodule of the permutation representation on
five letters, with any rank-one twist of finite order.

For a mixed Hodge structure or variation $E$, we write
$W_\bullet E$ for its increasing weight filtration and
$\Gr^W_j E=W_j E/W_{j-1}E$. For pure objects $A_i$ we use
brackets for additive classes in the split Grothendieck group,
where $[A\oplus B]=[A]+[B]$. Taking determinants sends an
alternating sum in this group to a tensor product of lines
\[
 \det\left(\sum_i(-1)^i[A_i]\right)
     \simeq \bigotimes_i(\det A_i)^{(-1)^i}.
\]
An exponent $-1$ on a line denotes its dual.

\begin{prop}[Cancellation in weight $h+1$]\label{parabolic:cancellation}
Let $f_i:U_i\to C$ be smooth families over a smooth affine
curve, with rank-one local systems $\cL_i$ of finite order.
Suppose the compactly supported cohomology of the fibres is
concentrated in degrees $a,b$, respectively, and forms local
systems $E_1=R^a f_{1!}\cL_1$ and $E_2=R^b f_{2!}\cL_2$.
On $U=U_1\times_C U_2$ let $\cL$ be the external product
of these coefficients over $C$, twisted by the pullback of a
rank-one local system $L$ of finite order on $C$. Write
\[
 h=a+b,\qquad E=E_1\otimes E_2\otimes L,\qquad
 \mathcal V_1=\Gr^W_aE_1,\qquad \mathcal V_2=\Gr^W_bE_2.
\]
Suppose that
\begin{enumerate}
\item the pure pieces of weight $h+1$ in the Leray spectral
sequence for $U\to C$ and in the cohomology sequences of the
weight filtration on $E$ admit algebraic projectors and
inverse polarizations, and the maps between these pieces are
induced by algebraic correspondences,
\item the determinant of
$\sum_{n=h+1}^{h+2}(-1)^n[\Gr^W_{h+1}H_c^n(U,\cL)]$
is a Fermat product, and
\item the determinant of $H^0(C,(\Gr^W_{h-1}E)^\vee)$ is a
Fermat product.
\end{enumerate}
Then the determinant of $\pr(C,\mathcal V_1\otimes \mathcal V_2\otimes L)$
is algebraically isomorphic to a Fermat product.
\end{prop}

\begin{proof}
The relative K\"unneth formula with compact supports leaves
only row $h$ in the Leray spectral sequence. The
fibre weights are bounded above by their degrees, so
$\Gr^W_h E=\mathcal V_1\otimes \mathcal V_2\otimes L$. For a pure variation $F$
of weight $u$ on $C$, $H_c^1(C,F)$ has weights at most $u+1$
and its weight-$(u+1)$ quotient is $\pr(C,F)$.
By duality $H_c^2(C,F)$ is
$H^0(C,F^\vee)^\vee(-1)$, pure of weight $u+2$
\cite{SaitoMHM}. Thus $W_{h-2}E$ makes no contribution in
weight $h+1$ in either degree. Apply $H_c^\bullet(C,-)$ to
$0\to W_{h-1}E\to E\to\Gr^W_h E\to0$. Taking weight $h+1$
leaves the exact sequence
\[
\begin{aligned}
 0\longrightarrow\Gr^W_{h+1}H_c^1(C,E)
 &\longrightarrow \pr(C,\Gr^W_h E)
 \xrightarrow{\partial} H_c^2(C,\Gr^W_{h-1} E)\\
 &\longrightarrow \Gr^W_{h+1}H_c^2(C,E)
 \longrightarrow 0 .
\end{aligned}
\]
Taking the alternating sum gives
\[
 [\Gr^W_{h+1}H_c^1(C,E)]-[\Gr^W_{h+1}H_c^2(C,E)]
   =[\pr(C,\Gr^W_h E)]
      -[H_c^2(C,\Gr^W_{h-1}E)].
\]
The image of $\partial$ cancels in the alternating sum even
when $\partial\ne0$. Hypothesis~(1) makes the equality valid
in the split Grothendieck group of homological motives.
For each map of a pure exact sequence
the projector onto its image is a polynomial in its composite
with its adjoint, using the given algebraic polarizations.
Multiplying the equality by $(-1)^{h+1}$ gives the signs of
the total degrees on the left. Its determinant is then a
Fermat product by hypothesis~(2). By duality and hypothesis~(3)
the determinant of $H_c^2(C,\Gr^W_{h-1}E)$ is also a Fermat
product. Cancelling this factor gives the claim.
\end{proof}

For two moving paths as defined in Section~\ref{abs:section},
the weight $h-1$ term pairs the top
weight of one fibre with the next weight of the other.
We shall express this second weight in terms of shorter paths.
Schur's lemma then reduces the calculation of sections to
one-dimensional spaces of intertwiners. Sections~\ref{abs:section}
and~\ref{sec:pathjoin} construct the requisite splittings and
intertwiners for Katz realizations.

\section{Contractions of the determinant cycle}
\label{sec:flag-contractions}

Let $s\geq2$ and let $\sigma_1,\ldots,\sigma_s$ be
nonzero elements of $\Q/\Z$. The entries may repeat. For $t\ne0,1$
put
\[
 U_t=\{(u_1,\ldots,u_s):u_i\ne0,1,\ \prod u_i=t\},\qquad
 \mathcal L=\prod_i[1-u_i]^{\sigma_i}.
\]
Write $V_t=H^{s-1}(U_t,\mathcal L)$ and choose the smooth
projective character realization $Y_t$ of \cite[\S\S3--6]{ZhengDwork}.
Compactly supported and ordinary character cohomology agree in degree
$s-1$. We use the usual alternation on $V_t^{\otimes k}$,
so a permutation of the geometric factors acts with the
additional sign $(\sgn\pi)^{s-1}$.

We specify the determinant cycle $\eta_t$ from the proof of
\cite[Theorem~6.1]{ZhengDwork}. On the line with coordinate $z$
write $B_i$ for the standard bundle of degree $i$ with full
flags at zero and infinity and a covector at one. Use the
lists $0,\ldots,0$ and $\sigma_1,\ldots,\sigma_s$, with
negative exponents on the graded frames at infinity. We call
an intermediate bundle standard when it is isomorphic, with
its markings, to the corresponding $B_i$. This isomorphism
is unique. An elementary modification at $t$ is an inclusion
of successive bundles with length-one quotient supported at
$t$, transporting the markings. In standard frames the step
from $B_i$ to $B_{i+1}$ has space $U_t$ with coefficient
$\prod_j[1-u_j]^{\sigma_{j-i}}$, the subscripts taken modulo $s$.
The cyclic relabelling $u'_j=u_{j+i}$ identifies this coefficient
with $\mathcal L$. These relative identifications may thus be
used at every position in the exchange calculation of
\cite[\S\S5--6]{ZhengDwork}.

In the frame at zero fix the composite of the $s$ steps to be
$M_*=(z-t)/(1-t)$ times the identity. Its quotient is killed
by $z-t$. The proof just cited computes the top alternating
projector as a nonzero multiple of the correspondence of pairs
of complete flags in this quotient with matching roots.
The final plane is the entire quotient, so after trivializing
the character of $M_*$ the correspondence factors through a
point. In particular the projected incidence of a single
chain gives a nonzero generator $\eta_t$ of $\bigwedge^s V_t$.

\begin{prop}[Contraction at an intermediate lattice]\label{flag:contraction}
Let $a+k=s$ with $a,k>0$, and put $b=ak$, $p=\binom a2$ and
$q=\binom k2$. Up to Tate twists, contraction of $\eta_t$ on its
first $a$ positions factors through
\[
 H_c^b(G^\circ,\chi)\longrightarrow H^b(G^\circ,\chi),
\]
where $G^\circ$ is the open locus of standard intermediate bundles in
$G(a,s)$ and $\chi$ is the character of the remaining modification.
After choosing a smooth projective compactification $Z$ of a
finite \'etale cover of $G^\circ$ trivializing $\chi$, the resulting
correspondence from $Z$ has
codimension $b+q$ in $Z\times Y_t^k$. Its image after projection
to the alternating character summand is $\bigwedge^k V_t$.
\end{prop}

\begin{proof}
Put $\Lambda=B_s/M_*B_0$, an $s$-dimensional vector space. A
choice of basis identifies the Grassmannian $G(a,\Lambda)$ of
$a$-planes in $\Lambda$ with $G(a,s)$.
The intermediate upper modification is the inverse
image of an $a$-plane $H\subset \Lambda$. Over the standard locus
$G^\circ\subset G(a,\Lambda)$, the two segments of the complete chain have
intermediate data in the flags of $H$ and $\Lambda/H$, respectively.
In each segment retain the open locus of standard intermediate bundles.
This describes smooth maps $\pi_\pm:C_\pm\to G^\circ$ of relative
dimensions $p,q$. In the spaces of $a$ and $k$
modifications in standard frames, respectively, $C_-$ and $C_+$ are the closed loci
where the segment quotient is killed by $z-t$. A terminal
segment then contains $(z-t)B_s$, and an initial segment embeds in
$B_s$ through $M_*$ by the same local lattice condition.
The flags and the fixed composite recover both segments in their
standard frames. Thus the complete incidence on the product of
standard opens is $C_-\times_{G^\circ} C_+$.

The character factors telescope along a segment to the character
of its composite, as in \cite[\S\S4--6]{ZhengDwork}. They
restrict to $\pi_-^*\chi^\vee$ and $\pi_+^*\chi$ since the character of
the fixed composite has been trivialized. Write $i_\pm$ for the
two closed inclusions into the spaces of modifications in standard frames.
For a compactly supported class $\alpha$ in the dual coefficient
system on the first product, contraction on the second product
is therefore
\[
 i_{+*}\pi_+^*\bigl(\operatorname{forg}\,\pi_{-!}i_-^*\alpha\bigr).
\]
Here $\operatorname{forg}$ forgets compact supports. To verify
the formula, pair against a compactly supported dual class on the
second product and integrate on the fibre product. Integrating
first on the two flag fibres is the projection formula for the
smooth maps $\pi_\pm$. The degrees on the two products are
$a(s-1)=b+2p$ and $k(s-1)=b+2q$. Integration along $\pi_-$
therefore gives $H_c^b(G^\circ,\chi)(-p)$. Since $i_+$ has codimension
$q$, its Gysin map takes the resulting ordinary class to
degree $b+2q$ with twist $(q-p)$.

On a finite character cover $G'$ of $G^\circ$ the natural map
from compactly supported to ordinary cohomology factors through $H^b(Z)$. Match the roots on $G'$ and on
the second segment by the character identification above.
The incidence over the root cover of the open target is finite
over the inverse image of $C_+$. It is consequently proper
over the open target. Its closure in the projective product has
the same restriction, and induces the indicated pullback and
Gysin map after taking normalized traces. Its dimension is $b+q$
and $\dim(Z\times Y_t^k)=b+k(s-1)=2(b+q)$, so its codimension
is $b+q$. Restriction
determines the map on the clean character summand. Finally,
contractions of $\eta_t$ in the first $a$ positions span
$\ext^k V_t$ by Poincar\'e duality. Projecting
to that exterior power therefore gives the claimed image.
\end{proof}

\begin{lem}[Initial graded pieces at a marked point]\label{flag:marked-transport}
Let $E\hookrightarrow F$ be an inclusion of bundles on a smooth
relative curve over a base $B$. Suppose its cokernel is finite flat
over $B$. At a marked section $p$, let $(G_i)$ be a flag of
subbundles of $E_p$, with last term $G$, and let $K\subset F_p$
be a subbundle such that $G\to F_p/K$ is an isomorphism.
Call the successive quotients of the $G_i$ the initial graded pieces.
An ordered full flag of the torsion quotient induces a flag
of these ranks on each intermediate bundle at $p$. Their graded determinant
isomorphisms compose to the determinant isomorphisms of the
endpoint map. These assignments commute with change of base,
including on the loci where support sections meet.
\end{lem}

\begin{proof}
Take the inverse images of the successive members of the torsion
flag. They are bundles by the local flatness criterion, since
the remaining torsion quotients are flat over $B$ and the
kernels on fibres are bundles on a smooth curve. For an
intermediate bundle $E'$ and any $i$, the composite
$G_i\to E'_p\to F_p/K$ is the given inclusion of a subbundle.
Locally it admits a left inverse. Thus $G_i\to E'_p$ is a split
injection locally, and its image is a subbundle preserved by
base change. The endpoint image of $G$ is complementary to $K$.
The flag of this complement is precisely the image of $(G_i)$.
These images determine the initial subflags of the ordered chain,
since the maps on the initial graded pieces are isomorphisms.
Taking determinants of the graded maps gives the claimed
composition by functoriality of determinants.
\end{proof}

For characters on the initial graded pieces the lemma identifies the
Kummer roots by multiplication, even when the map on the
last graded piece is singular. A graded piece of rank one
transported isomorphically
can be used to fix the common scalar. We use this observation
in Lemma~\ref{mk:frames} and Section~\ref{mk:terminal}.

\subsection{Ordering a torsion quotient}
\label{mk:universal}
We shall order a torsion quotient after imposing conditions
on the underlying bundle map. To obtain a trace even for a
singular parameter space we construct it on the smooth Quot
scheme and then pull it back.

\begin{lem}[The parabolic image]\label{mk:survive}
Fix a bundle $F$ on $\PP^1$. Let $X$ parametrize a family of length
$l\ge 2$ torsion quotients of $F$, supported in an open curve $S'$.
Write $\pi:Y\to X$ for the proper map ordering each quotient
$Q$ by subsheaves $0=Q_0\subset\cdots\subset Q_l=Q$ with
$\operatorname{length}(Q_i/Q_{i-1})=1$. Let
$\rho:Y\to(S')^l$ record their successive supports. Let
$\KK$ be a coefficient on $X$ such that $\CC(X,\KK)$
has total Betti dimension one. Suppose
\[
 \rho_!\pi^*\KK\simeq D\otimes\boxtimes_{i=1}^l M_i',
\]
where $D$ has total Betti dimension one. On a nonempty affine open
$S\subset S'$ suppose that each $M_i'$ realizes the same absolutely
irreducible nonconstant system $\mathcal A$ up to a constant line and a
shift, and that $P=\pr(S,\mathcal A)$ has dimension $l$.

On compactly supported Betti cohomology the image of pullback from $X$
is spanned, up to these constant factors, by the extension
by zero of
\[
  \sum_{\tau\in\mathfrak S_l}\sgn(\tau)\,
  \widetilde v_{\tau(1)}\otimes\cdots\otimes\widetilde v_{\tau(l)}
\]
for any compactly supported lifts $\widetilde v_i$ of a basis of $P$.
There is a motivic map in the opposite direction inducing
a retraction on Betti realization.
\end{lem}
\begin{proof}
Let $\mathcal Q$ be the open of the length-$l$ Quot scheme of $F$ over
$\operatorname{Sym}^lS'$ and $\widetilde{\mathcal Q}$ its full flag space.
Both are smooth of dimension $l\rk F$. Locally about any
finite support we can use an affine coordinate and trivialize $F$
on a common open. Framing the sections of the quotient then gives
a matrix on $\C^l$ with $\rk F$ module generators, an open condition.
For $\widetilde{\mathcal Q}$ one adds a stable full flag. The map to $\mathcal Q$ is
small. In its fibre square before adding generators and removing
frames, a pair of flags with simultaneous stabilizer $H$ varies in
an orbit of dimension $l^2-\dim H$, and the allowed matrices form
the space $\operatorname{Lie}H$. Each such space contains regular
diagonal elements in a simultaneous adapted basis. Thus on every
one of the finitely many orbits the repeated-root locus has strictly
smaller total dimension. The same bound proves smallness over
the ordered target $\mathcal Q\times_{\operatorname{Sym}^l S'}(S')^l$.

By intermediate extension \cite{BBD}, the direct image on the
ordered target carries the permutation action over permutations of
the coordinates. After forgetting the order its invariant summand
is the constant sheaf on $\mathcal Q$. The inclusion is the pullback unit.
The proper trace between the two smooth schemes divided by $l!$
gives the projection, since both statements hold over the simple
spectrum and the shifted direct images are intermediate extensions.
Pull back both arrows by proper base change to $X$ and tensor with
$\KK$. The two arrows are motivic.
We use the permutation action and its invariant projector
only on Betti realization. In particular the invariant part
of $H_c^*(Y,\pi^*\KK)$ is one-dimensional, whatever the
dimensions of the fibres of $Y\to X$.

On $S^l$ the exterior product system is absolutely irreducible.
In sheaf degree, each permutation action thus differs from the
usual permutation of the tensor factors by a scalar, and the scalars form a character.
After the degree signs in cohomology there are still only two
possibilities. Writing $R=\rho_!\pi^*\KK$, the composite
\[
 H_c^*(S^l,R)\longrightarrow
 H_c^*((S')^l,R)\longrightarrow H^*(S^l,R)
\]
uses extension by zero, then forgetting supports and restriction.
Both arrows are equivariant. Its image, ignoring constant lines
and shifts, is $P^{\otimes l}$ by K\"unneth and the absence of
invariants and coinvariants of $\mathcal A$. Taking invariants is exact in characteristic
zero, so the invariants in $P^{\otimes l}$ have dimension at
most one. They are either $\Sym^l P$ or $\bigwedge^l P$.
Since $\dim P=l\ge2$, only the latter is possible and it
has dimension one. Thus restriction identifies the invariant
line in the middle group with $\bigwedge^l P$. Each alternating
lift maps to a generator, on which the normalized trace is
nonzero.
\end{proof}

\section{A determinant on a path of Kummer integrals}
\label{mk:section}
Consider a path of $d\ge 2$ vertices. Put $\sigma_0=\sigma_d=0$
and label the edges by nonzero $\sigma_i\in\Q/\Z$ for $0<i<d$.
Let $A_i\subset\A^1$ be pairwise disjoint sets of $p_i\ge 1$
points, with $p_1\ge 2$. Each point $b$ carries a nonzero label
$w_b\in\Q/\Z$. Put $\eta_i=\sum_{b\in A_i} w_b$.
The labels are the local Kummer exponents. We call them
\emph{quadratic} if every nonzero label equals $1/2$.
On the open $U\subset\A^d$ where all bracketed factors are nonzero use
\[
 \cL=\prod_{i=1}^d\prod_{b\in A_i}[x_i-b]^{w_b}
             \prod_{i=1}^{d-1}[x_i-x_{i+1}]^{\sigma_i}.
\]
The condition at infinity is
\begin{equation}\label{path:interval}
    \sum_{k=i}^h\eta_k+\sum_{k=i-1}^{h}\sigma_k\ne0
             \quad(1\le i\le h\le d)
                         \quad\text{in }\Q/\Z .
\end{equation}

\begin{thm}\label{abs:clean}
Under \eqref{path:interval}, $H^*_c(U,\cL)$ is pure and concentrated
in degree $d$, with dimension
\[
  l=p_1p_d\prod_{1<i<d}(1+p_i).
\]
It is realized by the character projector on a smooth projective
model. Its determinant is a Fermat product whose labels belong
to the subgroup of $\Q/\Z$ generated by the given labels.
If the labels are quadratic and $d$ is even, the determinant
line is spanned by the class of a cycle with $\Q$-coefficients
of codimension $dl/2$ on the $l$th power of this model.
\end{thm}

\begin{proof}[Proof of Theorem~\ref{abs:clean}, reduction to a flag calculation]
Take $t=x_d$ and integrate first in the other $d-1$
variables. We shall identify the resulting local system,
up to a constant factor, with the integral over elementary
modifications at $t$. A flag of a length-$l$ quotient then
gives a functional on $l$ copies of this system. We allow
the support of the quotient to meet $\bigcup_{i<d}A_i$, so
Lemma~\ref{mk:survive} applies before passage to a projective
model.

\smallskip\noindent\emph{The projective model.}
In $(\PP^1)^d$ blow up the loci of consecutive coordinates
at infinity in decreasing order of their length, down to length
two. These are toric blowups. On each string at infinity take
reciprocal coordinates and divide by one pivot at the blowup
of the origin. Among the nonzero ratios the adjacent differences
have independent differentials when they vanish, since the
edges form a forest. At the zero ratios the same construction
recurs on shorter strings. Finite intersections have independent
equations because at most one finite mark occurs on each connected
block of equal coordinates. This gives a divisor with normal
crossings. The order on an exceptional divisor for $[i,h]$ is
the negative of the sum in \eqref{path:interval}. An
edge has a simple pole when one or both of its endpoints
tend generically to infinity at the common scale.
Thus the local monodromy about every boundary component is
nontrivial. For the inclusion $j_U$ of the open this gives
$j_{U,!}\cL\simeq Rj_{U,*}\cL$, so the extension is clean.
Affine vanishing and duality give concentration, and the compact
and ordinary weight bounds give purity.

Clear the denominators and take the faithful character of the
cyclic root cover. On a smooth projective toroidal resolution
of its normalization \cite{KKMSD} the boundary has zero cohomology
in this character. Over a stratum, after extracting the
root of a unit, the cover is monomial. The local inertias generate
a nontrivial subgroup fixing each toric sheet and acting by
translations on its orbits. Thus on the compact cohomology of
each inverse image of a point of the stratum the faithful projection
is zero, by stratification into these orbits. Proper base change
gives the assertion. This also proves that the character projector
and the opposite one give a perfect pairing with algebraic inverse.
The sum over the Galois orbit of the character is primitive
for a deck-invariant ample class, since its cohomology occurs
in one degree.
\renewcommand{\qedsymbol}{}
\end{proof}

\subsection{The diagonal flag}\label{path:flags}

Consider the first $j$ vertices, with $1\le j<d$, and
let the last edge of exponent $\sigma_j$ end at a variable
point $t$. In the calculation of this integral we require
only the disjointness and size conditions on the $A_i$
and the nonvanishing of the finite and edge labels.
The scalar integral is
\begin{equation}\label{path:scalar}
 P_j(t)=\CC\left(\A^j,
     \prod_{i=1}^j\bigg([x_i-x_{i+1}]^{\sigma_i}
           \prod_{b\in A_i}[x_i-b]^{w_b}\bigg)\right),
                \qquad x_{j+1}=t .
\end{equation}
We use two elementary compact integrals. An affine bundle
of rank $n$ contributes $\LL^n$ by smooth trace. A nonconstant
affine linear function with a nontrivial Kummer exponent has
zero compact integral. The power cover of $\G_m$ is
a torus, and translation by a root of unity acts trivially
on its rational motive. This follows by splitting at $1$,
since the class of a root of unity in
$\C^\times\otimes_{\mathbb Z}\Q$ vanishes. The relative
calculation follows by stratifying according to nonzero
minors and using localization.

We also need the integral on a projective hyperplane.
For a list $C=(\gamma_1,\ldots,\gamma_n)$ of nonzero labels
of sum zero, $n\ge2$, write
\[
  \JJ(C)=\CC\left(
  \left\{[y_1:\cdots:y_n]\in\PP^{n-1}:
        \sum_i y_i=0,\ \prod_i y_i\ne0\right\},
                   \prod_i[y_i]^{\gamma_i}\right).
\]
The coefficient descends under common scaling. As in
Proposition~\ref{parabolic:rank-one}, the coordinate power
map identifies this motive with a character summand of the
projective Fermat hypersurface. Each boundary stratum has
a coordinate stabilizer acting nontrivially in the character.
Weak Lefschetz and duality leave only degree $n-2$ in
this character. The coordinate sections on the sum-zero
hyperplane are in general position, so the compact Euler
characteristic with the rank-one coefficient is
\[
 \sum_{a=0}^{n-2}(-1)^a\binom na(n-1-a)=(-1)^{n-2}.
\]
Thus $\JJ(C)$ has total Betti dimension one.
For $n=2$ it is the unit.
If the integral also has coordinates of exponent zero, each
such coordinate may be removed at the cost of a shift $[-1]$.
To see this, allow the coordinate to vanish and solve for it.
The remaining space is a projective torus with a nontrivial
character, so its compact integral vanishes. Localization gives
the shift. The argument requires at least one nonzero label.

Set $V_0=\C$, $V_1=\bigoplus_{b\in A_1}\C$,
and inductively
\[
 V_j= V_{j-1}\oplus\bigoplus_{b\in A_j} V_{j-1},\qquad
 r_0=1,\quad r_1=p_1,\quad r_j=(p_j+1)r_{j-1}
                    \quad (j>1).
\]
Thus $r_i=\dim V_i$. Denote the summand indexed by
$b\in A_i$ by $V(b)$, a copy of $V_{i-1}$.
Keeping the decomposition of the first summand gives
$V_j=\bigoplus_{i\le j}\bigoplus_{b\in A_i} V(b)$.
At infinity use the flag $F$ of diagonal inclusions
\[
             V_0\subset V_1\subset\cdots\subset V_j .
\]
The image of $V_0$ is the line of all-ones vectors in $V_1$.
For $i>1$ the subspace $V_{i-1}\subset V_i$ is the
diagonal of all $p_i+1$ copies. At a finite mark $b$
take the two-step flag with first subspace $V(b)$.
The only endomorphisms preserving all these flags are
scalars. A block diagonal endomorphism preserving
the last diagonal has identical blocks on the $p_j+1$
copies, and induction finishes the proof. At $j=1$
this uses only the line spanned by the all-ones vector.

Define
\[
     \alpha_{j,b}=w_b+\sum_{k=i}^j\sigma_k
                      \quad (b\in A_i).
\]
Use labels $\alpha_{j,b}$ and zero at $b$, in that order.
For $D$ invertible preserving the flag at infinity let
$\Xi_j(D)$ be the product of the graded determinant
characters given recursively by
\begin{align*}
  \Xi_1(D)&=[\det D]^{-\sigma_1}
                 [D|_{V_0}]^{-\sum_{b\in A_1}w_b},\\
  \Xi_j(D)&=[\det D]^{-\sigma_j}
     [\det L]^{-\sum_{b\in A_j}w_b}\Xi_{j-1}(L),
      \qquad L=D|_{\Delta V_{j-1}} .
\end{align*}
The finite and infinite characters together are trivial
on common scalars. For $j>1$ the new finite blocks contribute
$r_{j-1}(\eta_j+p_j\sigma_j)$ to the scalar exponent, and
the old ones acquire $r_{j-1}\sigma_j$. Their sum cancels
$-r_j\sigma_j-r_{j-1}\eta_j$ from infinity. For $j=1$
the two exponents are $\eta_1+p_1\sigma_1$ and its negative.

\subsection{A modification at a finite mark}

Choose $a\in A_1$, take a basis vector $e$ of $V(a)$
and let $e^*$ be the corresponding coordinate row.
Let $\Theta$ act by $b$ on $V(b)$. Consider invertible
matrices $D$ preserving $F$ and subject to the following
conditions. In the column block of $b\ne a$ the only possible
nonzero rows of $D$ are its own block and the row $a$.
The diagonal block $B_b$ in such a column is invertible.
There is no condition on the column $a$. Set
\[
 v=D^{-1}e,\quad H=e^*v=\frac{\prod_{b\ne a}\det B_b}{\det D},
 \qquad m=e^* D,\qquad
        l_j(t)=m(\Theta-t)v/H .
\]
The cofactor formula shows that $H\ne0$. Let $I_j(t)$ be
the compact integral over this open set of matrices modulo
common scalars, with coefficient
\begin{equation}\label{path:integrand}
    \Xi_j(D)
    \prod_{b\ne a}[\det B_b]^{\alpha_{j,b}}\,
                            [l_j(t)]^{\alpha_{j,a}}.
\end{equation}
For example one can normalize $D$ to be the identity
on the innermost line of the flag. Denote by $I_j^0$
the integral with the entire last factor removed,
including its open condition, when $\alpha_{j,a}=0$.

\subsection{Calculation of the elementary integral}
\begin{prop}\label{path:recursive}
Whenever $I_j^0$ is defined it vanishes. Over the whole
affine $t$-line there is an isomorphism
\[
                  I_j(t)\simeq K_j\otimes P_j(t)
\]
where $K_j$ is a constant tensor product of shifted Tate
objects and Fermat lines $\JJ(C)$ with $|C|=3$. For quadratic labels
$K_j$ is a shifted Tate object.
\end{prop}

\begin{proof}[Proof of Proposition~\ref{path:recursive}]

\noindent\emph{One variable.}
For exponents $\alpha,\sigma$ with $\sigma\ne0$ and
parameters $A,B$ consider
\begin{equation}\label{path:one}
           {\CC}_z\left([z]^{-\sigma}
                   [A+Bz]^{\alpha+\sigma}\right).
\end{equation}
For $B=0$ the integral vanishes. Suppose $B\ne0$.
When $\alpha\ne0$, scaling by $-A/B$ for $A\ne0$ and
using vanishing for $A=0$ gives
\[
          \JJ_{\alpha,\sigma}[A]^\alpha[B]^\sigma ,
\quad
 \JJ_{\alpha,\sigma}={\CC}_z([z]^{-\sigma}[1-z]^{\alpha+\sigma}).
\]
If $\alpha+\sigma=0$, removal of $1$ gives
$\JJ_{\alpha,\sigma}=\one[-1]$. Otherwise
$\JJ_{\alpha,\sigma}=\JJ(-\sigma,\alpha+\sigma,-\alpha)$.
Both have Betti cohomology in degree one.

For $\alpha=0$ factor out $[B]^\sigma$. Fill in
$z=\infty$ and put $u=1/z$. The filled integral is
the integral of $[1+(A/B)u]^\sigma$ over the affine
$u$-line. It is $\LL$ supported at $A=0$.
The added point $u=0$ contributes the constant object.
In particular suppose there is another compact
integration in variables carrying a coefficient $G$
with integral zero, and $A$ depends on these variables,
with $B$ in the base. Then integration of
\eqref{path:one} against $G$ gives
\begin{equation}\label{path:zero}
         [B]^\sigma\LL\otimes{\CC}_{A=0}(G)
       \simeq [B]^\sigma\LL[1]\otimes{\CC}_{A\ne0}(G).
\end{equation}
Both isomorphisms follow from localization triangles. The
second uses the vanishing of the integral of $G$ over the whole space.

\smallskip\noindent\emph{The case $j=1$.}

Write $p=p_1$, $\sigma=\sigma_1$. Normalize $D$ by
making it fix the all-ones vector. Outside the first
row $m$ (indexed by $a$) the $b$-row is $d_b$ in column
$b$ and $1-d_b$ in column $a$, with $d_b\ne0$. Set
$u_a=1$ and $u_b=1-d_b^{-1}$ for $b\ne a$.
Then $\sum m_b=1$, $v=Hu$,
\[
        H^{-1}=m u,\qquad
        \det D=(m u)\prod_{b\ne a}d_b,\qquad
        l_1(t)=m(\Theta-t)u .
\]
The integrand is
\[
       \prod_{b\ne a}[d_b]^{w_b}\,
                   [m u]^{-\sigma}
                   [m(\Theta-t)u]^{w_a+\sigma}.
\]
On $\sum m_b=1$ the linear form $m u$ is nonconstant.
Thus $I_1^0=0$ if $w_a+\sigma=0$. In $I_1(t)$ the two affine
forms must have dependent linear parts, by integration
in $m$. Hence $(\Theta-y)u=(a-y)\one_{\rm col}$ for some
unique $y$, where $\one_{\rm col}$ is the all-ones
column. This gives
\[
       y\ne b\ (b\ne a),\qquad
       d_b=\frac{b-y}{b-a},\qquad
       m(\Theta-t)u=(a-y)+(y-t)m u .
\]
Every such $y$ occurs. There remain $p-2$ free affine
coordinates in $m$. Applying \eqref{path:one} with
$\alpha=w_a$ now gives
\[
           I_1(t)=\LL^{p-2}\JJ_{w_a,\sigma_1}\otimes P_1(t).
\]

\smallskip\noindent\emph{Induction.}

Let $j>1$, $U=V_{j-1}$, $r=\dim U$, $q=p_j$,
$\sigma=\sigma_j$, and $\alpha=\alpha_{j-1,a}$.
Index the copies of $U$ by $0$ and $s\in A_j$.
In the following computation $\Theta,e,e^*$ refer to the
space $U$, with $\Theta$ acting by $b$ on each $V(b)$
for $b\in\bigcup_{i<j} A_i$.
Write $L$ for the restriction of the new matrix to
the diagonal copy of $U$. Set
\[
     v_0=L^{-1}e,\quad H_0=e^*v_0,\quad m_0=e^*L .
\]
The matrix $L$ lies in the matrix open set at step $j-1$ before
imposing the condition on $l_{j-1}$. Write the new
matrix in blocks as
\begin{align*}
 D_{00}&=L-e\sum_s R_s,&
 D_{0s}&=e R_s,\\
 D_{s0}&=b_s e^*,&
 D_{ss}&=B_s=L-b_s e^*,&
 D_{ss'}&=0\quad (s\ne s',\ s,s'\ne0).
\end{align*}
Here the $R_s$ are rows and the $b_s$ are columns.
The form of the off-diagonal blocks follows from
the finite column conditions. The row sums of blocks
are all $L$ since $D$ preserves the diagonal. The
old diagonal blocks outside $a$ are unchanged,
and the remaining flag is the old one on $L$.
In particular $H_0\ne0$. Conversely these formulas
impose all flag and column conditions. Use the same
scalar normalization on $L$ and $D$.

Put $z_s=B_s^{-1}b_s$, $h_s=1+e^*z_s$.
These are free columns $z_s$ subject to $h_s\ne0$,
since $B_s=L(\id+z_s e^*)^{-1}$. Put
\[
       v_s=v_0+H_0 z_s,\qquad
       \delta=1-\sum_s R_s v_s .
\]
In particular $e^*v_s=H_0 h_s\ne0$. Taking a Schur
complement gives
\begin{align}
 \det D&=(\det L)^{q+1}\delta/\prod_s h_s ,
             &\det B_s&=\det L/h_s,\label{path:det}\\
 D^{-1}e&=(v_0,(-H_0 z_s)_s)/\delta .\nonumber
\end{align}
Eliminating the new blocks leaves on the first copy the matrix
$L-e\sum_s(R_s+R_s z_s e^*)$.
Consequently
\begin{equation}\label{path:last}
  H_0 l_j(t)= m_0(\Theta-t)v_0-
        \sum_s R_s\big((\Theta-s)v_0+(s-t)v_s\big).
\end{equation}
This last identity uses the row of $D$, including
the entries $R_s$ on the new copies.

Write $G(L)$ for the old coefficient without the
factor at $a$. The other factors in the new integrand,
including infinity, multiply to
\begin{equation}\label{path:G}
     G(L)\,[H_0]^\sigma[\delta]^{-\sigma}
                       \prod_{s\in A_j}[h_s]^{-w_s}.
\end{equation}
The new blocks have exponents $w_s+\sigma$,
the old blocks gain $\sigma$, and infinity contributes
$[\det D]^{-\sigma}[\det L]^{-\sum_s w_s}$ times
the old coefficient at infinity. This proves
\eqref{path:G} by \eqref{path:det} and the cofactor
formula for $H_0$. Since $\delta$ varies nontrivially
in the rows, $I_j^0=0$ whenever it is defined.

To compute $I_j(t)$, fix the columns and integrate the rows. Unless the linear parts in \eqref{path:last}
and $\delta$ are proportional, one can vary $\delta$
alone and obtain zero. Proportionality requires a common scalar $y$ such that
\begin{equation}\label{path:collapse}
               (\Theta-s)v_0=(y-s)v_s\quad(s\in A_j).
\end{equation}
The $e^*$ coordinate shows $y\ne s$ and
$h_s=(a-s)/(y-s)$. Conversely every $y$ outside
$A_j$ determines all columns $z_s$ uniquely, since
$H_0\ne0$. The proportionality locus is a graph,
also scheme-theoretically by these formulas.
There are $qr-1$ free affine row coordinates besides
$\delta$. We are left with
\[
 H_0 l_j(t)=A+(y-t)\delta,\qquad
 A=m_0(\Theta-y)v_0=H_0 l_{j-1}(y).
\]
Thus the coefficient in $\delta$ is \eqref{path:one}
with $B=y-t$, multiplied by
\[
            G(L)[H_0]^{-\alpha}\prod_s[y-s]^{w_s}.
\]
If $\alpha\ne0$ the factor $[A]^\alpha$ restores
the old integrand. If $\alpha=0$, the integral of $G(L)$ is $I_{j-1}^0$,
which vanishes by induction. Formula \eqref{path:zero} then
restores the old open condition. We have proved
\[
 I_j(t)=\LL^{qr-1}\JJ_{\alpha,\sigma}
  \otimes{\CC}_y\left(I_{j-1}(y)[y-t]^\sigma
                           \prod_{s\in A_j}[y-s]^{w_s}\right)
\]
with $\JJ_{0,\sigma}=\LL[1]$ by \eqref{path:zero}.
In particular the constants are given by
\[
  K_1=\LL^{p_1-2}\JJ_{w_a,\sigma_1},\qquad
  K_j=K_{j-1}\otimes\LL^{p_jr_{j-1}-1}
                 \JJ_{\alpha_{j-1,a},\sigma_j}\quad(j>1).
\]
For quadratic labels each factor $\JJ_{\alpha,\sigma}$ is
$\one[-1]$ or $\LL[1]$.

\end{proof}

\subsection{The moving coefficient}
Return to the hypotheses of Theorem~\ref{abs:clean}. Set
\[
 \begin{gathered}
 j=d-1,\qquad r=r_j,\qquad f=p_d,\qquad l=fr,\\
 \Sigma_0=\bigcup_{i\le j} A_i,\qquad
 S'=\A^1-A_d,\qquad S=S'-\Sigma_0 .
 \end{gathered}
\]
We call the points of $\Sigma_0$ the old marks. At $b\in A_i$,
$i\le j$, the first grade has dimension $c_b=r_{i-1}$ and
label $\alpha_{j,b}$. At infinity the graded characters of
$\Xi_j$ have exponents $\beta_h^{(j)}$ and multiplicities $n^\infty_h$
given by
\[
 \begin{aligned}
 \beta_0^{(j)}&=-\sum_{k=1}^j(\sigma_k+\eta_k),
       & n^\infty_0&=1,\\
 \beta_h^{(j)}&=-\sum_{k=h}^j\sigma_k
                   -\sum_{k=h+1}^j\eta_k,
       & n^\infty_h&=r_h-r_{h-1}\quad(1\le h\le j).
 \end{aligned}
\]
Let $\lambda(u,v)$ denote the interval sum on the left of
\eqref{path:interval} for $[u,v]$. Then
\[
  \beta_h^{(j)}=-\lambda(h+1,j)\quad(h<j),\qquad
  \beta_j^{(j)}=-\sigma_j,\qquad
  \beta_h^{(j)}-\eta_d=-\lambda(h+1,d)\quad(h\le j).
\]
Thus all infinity labels remain nonzero after twisting by
the characters at $A_d$. The only possible zero labels
among the retained grades occur at old marks.
Let $\gamma^{[n]}$ mean $n$ copies of $\gamma$. Omitting
the zero entries, form the two lists
\[
 \begin{aligned}
 B_0&=\left((\alpha_{j,b}^{[c_b]})_{b\in \Sigma_0},
               ((\beta_h^{(j)})^{[n^\infty_h]})_{0\le h\le j}\right),\\
 B&=\left((\alpha_{j,b}^{[c_b]})_{b\in \Sigma_0},
        ((\beta_h^{(j)}-\eta_d)^{[n^\infty_h]})_{0\le h\le j},
                              (w_b^{[r]})_{b\in A_d}\right).
 \end{aligned}
\]
The zero-sum condition is scalar invariance of
\eqref{path:integrand}, with the compensating twist
at infinity in the second list.

For a local monodromy matrix $T$, the Jordan columns for
an exponent $\alpha$ are the column lengths of the partition
of Jordan block sizes at eigenvalue $\exp(2\pi i\alpha)$.
The $k$th column counts blocks of size at least $k$.
The variation rank is $\rk(T-1)$.

\begin{lem}\label{mk:rigid}
Put $\mathcal P=P_j(t)\prod_{b\in A_d}[b-t]^{w_b}$,
a coefficient on $S'$. On $S$ its Betti realization is
$\mathcal A[-j]$ for an absolutely irreducible rank-$r$ local system $\mathcal A$.
Its local Jordan columns, recorded with their exponents, are
\[
 \begin{array}{ll}
 b\in \Sigma_0 &(c_b,\alpha_{j,b}),\quad(r-c_b,0),\\
 b\in A_d &(r,w_b),\\
 \infty &(n^\infty_h,\beta_h^{(j)}-\eta_d)\quad(0\le h\le j).
 \end{array}
\]
Columns belonging to the same exponent are to be sorted by size.
The system is physically rigid and $\pr(S,\mathcal A)=H^d_c(U,\cL)$
has dimension $fr$.
\end{lem}
\begin{proof}
Starting at rank one, tensor at step $i$ by the fixed characters
in $A_i$, then take middle convolution with kernel
$[x_i-t]^{\sigma_i}$. We check that this computes the actual
compact integral on the whole affine $t$-line. By induction the
input, in perverse degree zero, is an intermediate extension.
It is lisse at the new fixed marks. In the coordinates
$(x_i,x_i-t)$ the twisted input and the kernel give an external
product of two intermediate extensions. At infinity the input
exponents after the kernel twist are
$\beta_h^{(i-1)}-\eta_i-\sigma_i$ (initially $-\eta_1-\sigma_1$).
They are all nonzero by \eqref{path:interval}. Thus direct image
across that section agrees with extension by zero. The compact
and ordinary convolutions coincide.

Even when $t$ is a fixed mark, the fibre coefficient, before
shifting, has no punctual subsheaf, so its compact $H^0$
vanishes. Its compact $H^2$ is computed on the lisse open.
There the coefficient has no coinvariants. At the first step
at least one of the $p_1\ge2$ nontrivial marks remains distinct
from $t$. At later steps the input is irreducible of rank at
least two, and a rank-one twist preserves irreducibility.
Thus the convolution of the two perverse inputs has stalks
only in degree $-1$. The same holds for its Verdier dual by
the agreement of the two convolutions and the argument with
opposite labels. Its costalks are therefore concentrated in
degree $1$, proving intermediate extension across all finite
marks. On the lisse open Katz's theorem
\cite[5.10.1--5.10.2]{Katz} gives irreducibility, since in
each case the twisted input has at least two actual finite
singularities. Undoing the shifts gives the sheaf of invariant
stalks in the stated degree.

In the Jordan rules of \cite[Proposition~1.2.1]{DR} the finite
variation rank at an old point is unchanged, and the action
on its variation image is multiplied by the kernel eigenvalue.
At a new point the variation rank is the input rank. A zero
resulting exponent on this image gives $c_b$ blocks of
size two at eigenvalue one. Otherwise it gives $c_b$ blocks
of size one at the stated exponent. All other blocks are
trivial. The correction to the sum of the finite variation
ranks in \cite[Theorem~2.4(i)]{MC} is the dimension of the
invariants at infinity after the kernel twist. This is zero
by the interval calculation. Thus the rank is $p_1$
at step one and $r_{i-1}+p_i r_{i-1}=r_i$ afterwards.
In particular $r_i\ge 2c_b$ at every old or new mark, as
required in the size-two case. At infinity the input columns
are shifted by $-\sigma_i$
after the fixed twist and a column of length $r_i-r_{i-1}$
is inserted at $-\sigma_i$. If an input eigenvalue is one,
this is the rule lengthening all its blocks by one and filling
out with singletons. The inserted column is at least as long as
the previous first column. This gives the displayed list.

The finite flag varieties have total dimension
$\sum_{b\in \Sigma_0}c_b(r-c_b)=r^2-\sum_{b\in \Sigma_0}c_b^2$.
At infinity the dimension is
$\sum_{i=1}^j r_{i-1}(r_i-r_{i-1})=\sum_{b\in \Sigma_0}c_b^2-1$.
For each local matrix the dimension of its conjugacy class
is twice the corresponding flag dimension, by the Jordan
column formula for the centralizer. The sum is $2r^2-2$,
so the index of rigidity is two and Katz's rigidity criterion
applies \cite{Katz}. There are no invariant stalks
at infinity or $A_d$. At the old finite points the compact
integral already includes the invariant stalks. Integrating
in $t$ therefore gives the parabolic cohomology. Its dimension
is $\sum_{b\in \Sigma_0}c_b+fr+r-2r=fr$.
\end{proof}

\subsection{Compact integration with two fixed ends}\label{mk:frame}
Following Crawley--Boevey \cite{CB}, by a \emph{parabolic bundle}
we mean a vector bundle equipped with flags in the marked
fibres. Morphisms preserve the flags. The Kummer labels specify
characters on the graded determinants, and no stability weights
are needed.

At each mark $p\in \Sigma_0\cup A_d\cup\{\infty\}$ denote the
column lengths and exponents in Lemma~\ref{mk:rigid} by
$(h_{pa},\alpha_{pa})$, with $a$ indexing the grades of
the flag at $p$. Consider the star-shaped quiver with arrows towards the centre.
Its central
vertex has dimension $r$ and its arm at $p$ has successive
dimensions $r-\sum_{a\le k}h_{pa}$, stopping before zero.
For a dimension vector with successive drops $b_{pa}$,
including the final drop to zero, its scalar exponent is
$\sum_{p,a}\alpha_{pa}b_{pa}$. This is the character exponent
of a scalar acting on the corresponding graded determinants.

First order the columns for each eigenvalue by decreasing
size. The drops are then the successive rank losses on
multiplying the factors $T_p-\exp(2\pi i\alpha_{pa})$,
where $T_p$ denotes local monodromy at $p$.
By Crawley--Boevey \cite[Theorem~1.5]{CB} the vector
is a positive real root and has no proper decomposition
into positive roots each of scalar exponent zero.
We need this assertion for decompositions in which every
summand has positive central dimension. For these it holds
in any order of the pairs $(h_{pa},\alpha_{pa})$ along
each arm. Swapping adjacent drops is a simple
reflection. It preserves the central entry, hence preserves
positivity for these roots. Swapping the labels at the same
time preserves each summand's scalar exponent. In particular
we may reverse the graded lists to pass from the increasing
flags used here to the decreasing flags of \cite{CB}.

The real root is primitive by its quadratic form
being one. Thus the coprimality condition with the
degree in \cite[Theorem~1.1]{CB} holds in every
degree. Write $E_i$ for the resulting unique indecomposable
parabolic bundle of degree $i$ with these graded dimensions.
The same theorem gives a positive
root for every indecomposable summand of any
parabolic bundle, without a coprimality condition
in this direction. In a decomposable bundle some
summand must therefore have nonzero scalar exponent.
Scaling that summand gives a one-dimensional torus on which
the determinant character is nontrivial. For $E_i$, the
algebra $\End_{\rm par}(E_i)$ of flag-preserving endomorphisms
is local. Its group of units modulo scalars is the split
unipotent group
\[
 U_i=1+\rad\End_{\rm par}(E_i),\qquad u_i=\dim U_i .
\]

In degree zero the bundle is the trivial one on $V_j$ with the
diagonal flag at infinity and the subspaces $V(b)$ at the old
marks. Its endomorphisms are scalars, so $u_0=0$ and
$E_{fr}=E_0(f)$ has $u_{fr}=0$. Fix graded determinant frames
on all representatives. We use two kinds
of maps between fixed bundles, each taken modulo one scalar.
\begin{itemize}
\item An upper elementary inclusion with support $t\in S'$
carries each old marked subspace isomorphically to the
corresponding subspace. Its quotient grade at that mark may
be singular. At infinity and at $A_d$ all grades are invertible.
\item An \emph{exchange} at a mark is an isomorphism $g$
of the underlying bundles such that $g(G)$ is complementary
to the new subspace $K$, where $G$ is the old subspace.
The two graded maps are the projection of $g(G)$ onto the
new quotient and the inverse of $K\xrightarrow{g^{-1}}E_p\to E_p/G$,
where $E_p$ is the source fibre. The other flags are preserved.
One may exchange at several distinct marks simultaneously.
\end{itemize}
The coefficient is the product of the characters of the graded
determinant multipliers. At an old mark we omit the quotient
grade from the elementary coefficient, so the map on that
grade may be singular. Every retained grade must be
invertible, even if its exponent is zero. The
scalar ambiguity can always be removed by the first line at
infinity, which stays invertible. Equivalently, the product defining
a root of order $M$ is homogeneous of degree $nM$, and the root
coordinate has scalar weight $n$.
For each arrow divide the compact integral by $\LL^{u_{\rm in}}$,
where $u_{\rm in}$ is the dimension of the input group modulo
scalars. Write $M'_i$ for the resulting elementary integral from
$E_i$ to $E_{i+1}$, and $M_i$ for its restriction to $S$.

\begin{lem}[Composition with frames]\label{mk:frames}
For a chain of these arrows with fixed indecomposable ends and
variable intermediate parabolic bundles, the compact direct image
over the ordered supports, divided by $\LL^{u_{\rm in}}$, is
the product of the normalized elementary and exchange integrals.
This includes a final exchange with fixed output.
\end{lem}
\begin{proof}
Starting with the fixed input, a positive step is given by a
line in the fibre and the corresponding upper lattice. At a
selected mark the image of the old subspace must keep its
dimension, an open condition. The intermediate subspace is then
forced. Exchanges choose complementary subspaces in a Grassmannian
open. Finally choose an isomorphism to the prescribed output modulo
scalars. This constructs the chain as a scheme without frames at
the intermediate bundles. The locus of a given intermediate
isomorphism type is locally closed. On the locally closed stratum
of a fixed splitting type, it is given in a trivialization by
an orbit of the automorphism group of the split bundle.
The determinant characters multiply without intermediate
frames.

Fix the prefix ending at a decomposable intermediate bundle.
Precompose the continuation by the torus scaling a summand
of nonzero scalar exponent. In the lattice description this transports the later lattices and
flags and adjusts the final identification. It preserves all
supports. For a last exchange it changes the isomorphism to
the fixed output, keeping the image of the specified subspace
fixed as a subspace. Even here the multiplier is the graded
character on the input. The torus need not preserve the fixed
complementary subspace. Multiplication of root coordinates
realizes this identity of coefficients.

The compact direct image of these continuations vanishes.
To see this, integrate also over the acting torus. By change of
variables the result is the original image tensored with
$\CC(\G_m)$, which contains a shift of the original image as
a summand. The nontrivial Kummer character makes the same
integral zero.
Relatively, split the bundle at a geometric generic point of
the prefix stratum, descend its summands to a finite extension,
and extend the splitting over a finite \'etale cover of a dense
open. Finite trace, localization and Noetherian induction give
vanishing over the whole stratum with the ordered supports
retained. At each intermediate place remove first the complement
of the closure of the indecomposable orbit and then its boundary.
Doing so in chronological order gives an isomorphism of compact
direct images.

Add identifications with the chosen representatives modulo
scalars at the intermediate places. On each reduced stratum
of the indicated type, the flag-preserving maps from the fixed
representative form a vector bundle by cohomology and base
change, since the dimension of this Hom space is constant.
The invertible locus is smooth and surjective over the stratum,
and its fibres are principal homogeneous spaces for the
automorphism group by precomposition. After scalar normalization
the resulting torsors under the $U_i$
have relative compact traces $\LL^{u_i}$ by the successive
affine bundles of a split unipotent torsor. With frames the space
is a product of two-ended arrow spaces. Dividing by these frame
factors and the one initial factor gives one division for the
input of every arrow. The calculation holds over the support
product, including its diagonals.
\end{proof}

\subsection{An elementary step followed by one exchange}
At $a\in A_1$ let $\operatorname{rot}_a$ increase degree by one by allowing a simple
pole in the first line, keeping the old quotient as a hyperplane
and the pole as the last grade. The inverse kills this last
quotient. Thus $\operatorname{rot}_a$ preserves indecomposability and identifies
automorphism groups. Use a fixed local coordinate to identify
the rotated determinant lines. Write $D_i$ for the normalized
compact exchange from $E_i$ to $\operatorname{rot}_a(E_{i-1})$. For $1\le i<l$,
\begin{equation}\label{mk:slide}
 M_i\otimes D_{i+1}\simeq D_i\otimes M_{i-1}
                  \qquad\text{on }S .
\end{equation}
To see this, compose the inclusion at $t$ with the exchange at
$a$. The fibre map at $a$ is invertible, so the new hyperplane
can equally be chosen before the inclusion. The two chains are
isomorphic, with identical determinant multipliers. Undoing $\operatorname{rot}_a$
in the rotated elementary step leaves the multipliers unchanged
in the fixed local frame. Apply Lemma~\ref{mk:frames} to each
order. The automorphism group of $\operatorname{rot}_a(E_{i-1})$
modulo scalars has dimension $u_{i-1}$.

To start the recursion we compute $M_0\otimes D_1$ directly. The first line at $a$ maps
to a unique line at the intermediate step since $t\ne a$.
Increase the degree of $E_0$ by allowing a simple pole
in the direction $e$ at $a$. The resulting bundle
$E^\sharp$ has the rotated flag at $a$, with first
space $V'_a=V_j/V(a)$ and last quotient the pole line.
Use the original flag elsewhere. Consider a map
$T:E_0\to E^\sharp$ with length-one quotient at $t$.
Require it to respect flags elsewhere and require
$T(a)e$ transverse to $V'_a$. In the target row $a$
take the polynomial convention for $\OO(a)$, so that
constant maps of the identical untwisted row acquire
the factor $z-a$. Normalize by a common scalar. Then
all rows except row $a$ are the corresponding rows
of a constant invertible matrix $D$. The leading
coefficient of the remaining row is $m=e^*D$.
At infinity $D$ preserves $F$. At $b\ne a$ the
finite flag condition is exactly the column condition
on $D$ and the vanishing at $z=b$ of the entries of
row $a$ in that column block. Consequently this row is
\[
             m(z-\Theta)+\kappa e^*
\]
and the determinant is
\[
       \det T(z)=\det D\,\big(z-m\Theta v+\kappa H\big).
\]
Since $H\ne0$, the point $t$ determines
$\kappa=l_j(t)$. Transversality at $a$ says
$\kappa\ne0$. The image of the source line in the
pole quotient has multiplier $\kappa$ in the chosen
frames. This gives \eqref{path:integrand}. At $c\in A_d$ the
local monodromy is scalar by Lemma~\ref{mk:rigid}. The additional
factor there is $[\det D\,(c-t)]^{w_c}$.
Together these contribute $[\det D]^{\eta_d}$, cancelled
by the compensating twist at infinity, and the factors
$\prod_{c\in A_d}[c-t]^{w_c}$ of $\mathcal P$.
Thus Proposition~\ref{path:recursive} computes
$M_0\otimes D_1$ on $S$. Iterating \eqref{mk:slide} gives
\begin{equation}\label{mk:undivided}
          M_i\otimes D_{i+1}\simeq K_j\otimes\mathcal P
                  \qquad(0\le i<l).
\end{equation}
Since $D_{i+1}$ is constant and $M_i\otimes D_{i+1}$ realizes
an absolutely irreducible local system in one degree, a second
independent class of $D_{i+1}$ would split that system or
produce a second degree. Hence $D_{i+1}$ has total Betti
dimension one and $M_i$ realizes an irreducible local system
up to a shift.

\begin{lem}\label{mk:sing}
Each $D_{i+1}$ is a shifted Tate twist of a Fermat line. Its
labels belong to the original subgroup of $\Q/\Z$.
\end{lem}
\begin{proof}
Forget the flag at $a$. The two resulting bundles are isomorphic
since the exchange integral is nonzero.
Identify them and let $\mathfrak A$ be the endomorphism algebra of
the coarsening and $H=\mathfrak A^\times$. If the input specifies a
line spanned by $v$ and the output the hyperplane with
equation $\lambda$, the framed open condition on $g\in H$
is $\ell(g)=\lambda g v\ne0$. Taking $\ell(g)=1$ fixes
the common scalar and gives
\begin{equation}\label{ph:linear}
  D_{i+1}\simeq\LL^{-u_{i+1}}\otimes
              \CC(\{g\in H:\ell(g)=1\},\chi(g)).
\end{equation}
Here $\chi$ is a product of determinant characters on the
reductive quotient of $H$. On the merged block use
the hyperplane label on the entire determinant and the
difference of the labels on $\ell(g)$, by multiplicativity
of determinant for the two complementary grades. All other
grades are unchanged.

This $\chi$ is nontrivial. With unequal labels its scalar
restriction is nontrivial by the original scalar balance.
With equal labels, triviality would give a coarsened
bundle on which all summand scalings have trivial character.
It is decomposable since its quadratic form is $1+(r-1)>1$.
In each indecomposable summand duplicate the merged step
to replace its drop $c$ by $(0,c)$, preserving the
endomorphisms and hence indecomposability. Choose a
summand with $c>0$. The simple coroot at the inserted
vertex pairs to $c$, so subtracting the simple root gives
a root with drops $(1,c-1)$, positive because its centre
is positive. Here the simple lowering operator for the inserted
vertex is injective on the positive weight-$c$ space of the
adjoint representation, by the $\mathfrak{sl}_2$ root string.
Permute these two positions for all summands
if necessary. This is a forbidden decomposition with
unchanged scalar characters.

Write $\mathfrak A/\rad \mathfrak A=\prod_\nu\operatorname{Mat}_{a_\nu}(\C)$
and $\chi=\prod_\nu\chi_\nu(\det g_\nu)$. If $\ell$ were
nonzero on the radical, its level set would be an affine
bundle over the entire product of general linear groups
and the compact integral would vanish by the nontrivial
character. Hence the radical contributes an affine factor.
On the quotient write $\ell=\sum_\nu\tr(C_\nu g_\nu)$.
Every $C_\nu$ is invertible. Otherwise choose a basis with
a zero column and scale the corresponding row of $g_\nu$.
Stratifying by a nonzero entry of that row exhibits a free
torus factor with Euler characteristic zero, even with
the character. A complex of total Betti dimension one has Euler
characteristic $\pm1$. Change variables to make
$\ell=\sum_\nu\tr(g_\nu)$.

On a cell for upper triangular left multiplication write
each $g_\nu=u_\nu t_\nu p_\nu$, with upper unitriangular
$u_\nu$, diagonal $t_\nu$ and chosen representative
$p_\nu$ of the flag coset. If some $p_\nu$ has a nonzero
lower entry, solve the trace equation for the matching
upper entry of $u_\nu$, stratifying to fix that entry.
The diagonal variables stay free and a nontrivial Kummer
factor kills the integral. Otherwise only upper triangular
matrices remain. Off-diagonal coordinates give affine
factors and the diagonal integral is
\[
                \sum_j t_j=1,\qquad t_j\ne0,\qquad
                          \prod_j[t_j]^{\gamma_j},
\]
where the list repeats the exponent of $\chi_\nu$ exactly
$a_\nu$ times. Adjoin $-\sum_j\gamma_j$ as the label of
the homogenizing coordinate. If $n_0$ labels in this list
vanish and $C$ is the list of the others, Section~\ref{path:flags}
gives $\JJ(C)[-n_0]$ for the diagonal integral. The affine
factors contribute $\LL^{\dim\rad \mathfrak A+\sum_\nu\binom{a_\nu}2}$
before the normalization in \eqref{ph:linear}. All exponents
come from products and quotients of the original characters.
\end{proof}

\subsection{The two endpoint integrals}\label{mk:terminal}
Let $\Sigma=\Sigma_0\cup A_d\cup\{\infty\}$, $\Omega=\omega_{\PP^1}(\Sigma)$,
$E=E_0$ and $m=|\Sigma_0|$. In the projective space of flag-preserving
maps $T:E\to E\otimes\Omega$, let $X'$ be defined by the following
conditions on the graded residues.
At $b\in \Sigma_0$, the graded map on $V(b)$ is invertible and the
graded map on $V_j/V(b)$ is zero. At $A_d$ and infinity all grades are
invertible.
Use the graded determinant characters defining $B$ on
the invertible grades. We keep their invertibility even
where the exponent vanishes. Denote the coefficient by $\KK$.
Since the first grade at infinity is a line,
we can normalize it to the identity.

The image of $T$ lies in the lower modification $F$ of $E\otimes
\Omega$ requiring values in $V(b)$ at each $b\in \Sigma_0$. In polynomial
coordinates for $\Omega=\OO(m+f-1)$, with $z$ the affine
coordinate, the injection of $F=E(f)$ multiplies the row
block $V(b)$ by $\prod_{b'\in\Sigma_0\smallsetminus\{b\}}(z-b')$.
In particular its kernel on fibres at $b$ is
$K_b=\bigoplus_{b'\in\Sigma_0\smallsetminus\{b\}}V(b')$, and its leading matrix is
the identity. The induced map to $F$ takes $V(b)$ isomorphically
onto $F_b/K_b$ after projection. Its cokernel is a flat family
of length $l=fr$ supported in $S'$. The degree
difference is $fr$, the map is invertible at infinity and
at $A_d$, and it is injective as a map of sheaves on
each fibre. Conversely these
conditions recover $X'$.

Order the quotient, writing $\pi:Y\to X'$ and $\rho:Y\to(S')^l$
as in Lemma~\ref{mk:survive}. The last bundle $F$ carries the
rotated flags with first spaces $K_b$ and unchanged flags elsewhere.
Inverse rotation at all $b\in \Sigma_0$ requires the $V(b)$
row of $F=E(f)$ to vanish at $b$. In polynomial frames the
resulting subbundle is $E(f-1)$ embedded in $F$ by the row
multipliers $z-b$. The recovered first space at $b$ is $V(b)$
and the leading matrix at infinity is the identity. Thus the
inverse rotation gives $E_{(f-1)r}$, proving indecomposability.
Let $D_\partial$ denote
the simultaneous exchange integral from $E_l$ to the parabolic
bundle $F$. Lemma~\ref{flag:marked-transport} identifies the ordered
space with the chain ending in this exchange. At each
$b\in\Sigma_0$ the transported subspace $V(b)$ is complementary to
$K_b$ in the last fibre. Only the initial graded piece is used here.
The leading matrix and the fixed nonzero factors at retained
grades identify the character of the chain with $\pi^*\KK$,
up to choices of roots of constants. Lemma~\ref{mk:frames} gives
\begin{equation}\label{mk:endprod}
 \rho_!\pi^*\KK\simeq D_\partial\otimes
                          \boxtimes_{i=0}^{l-1} M'_i ,
\end{equation}
since $u_0=u_l=0$.

To compute the two constant integrals in this construction,
put
\[
 e=\sum_h\binom{n^\infty_h}2+\sum_{b\in \Sigma_0}\binom{c_b}2,\qquad
 n_0=\sum_{b\in \Sigma_0:\,\alpha_{j,b}=0}c_b.
\]
Then
\begin{equation}\label{mk:two}
 \CC(X',\KK)\simeq \LL^{e+f\binom r2}\JJ(B)[-n_0],
 \qquad D_\partial\simeq\LL^e\JJ(B_0)[-n_0].
\end{equation}

For the first identity let $\BB=\mathcal E\!\mathrm{nd}_{\rm par}(E)$
be the sheaf of endomorphisms preserving the flags.
The graded residues give the exact sequence
\[
 0\longrightarrow\BB^\vee\otimes\omega_{\PP^1}
 \longrightarrow\BB\otimes\Omega
 \longrightarrow\bigoplus_{p\in\Sigma,h}
                         \End(\Gr_h E_p)\longrightarrow0.
\]
In an adapted frame $\BB$ consists of block upper
triangular matrices modulo a local parameter. The trace
annihilator of this flag algebra consists of the strictly
block upper triangular matrices. Thus the logarithmic forms
with all graded residues zero are exactly the forms whose
trace pairing with $\BB$ is regular. Now $h^0(\BB)=1$ and
$\chi(\BB)=1$ by the flag dimensions in Lemma~\ref{mk:rigid}.
Thus $H^1(\BB)=0$. By Serre duality the residue map on
global sections is injective and its cokernel embeds in
$H^0(\BB)^\vee$. The residue theorem for $\tr T$ gives
one nonzero relation, the vanishing of the sum of the
graded traces. This is therefore the whole relation space.
Setting the omitted grades to zero leaves the same trace
condition on the remaining blocks.

For the second identity an exchange is an invertible constant
matrix $g$ preserving the flag at infinity with all diagonal
blocks $g_{bb}$ invertible, modulo scalars. The map recording
its graded blocks at infinity and its $g_{bb}$ is linear on
the ambient flag algebra. On its strictly flag-lowering ideal
the image in $\bigoplus_b\End(V(b))$ is exactly the total
trace-zero hyperplane. Its annihilator consists of the block
diagonal matrices preserving the infinity flag, hence of
scalars. The ideal has dimension $\sum_b c_b^2-1$ by
Lemma~\ref{mk:rigid}, so it maps isomorphically to this
hyperplane. For arbitrary graded blocks at infinity choose
any lift in the flag algebra, then use the ideal to attain
the desired $g_{bb}$. Consequently the only relation is
equality of the two total traces. Changing one set of signs
gives the same hyperplane
calculation. The marks in $A_d$ contribute $[\det g]^{\eta_d}$,
restoring the original infinity labels of $B_0$.

In either hyperplane, stratify each invertible matrix by its
left upper triangular coset as in Lemma~\ref{mk:sing}. A
nonzero entry below the diagonal allows one to solve the trace
relation for a single upper unipotent coordinate. All diagonal
coordinates then vary freely modulo common scaling and the
coefficient on that torus is nontrivial. Only the upper
triangular stratum contributes. The strictly upper triangular entries contribute
$e+f\binom r2$ affine coordinates for $X'$ and $e$ for
the exchange. The diagonal variables account for the difference
between a Tate twist and a shift here. At each old mark $b$
the $c_b$ invertible entries of the retained block all have
exponent $\alpha_{j,b}$ in both integrals. The omitted
block is zero in the first calculation and has no independent
entries in the second. It contributes no diagonal variables.
The new blocks have exponents $w_b\ne0$, and the two sets of
infinity exponents $\beta_h^{(j)}-\eta_d$ and $\beta_h^{(j)}$
are nonzero by \eqref{path:interval}. Thus the diagonal lists
before deletion are $B$ and $B_0$ with precisely the same $n_0$
zero labels reinserted. Deleting any one of these variables
gives $[-1]$ by localization on the projective hyperplane
of Section~\ref{path:flags}. This proves both formulas in
\eqref{mk:two}.

Put $T_0=\sum_{b\in \Sigma_0}c_b^2+\sum_h (n^\infty_h)^2=2e+2r$.
Since $|B_0|=2r-n_0$ and $|B|=2r+fr-n_0$, the two Betti
degrees are
\[
 \begin{aligned}
 \CC(X',\KK)&:\quad 2e+2f\binom r2+|B|-2+n_0=T_0+fr^2-2,\\
 D_\partial&:\quad 2e+|B_0|-2+n_0=T_0-2.
 \end{aligned}
\]
They equal the dimensions of the respective projective
trace hyperplanes.

\subsection{Trace and extension to a projective variety}
\begin{proof}[Conclusion of the proof of Theorem~\ref{abs:clean}]
Extend by zero from $S^l$ to $(S')^l$ in \eqref{mk:endprod},
then take the normalized trace of Lemma~\ref{mk:survive}.
Tensor the entire map with $\bigotimes_{i=0}^{l-1}D_{i+1}$.
By \eqref{mk:undivided} we obtain a morphism
\begin{equation}\label{mk:unshift}
 D_\partial\otimes K_j^{\otimes l}\otimes
          \CC(S,\mathcal P)^{\otimes l}
 \longrightarrow
 \CC(X',\KK)\otimes\bigotimes_{i=0}^{l-1}D_{i+1}.
\end{equation}
Here we use the tensor products $M_i\otimes D_{i+1}$
directly, so the construction requires no inverse to an
exchange motive. By Proposition~\ref{path:recursive},
Lemma~\ref{mk:sing} and \eqref{mk:two}, we can write
\[
 D_\partial\otimes K_j^{\otimes l}=L[-m_L],\qquad
 \CC(X',\KK)\otimes\bigotimes_{i=0}^{l-1}D_{i+1}=R[-m_R],
\]
where $L,R$ are Chow motives with one-dimensional Betti
realizations. We include all powers of $\LL$ in $L,R$,
so each realization lies in the degree equal to its weight.

Put $U^\circ=U\cap\{x_d\in S\}$. Its character integral is
$\CC(S,\mathcal P)$. On Betti cohomology the map from this
integral to $H^d_c(U,\cL)$ is the parabolic quotient of
Lemma~\ref{mk:rigid}. It is onto by the exact sequence for the
missing finite stalks. The functional \eqref{mk:unshift}
factors through the determinant line of this quotient and is
nonzero there. The normalized trace first averages
over permutations. By Lemma~\ref{mk:survive} restriction
is injective on the invariant line, so a tensor whose
parabolic image is zero has trace zero. The identifications
of the irreducible systems on $S$ differ only by scalars.
Hence on the quotient the projector is ordinary alternation
on the underlying $l$ vectors.

Let $\mu_L,\mu_R$ be the weights of the Betti lines. A nonzero
map on the determinant preserves both weight and degree, so
\[
 \mu_R=\mu_L+dl,\qquad \mu_R+m_R=\mu_L+m_L+dl .
\]
Thus $m_L=m_R$. After cancelling this common shift extend the map from
the product of open root covers over $(U^\circ)^l$ to the
product of our projective models. For the proper boundary $Z$,
\[
 \Hom(\CC(Z)[-1]\otimes L,R)=0 .
\]
For smooth projective $Z$ this is negativity of Chow motives
(the higher Chow index is negative). For a singular $Z$ use
the proper descent triangle for a resolution and induction on
the centre and its inverse image, with the same vanishing for
every strictly negative shift of the source. This works also
for deck projections. Localization gives a lift, which between
Chow motives is a correspondence. All lifts induce the same
nonzero map on the Betti determinant, since the compact
classes surject onto the parabolic quotient.

This identifies $\det H_c^d(U,\cL)$ with $R\otimes L^\vee$
by algebraic correspondences on realization. For the inverse write $L_-,R_-$ for the Chow lines obtained
by negating all labels. Poincar\'e duality on the Fermat factors
and the Tate pairings identify $L_-$ with
$L^\vee(-\mu_L)[-2\mu_L]$, and similarly for $R_-$. Hence
$R_-\otimes L_-^\vee$ is dual to $R\otimes L^\vee$ with
twist $(-dl)[-2dl]$, exactly the twist for duality on the
$l$-fold product of the projective $d$-folds. The transpose
of the functional for the opposite characters therefore maps
back to the required determinant line. Its composite with
the original functional is nonzero by perfect duality of
the opposite character spaces. Dividing by that scalar gives
the inverse on realization. For quadratic labels the Fermat lines
are Tate by the two families of maximal linear spaces on a
split even-dimensional quadric, and the determinant line is
spanned by a cycle with $\Q$-coefficients when $d$ is even.
\end{proof}

\paragraph{A rank-sixteen example.}
Take $(p_1,p_2,p_3,p_4)=(2,1,1,2)$ with all labels equal to
$1/2$. Each interval in \eqref{path:interval} has odd total
multiplicity. Here $r=8$, $f=2$, and both lists of block sizes
are $1,1,2,4$. The old exponents are $0,0,1/2,0$.
Thus $n_0=6$ and $e=14$. The two lists have lengths
$|B|=26$ and $|B_0|=10$. Their quadratic characters give
$\JJ(B)\simeq\LL^{12}$ and $\JJ(B_0)\simeq\LL^4$.
Formula~\eqref{mk:two} now gives
\[
       \CC(X',\KK)=\LL^{82}[-6],
           \qquad D_\partial=\LL^{18}[-6].
\]
Here $T_0=44$, so the two cohomological degrees are $170$
and $42$. The endpoints differ by $\LL^{64}$. The recurrence
for the elementary constant gives $K_3=\LL^5[-1]$. Write
the product of the sixteen exchanges on realization as
$\LL^u[-v]$. In
\eqref{mk:unshift} the constant factor on the left is
$\LL^{98}[-22]$. The determinant line contributes weight
and degree $64$, so comparison of weights gives
$2(82+u)=2\cdot98+64$, and comparison of degrees gives
$6+v=22$. Thus $u=48$ and $v=16$. The normalized line has
Tate exponent $82+48-18-80=32$.
This constructs a class of codimension $32$ on the sixteenth
power. The terminal calculation includes quotients with repeated
support on any of the four old marks.

\Needspace{16\baselineskip}
\part{Rigid local systems and their tensor products}
\section{Specialization and weight-graded pieces}
\label{abs:section}

We now allow marked points on different vertices to coincide.
Specialization gives a determinant involving all weights.
In addition, a global section may contribute in degree $d-1$
for a path on $d$ vertices. We therefore construct the
projectors in length $d$ using only determinants of shorter
paths, then specialize one determinant map and separate the
weights.

Let $B\subset\PP^1$ be a finite set containing infinity and put
$C=\PP^1-B$. Write
\[
 O_d(B)=\{x\in C^d:x_i\ne x_{i+1}\ (1\le i<d)\}.
\]
We call the number $d$ of vertices the \emph{length} of the
path. The labels of the marked fibres and consecutive diagonals
are the local Kummer exponents in $\Q/\Z$. At each vertex
the labels on its fibres and incident edges sum to zero.
Write $\cL$ for the corresponding rank-one coefficient and
$D_d=\CC(O_d(B),\cL)$ for its compactly supported motive.
In $O_d(B)$ we delete every fibre over $B$ at every vertex,
even if its label is zero. Write $w_{i,c}$ for the label at $x_i=c$ and put
\[
  L_i(x_i)=\prod_{c\in B-\{\infty\}}[x_i-c]^{w_{i,c}},\qquad
  \cL=\prod_{i=1}^d L_i(x_i)
             \prod_{i=1}^{d-1}[x_i-x_{i+1}]^{\sigma_i}.
\]
The balancing condition determines the labels at infinity.
For a moving path of length $j$, assume the edge labels are nonzero and
add the factor $[x_j-t]^{\sigma_j}$, $\sigma_j\ne0$,
counted in the balance. The moving open $U_j(t)$ is obtained
from $O_j(B)$ by deleting only $x_j=t$, where $t\in C$.
Set $V_0=\one$ and
\[
        V_j(t)=\Gr^W_j H^j(U_j(t),\cL).
\]
From now on $V_j$ denotes this pure variation on $C$.
Theorem~\ref{abs:all} identifies it with the image of the
natural map $H_c^j(U_j(t),\cL)\to H^j(U_j(t),\cL)$.

\subsection{Splittings and determinants}\label{abs:weights}

Call a smooth projective variety admissible if it has algebraic
K\"unneth projectors and polarizations with algebraic inverses on
its cohomology. We use the same condition for a Chow summand, with the
K\"unneth projectors and polarizations required on that summand.
Here a Chow summand is cut out modulo rational equivalence.
The auxiliary projectors on its cohomology are required only
modulo Betti homological equivalence. We first work rationally,
keeping the whole Galois orbit of a character together.
For algebraic maps between such rational objects of equal
weight, images and kernels have algebraic projectors.
If $f^\dagger$ denotes the adjoint, choose a polynomial
equal to $1/x$ on the nonzero spectrum of $f^\dagger f$ and
zero at $0$. The composite of this polynomial in $f^\dagger f$
with $f^\dagger$ is inverse on the image, with image in the
orthogonal complement of the kernel. Positivity follows by
using the Weil operator, with which Hodge maps commute.
The polynomial may be chosen rational by the minimal polynomial.
This argument applies after coefficient extension by restriction
of scalars, or by using all the conjugates and conjugating the
coefficients in the adjoint.
It also proves that the condition passes to Chow retracts.
For a retraction $pi=1$, transfer the K\"unneth projectors
by $p$ and $i$ and use the orthogonal projection onto $\im i$
to restrict the inverse polarization. The condition is preserved
by sums, duals, tensor products and Chow twists
$(r)[2r]$. In particular the pure objects used here include
the Fermat lines. For a character nontrivial on every coordinate
the entire rational orbit occurs only in the middle degree, by
weak Lefschetz and duality. It is primitive, so the intersection
pairing and the projected diagonal give a polarization up to sign
and its inverse. The invariant middle line, when present, is
generated by a power of the hyperplane class.

In the category of Section~\ref{sec:parabolic-det}, call a motive
over $\C$ \emph{admissible} if it belongs to the thick
subcategory generated by these Chow objects, their finite
tensor products and their Tate twists. For such a motive $T$ we call
$\Gr^W_q H^n(T)$, computed in the mixed Hodge realization,
a \emph{weight-graded piece} of $T$. We recall why each such
piece is represented by a pure object as above, functorially
for motivic maps. Use the Chow weight complex
\cite[\S\S2.3--2.4 and Proposition~5.3.3]{Bon},
\cite{Heb}, \cite[Corollary~4.5]{Aok} and Hodge realization
\cite{Tub}. Take the additive idempotent completion $\mathcal A$
of the generators with their tensor products and Chow twists.
Its objects satisfy the preceding condition. Since $\mathcal A$
lies in the heart of the Chow weight structure,
 $\Hom(A,A'[i])=0$ for $A,A'\in\mathcal A$
and $i>0$. Thus the generated subcategory has a bounded weight
structure with heart $\mathcal A$. Its weight decompositions
are also Chow weight decompositions in the ambient category,
since the inclusion preserves the heart and the structures
are bounded. For the resulting complex $T^\bullet$ the
cohomological spectral sequence is
\[
 E_1^{p,q}=H^q(T^p)
 \quad\Longrightarrow\quad H^{p+q}(T),\qquad
 E_2^{p,q}=\Gr^W_q H^{p+q}(T).
\]
The first differential is algebraic. In each row its homology
is obtained by the preceding splittings, and purity kills the
higher differentials. In each total degree the induced
filtration is the weight filtration, by uniqueness of the
filtration with pure graded pieces of the indicated weights.
A homotopy of chain maps has no effect
on the second page. In particular two choices of weight
complex give algebraically isomorphic pure objects, by applying
the comparison to the identity of $T$ in both directions.

We also need maps to and from a single Chow object $B_0$
for which no K\"unneth projectors are given. On the admissible
side choose, inside $H^q(T^0)$, an algebraic splitting
\[
 \ker d^0=\im d^{-1}\oplus P_q,\qquad
 P_q\simeq \Gr^W_q H^q(T),
\]
where the differentials are those of the row $H^q(T^\bullet)$.
Use the ambient weight complex functor, with $B_0$ in degree
zero. For $T\to B_0$ restrict $T^0\to B_0$ to $P_q$.
For $B_0\to T$ compose $B_0\to T^0$ with projection onto
$P_q$. In the first case the chain map kills boundaries, and
in the second its image consists of cycles. Hence these
operations induce the required maps on the second page.
The projector on the admissible side kills all other
cohomological degrees. No K\"unneth projector on $B_0$ enters
either construction.

Conversely, if a Chow object belongs to the generated
subcategory, its one-term weight complex
splits up to homotopy through the degree-zero term of such a
complex. The composite on the one-term complex is the identity
even before passing to cohomology, since on a one-term complex
a null-homotopic endomorphism is zero.
Thus this Chow object is a retract of an object of
$\mathcal A$ and has algebraic K\"unneth projectors and inverse
polarizations by the retraction argument above. Thus for a
Chow object the two definitions of admissibility agree.

For an admissible motive $T$ write
\[
 \Delta_m(T)=\bigotimes_i\big(\det\Gr^W_m H^i(T)\big)^{(-1)^i},
       \qquad \Delta(T)=\bigotimes_m\Delta_m(T),
\]
with negative exponents denoting duals. The exterior powers in these
determinants use the usual permutation action on the underlying
tensor spaces. By the K\"unneth sign rule, in odd cohomological
degree the symmetrizer on the geometric factors realizes the
antisymmetrizer on these spaces. Each $\Delta_m$
is multiplicative in triangles, by taking the determinant of
the row of the weight complex, or by strictness and splitting
the long exact sequence on the weight-graded pieces. In tensor products
one uses K\"unneth and
$\det(A\otimes B)=(\det A)^{\dim B}\otimes(\det B)^{\dim A}$.
In particular the property that every $\Delta_m$ is a Fermat
product is preserved by products, shifts and Tate twists.
We use the same rule for $\Delta$ alone, for which the exponents
in the tensor formula are Euler characteristics. The assertion
about a determinant of a whole row does not extend automatically
to its individual summands.

\begin{thm}\label{abs:all}
For arbitrary balanced rational labels, allowing coincidences
of marks at different vertices, the following hold. If $M\ge2$
is a common denominator, the comparisons use coefficients in
$\Q(\mu_M)$ and Fermat lines of degrees dividing $M$.
\begin{enumerate}
\item The compactly supported motives $D_d$ are admissible, and
$\Delta_m(D_d)$ is a Fermat product in every weight.
The projective models described below and their closed boundary
intersections are admissible. For every degree $k$ and deck character
$\chi$ on such a model $Y$, $\det H^k(Y)_\chi$ is a Fermat
product.
\item For a moving path on $j$ vertices with nonzero edge labels,
ordinary and compactly supported cohomology are concentrated
in degree $j$. The natural map from compactly supported to
ordinary cohomology identifies $\Gr^W_j H_c^j(U_j(t),\cL)$
with $V_j(t)$. The local system $V_j$ is zero or absolutely
irreducible. At every $t\in C$ an algebraic projector on the
projective model realizes $V_j(t)$, and $\det V_j(t)$ is a
Fermat product.
\item For a fixed path with nonzero edge labels, the group
$\Gr^W_{d-1}H^{d-1}(O_d(B),\cL)$ is zero or a line.
In the latter case it is the image, by restriction, of an
algebraic correspondence from a fixed Fermat product to the
projective model.
\end{enumerate}
\end{thm}

\subsection{The projective models and their boundary}\label{abs:boundary}

Blow up $(\PP^1)^d$ at the coordinate loci
$x_i=c$ for $i\in I$, $|I|\ge2$, for each $c\in B$,
taking strict transforms in decreasing order of $|I|$.
Loci at different values either are disjoint or use disjoint
coordinates. Near $c$ use $y_i=x_i-c$ for finite $c$
and $y_i=1/x_i$ for $c=\infty$. The
coordinate blowups have charts, indexed by orders of the
coordinates at $c$, of the form
\[
              y_{i_u}=r_1\cdots r_u .
\]
On a coordinate stratum put two indices in the same group
if the ratio of their $y$-coordinates is finite and nonzero
there. Such a group consists of coordinates on a common
\emph{scale}. An \emph{anchor} is a chosen index in the group,
used to normalize its ratios. Coordinates away from $B$ are
called free. An interval of free variables is a consecutive
string of such vertices. We contract an edge on a stratum
where its two coordinates agree.
For $u<v$ an edge joining these indices has strict equation
$1-r_{u+1}\cdots r_v=0$, and cannot meet a coordinate zero
in this product. Thus on a stratum of the coordinate boundary,
the edge equalities in each group of coordinates of a common
scale are equalities of ratios on a forest. These ratios are
independent torus coordinates. To see this, choose a root in
each component and take its value together with all ratios
along oriented edges, then divide by simultaneous dilation.
Off the fixed marks, the edge differences are likewise
independent along any intersection. This proves simple normal
crossings. In a family with a single moving mark $x_i=s$ at any
vertex, $s\in C$, the extra equality fixes one coordinate in
a contracted block of free variables and is transverse over $C$.

Take the normalization in the cyclic root cover for a common
denominator, then a smooth projective toroidal resolution with
the subdivisions compatible on faces \cite{KKMSD}. We use the
entire cover $Y$ and the deck projectors, allowing disconnected
covers. The reduced boundary $\partial Y$ can be taken simple normal
crossings, with labelled strata, using further subdivisions
if needed. The construction is relative over the moving open,
since the incidence pattern and exponents are constant there.

Consider an open boundary stratum. The free variables
are divided into intervals, with some consecutive edges contracted.
The remaining inequalities are those of shorter paths. A group
$I$ at a common scale above $c$ contributes a torus
$(\G_m)^I/\G_m$ with some edge ratios equal to $1$ and
the others different from $1$. Its factors are points, tori and
three-point curves. Leading coefficients of the branch equations
within a scale are monomials times differences from $1$ in
these coordinates. Across scales the leading term of $y_i-y_j$
is a signed monomial. At infinity use
$x_i-x_j=(y_j-y_i)/(y_i y_j)$, retaining both denominator
factors. Edges from fixed coordinates to free ones give
fixed marks. On contracted edges between free variables one can use the affine
differences themselves as normal coordinates. These descriptions
are global on the indicated open strata by the choices of roots
of the trees, one anchor per scale and an affine coordinate off
infinity.

To check the effect of the cover, write its equation locally as
$w^M=u\prod z_i^{m_i}$ for normal parameters $z_i$ and a unit
$u$. Over the stratum the sheets are given by the
$g$th root of the residual unit, $g=\gcd(M,(m_i)_i)$.
Adjoining a root of the unit splits the toric model,
and the primitive monomial with exponents
$(M/g,(-m_i/g)_i)$ labels these sheets. The remaining inertia
acts by torus translations on each orbit after subdivision.
Finite-order translations act trivially on rational torus
motives, as follows from the splitting for $\G_m$ and the
vanishing of the class of a root of unity in
$\C^\times\otimes\Q$. Equivalently, in the above normal
coordinates each orbit over the sheet cover is a split torus
torsor, whose compact class is obtained by the line-bundle
localization triangle in each direction. Thus all character
contributions are obtained from residual Kummer coefficients
on the displayed factors and Tate objects. Projection on the
character of a product of units gives the external product of
the corresponding coefficients, by finite transfer.
Explicitly, after pulling back to $v^M=u$ and putting $w'=w/v$,
the orbits are constant split tori on the $g$ sheets.
The change $v\mapsto\zeta_M v$ permutes the sheets and acts
by finite translations on their tori. Taking descent invariants
therefore retains only the permutation action on the sheets.
For exponent $k/M$ this gives zero unless $M/g$ divides $k$,
and otherwise gives $[u]^{k/M}$ times the torus integral.
This calculation works on each whole open stratum.
If $a_1,\ldots,a_b$ are the anchors of its successive scales
at $c$, the normal parameters there are
\[
        y_{a_1},\quad y_{a_2}/y_{a_1},\quad\ldots,\quad
        y_{a_b}/y_{a_{b-1}} .
\]
The edge ratios within a scale, minus one for contracted edges,
complete the toric coordinates with the free root ratios.
Thus no permutation of the torus directions is introduced in
passing around the stratum.
Three-point character integrals are generated by Fermat lines
and Tate objects, by the coordinate power cover of a line and
localization at its three missing points.

If a moving mark survives in a free interval, it is still
a single moving mark. If a contracted block is fixed at $s$,
the remaining segments each have at most one moving mark,
from the edge to that block. Other factors depending on $s$
alone are rank-one local systems of finite order. Hence the description also applies
to products of paths over the same moving parameter with at
most one moving mark on each path. All closed boundary
intersections are unions of the indicated strata. In particular
for length $d$ their admissibility follows from the results
for shorter lengths, and $\Delta_m(\CC(\partial Y))$ is a
Fermat product for every $m$. For this fixed-fibre
assertion one may add all unramified exclusions $x_l=s$ first
on a shorter interval. The difference is stratified by the
nonempty sets of indices at $s$, so again involves only shorter
paths.

\subsection{Global sections in degree \texorpdfstring{$d-1$}{d-1} and inverse Lefschetz maps}

Recall the comparison on a smooth open curve $j_0:C_0\hookrightarrow
\bar C_0$ with smooth projective completion. For a polarizable
geometric variation $F$ of weight $q$, let
$I=(j_0)_{!*}(F[1])$, pure of weight $q+1$.
At each missing point the stalk of $I$ is concentrated in
degree $-1$ and has weight at most $q$ there
\cite{SaitoMHM}. Thus the triangle for extension by zero
gives a surjection $H_c^1(C_0,F)\to H^0(\bar C_0,I)$
with kernel of weights at most $q$. Dually the map from
$H^0(\bar C_0,I)$ to $H^1(C_0,F)$ is injective with cokernel
of weights at least $q+2$. In particular the parabolic image
identifies the weight-$q+1$ groups on both sides.

To compute the cohomology of $U_j(t)$, project to $x_j$
on the curve $C-\{t\}$. By induction from a point the
fibre has ordinary and compactly supported cohomology only in degree
$j-1$. Local topological
triviality follows by moving the marked points on the line
and applying the same homeomorphism in every coordinate.
The fixed twist $L_j$ and the whole preceding system extend
over $x_j=t$. Thus a loop around $t$ acts on every
subquotient of the new coefficient by the nontrivial scalar
$\exp(2\pi i\sigma_j)$. Both invariants and coinvariants
vanish. By duality the compactly supported cohomology in degree
two vanishes, and ordinary cohomology in degree zero vanishes as
well. Since the base is a noncompact affine curve, only
degree one remains for either support condition. This proves
concentration in total degree $j$. Write
$F_c,F_o$ for the compactly supported and ordinary fibre systems in
degree $j-1$, both twisted by $L_j[x_j-t]^{\sigma_j}$,
and set $I_j=\im(F_c\to F_o)$.
Inductively the image of the preceding fibre comparison is
$V_{j-1}$ before twisting. On $C-\{t\}$ the comparison factors as
\[
 H_c^1(F_c)\twoheadrightarrow H_c^1(I_j)
 \longrightarrow H^1(I_j)\hookrightarrow H^1(F_o).
\]
The two outer arrows follow from the same meridian argument
on the kernel and cokernel. Consequently
the new comparison has image
\[
       V_j=\MC_{\sigma_j}(V_{j-1}\otimes L_j).
\]
Here the middle convolution is the parabolic $H^1$ with kernel
$[x_j-t]^{\sigma_j}$. The higher weight quotient of the ordinary
coefficient contributes only weights $>j$ to ordinary $H^1$.
Thus the image is the lowest weight. Poincar\'e duality
pairs $H_c^j(U_j(t),\cL)$ with $H^j(U_j(t),\cL^\vee)$
into $\Q(-j)$, after coefficient extension. The two
comparison maps for opposite labels are transposes.
Surjectivity onto weight $j$ for the opposite labels
therefore gives injectivity on weight $j$ for $\cL$.
For at least two actual finite singularities this middle
convolution preserves irreducibility
\cite[5.1.6--5.1.7, Theorem~5.10.2]{Katz}.
An irreducible input with at most one
actual finite singularity has rank one. With no such singularity
the parabolic group vanishes, and with one it has dimension at
most one by the three-point calculation. This proves the
assertion about irreducibility as well.

We prove Theorem~\ref{abs:all} by induction on $d$, using
the preceding topological facts in every length. We prove
part~(3) and the admissibility of $Y$ and $D_d$ in this
subsection. The remaining determinant calculations and the
conclusion of parts~(1) and~(2) are in
Section~\ref{abs:resonance}.
Length zero is the unit. In length one the projective model
is a union of smooth curves, and the comparison for a
nonconstant character is Proposition~\ref{parabolic:rank-one}
after deleting only the branch values. Unramified deletions
add finite sets, the constant character has Tate cohomology,
and the same argument applies at a moving point.
Assume now all the claims in smaller lengths.

For a fixed path with a zero edge label, fill in this diagonal.
The filled integral is a product over the two paths and the
closed term is a contracted path. Localization proves the
assertions for $D_d$. The boundary description and localization
then give admissibility of the projective character summand.
Purity on the smooth projective model gives the determinant
in each degree.
When all edge labels are nonzero, project to $x_d$. The moving
calculation on the prefix and the affine base give vanishing
of ordinary groups below $d-1$ and
\begin{equation}\label{abs:extra}
  \Gr^W_{d-1}H^{d-1}(O_d(B),\cL)
      =H^0(C,V_{d-1}\otimes L_d).
\end{equation}
The ordinary group is the section space of the
entire preceding system with its twist, and a higher weight
quotient has only sections of higher weight. The right hand
side of \eqref{abs:extra} is zero unless the displayed
coefficient is the constant rank-one system.

If it is constant of rank one, the determinant of its fibre
is the fibre itself. The length $d-1$ assertion then gives a
map from a Fermat product onto this line at a very general
point of $C$. The fibre of the twist $L_d$ there is
a character summand of the finite cover of that point. A
choice of a lift trivializes it. Represent the map in
the projective fibre, first shrinking $C$ so that the map
$Y\to\PP^1$ given by $x_d$ is smooth over it. If the model
of that fibre differs from
the preceding model, the closure of the graph of the identity
on the open transfers the class, with unchanged restriction.
The possible Fermat products form a countable list. By the
relative Hilbert schemes of the products with the fixed
sources, spread the cycles over a connected generically finite
multisection, shrinking the open if necessary. Stratify the parameter schemes of tuples of cycles with
coefficients in $\Q(\mu_M)$ into smooth connected strata.
Choose the point outside the countable union of the images
of nondominating strata. The universal tuple on the chosen
stratum gives a global cycle class on the pulled-back smooth
family. Its action on the cohomology of the fibres is flat,
also after restriction to the open fibre. Thus it remains nonzero
on a general multisection. Both the source and target of the restricted map are
constant. Hence on the connected multisection the map has
the same nonzero value on every sheet. Trace multiplies
this map by the degree of the multisection. Taking the closure
in the product with $Y$ gives a correspondence into
$H^{d-1}(Y)$ lifting the section. There is no codimension
shift here, since both the ambient product and the cycle
gain one dimension. This proves part~(3) without using inverse
Lefschetz on $Y$.

For $k<d$ the kernel of restriction to the open is the
image of
\[
       \big(\Gr^W_{2d-k} H^{2d-k}(\partial Y)\big)^\vee(-d)
                       \longrightarrow H^k(Y)
\]
by localization, duality and strictness. This map is algebraic
on the source pieces by Section~\ref{abs:weights}. Add the
correspondence just constructed when necessary. Working with
all character conjugates, and taking the underlying rational
maps, gives a surjection $r$ from sources projected to weight
$k$ onto $H^k(Y)$. Take all coefficients
of the maps in a rational basis of the common coefficient
field and include the sources of the already resolved characters
with a zero edge label. Their images span after extension of scalars,
hence also rationally.

Let $\theta$ denote cup product with a deck-invariant ample
class and write $A$ for the source of $r$. Consider
\[
 \beta=r^t\theta^{d-k}r\colon A\longrightarrow A^\vee(-k).
\]
Here $r^t$ uses Poincar\'e duality on $Y$ and takes
$H^{2d-k}(Y)$ to $A^\vee(-d)$ before the twist. The radical
of $\beta$ is $\ker r$, by surjectivity of $r$ and hard
Lefschetz on $Y$. Both ends of $\beta$ are admissible.
Applying the adjoint construction to $\beta$ gives an algebraic
projector onto $(\ker r)^\perp$ on $A$, without taking any
polarized adjoint on $Y$. Write $r_0$ for the restriction of
$r$ to this complement. The correspondence
\[
             r_0(r_0^t\theta^{d-k}r_0)^{-1}r_0^t
\]
is inverse to $\theta^{d-k}$ in the indicated degrees, and
zero in the others. The inverse inside parentheses is on the
already admissible source, with the appropriate duals and
twists. Composing with $\theta^{d-k}$ on the two sides
constructs the K\"unneth projectors. The remaining middle projector
is their complement. The primitive decompositions and the
intersection forms on their primitive terms now give algebraic
polarizations and inverses in all degrees. This proves
admissibility of $Y$, and hence of $D_d$ by localization,
\emph{before} evaluating its determinant in length $d$.

For later use, a fixed value $s\in C$ may also be removed
at a single vertex. Impose the unramified deletions $x_i=s$
at the other vertices and stratify the difference by the
coordinates equal to $s$. One obtains shorter paths with
fixed marks, proving admissibility also in this convention.
The projective model with the extra horizontal divisor is
admissible by its boundary description. This last argument
uses only the admissibility proved above for arbitrary $B$.

\subsection{Specialization of a determinant functional}
\label{abs:nearby}

To specialize an algebraic correspondence through a collision
we use the Kummer extension of \cite[Definition~4.29]{Ayoub}
twisted by $(-1)$. For another construction of the unipotent
functor see \cite[\S3]{CVS}. We need the effect of ramified base
change on the determinant.

Let $z$ be a parameter, $j$ the open immersion over $z\ne0$
and $i$ the closed fibre. On $\G_m$ use the Kummer extension
\[
   \one\longrightarrow \mathrm{Log}\longrightarrow\one(-1)
            \xrightarrow{\kappa(z)}\one[1]
\]
where $\kappa(z)\in H^1_{\rm mot}(\G_m,\Q(1))$ is the
motivic cohomology class of the coordinate. In the category
allowing filtered colimits set
\[
 \Psi^{\mathrm{un}}_z(T)=
 \mathop{\rm colim}_{m}i^* Rj_*
       \big(T\otimes z^*\Sym^m \mathrm{Log}\big),\qquad
 \Psi_z(T)=\bigoplus_{\alpha\in\frac1M\Z/\Z}
             \Psi^{\mathrm{un}}_z(T\otimes[z]^\alpha).
\]
Transitions use the unit in $\mathrm{Log}$. Here $M$ is a common
denominator for the Kummer characters in a degeneration,
including parameter characters. We form the colimit in the
presentable category and use the colimit extension of the
realization on constructible objects. In particular every
finite stage is computed by the six operations on constructible
objects. The exact constructions above
commute with proper direct image by base change and the
projection formula at each stage, and with smooth pullback.
Symmetric multiplication together with multiplication of the
characters gives the product map for $\Psi_z$. The choices
of character identifications may be made with a single
$M$th-root torsor. We check constructibility on the charts
where the functors are used.

On a punctured disk, for the unipotent part of a local
system, write $\mathcal N$ for the logarithm of monodromy. We obtain
the kernel and cokernel of $\mathcal N+\partial_v$ on
vector-valued polynomials in $v$ in the colimit. This follows
from the Betti logarithm extension in the monomial basis of
$\Sym^m \mathrm{Log}$, scaling $v$ by a fixed nonzero constant according
to the normalization of the coordinate class. At each finite stage the difference of monodromy and the
identity is $\mathcal N+\partial_v$ times an invertible power series in
that nilpotent operator. In the colimit the kernel consists of the
elements $\exp(-v\mathcal N)w$ with $w$ in the fibre. The
cokernel vanishes by integration after conjugation. An eigenvalue different from $1$ gives neither
kernel nor cokernel. The summand twisted by $[z]^\alpha$
therefore retains the generalized eigenspace of eigenvalue
$\exp(-2\pi i\alpha)$. Every eigenspace of order dividing
$M$ occurs once in $\Psi_z$, in its original degree.
For a complex with locally constant cohomology use the
two-column spectral sequence of the punctured disk. Filtered
colimits are exact and kill its cokernel column, so there
is only the kernel in each cohomological degree, canonically.
Evaluation at $v=0$ identifies
the product map with tensor product on these spaces. After
$z=u^e$ with $M\mid e$, trivializing the pulled-back
characters and rescaling the logarithm by $e$ give a map
from $\Psi_z$ to the unipotent functor after base change.
The pulled-back extension class is $e\kappa(u)$, so the
map to the extension for $u$ is the identity on its unit
and multiplication by $e$ on its quotient. It induces
compatible maps on symmetric powers. The map on nearby
cycles is the base change map for open direct image
followed by the logarithm identification. In the polynomial
description it sends $\exp(-v\mathcal N)w$ to $\exp(-ev\mathcal N)w$.
It is therefore an isomorphism on Betti groups when all
monodromy eigenvalues have order dividing $M$.
The same applies locally for a ramified
map of smooth curves, after extracting the root of a unit
\'etale locally.

In a product chart
with $z=u_1\cdots u_b$ at the intersection of the $b$
vertical components, remove the coordinate divisors and
use a Kummer coefficient with exponents $\gamma_i$ on them
and a unit factor. The twist $\alpha$ contributes if and only if
\[
                      \gamma_i+\alpha=0\quad(1\le i\le b).
\]
Its contribution is the residual unit character times the
ordinary cohomological motive of $\G_m^{b-1}$. To verify this,
pull the unit character out by the projection formula, since
it extends across the coordinate divisors. For a product of
coordinate Kummer systems, restriction of $Rj_*$ to the
origin may be computed by ordinary cohomology on the torus.
In one variable this follows for the unit from the purity
triangle and contraction of the affine line. The restriction from global sections on $\A^1$ to the origin
is an isomorphism on both $\one_{\A^1}$ and the term supported
at the origin in the purity triangle, hence on the open
direct image of the unit. For a nontrivial
character both sides vanish by the coordinate power map,
since finite rotations act trivially on the torus motive.
The assertion follows by external products and extensions
for all logarithm stages, whose graded pieces are Tate twists.
Use $(z,u_2,\ldots,u_b)$ as torus coordinates. The exponents
are then $\gamma_1+\alpha$ and $\gamma_i-\gamma_1$ for $i>1$.
A nontrivial exponent in any $u_i$ kills the integral.
In the $z$ coordinate a nontrivial exponent kills
every successive quotient of the logarithm filtration.
For the trivial character,
$R\Gamma(\G_m,\Sym^m \mathrm{Log})$ has its unit term with cone
$\one(-m-1)[-1]$. For $m=0$ this is the torus splitting.
For the induction, the connecting map on the last two
quotients of the symmetric filtration is $m$ times the
coordinate class, by expanding the symmetric product with
one factor in the subobject. The unit part $\one(-m)$
of the new quotient therefore maps isomorphically onto the
previous cone shifted by one. After taking cones of the
compatible unit maps the other term is
$\one(-m-1)[-1]$, as claimed.
Transitions on the cones vanish as
$\Hom(\one,\one(-1))=0$. This leaves only the unit in
the colimit, proving the calculation. Horizontal coordinates
with coefficients extended by zero are external factors
in these charts and hence give zero on their missing locus.
One can use the external product formula for $Rj_*$ here by
duality from that for $j_!$. A unit in the equation of $z$
can be absorbed into one vertical coordinate, retaining its
contribution to the residual character. In particular these
calculations give constructible objects, and show the order
bound on the semisimple part of Betti monodromy. For the
latter assertion, a further character of denominator a
multiple of $M$ contributes zero unless already of order
dividing $M$, and geometric monodromy is quasi-unipotent.

\begin{lem}\label{abs:transfer}
Suppose a relative compactly supported motive $T$ over the
punctured parameter curve is obtained by localization from smooth projective
families and relative Chow summands, with shifts and twists.
For these projective inputs and their transposed summands
suppose the fibres and the nearby cycles $\Psi_z$ are admissible
and the local monodromy eigenvalues have orders dividing $M$.
If $\Delta(T_s)$ is a Fermat product at very general $s$,
then $\Delta(\Psi_z T)$ is a Fermat product.
\end{lem}
\begin{proof}
Take the signed list of projective inputs given by localization.
Shifts change the signs by their parity and twists contribute
Tate factors with exponents determined by Euler characteristics,
which are unchanged on passing to $\Psi_z$ by the order bound.
For a summand $P$ of relative dimension $r$ the inverse factor
in degree $i$ uses $H^{2r-i}(P^t)(r)$, where $P^t$ denotes
the transposed summand. In a complex we use the Chow twist
$(r)[2r]$, putting this dual space in degree $-i$.
At a very general point choose a single
nonzero algebraic map from this product to a fixed Fermat
product of the required weight. This is possible by the
hypothesis, multiplicativity and admissibility on that fibre.
The fixed lines come from a countable list. As above spread
the map and the K\"unneth projectors after a generically finite
base change, shrinking the punctured curve. Compose with the
exterior projectors. There is no need for the K\"unneth projectors
to be idempotent modulo rational equivalence.

At a point above the puncture increase the ramification index
to a multiple of $M$. Write $\pi$ for the resulting base
change, $u$ for the local parameter, $P_\nu$ for the individual
projective factors including repetitions and Chow twists, and
$F$ for the constant target. With $\phi$ the spread map,
including the projectors, use the composite
\[
 \bigotimes_\nu\Psi_z P_\nu
  \longrightarrow \bigotimes_\nu\Psi^{\mathrm{un}}_u(\pi^*P_\nu)
  \longrightarrow \Psi^{\mathrm{un}}_u\Big(\bigotimes_\nu\pi^*P_\nu\Big)
  \xrightarrow{\Psi^{\mathrm{un}}_u(\phi)}\Psi^{\mathrm{un}}_u(F)\simeq F .
\]
The last identification follows from the one-variable unit
calculation. This composite is motivic. Its restriction on Betti groups
to the prescribed exterior powers is nonzero by the polynomial
calculation. Over the multisection the induced map on
the selected degrees is a nonzero flat map of lines. In the
kernel description its value on a tensor of horizontal
polynomials is the value of this same flat map on their
constant terms. The change of uniformizer and the trivializations
are taken once for the whole tensor product. The source
and the constant target are admissible, so the induced
map on weight-graded pieces is algebraic by
Section~\ref{abs:weights}. Applying the product map and the
relative trace gives the pairing of complementary degrees
on the original nearby cycles. On Betti groups it is the
fibre pairing under evaluation at zero, so its adjoint is
an isomorphism. Strictness gives a perfect pairing on the
corresponding weight-graded pieces. For a projective
input $P$ write $H_i=H^i(\Psi_z P)$. The factor on the source
corresponding to a positive determinant is the line
$\bigwedge^{\dim H_i} H_i$ in the selected K\"unneth degree.
Its only nonzero weight-graded piece is
$\bigotimes_q \det\Gr^W_q H_i$, by the exterior-power
filtration. The opposite sign uses the corresponding dual
line. On associated gradeds these identifications are the
usual exterior-product maps, with the degree signs, and
are algebraic. The tensor product of the selected lines is
one-dimensional and maps nontrivially to the constant target.
By strictness this map remains nonzero on the corresponding
weight-graded piece. We thus obtain an isomorphism
of the signed product of the nearby determinants with the
fixed line. Exactness and multiplicativity give the assertion
for $T$.
\end{proof}

\subsection{A single moving marked fibre}

At a single vertex let an additional marked fibre $x_i=s$
of nonzero label move from $s\in C$ to a fixed point $c\in B$.
We keep $c$ in $B$ even if its label vanishes. Write $T$ for
the relative compactly supported motive over $C$, and $T_c$ for
the motive on $O_d(B)$ obtained by adding the label of $s$ to
that of $c$ at this vertex. Use a local parameter $z$ at $c$,
taking $z=1/s$ when $c=\infty$.

\begin{lem}\label{abs:collision}
Assume Theorem~\ref{abs:all} in all lengths less than $d$
and admissibility of the compactly supported motives and
projective models in length $d$, including those with one
additional marked fibre. If $\Delta(T_s)$ is a Fermat product
for very general $s$, then so is $\Delta(T_c)$.
\end{lem}
\begin{proof}
Compactify with $s$ as one more coordinate and perform
the coordinate blowups at $B$ of Section~\ref{abs:boundary},
now including that coordinate. The new edge joins $s$ to
one vertex. Thus the graph is a tree, and the same forest
coordinates give normal crossings. In a chart over $c$ choose
$s$ as anchor of its scale group, say group $b$. With
$y_s=z$ the product of the first $b$ normal parameters of
Section~\ref{abs:boundary} telescopes to $z$. In particular
all vertical components have multiplicity one.
Later coordinate zeros, components at other fixed marks and
the strict transforms of edge equalities are horizontal.
We compute nearby cycles on this proper model with the
coefficient on the punctured open extended by zero.
Horizontal deletions give zero by Section~\ref{abs:nearby}.

The remaining strata are indexed by successive groups of
coordinates approaching $c$, ending with the group containing
$s$. In the groups preceding it there are only torus and
three-point factors. In its own group normalize the coordinate
of $s$ to $1$. If vertex $i$ belongs to this group, root
the component containing it at $s$. Otherwise $s$ is an
isolated vertex there. In both cases all the other factors
in the group are tori and copies of $\G_m-\{1\}$, by the
edge-ratio description. Each surviving residual character
is a product on these factors and on the remaining free
intervals. An edge on a common scale gives
a monomial times the difference of $1$ and an edge ratio.
Across scales its leading term is a signed monomial,
and an edge from a free coordinate to $c$ induces a
mark at $c$. These formulas apply to the units in normal
equations as well. The chosen anchors and scale parameters
are defined along each such stratum, so the calculation of
Section~\ref{abs:nearby} uses one system of normal coordinates
there. If any variable besides $s$ approaches $c$, all
free intervals have length strictly less than $d$.
This includes the case of all variables at the scale of $s$,
when there is no free interval.

If only $s$ approaches $c$, there is a single vertical parameter.
Exactly one twist survives, and its coefficient is the merged
coefficient, up to a constant from the choice of homogeneous
coordinates. For example, at $c=\infty$ with $z=1/s$ the
additional factor of exponent $\rho$ is
$[-1/z]^\rho[1-zx_i]^\rho$. The twist $\alpha=\rho$
cancels the vertical character, leaving the original finite
exponents and increasing the balancing exponent at infinity
by $\rho$. Thus the term $T_c$ occurs once. Let $S$ run over the other strata with a surviving twist.
Write $b(S)$ for the number of scales and $\cL_S$ for the
residual coefficient. Proper base change and localization give
the equality of motivic classes
\[
 [\Psi_z T]=[T_c]+\sum_S
 [\CC(S,\cL_S)\otimes R\Gamma(\G_m^{b(S)-1},\one)] .
\]
The torus factor has ordinary cohomology, while integration
over $S$ has compact supports. For each summand the determinant
$\Delta$ is a Fermat product by induction. All terms are
admissible, including $T_c$ by the length-$d$ hypothesis.

We check that Lemma~\ref{abs:transfer} applies to $T$. Over
the punctured open, take the projective root-cover model
with the one moving mark. Stratify its boundary as in
Section~\ref{abs:boundary}, and compactify the shorter paths
in the resulting products. Repeating decreases the total
number of free path variables in each boundary term.
Tori and three-point factors use constant projective inputs.
Characters pulled from the parameter use deck summands of
finite \'etale covers there. This gives a finite localization
expression in smooth projective families and their summands,
after shrinking away from $c$. For the nearby cycles of
these projective inputs, stratify back into opens and boundary.
For a product of such opens include $s$ only once as a common
coordinate. The graph obtained by attaching at most one
vertex of each disjoint interval to $s$ is still a forest.
The preceding chart calculation therefore applies verbatim
to this product, with any additional character of the
parameter absorbed into the twist. It proves admissibility of
its nearby cycles and the semisimple order bound. The same
properties follow for the projective inputs by localization,
also for the transpose character projectors, which replace
the labels by their negatives.
Their fibres over the punctured curve are admissible by the first part of
the induction. Lemma~\ref{abs:transfer} gives the claim for
$\Delta(\Psi_z T)$, and cancellation gives it for the
single remaining term $T_c$.
\end{proof}

\subsection{Removing resonance at infinity and separating degrees}
\label{abs:resonance}

\begin{proof}[Conclusion of the proof of Theorem~\ref{abs:all}]
We first prove that $\Delta(D_d)$ is a Fermat product.
Assume the edge labels are nonzero, as we have already treated
the other case. Separate repeated finite marks by moving
one occurrence at a time to a fresh point. Write $\delta_i$
for the original infinity labels. Choose a nonzero label $u$
of order dividing $M$ and prescribe new infinity labels
\[
      \delta'_i=-\sigma_i\quad (i<d),\qquad \delta'_d=u .
\]
At each vertex add two finite marks with labels $u,-u$,
and a third with label $\delta_i-\delta'_i$ if this
difference is nonzero. Use distinct fresh points for
all these additions. Balance is preserved and, for every
interval $[l,h]$,
\[
 \sum_{i=l}^h\delta'_i+\sum_{i=l}^{h-1}\sigma_i
              =\delta'_h\ne 0 .
\]
This is the negative of the sum in \eqref{path:interval}.
Each finite set now has at least two marks. Thus
Theorem~\ref{abs:clean} applies to the affine open with only
the labelled finite marks and edges deleted. No new
denominator is required even if every nonzero label is
$1/2$.

The difference between this affine open and the open with
all finite marked values deleted at every vertex consists
of shorter paths. Stratify it by the exact set of
coordinates at fixed values and by their assignments. The
free intervals then have all the fixed values excluded,
with the incident edge labels transferred to the adjacent
vertices. The same argument permits any extra unramified
fixed deletions, and permits keeping a fresh mark excluded
only at its own vertex. Consequently the determinant assertion
passes between these conventions by localization and
induction on length.

Undo the additions by moving each new mark to infinity,
and then undo the separations by moving one mark at a time
back to its prescribed point. At each step let $B$ contain
all the remaining positions and the collision point, omitting
the current fresh point $s$. Keep $x_i=s$ deleted solely at
the vertex with its label. This is exactly $T$ of
Lemma~\ref{abs:collision}. The combined exponent at the target
may be zero, since the statement keeps that value deleted
irrespective of its label. The starting statement applies to every
configuration of the distinct finite marks. After each
collision the same is therefore true with the prescribed
identifications, which supplies the very general hypothesis
at the next step. This proves the assertion for $\Delta(D_d)$.

To extract each weight, work on the projective model $Y$
with boundary $\partial Y$. In the chosen character, the restriction
\[
              H^m(Y)\longrightarrow H^m(\partial Y)
\]
is surjective for $m\ge d+1$ and bijective for $m>d+1$,
by duality and the vanishing of ordinary cohomology below
$d-1$. At $m=d+1$ the kernel is
$\Gr^W_{d+1}H_c^{d+1}(O_d(B),\cL)$ since $H^d(\partial Y)$ has
weights at most $d$. The determinant of this kernel is a
Fermat product by duality from \eqref{abs:extra} for the
inverse character. These maps on weight-graded pieces are
algebraic by admissibility.

For $m\ge d+1$ surjectivity makes $H^m(\partial Y)$ pure of
weight $m$. All higher degrees are also pure of their own
weights, and lower degrees have smaller weights by properness.
Consequently
\[
  \Delta_m(\CC(\partial Y))\simeq
                    \bigl(\det H^m(\partial Y)\bigr)^{(-1)^m}
\]
in the chosen character. The left side is a Fermat product
by the boundary calculation. The restriction map now gives
the same conclusion for $\det H^m(Y)$ in degrees above $d$,
and duality gives it in degrees below $d$. Localization for
$D_d$ and $\partial Y$ gives $\Delta(\CC(Y))$ in this character,
so cancellation determines the middle determinant. Applying
localization separately in each weight proves part~(1).

Finally consider a mark at $t$ on a single vertex. Impose
all unramified deletions at $t$ and then restore them. The
extra terms involve strictly shorter intervals. Thus in each weight the determinant of the
alternating sum for compactly supported cohomology is a Fermat
product, even in characters for which an edge label or the
additional label vanishes. Localization with the boundary and
purity give each degree determinant on this projective model
as well. For $U_d(t)$, concentration and the weight-$d$
comparison prove part~(2). Restriction from the projective model
surjects onto the ordinary lowest weight. Its algebraic
splitting follows from admissibility of both objects and
Section~\ref{abs:weights}. The same maps realize the comparison
for the opposite characters and their duals.
\end{proof}

\begin{cor}[The full branch complement]\label{abs:full}
Let $U^\circ\subset(\PP^1)^d$ be the complement of the marked
fibres and consecutive diagonals with nonzero labels.
Then $\CC(U^\circ,\cL)$ is admissible and each
$\Delta_m(\CC(U^\circ,\cL))$ is a Fermat product over the same
coefficient field. Suppose the open cover has a smooth projective
model $X$ with deck action and that the natural map
\[
 H_c^\bullet(U^\circ,\cL)\longrightarrow H^\bullet(X)_\chi
\]
is an isomorphism with both sides concentrated in degree $d$.
Then correspondences on powers of $X$ realize the determinant
comparison in that degree.
\end{cor}
\begin{proof}
Stratify $U^\circ-O_d(B)$ by the exact indices assigned values
of $B$, their values, and the equalities among consecutive free
coordinates. Contract the equality edges. The remaining free
intervals carry shorter path integrals, with fixed values,
including infinity, contributing the corresponding incident
edge labels. Thus localization gives the first assertion.
For the second, the rational orbit of the character is cut
out by a deck projector. This part is primitive for an
invariant ample class by concentration, also for the
conjugates. Its middle pairing and inverse are algebraic by
the intersection form and projected diagonal. The natural map in the
statement is motivic, so the induced isomorphism on the
weight-$d$ pieces and its inverse are algebraic.
\end{proof}

\begin{cor}\label{abs:sign}
For quadratic labels every determinant in
Theorem~\ref{abs:all} and Corollary~\ref{abs:full} is
a Tate line with its comparison
defined by rational cycles. In particular, in even degree $m$
on the projective model, the determinant of a character space
of dimension $n$ is generated on the $n$th power by a cycle in
codimension $mn/2$.
\end{cor}
\begin{proof}
Take $M=2$. The character lines of the Fermat quadrics are
Tate. In even dimension the two families of maximal linear
spaces on a split quadric span its middle cohomology. The maps, including
the character projectors, have coefficients in
$\Q(\mu_2)=\Q$. Applying the inverse determinant comparison
to the Tate generator gives the cycle.
\end{proof}

\section{Two moving paths and their parabolic determinant}
\label{sec:pathjoin}

We project one fixed path in two ways. Projection to an end
vertex identifies the group one degree below the middle with
the line in \eqref{abs:extra}, when this line is nonzero.
Projection to an interior vertex identifies the same group
with a space of maps between the systems on the two arms.
These maps are the intertwiners needed in
Proposition~\ref{parabolic:cancellation}.

\paragraph{Katz realizations.}
Let $C=\PP^1-B$ with $B$ finite and nonempty. For the two
irreducible physically rigid local systems of
Theorem~\ref{intro:pair} choose the same point of $B$ as
infinity. A system of rank greater than one has at least two
actual finite singularities, since the fundamental group
with at most one finite puncture is cyclic or trivial.
Quasi-unipotence puts the local eigenvalues of both systems
in $\mu_M$ for some $M$. In either direction Katz's algorithm
over $\C$ \cite[5.10.1--5.10.5]{Katz} uses rank-one twists
of finite order and middle convolutions by nontrivial Kummer
characters in this group. The initial rank-one system is a
product of translated Kummer local systems with the prescribed
finite local exponents. Absorb each twist before the next
convolution into $L_j$ and retain any final twist in the
parameter. The parabolic recursion in the proof of
Theorem~\ref{abs:all} realizes this sequence of operations by
a moving path. These are the Katz realizations used in both
theorems below.

\begin{thm}[Comparison of Katz realizations]\label{path:intertwiner}
Let $\mathcal V_1,\mathcal V_2$ be two nonzero pure moving path systems
of lengths $a,b$ as in Section~\ref{abs:section}, allowing
rank-one twists of finite order in the parameter and the
empty path. Use the same coordinate $t$ on $C$. If $\mathcal V_1$ and $\mathcal V_2$
are isomorphic as complex local systems, there is a constant
Fermat product $F$ of weight $b-a$ and an algebraic isomorphism
\[
                        \mathcal V_1(t)\otimes F\simeq \mathcal V_2(t)
\]
for each $t\in C$. The isomorphisms on Betti
fibres can be chosen flat. The conclusion also applies
to duals, with their Tate twists, and to an isomorphism
over a finite Galois cover if the restrictions are still
irreducible. In this last case a further rank-one twist
of finite order in the parameter is allowed.
\end{thm}

\begin{proof}
Deleting further points of $C$ preserves
the lowest weight in the parabolic recursion of
Theorem~\ref{abs:all}. At any additional
puncture the coefficient before the next convolution
extends across the point. The lowest weight of ordinary
$H^1$ is the cohomology of its middle extension there.
Restriction induces the identity on this group. Applying
this observation from the first vertex to the last proves
the claim for the natural restriction maps of the opens.
These are motivic maps, hence algebraic on the lowest
weight by Section~\ref{abs:weights}. Thus take a common finite set $B$
containing infinity and the omitted points of the base,
including the poles and zeros used for twists.
For a change of coordinate $g(x)=(\alpha x+\beta)/(\gamma x+\delta)$
use the identity
\[
 g(x)-g(y)=\frac{(\alpha\delta-\beta\gamma)(x-y)}
                   {(\gamma x+\delta)(\gamma y+\delta)} .
\]
Applied to all vertices and the moving parameter at once,
this relabels the fixed fibres by balance and contributes
a rank-one twist of finite order in the parameter. These identifications
are induced on the opens by changing coordinates and multiplying
roots, after choosing roots of constants.

Reverse all the exponents of the first path. This realizes
$\mathcal V_1^\vee(-a)$ algebraically by Poincar\'e duality, since
the natural map $H_c^a\to H^a$ identifies the weight-$a$
pieces for both sets of labels by Theorem~\ref{abs:all}.

Concatenate the first path, the vertex $t$ with the
needed fixed character, and the second path in reverse
vertex order. On each nonempty arm use its moving
label at the edge to $t$, negated for the first arm.
In the affine frame take
at $t$ the ratio of parameter twists and give infinity
the balancing label. This makes a fixed path of
length $a+b+1$, with all edge labels nonzero. Project to $t$.
The open fibre is precisely the product of the two
moving opens. Its ordinary cohomology is concentrated
in degree $a+b$. In that degree the lowest weight is
$\mathcal V_1^\vee(-a)\otimes \mathcal V_2$, with the parameter twists
included. Sections of the quotient of higher weights
have weights at least $a+b+1$, by evaluation in a
fibre. Ordinary Leray therefore gives
\begin{equation}\label{path:joinline}
 \Gr^W_{a+b}H^{a+b}(O_{a+b+1}(B),\cL)
       =H^0\big(C,\mathcal V_1^\vee(-a)\otimes \mathcal V_2\big).
\end{equation}
The right side is one-dimensional by irreducibility.
The left side, read from an end, is the line of global sections in
\eqref{abs:extra}, or the trivial system for two empty
arms. Its construction gives a fixed
Fermat product mapping isomorphically to it by a
correspondence. For evaluation one may pull the projective
representative back by the closure of the graph from
a projective model of the fibre to the compactification
of the joined path. Over the open fibre this is the
graph of the given inclusion. The restriction to the
lowest weight thus gives the evaluation map. On taking
separate roots for the two arms, their product gives
the joint root, so finite trace identifies the desired
characters on the two models.

Write $G$ for the Fermat product mapping to the left of
\eqref{path:joinline}. Evaluation and tensor adjunction give
\[
  G\longrightarrow \mathcal V_1^\vee(-a)\otimes \mathcal V_2,
       \qquad \mathcal V_1\otimes G(a)\longrightarrow \mathcal V_2,
\]
where the second map is its adjoint. Since $G$ has weight
$a+b$, the required factor $F=G(a)$ has weight $b-a$.
The adjoint is an isomorphism by irreducibility. Its
inverse is algebraic by admissibility, and flatness follows
from the description as restriction of a global section.
An empty arm contributes only its parameter twist.

Finally, suppose the restrictions to a normal subgroup of
finite index are irreducible and isomorphic. The whole
group preserves the resulting one-dimensional intertwiner
space and acts on it through a character of the finite
quotient. Twisting the target by its inverse reduces to the
case just proved.
\end{proof}

\subsection{The parabolic determinant of a tensor product}
\label{sec:pathpar}

We now use the middle degree of the joined path. In this
degree the coefficient on the base is a tensor product,
which may fail to be rigid even when both factors are rigid.

\begin{thm}[Two rigid coefficients]\label{path:parpair}
Let $\mathcal V_1,\mathcal V_2$ be moving path systems on $C$ as defined at the
beginning of Section~\ref{abs:section}, with nontrivial Kummer
convolution kernels of finite order and fixed rank-one twists
of finite order. Let $L$ be a rank-one local system of finite
order on $C$.
The pure Hodge structure
\[
                \pr(C,\mathcal V_1\otimes \mathcal V_2\otimes L)
\]
is realized by an algebraic projector on any smooth
projective compactification of the relative product of
the two projective path models, after adjoining the cyclic
cover for the product of the parameter characters.
Its determinant is a Fermat product. One or both inputs
may be constant of rank one. The assertion applies
in particular to any two irreducible physically rigid systems
with quasi-unipotent local monodromies in their Katz
realizations, allowing common singularities.
\end{thm}

For the rest of this section let $a,b$ be the two lengths,
$h=a+b$, and put
\[
 J=\mathcal V_1\otimes \mathcal V_2\otimes L,\qquad P=\pr(C,J).
\]
Thus $J$ is pure of weight $h$ and $P$ of weight $h+1$.
We will construct a projector for $P$ and evaluate the two
determinants in Proposition~\ref{parabolic:cancellation}.

\subsection{Splitting the two columns over a curve}

Consider smooth projective families $f:Z\to C$ whose
fibres and compactly supported motives $\CC(Z,\one)$ are admissible.
We include projective character summands with their coefficient
conjugates. In each weight, take
sums and Tate twists of the pure variations $R^q f_*\Q$.
As morphisms take flat maps induced on very general fibres
by algebraic correspondences. We close the category under
images of idempotents. Denote the resulting category by
$\mathcal V(C)$.

The category $\mathcal V(C)$ is semisimple. For a relative ample class the
hard Lefschetz isomorphisms have algebraic inverses on the
fibres by admissibility and the adjoint construction of
Section~\ref{abs:weights}. They and their inverses are flat.
The primitive decompositions therefore give flat polarizations
with algebraic inverses. Thus one may split maps by
adjoints on the fibres, using polynomials with
constant coefficients since the maps are flat.
Each such flat map is induced by a relative correspondence.
Use the countably many smooth strata of relative Hilbert
schemes as in the construction following \eqref{abs:extra}.
Choose a point where the given map is algebraic and which
lies outside the images of the nondominating strata.
On the connected stratum containing the chosen tuple, its
action on the prescribed degrees agrees everywhere with the
pullback of the given flat map. A generically
finite multisection and normalized trace give a correspondence
over an open set. Its closure gives the desired action on
the entire smooth base curve by flatness of the cohomology
action. This applies in particular to K\"unneth projectors.

For each such variation $E$ the groups
\[
              \Gr^W_m H^p_c(C,E)
\]
are obtained by algebraic projectors on admissible
objects. They are functorial for morphisms in $\mathcal V(C)$. For $E=R^q f_*\Q$ the Leray spectral
sequence with compact supports has only columns $p=1,2$, since $C$ is an open
curve. The usual Leray filtration is a
filtration of mixed Hodge structures \cite{SaitoMHM}.
For $f:Z\to C$ the exact sequence is
\[
 0\longrightarrow H_c^2(C,R^{n-2} f_*\Q)
 \longrightarrow H_c^n(Z)
 \longrightarrow H_c^1(C,R^{n-1} f_*\Q)
 \longrightarrow 0.
\]
A relative correspondence projecting onto degree
$q$ induces an algebraic operation on the weight-graded
pieces of $H_c^n(Z)$. On a relative
product of two such families one pulls back by the
proper first projection, multiplies by the cycle class
on the smooth product, and uses the smooth trace on
the second projection. These operations act on the
relative direct images before taking compactly supported cohomology
on $C$, hence preserve the base degree on Leray.
After pushforward to a point they give a morphism of
geometric motives, to which the Chow weight complex
of Section~\ref{abs:weights} applies.
In total degree $p+q$ the correspondence acts as the
identity on the desired column and as zero on the other.
Although its lift need not be idempotent on cycles, in a
basis adapted to the two-step Leray filtration its action
on cohomology has one of the forms
\[
    \begin{pmatrix}1&u\\0&0\end{pmatrix}
    \quad\text{or}\quad
    \begin{pmatrix}0&u\\0&1\end{pmatrix}.
\]
Thus it is a projector whose image maps isomorphically to
the desired subquotient. Two lifts give isomorphic images
by projection. An arrow
between variations is treated by the same relative
cycle calculation between the images. If the degrees
differ, use the indicated Tate twists and the resulting
shift of total degree. This proves functoriality on the
subquotients. In particular, for a summand of $R^q$ one
first separates the entire column as above and then
acts there by the idempotent of the summand. For the
ordinary Leray sequence use columns $0,1$ and duality
on the total spaces. Evaluation of $H^0$ into a
fibre is algebraic, by restriction. It identifies
the section space with the invariant subspace there.
We will also use the resulting algebraic identification
\[
   H_c^2(C,E)\simeq H^0(C,E^\vee)^\vee(-1).
\]
For $E=R^q f_*\Q$ and relative dimension $r$,
Poincar\'e duality on $Z$ pairs $H_c^{q+2}(Z)$ with
$H^{2r-q}(Z)$. Compact column two annihilates ordinary
column one, since the base degrees add under cup product.
Its pairing with the column-zero quotient is fibrewise
duality followed by the trace on $C$, hence perfect.
The two columns have just been realized by algebraic
projectors, and the total trace pairing is motivic.
This proves the identification on weight-graded pieces and on
the corresponding direct summands. Here $H^0$ of a pure
variation is pure of its fibre weight, by the lower weight
bound and evaluation into a fibre.

Write $[E]$ for the class of $E$ in the split Grothendieck
group of $\mathcal V(C)$, graded by weight.
The construction gives additive operations
\begin{equation}\label{path:eulerfun}
 \mathcal D_m([E])=
             -[\Gr^W_m H_c^1(C,E)]
             +[\Gr^W_m H_c^2(C,E)]
\end{equation}
with values in the split Grothendieck group of
admissible pure objects. Here brackets denote
additive classes until taking their determinants.
For a smooth projective family the operation on the
alternating sum of the $R^q$, with the usual signs,
gives the alternating sum of weight $m$ in the
compactly supported cohomology of the total space.
More generally if $f:Z\to C$ is smooth and has a
relative normal crossing compactification satisfying
the same hypotheses on the compactification itself and all
closed boundary intersections,
then
\begin{equation}\label{path:relEuler}
 \mathcal D_m\left(\sum_{q,u}(-1)^q
    [\Gr^W_u R^q f_!\Q]\right)
   =\sum_n(-1)^n[\Gr^W_m H_c^n(Z)].
\end{equation}
Use the relative compact-support complex of the
compactification and the closed boundary intersections,
with alternating restrictions. Its fibre weight rows
have flat algebraic differentials and split in $\mathcal V(C)$. The spectral sequence degenerates at the
second page by purity. On each fibre this complex, with the
compactification in degree zero and the $p$-fold intersections
in degree $p$, is itself a Chow weight complex. The
alternating restriction complex is obtained by iterating the
localization triangles, with smooth projective terms in the
heart of the Chow weight structure. Its filtration by columns
is a weight Postnikov tower. The identification with the
weight-graded pieces of each fibre is therefore algebraic
by Section~\ref{abs:weights}. Thus one may compute the alternating
sum on the left using the proper terms. For each such
term the two Leray columns give the identity. On the right
the same alternating sum computes the class of the compactly
supported motive by localization and the Chow weight complex of
Section~\ref{abs:weights}. The calculation applies to
character summands by equivariance, keeping orbits of
intersections together.

In applying \eqref{path:relEuler} to the two arms we may
shrink $C$. Deleting a point of $C$ contributes its fibre by
localization. That fibre has compactly supported cohomology only
in degree $h$, of weights at most $h$, so it contributes
nothing in weight $h+1$. Its admissibility follows from
Theorem~\ref{abs:all}. The parabolic group is unchanged by
deleting points where the local system extends.

\subsection{The boundary of a moving path}

For a moving path of length $j$ write
$\EE_j(t)=H_c^j(U_j(t),\cL)$. Include any parameter twist in
both $\EE_j$ and its top weight $V_j$. For an empty path
$\EE_0=V_0$ is this twist, or $\one$ if none is present.
By a constant coefficient we mean a constant pure variation
or a virtual difference of such variations of the same weight.
We use such a coefficient $A$ only
when $\det A$ is a Fermat product, with duals for negative
multiplicities. This condition is preserved by sums,
differences, duals, Tate twists and tensor products.
For $j\ge1$ we claim
\begin{align}
 [\Gr^W_j\EE_j]&=[V_j],\label{path:parlead}\\
 [\Gr^W_{j-1}\EE_j]&=\sum_\nu [A_\nu\otimes V_\nu']
                                                  \label{path:parlower}
\end{align}
where the $V_\nu'$ are shorter moving paths, possibly
with parameter characters, or parameter characters
alone. The $A_\nu$ are constant coefficients as
above. This description holds for every
weight below $j$.

Compactify the moving open over $C$ by blowing up at the
fixed values in $B$, then take the projective
toroidal cyclic resolution. The additional divisor
$x_j=t$ is transverse to the indicated boundary.
On a contracted block of free variables
the edge differences, together with the value of
its last coordinate, are independent. Over $B$
the moving value cannot be met on the same block.
This gives a smooth projective family $Y_j$ with
relative boundary $\partial Y_j$. Take cohomology in the
chosen character.

Stratify the boundary as in Section~\ref{abs:boundary}.
Each stratum is built from constant factors and at
most one moving factor of shorter length. On the
free variables a contracted edge joins adjacent
vertices. A variable fixed at $B$ disconnects the
path. Only the segment leading to the last vertex
can carry the moving mark. Fixing the last variable
at $t$ instead transmits the moving mark along the
preceding edge. A resulting scalar factor is a
parameter character, since a leading coefficient
involving $t$ and a fixed value is a constant times
a power of their difference. Torus directions give
constant three-point factors and Tate objects.
For a zero edge label we fill in the diagonal and
subtract the contracted path. A final zero moving
label is handled by filling its section and subtracting
the shorter moving path. The calculation includes
other characters of the same cyclic cover. These
facts give, by induction, the stated description
of the alternating sum in each weight of the boundary.
For a fixed path in a stratum we use its full alternating sum
in that weight. The determinant of the sum is a Fermat product
by Theorem~\ref{abs:all}.

We verify admissibility for the families occurring in
\eqref{path:relEuler}, including products of two families
over $C$. A product of two moving opens with an additional
parameter character, integrated over $C$, is the
fixed path with the common vertex inserted, as in
\eqref{path:joinline}. Its compactly supported motive is
admissible by Theorem~\ref{abs:all}. This includes
the empty arms and zero edge labels. Admissibility is
preserved on tensoring with a constant admissible motive.
For projective families, stratify each by its moving
open and the indicated boundary terms. Repeating
the calculation on smaller lengths proves admissibility
of their compactly supported motives by localization.
Parameter twists of finite order occur as summands
of finite \'etale covers of the parameter open. The
closed boundary intersections are unions of the same
strata. Applying the calculation to their fibre products
also verifies the hypotheses of \eqref{path:relEuler} for
two arms after a parameter twist.

It remains to justify additivity for this stratification
in the split Grothendieck group of $\mathcal V(C)$. Use the spectral sequence
of a finite closed filtration with the indicated strata as
successive differences. After shrinking $C$ the terms are
variations, and taking $\Gr^W_u$ is exact. The products
described above represent the first page. Each stratum already
has weight-graded pieces in $\mathcal V(C)$ before we take
any alternating sum. For its path factors use the
relative compactification complex in \eqref{path:relEuler},
including for zero labels. For the other factors use finite
transfer and the torus splittings of Section~\ref{abs:boundary}.
All these constructions agree on each fibre with the absolute
ones by the weight complex comparison. The subtractions for
zero labels concern only the resulting alternating sums.
The abutment is represented independently by the complex of the proper
boundary intersections. On each fibre all partial unions
have admissible compactly supported motives by localization. Thus
the entire exact couple on weight-graded pieces, including its
connecting maps, is algebraic there by
Section~\ref{abs:weights}. In particular all differentials
are flat and algebraic on very general fibres. Their kernels
and images are represented by the adjoint construction above,
page by page. The abutment filtration also splits in this
category since its steps are flat images of maps from partial
unions, with fibrewise algebraic projectors. The orthogonal
projections onto them are flat because the polarization is
flat. The identifications of their quotients with the last
page are algebraic on the fibres by the same exact couple.
Taking alternating sums gives the claimed additivity
without imposing any global splitting on a mixed variation.

Finally, concentration of compactly supported cohomology in degree $j$ implies that
on fibres the map $H^q(Y_j)\to H^q(\partial Y_j)$ is an
isomorphism for $q>j$ and surjective for $q=j$. Thus in
degrees $q\ge j$ the boundary cohomology is pure of weight
$q$. Its class is $(-1)^q$ times the alternating sum
in weight $q$. For $q<j$ hard Lefschetz
gives $H^q(Y_j)\simeq H^{2j-q}(Y_j)(j-q)$.
Theorem~\ref{abs:all} gives \eqref{path:parlead}.
In each lower weight subtract the alternating sum for $\partial Y_j$
from that for $Y_j$ and multiply by $(-1)^j$. For instance,
\[
 [\Gr^W_{j-1}\EE_j]=
 [\Gr^W_{j-1}H^{j-1}(\partial Y_j)]-[H^{j+1}(\partial Y_j)(1)] .
\]
This proves \eqref{path:parlower} and the assertion for lower
weights. The induction starts with a point.

\subsection{The projective summand}

Let $f:Y\to C$ be the fibre product of the two projective
path families and the cyclic cover for the parameter
characters. The restriction
from each path model to its open surjects in middle degree
onto the lowest ordinary weight. Its kernel is flat with
algebraic orthogonal projector on the fibres, by the absolute
splittings. Taking the two orthogonal complements, the
relative K\"unneth summand and the character of the finite
cover gives $J$ as a summand of
$R^hf_*\Q$ with the indicated coefficients. We can therefore
represent
\[
              P=\Gr^W_{h+1}H_c^1(C,J)
\]
as an algebraic summand of $\Gr^W_{h+1}H_c^{h+1}(Y)$.

Let $\bar Y$ be any smooth projective compactification of $Y$.
Factor the natural map from compactly supported to ordinary
cohomology through $\bar Y$ and restrict it to $P$. This gives
\[
 P\ \xrightarrow{\iota}\ H^{h+1}(\bar Y)
    \ \xrightarrow{\rho}\ \Gr^W_{h+1}H^{h+1}(Y).
\]
The composite is injective. In the map from compact to
ordinary Leray, column two maps to zero, while the image
lies in filtration at least one, where ordinary Leray has
only column one. Thus on $P$ the map is precisely the
natural map $H_c^1(C,J)\to H^1(C,J)$ on weight $h+1$. For a pure
variation of weight $h$ this identifies the top compact
weight with parabolic cohomology \cite{SaitoMHM}.
Both arrows are algebraic on these degrees by
Section~\ref{abs:weights}, using the one-term complex
for $\bar Y$. The source and final target are admissible,
so $\rho\iota$ has an algebraic left inverse $\lambda$.
Consequently $\iota\lambda\rho$ acts on $H^*(\bar Y)$ as a
projector onto $\iota(P)$, zero outside degree $h+1$. This gives
an idempotent modulo homological equivalence. Given two
compactifications, the maps $\iota_2\lambda_1\rho_1$ and
$\iota_1\lambda_2\rho_2$ give mutually inverse isomorphisms
of the summands, since $\lambda_i\rho_i\iota_i=1_P$.
If the base has been shrunk, the same
$\bar Y$ compactifies the restricted open, and $P$ is
unchanged by deletion of points where $J$ extends.

\subsection{Taking the determinant}

\begin{proof}[Proof of Theorem~\ref{path:parpair}]
Write $\EE_a^{(1)},\EE_b^{(2)}$ for the two fibre systems,
including their respective parameter twists. In the notation
of Proposition~\ref{parabolic:cancellation} these are $E_1,E_2$,
and $\mathcal V_1,\mathcal V_2$ are their top weight quotients.
Put $E=\EE_a^{(1)}\otimes\EE_b^{(2)}\otimes L$.
The compactly supported motive of the joined path is $D_{h+1}$.
Its relative cohomology with compact supports is concentrated
in degree $h$, where it equals $E$.
Apply \eqref{path:relEuler} in weight $h+1$. For a coefficient
of weight $u\le h$ the first compact column has weights at
most $u+1$, and the second is pure of weight $u+2$.
Thus only the first column of $J=\Gr^W_h E$ and the second
column of $\Gr^W_{h-1} E$ contribute. This gives the cancellation
of Proposition~\ref{parabolic:cancellation} in the split
Grothendieck group, even if a connecting map between the columns is nonzero.
Restoring the sign $(-1)^h$ of the fibre degree gives
\begin{equation}\label{path:parsubtract}
 \sum_n (-1)^n[\Gr^W_{h+1}H^n(D_{h+1})]
 =(-1)^h\left(
 [H_c^2(C,\Gr^W_{h-1}E)]-[P]\right).
\end{equation}
Here $P$ has the algebraic realization just constructed.
The determinant of the left side is a Fermat product by
Theorem~\ref{abs:all}. On the right we have
\[
 \Gr^W_{h-1}E =
 \left((\Gr^W_{a-1}\EE_a^{(1)})\otimes \mathcal V_2
       \oplus \mathcal V_1\otimes(\Gr^W_{b-1}\EE_b^{(2)})\right)\otimes L .
\]
Apply \eqref{path:parlower} and dualize to compute
sections. For two nonzero irreducible moving paths
the section space of their tensor product with a rank-one
twist of finite order is either zero or one-dimensional. In the latter
case it is a Fermat product by
Theorem~\ref{path:intertwiner}, using duality on one
factor. This computation agrees with the algebraic
realization in \eqref{path:eulerfun} by evaluation
into a fibre. The two algebraic inclusions into that
fibre have the same image, so the adjoint construction
identifies their sources. For a constant factor $A$ the
identity $H^0(C,A\otimes F)=A\otimes H^0(C,F)$ is algebraic
by the same argument. Each virtual constant coefficient
therefore contributes zero or its tensor product with a
Fermat product.
Its contribution to the determinant is again a Fermat
product. Thus $\det H_c^2(C,\Gr^W_{h-1}E)$ is a Fermat product.
Cancellation in \eqref{path:parsubtract} proves the assertion
for $\det P$.
\end{proof}

\subsection{The correction term and low-order characters}

Put
\[
       \Sigma=H^0(C,(\Gr^W_{h-1} E)^\vee).
\]
Taking determinants in \eqref{path:parsubtract} and using
$H_c^2(C,\Gr^W_{h-1}E)=\Sigma^\vee(-1)$ gives
\begin{equation}\label{path:lineidentity}
 \det P \simeq
    \Delta_{h+1}(D_{h+1})^{(-1)^{h+1}}
                \otimes(\det\Sigma)^\vee(-\dim\Sigma).
\end{equation}
For $h=0$ this recovers the rank-one calculation, since the
weight-one Euler determinant is the inverse of the parabolic
determinant. In general the extra factor records precisely the
sections arising from the boundary of the two paths.

\begin{cor}\label{path:smallorders}
Suppose all labels for a finite collection of such pairs and
parameter characters have a common denominator $M\in\{2,3,4,6\}$.
For any product of their determinant lines and duals whose
Hodge type is $(p,p)$, its identification with the Tate line
of weight $2p$ is algebraic over $\Q(\mu_M)$. In particular,
if the local monodromies of both irreducible rigid inputs have
only eigenvalues $1,-1$ and $L$ has order dividing two, the
parabolic determinant is algebraic with rational coefficients
in the Katz realization. For $n=\dim P>0$ this gives a class of codimension
$(h+1)n/2$ on the $n$th power of the compactification.
\end{cor}

\begin{proof}
All factors in \eqref{path:lineidentity} use the same denominator
by Theorems~\ref{abs:all} and~\ref{path:intertwiner}. For quadratic labels
the conclusion follows from quadrics, as in
Corollary~\ref{abs:sign}. Katz's rank reductions use only the
group generated by the given eigenvalues. In the remaining
cases $K=\Q(\mu_M)$ is imaginary quadratic.

If a character is trivial in one coordinate, taking the
quotient by that coordinate group yields projective space,
so any surviving line is Tate. Otherwise all labels are
nonzero. Work on the projective sum-zero hyperplane in
$m$ coordinates with $y_i\ne0$, normalizing $y_m=1$.
Two coordinates give a point and three give a Fermat curve
character. For $m\ge4$ let $\alpha,\beta$ be the first two
labels. If $\alpha+\beta\ne0$, integrate in the first two
coordinates with $u=y_1+y_2$ fixed. At $u=0$ the character
$[y_1]^{\alpha+\beta}$ kills the torus integral.
Elsewhere division by $u$
gives $\JJ(\alpha,\beta,-\alpha-\beta)$ times the integral
with these two labels replaced by their sum. If the two
labels are opposite, set $v=y_1/y_2$, $w=1/y_2$ and
$R=\sum_{i>2}y_i$. Then $v=-1-wR$ and the first two factors
give $[v]^\alpha$. Filling $w=0$ adds a zero integral, since
at least one of the free coordinates $y_3,\ldots,y_{m-1}$
still carries a nontrivial character. For $R\ne0$ the change
from $w$ to $v$ gives zero by the same torus calculation.
For $R=0$ integration in $w$ contributes $\LL$ up to a constant
character and leaves the sum-zero integral on the remaining
$m-2$ coordinates. These are motivic operations
on clean character summands, hence give algebraic comparisons
of the corresponding Fermat lines. Induction leaves only
Tate twists and three-point lines $\JJ(C')$, where $C'$ is
a list of three nonzero labels of sum zero. Dualizing a three-point line replaces
its labels by their negatives up to Tate twist.

Each three-point line is a $K$-line in $H^1$ of a Fermat curve.
In a fixed embedding it has type $(1,0)$ or $(0,1)$. Two lines
of opposite type pair algebraically to a Tate line. The
tensor of generators has type $(1,1)$, as does its conjugate
because the coefficient field is imaginary quadratic. In a
rational basis of $K$ both coefficients are therefore rational
Hodge classes on a product of curves. The Lefschetz $(1,1)$
theorem gives the divisors. Duality gives the inverse comparison.
The balanced type assumption pairs off all the three-point
lines, proving the assertion.
\end{proof}

\subsection{A Chow summand on the determinant power}

\begin{cor}\label{path:chowsplit}
In Theorem~\ref{path:parpair} put $n=\dim P>0$ and let
$\bar Y$ be any of the indicated compactifications. With coefficients
in $K=\Q(\mu_M)$, the projector onto the determinant obtained by
applying the exterior-power projector to the $n$th tensor
power of the parabolic summand lifts to a Chow idempotent on
$\bar Y^n$. Its image can be chosen isomorphic to a tensor product
of character summands of Fermat curves, duals and Tate twists.
For quadratic labels it is a rational Tate summand.
\end{cor}

\begin{proof}
The reduction of a Fermat line to three-point lines in the proof
of Corollary~\ref{path:smallorders} works for every $M$. Only
the subsequent pairing by divisors used the restriction on $M$.
For each three-point line take the actual Chow summand of the
Fermat curve cut out by the character idempotent of its finite
diagonal group. Nontriviality kills degrees zero and two.
Let $F$ be the tensor product so obtained with the indicated
duals and twists. For quadratic labels use a Tate motive directly.

In the category modulo homological equivalence we have inverse
maps between $F$ and the determinant summand by
Theorem~\ref{path:parpair}. If $e_{\det}$ denotes the stated
homological projector, take the maps in the form
$e_{\det}i_0$ and $p_0e_{\det}$. Their composite on the
ambient power is then exactly $e_{\det}$. Represent them
by Chow correspondences
\[
                 F\xrightarrow{i}h(\bar Y^n)
                         \xrightarrow{p}F .
\]
On the middle object insert the permutation idempotent on
both arrows, alternating for $h+1$ even and symmetric for
$h+1$ odd, where $h$ is the sum of the two path lengths.
This preserves the maps on realization. The endomorphism
$u=pi-1_F$ is homologically trivial and nilpotent by
Kimura's theorem \cite[Proposition~7.5]{Kimura}, since $F$
is a summand of a twist of a product of curves. For coefficients
in $K$, the regular representation embeds the correspondence
algebra into matrices of rational correspondences on a direct
sum of copies of the ambient motive. Extend $u$ there by zero
on the complementary summand and apply rational nilpotence.
Replacing $p$ by $(1_F+u)^{-1}p$ now gives $pi=1_F$ in Chow.
Hence $ip$ is the asserted lift. We used nilpotence only for
endomorphisms of $F$.
\end{proof}

\Needspace{16\baselineskip}
\part{Powers of Calabi--Yau varieties}
\section{A determinant criterion for powers}\label{sec:detcriterion}

Let $X$ be smooth and projective. We identify $H^*(X^j,\Q)$
with $H_X^{\otimes j}$, where $H_X=H^*(X,\Q)$.
Arapura's reduction to the determinant \cite[Theorem~3.16]{Arapura}
gives generators for the Hodge classes on all powers. To show
that the number of factors is sharp for $\mathcal R_m(X)$,
we shall use the fact that the diagonal and the small diagonal
determine both the Poincar\'e pairing and the cup product.

\begin{thm}[The determinant criterion]\label{det:criterion}
Let $X$ have even dimension $d$. Suppose $H_X=A\oplus W$ as
graded Hodge structures, where $A$ has an algebraic basis and
$0\ne W\subset H^d(X,\Q)$. Put $N=\dim W$. Suppose the intersection pairing on $W$ is
nondegenerate and its inverse is algebraic on $X^2$. Let
$\SO(W)$ act trivially on $A$ and naturally on $W$, and suppose
that it fixes all Hodge classes on all powers of $X$.

The rational Hodge conjecture holds on $X^j$ for $j<N$.
It holds on $X^N$ if and only if the line $\det W=\ext^N W$
is algebraic there,
in which case it holds on every power. For $N\geq4$, the least
$m$ for which $\mathcal R_m(X)$ contains all Hodge classes on
all powers is $N$, whether or not $\det W$ is algebraic.
\end{thm}

\begin{proof}
The first fundamental theorem for the special orthogonal group
expresses its invariants in tensor powers of the standard module
as combinations of inverse pairings and generators of the
determinant line \cite{Weyl}.
This description works over $\Q$ by extension of scalars, since
the indicated generators are rational. Apply it in every K\"unneth
summand, inserting algebraic basis classes in the positions
occupied by $A$. With fewer than $N$ copies of $W$ the inverse
pairing suffices. The sole additional generator, a nonzero
$\omega\in\det W\subset W^{\otimes N}$, is a Hodge class since its line is a
rational Hodge structure of rank one. This proves the assertions
about algebraicity and, for $N\ge4$, the upper bound $m\le N$.

Now suppose $N\ge4$. Extend a reflection of $W$ to an
involution $r$ of $H_X$ by the identity on $A$. It fixes every
Hodge class on $X^j$ for $j<N$, in particular both diagonals
above. Invariance of the diagonal gives invariance of the
Poincar\'e pairing. For the small diagonal $\Delta_{123}$,
use the identity
\[
  \langle x\cup y,z\rangle
       =\int_{X^3}[\Delta_{123}]\cup(x\boxtimes y\boxtimes z).
\]
Nondegeneracy gives $r(x\cup y)=r(x)\cup r(y)$. Thus $r$
preserves the unit and the trace as well. Its tensor powers
commute with pullback by projections, permutations and partial
diagonals, hence also with pushforward by duality. They fix
$\mathcal R_{N-1}(X)$ pointwise, even when the intermediate
powers are arbitrarily large. Since $r^{\otimes N}\omega=-\omega$,
the lower bound follows.
\end{proof}

\begin{rem}
The same lower bound holds for $N\ge4$ if a factor $\SO_N$
fixes all Hodge classes on all powers, acts on $H_X$ through
copies of the standard and trivial representations, and a
determinant tensor on one standard summand is a nonzero Hodge
class. Extend the action to the orthogonal group using the same
reflection on each standard summand. The diagonal and the small
diagonal of $X$ again show that this reflection commutes with
all the operations defining $\mathcal R_m(X)$.

In the odd-dimensional variant of Theorem~\ref{det:criterion},
the middle pairing is alternating and we assume invariance under
$\Sp(W)$. The first fundamental theorem for the symplectic group
requires only the pairings, so the Hodge conjecture holds on
every power.
\end{rem}

\begin{lem}[The inverse pairing]\label{det:pairing}
Let $X$ have dimension $d$ and let $W\subset H^d(X,\Q)$ be a
summand on which the intersection pairing is nondegenerate.
Suppose that $H^j(X,\Q)$ for $j\ne d$ and the orthogonal
complement of $W$ in $H^d(X,\Q)$ are spanned by algebraic
classes. Then the projectors onto $W$ and its complement, as
well as the inverse pairing on $W$, are algebraic.
\end{lem}

\begin{proof}
In complementary degrees $j$ and $2d-j$ away from the middle,
choose dual algebraic bases for the Poincar\'e pairing. In the
middle use the algebraic orthogonal complement of $W$, with its
dual basis. The corresponding K\"unneth tensors give the
algebraic projector onto their sum. Subtract its class from the
diagonal to obtain the class of the projector onto $W$, which
is the inverse pairing on $W$ under the middle K\"unneth
identification.
\end{proof}

In our applications $\SO(W)$ is the identity component of the
Zariski closure of geometric monodromy on $W$. We call this
component the connected monodromy group. At a very general point
the theorem of the fixed part, applied as in
\cite[Lemma~1.3]{ZhengDwork}, gives
the invariance required in Theorem~\ref{det:criterion}.

\section{Calabi--Yau deformation components}
\label{cy:components}

Fix an even dimension $d\ge4$. We construct double covers of
$(\PP^1)^d$ and double covers branched along two fibres of a
pencil. In each case the branch parameters give all first-order
deformations of the smooth model (Propositions~\ref{cy:tree-ks}
and~\ref{cy:sparse-ks}). Moving one branch point gives connected
monodromy $\SO(W)$ for the trees and $\SO(P_s)$ for the simplex
pencil (Propositions~\ref{cy:tree-monodromy}
and~\ref{cy:sparse-monodromy}).

\subsection{Double covers associated with a path and the three-arm star}

Index the coordinates of $Q=(\PP^1)^d$ by the vertices of a
tree $T$. We consider the following two pairs $(T,K)$, where
$K$ records which coordinates have a branch fibre at infinity.
\begin{itemize}
\item $T$ is a path on $d$ vertices and $K$ is a nonempty
interval of vertices, possibly the whole path.
\item $d=4$, $T$ is the three-arm star $K_{1,3}$ and $K=\varnothing$.
\end{itemize}
Write $\delta_i=1$ on $K$ and $0$ elsewhere. At vertex $i$
choose a set $A_i$ of $p_i=4-\deg_T(i)-\delta_i$ points of
$\mathbb A^1$, called \emph{finite marks}. Take all these
points distinct across the vertices. The branch divisor consists
of the marked coordinate fibres, the fibres at infinity indexed by
$K$, and the diagonals of the edges. In affine coordinates the
equation is
\begin{equation}\label{cy:tree-equation}
 y^2=\prod_i\prod_{a\in A_i}(x_i-a)
                  \prod_{\{i,j\}\in E(T)}(x_i-x_j).
\end{equation}
For the star, the central vertex carries one finite mark and
each leaf carries three. We write $+$ and $-$ for the eigenspaces
of the covering involution.

\begin{prop}\label{cy:tree-geometry}
The double cover in \eqref{cy:tree-equation} has a smooth projective
model $X$ with $K_X\simeq\mathcal O_X$ and
$H^i(X,\mathcal O_X)=0$ for $0<i<d$. Its invariant cohomology is
algebraic. Its anti-invariant cohomology is concentrated in degree
$d$, and $W=H^d(X,\Q)^-$ has Hodge polynomial
\begin{equation}\label{cy:matching}
 \sum_{j=0}^d h^{j,d-j}(W)z^j
   =\sum_M z^{|M|}(1+z)^{d-2|M|},
\end{equation}
where $M$ runs over matchings of $T$, that is, sets of pairwise
disjoint edges, with no edge joining two vertices of $K$.
\end{prop}

Theorem~\ref{cy:components-all} will identify this $W$ with the
orthogonal complement of the persistent middle classes, using
Propositions~\ref{cy:tree-ks} and~\ref{cy:tree-monodromy}.

\begin{proof}
Write $L$ for the square root of the branch line bundle.
For each connected subset $I\subset K$ with $|I|\ge2$, blow
up $\{x_i=\infty\text{ for all }i\in I\}$, in decreasing order
of $|I|$ and taking strict transforms. If $|I|=l$, the centre
lies on $l$ coordinate fibres and $l-1$ edge diagonals.
The multiplicity $2l-1$ is odd, so the exceptional divisor
$E$ belongs to the new branch and the new root is the
pullback of $L$ tensored with $\OO(-(l-1)E)$.

At a point of $Q$, group adjacent vertices with equal coordinates
into maximal connected subtrees, called clusters. On a cluster at
infinity put $u_i=1/x_i$. The branch equations there are $u_i=0$
for $i\in K$ and $u_i-u_j=0$ for the edges of the cluster.
For the blowup of a subtree $I\subset K$, the chart indexed by
$k\in I$ has coordinates $u_k$ and $u_i/u_k$ for $i\in I\setminus\{k\}$. Among the nonzero ratios the edge differences
are independent because their graph is a forest. Connected strings
of zero ratios give the same calculation on fewer vertices.
Edges leading outside the marked subtree give independent difference
coordinates, by orienting them away from the subtree and solving
successively for the unmarked coordinates. At any cluster with common finite value $a$, the
edge differences and at most one equation $x_i=a$ are independent.
The resulting reduced branch is therefore a normal crossing divisor.

Now blow up the pairwise intersections of branch components until
their transforms are disjoint. The corresponding exceptional
divisors are unbranched and the branch root loses each exceptional
divisor with multiplicity one. In both operations the change in
the root cancels the canonical discrepancy. The branch on $Q$ has
multidegree $(4,\ldots,4)$, so its root is $-K_Q$ and the final
cover has trivial canonical bundle. Its base is rational. The
formula for the direct image of the structure sheaf and Serre
duality give the intermediate vanishing.

The base and the successive centres have algebraic cohomology.
For the blowups at infinity this follows by stratifying each
intersection on the smooth toric base into torus orbits. On each
orbit the defining equations reduce to binomial equations. By
diagonalizing the corresponding lattice map, their intersections
are finite unions of translates of subtori. A stratum open in an $m$-dimensional torus
is open in $\mathbb A^m$. Its Borel--Moore homology in degree
$j$ has zero weight-$(-j)$ part below degree $2m$, by localization
and the lower weight bound on the complement. Thus the pure
homology of the projective intersections is generated by
closures of strata, by strictness and induction.
The pair blowups preserve this property by the blowup formula.
Finite trace then gives algebraicity of the invariant cohomology.

Write $U$ for the complement of the original branch and
$\mathcal L$ for its sign local system. On the normal crossing
model the extension of $\mathcal L$ is clean because each boundary
meridian acts by $-1$. Over the open part of the centre where only the two chosen
components meet, the blowup adds to the complement a projective
line missing two points, with nontrivial sign at both points.
Over a point on any further component its strict transform
contains the whole exceptional fibre, so nothing is added there.
The compact sign cohomology of each added fibre vanishes. Thus the
anti-invariant cohomology is $H^*_c(U,\mathcal L)\simeq
H^*(U,\mathcal L)$. The branch is ample, and $U$ is affine.
Affine vanishing and its dual give concentration in degree $d$.

To prove \eqref{cy:matching}, allow branch degree $2a_i+2$
in coordinate $i$ and vary the number of finite marks accordingly.
We claim that the polynomial becomes
\[
  \sum_M z^{|M|}\prod_{i\notin V(M)}\bigl(a_i(1+z)\bigr),
\]
where $V(M)$ denotes the set of endpoints of $M$ and the factor
$a_i(1+z)$ occurs once per uncovered vertex. The empty tree gives
$1$, a single vertex gives $a_i(1+z)$ by the genus formula, and
disjoint unions give products by K\"unneth for the sign systems.

Choose a leaf $i$ outside $K$ if possible and any leaf otherwise.
Raising $a_i$ by one adds
$(1+z)$ times the polynomial of the tree with $i$ removed.
Let $R$ be the normal crossing branch and $L$ its root
on the blown-up base $Q'$. The signed Hodge coefficient is
\[
  (-1)^{d-j}h^{j,d-j}(W)
   =\chi\bigl(Q',\Omega^j_{Q'}(\log R)\otimes L^{-1}\bigr).
\]
On the model with disjoint branch components this follows from
the anti-invariant differential forms on a double cover.
For a blowup of a pairwise intersection, first include the
exceptional divisor $E$ in the logarithmic boundary. In local
coordinates $x,y$ for the pair, $d\log x,d\log(y/x)$ give
the pullback of the old logarithmic bundle. The inverse root
acquires a factor $\OO(E)$, whose quotient by $\OO$ restricts
to $\OO_{\PP^1}(-1)$ on the fibres of $E$. Hence this twist
does not change the derived pushforward. Removing $E$ from
the log boundary has residue quotient on $E$ given by log forms
of degree $j-1$ twisted by the new inverse root. Filter these
forms by the number of differentials pulled back from the
centre, with its induced boundary. The relative logarithmic
cotangent line restricts to $\Omega^1_{\PP^1}(\log\{0,\infty\})$,
which is trivial. After the twist every graded piece on a
fibre is a sum of $\OO_{\PP^1}(-1)$, so the residue quotient
also has zero derived pushforward.

Add two finite branch fibres $G,G'$ at the leaf, choosing new
marks distinct from all the old ones. They are disjoint and
linearly equivalent on $Q'$, and the root changes from $L$
to $L(G)$. Their induced branches are the shorter tree with
one compensating mark at the neighbour. Write
\[
 e_j(G)=\chi\bigl(G,\Omega_G^j(\log R|_G)\otimes L^{-1}|_G\bigr),
 \qquad e_{-1}(G)=0 .
\]
The two fibres give the same numbers, since the mark moves
in the connected complement of a finite set and the logarithmic
bundles vary in a smooth family there. In the conormal sequence
for $G$ transverse to $R$ the conormal line is trivial.
Consequently replacing $L^{-1}$ by $L^{-1}(-G)$ subtracts
$e_j(G)+e_{j-1}(G)$ from the Euler characteristic in degree $j$.
The residue sequences for $G,G'$ add back $2e_{j-1}(G)$.
The net change $-e_j(G)+e_{j-1}(G)$, multiplied by $(-1)^{d-j}$,
is the sum of the two consecutive Hodge coefficients of the
shorter tree.

At $a_i=0$, if $i\in K$, the neighbour is marked
there also and no finite mark remains at $i$. Integrating the sign
on the leaf line gives zero. If $i\notin K$, it carries
one fixed finite mark. Away from its coincidence with the
neighbour variable the leaf sign is the nontrivial sign on a
twice-punctured projective line and integrates to zero. At
coincidence the sign becomes trivial on the affine line and
contributes $z$ times the polynomial with the leaf and neighbour
removed. The incident edges supply the compensating marks on
the new endpoints. This gives the terms of the sum containing
the leaf edge. The increments in $a_i$ give exactly the other
terms. Taking every $a_i=1$ proves \eqref{cy:matching}.
\end{proof}

\begin{prop}\label{cy:tree-ks}
For a path, fix two distinct finite marks at $0,1$ by a
simultaneous affine transformation. For the star, use a
simultaneous projective transformation to fix three leaf marks.
The resulting local slices of the labelled configuration
spaces have dimensions $2d-|K|$ and $7$, respectively. Their
Kodaira--Spencer maps are isomorphisms at every configuration.
\end{prop}

\begin{proof}
The coordinate descriptions of the centres in the preceding
proof depend algebraically on the distinct marks, so the blowups
and the double cover give a smooth family over each slice. Suppose a motion over the
dual numbers gives a trivial deformation. Trivialize it by an
isomorphism inducing the identity on the central fibre.
Differentiate the resulting map to $Q$. The average of its
derivative under the deck involution is an invariant section
of the pullback of $T_Q$. The quotient is a proper birational
modification of the normal variety $Q$, so the invariant section
descends to a vector field $(\xi_i)_i$ on $Q$. At a general branch
point the involution fixes the ramification point, so averaging
preserves the derivative there. If the local moving branch is
$F+\varepsilon\dot F=0$, its pullback is a unit times a square.
Differentiation at the ramification point gives
$\dot F+dF(\xi)=0$ on the branch.

For every fixed edge diagonal this gives $\xi_i=\xi_j$. For each
marked fibre it identifies the mark's velocity with the value
of this common projective vector field. In the path the common
field vanishes at infinity and at the two normalized finite
marks. In the star it vanishes at the three normalized marks.
A vector field on $\PP^1$ with three zeros vanishes identically,
so the motion is zero.

Contraction with a volume form identifies $H^1(X,T_X)$ with
$H^{d-1,1}(X)$. From \eqref{cy:matching}, this dimension is $d$
plus the number of allowed edges. It is $2d-|K|$ for a path and
$7$ for the star. Before normalization a path has
$2d+2-|K|$ finite marks and the star has
ten. This proves surjectivity as well.
\end{proof}

For $|K|=1$ the branch configuration is the traintrack
configuration with distinct external points of Duhr, Klemm,
Loebbert, Nega and Porkert
\cite[eqs.~(4) and~(7)]{Fish}.
Before sending one mark to infinity there are three marks
at each endpoint and two at each interior vertex. A simultaneous
projective change of coordinates multiplies the right-hand side
of \eqref{cy:tree-equation}, with the marks transformed accordingly,
by a nonzero constant times the fourth power of a rational
function. The homogeneous branch equation has degree
four in each coordinate. This preserves the double-cover
function field over $\C$. We use the crepant resolution of
Proposition~\ref{cy:tree-geometry}.

\begin{prop}\label{cy:tree-monodromy}
Moving one finite mark at a leaf with all other marks fixed gives
connected monodromy $\SO(W)$ for the path and star
families of Proposition~\ref{cy:tree-geometry}.
\end{prop}

\begin{proof}
Root the tree at the leaf $o$ carrying the moving mark $t$.
For a vertex $v$ take the subtree consisting of $v$ and its
descendants. Retain the marks and replace the edge to its parent
by a moving mark at $v$, using $t$ itself at the root. Let $W_v$
denote the resulting local system of middle sign cohomology.
Thus $W_o=W$. Write $w\prec v$ for the children of $v$ and put
\[
  n_v=\rk W_v,\qquad D_v=\prod_{w\prec v} n_w,\qquad m_v=n_v/D_v .
\]
In the matching formula at $z=1$, the terms leaving $v$ uncovered
contribute $2D_v$ and those containing an allowed edge $\{v,w\}$
contribute $D_v/m_w$. Hence
\[
 m_v=2+\sum_{\substack{w\prec v\\\{v,w\}\not\subset K}}m_w^{-1}.
\]
On each subtree $W_v$ is the middle convolution $\MC_{-1}$
with the quadratic character, applied to the tensor product of
the child systems and the signs at the fixed finite marks of
$v$. Let $x_v$ vary in the affine line with the fixed
marks of the subtree and $t$ removed. On this open set the map
from compactly supported to ordinary cohomology has image
$\MC_{-1}$ of that tensor product, by integration in $x_v$.
Extension by zero and restriction factor this map through the
middle sign cohomology of the full subtree, which is pure by
the proof of Proposition~\ref{cy:tree-geometry}. We show below that
the image has dimension $n_v$. The tensor product is irreducible
by induction, since the finite singularities of distinct children
are disjoint and each meridian acts on only one factor.
At a terminal vertex the input has $3-\delta_v\ge2$ fixed
finite signs. At every other vertex the singularities inherited
from any one child already give at least two finite punctures
with nonidentity monodromy, as the block calculation below
shows inductively. Thus the irreducibility theorem for middle
convolution applies at every step
\cite[\S1.1 and Proposition~1.2.1]{DR}.

For an endomorphism $A$ of a nonzero vector space $V$, call
$\rk(A)/\dim V$ its \emph{relative rank}. For a fixed finite
mark $y$ in this subtree let $g_{vy}$ be
its local monodromy and $[v,y]$ the path from $v$ to the vertex
carrying $y$, including both endpoints. Put
\[
 c_{vy}=\frac{\rk(g_{vy}-1)}{n_v},\qquad
 C_v=\sum_y\rk(g_{vy}-1),\qquad u_v=C_v/n_v-1.
\]
The Jordan block rules for $\MC_{-1}$ give
\begin{equation}\label{cy:treecost}
 c_{vy}=\prod_{z\in[v,y]}m_z^{-1},\qquad
 0\leq u_v\leq m_v^{-1}.
\end{equation}
At even distance from $v$ the nontrivial blocks are $J_2(1)$,
and at odd distance they are $(-1)$ singletons.

At finite punctures $\MC_{-1}$ preserves $\rk(g-1)$ for local
monodromy $g$ and interchanges
these two block types \cite[Proposition~1.2.1]{DR}. A fixed sign
at $v$ contributes $D_v$, and a mark in a child subtree contributes
$D_v c_{wy}$. Dividing by $n_v$ gives the product in
\eqref{cy:treecost}, once we have verified the convolution rank.
There are $3-\delta_v-\#\{w\prec v\}$ fixed signs at $v$.
Thus $C_v/D_v=3-\delta_v+\sum_{w\prec v}u_w$.
The rank of the convolution is $C_v$ minus
the number $b_v$ of Jordan blocks of eigenvalue $-1$ at infinity
before convolution. To keep track of the next step, the infinity
rule replaces $J_e(-1)$ by $J_{e-1}(1)$ and $J_e(1)$ by
$J_{e+1}(-1)$, omits blocks of size zero and adds negative
singletons to fill out the rank. If there are $a_v$ positive
blocks on input, the prescribed blocks occupy
$D_v-b_v+a_v$ dimensions. Exactly $a_v$ of them are negative.
The number of negative blocks on output is therefore
$a_v+(C_v-b_v)-(D_v-b_v+a_v)=C_v-D_v$.

If the subtree misses $K$, the monodromy at infinity
after convolution is scalar $-1$, the correction is $D_v$,
and $u_v=1/m_v$. If $v\in K$, the monodromy at infinity before
convolution is unipotent. The correction vanishes, $u_v=0$,
and all eigenvalues after convolution are $-1$. In the remaining
case exactly one child $w$ has a subtree meeting $K$.
The other infinity factors are scalar and together with the
fixed signs preserve the eigenvalue $-1$ on that child input.
The negative block count on $W_w$ is $C_w-D_w$ by the infinity
rule. Hence the correction divided by $D_v$ is
$1+u_w-1/m_w$. The resulting rank is $m_vD_v$, and
$u_v=(1+u_w-1/m_w)/m_v$. This proves \eqref{cy:treecost}
and identifies the convolution with $W_v$.

Let $G$ be the Zariski closure of monodromy on $W_{\C}$.
It is orthogonal by Poincar\'e duality, and $N=n_o\ge2^d\ge16$.
Let $w$ be the sole child of $o$. Here the involutions among the finite meridians are exactly
those at odd distance from $o$. By \eqref{cy:treecost}, the sum
of the relative ranks of $g-1$ over these involutions $g$ is
at most $(1+u_w)/m_o$. It is at most
$1/2$ if the edge is internal to $K$ and at most $3/5$ otherwise,
since then $m_o=2+1/m_w$ and $m_w\geq2$.
For each such $g$, the relative rank of $g-1$ is at most $1/4$.
An imprimitive decomposition into $l\geq3$ blocks would require
a connected permutation graph on those blocks. The nontrivial
unipotents cannot permute the blocks, and the involutions would
have to perform at least $l-1$ transpositions in total, forcing
the sum of their relative ranks to be at least $(l-1)/l\geq2/3$.
Exchanging two blocks in a decomposition into two would require
relative rank at least $1/2$. Thus $G$ is primitive.

Suppose next that $G$ preserves a tensor decomposition with
two factors of dimension greater than one, each finite meridian
acting as a simple tensor. For each such meridian $g$ write
$a,b$ for the relative codimensions of the
largest eigenspaces of its two factors, and $c$ for the relative
rank of $g-1$. Irreducibility gives $\sum a,\sum b\geq1$ by
intersecting these eigenspaces. For an involution normalize the
factors to involutions. Then $c=a+b-2ab$ since $c<1/2$, so
$a,b\leq c$ and $a+b<2c$. For a unipotent $g$ with $(g-1)^2=0$ only one
factor can be nontrivial and $a+b=c$, since otherwise the tensor
has a block of length at least three. If $o\in K$ then $\sum c=1$.
If $o\notin K$ then $\sum c\leq1+1/m_o$ and the two unipotents
at the root each have $a+b=c=1/m_o$. Thus
$\sum(a+b)<2$ in either case, a contradiction.

The unipotent radical of $G^\circ$ fixes a nonzero vector.
Its fixed space is $G$-stable by normality, so the radical
acts trivially. The restriction to $G^\circ$ is therefore
semisimple, and the isotypic summands form a single orbit
under $G$. Primitivity leaves only one summand. Multiplicity would give a preserved
tensor decomposition, by normalizing the endomorphism algebra
of its irreducible constituent. This constituent has dimension
greater than one by the root unipotents. Thus the connected Lie
algebra is semisimple and acts irreducibly. Its simple ideals
give tensor factors permuted by $G$. A generator interchanging
two factors of dimension $h$ is an involution, with absolute
normalized trace at most $1/h$ as seen from the trace of the
swap. Thus $c\geq(1-1/h)/2$. Equality with $c\leq1/4$ forces
$h=2$, no other swapped pair, and scalar action on the remaining
factors. In \eqref{cy:treecost} this occurs only at distance one
with $m_o=m_w=2$, both vertices in $K$. There is at most one
such generator, since $w$ then has at most one finite mark.
Its two exchanged factors have joint dimension four, strictly
less than $N$, giving a preserved tensor decomposition after
grouping them. If no factors are permuted, any separation of
simple ideals also gives a tensor decomposition. Therefore the
Lie algebra is simple.

Let $\theta$ be the highest root of $\mathfrak g=\operatorname{Lie}G$.
A highest-root vector has minimal rank among nonzero Lie
algebra elements, by the Borel fixed-point theorem on each
projectivized adjoint orbit closure. It is square-zero here by
applying this to the logarithm of a unipotent meridian at $o$.
To bound its
relative rank $c_\theta$, take a finite meridian $g$ at another
leaf at distance at least two. We claim that
$c_\theta\le1/(4m_o)\le1/8$. At even distance the logarithm
of $g$ gives the bound. At odd distance, necessarily at least
three, choose $Z\in\mathfrak g$ with $\operatorname{Ad}(g)Z\ne Z$.
This is possible since $\mathfrak g$ acts irreducibly and $g$
is nonscalar. Then $\operatorname{Ad}(g)Z-Z$ has rank at most
$2\rk(g-1)$, giving the same bound by \eqref{cy:treecost}.
In particular $c_\theta<1/m_o$.

The square-zero condition forces the highest weight $\lambda$
to satisfy $\langle\lambda,\theta^\vee\rangle=1$. The
self-dual type-$A$ possibilities are middle exterior powers and
have relative rank $n/(4(n-1))$ for $\bigwedge^{n/2}$ of
the standard $n$-space. The spin and half-spin possibilities in
types $B,D$ have relative rank $1/4$ by their signed
weights. In type $C$ the standard representation is symplectic.
For another fundamental weight $\omega_i$, $i\geq2$, complete
the logarithm of a meridian at $o$ to an $\mathfrak{sl}_2$-triple.
The weights of its semisimple element on
the standard symplectic space are $\pm h_1,\ldots,\pm h_n$,
where $h_1\ge\cdots\ge h_n\ge0$. The highest weight on
$\omega_i$ then gives $h_1+\cdots+h_i=1$, so the logarithm is
a long-root vector, contradicting $c_\theta<1/m_o$. The
exceptional relative ranks at the allowed fundamental weights
in types $G_2,F_4,E_6,E_7$ are $2/7,3/13,2/9,3/14$,
respectively, and $E_8$ has none. These fractions follow from
the Casimir trace $\operatorname{tr}((\theta^\vee)^2)=
2N(\lambda,\lambda+2\rho)/\dim\mathfrak g$, with long roots of
square two and $\rho$ the half-sum of positive roots, since
the nontrivial constituents for the highest-root $\mathfrak{sl}_2$
all have dimension two. The highest-weight list is the list of fundamental
weights with coefficient one in the highest-root coroot. Each
of the relative ranks listed above exceeds $1/8$. Thus $W_\C$
is the standard orthogonal representation and $G^\circ=\SO(W_\C)$.
\end{proof}

\subsection{Double covers branched along two smooth fibres of the simplex pencil}

Put $q=d+1$ and let $Y^0\subset\PP^q$ be the hyperplane
$\sum_{i=0}^q z_i=0$. On $z_0\ne0$ the coordinates
$v_i=z_i/(-z_0)$ satisfy $\sum_{i=1}^q v_i=1$. The simplex
pencil is defined by the rational function
\[
 x=\frac{\prod_{i=1}^q z_i}{(z_0/(-q))^q}=q^q\prod_{i=1}^q v_i .
\]
To obtain a morphism $x:Y\to\PP^1$, subdivide successively
the two-dimensional coordinate cones whose rays have opposite
orders for $x$, restricting each toric blowup to the strict
transform of $Y^0$. At each step
the sum of the two absolute orders, taken maximal among
opposite-sign pairs, either falls or occurs fewer times. The
subdivision uses the sum of the two primitive rays. Each blowup
has a smooth centre of codimension two on the strict transform
of the hyperplane, since the hyperplane meets every torus orbit
transversally. The order at a positive ray is always one. At a
centre of orders $1,-h$, a general member has local
equation $u-av^h$ up to coordinates and units along the centre.
It loses exactly one exceptional divisor. Consequently
$-K_Y=x^*\mathcal O_{\mathbb P^1}(1)$. The critical values of $x$
are confined to $0,1,\infty$. On the interior torus this follows
by differentiating the product on $\sum v_i=1$. Call a boundary
orbit \emph{horizontal} if its image meets $\G_m$, equivalently
if all rays of its cone have order zero. On such an orbit the
map restricts in the exceptional torus directions to a nontrivial
character. The exceptional torus
above the stratum $z_0=z_1=0$
has a horizontal ray of order zero and maps with degree one to
the base torus, since the two original orders are $-q,1$.
It supplies a section by properness. In particular
$x_*\mathcal O_Y=\mathcal O_{\mathbb P^1}$ by Stein factorization.

Call the points of $U=\PP^1\smallsetminus\{0,1,\infty\}$
the \emph{regular values} of $x$ and write $Y_a=x^{-1}(a)$ for
$a\in U$. These smooth fibres are birational to the
Greene--Plesser quotients $D_\psi/G_q$ of the Dwork hypersurfaces
of degree $q$ (see the proof of Lemma~\ref{cy:sparse-fibre}).
For distinct $a,s\in U$ let $X_{a,s}$ be
the smooth projective double cover of $Y$ branched along
$Y_a\sqcup Y_s$. The branch divisor lies in
$|x^*\OO(2)|=|-2K_Y|$, so the canonical bundle of $X_{a,s}$
is trivial. The double-cover formula, rationality of $Y$ and
Serre duality give $H^j(X_{a,s},\OO_{X_{a,s}})=0$ for $0<j<d$.

\begin{lem}\label{cy:sparse-fibre}
The cohomology of $Y$ is Tate. In every smooth fibre $Y_a$ of the
simplex pencil the off-diagonal Hodge numbers occur in degree
$d-1$, with one dimension at each bidegree $(j,d-1-j)$ for
$0\leq j\leq d-1$.
\end{lem}

\begin{proof}
Each original coordinate orbit cuts the hyperplane in a linear
coordinate complement. Its inverse image under the toric
subdivisions is stratified by products with split tori, since the
subdivisions involve only the vanishing coordinates. Thus the
Hodge--Deligne polynomial of $Y$ is diagonal. On a horizontal
boundary orbit the function $x$ is a unit on the original stratum
times a torus character. The character is primitive because the
orders on the vanishing coordinates have greatest common divisor
one. A horizontal cone occurs only when some order is $1$.
Taking the fibre removes a torus coordinate, so the boundary of
$Y_a$ also has diagonal Hodge--Deligne polynomial.

Choose $\psi$ with $\psi^{-q}=a$ and let $D_\psi=X_{q,\psi}$
be the Dwork hypersurface \eqref{intro:dwork}. We write its
homogeneous coordinates as $X_1,\ldots,X_q$, since $x$ denotes
the pencil.
The interior of $Y_a$ is the quotient of the open set
$\prod_i X_i\ne0$ of $D_\psi$ by the diagonal group
$G_q$ of the introduction. Put $z_i=X_i^q$ for $i>0$ and
$z_0=-\sum_{i=1}^qX_i^q$. The equation $x=a$ permits a lift
with $\sum X_i^q=q\psi\prod X_i$, and two such lifts differ
by $G_q$. On a stratum where a coordinate vanishes the
group induces every phase change on the remaining coordinates,
since the product condition can be corrected in a vanishing
coordinate. Its quotient is a linear coordinate complement, so
the quotient boundary has diagonal Hodge--Deligne polynomial.

Additivity and finite trace identify the off-diagonal terms for
$Y_a$ with those of $H^*(D_\psi,\mathbb Q)^{G_q}$.
The invariant Hodge numbers can be computed at the Fermat member
through the smooth equivariant family. The Griffiths residue ring
in bidegree $(d-1-j,j)$ has homogeneous degree $qj$ and relations
$X_i^{q-1}=0$ \cite{GriffithsRes}. The product character of the
residue is trivial on $G_q$. An invariant monomial has all
exponents equal modulo $q$, so each exponent equals $j$.
There is one such monomial. Weak Lefschetz handles the other
degrees, and $d-1$ is odd.
\end{proof}

\begin{prop}\label{cy:sparse-ks}
The two-parameter family $X_{a,s}$ has $h^{d-1,1}=2$ and its
Kodaira--Spencer map is an isomorphism at every parameter.
\end{prop}

\begin{proof}
Fix $a$ and let $s$ approach $a$.
The double-cover equation near $Y_a$ has
local form $w^2=u(u-\tau)$ with $u=x-a$ and $\tau=s-a$.
Blowing up the vertex along $Y_a$ gives reduced semistable fibre
$Y\cup(Y_a\times\mathbb P^1)\cup Y$ with two double intersections
equal to $Y_a$. Write $H^d_{\lim}$ for the limiting mixed Hodge structure.
The two restrictions from the middle component to the double
intersections have diagonal image and $H^{d-1}(Y)=0$. Thus the
semistable weight spectral sequence and duality give
\[
 \Gr^W_{d-1}H^d_{\lim}\simeq H^{d-1}(Y_a),\qquad
 \Gr^W_{d+1}H^d_{\lim}\simeq H^{d-1}(Y_a)(-1).
\]
In weight $d$ the degree-$d$ groups of the three components are
Tate by Lemma~\ref{cy:sparse-fibre}, hence so is the remaining
graded piece. The first Hodge indices in the two displayed
pieces are $0,\ldots,d-1$ and $1,\ldots,d$, each with
multiplicity one in its respective piece. Since $d\ge4$, the
Tate part contributes nothing to $\Gr_F^{d-1}H^d_{\lim}$.
It follows that $h^{d-1,1}(X_{a,s})=2$.

To see injectivity let a first-order motion be trivial and
differentiate the map to $Y$ in a trivialization. At the
ramification fibres above $a,s$ the $x$-component of this derivative
is respectively $\dot a,\dot s$. This follows by differentiating
the branch equation, since the other branch factor is a unit.
Averaging under the involution and using the projection formula
gives a vector field $\xi$ on $Y$. The section $dx(\xi)$ comes from
a vector field on the base, because $x_*\mathcal O_Y$ is trivial.
It vanishes at every critical value. At $0$ use a generic point
with $z_1=z_2=0$ and $z_0\ne0$. At $\infty$ use a generic
point where only $z_0$ vanishes. These points miss the blowup centres.
At $1$ use the critical point of the product on the interior
torus. The vector field on the base vanishes at all three points,
hence identically. Thus $\dot a=\dot s=0$, and the Kodaira--Spencer
map is injective. It is an isomorphism because both sides have
dimension two.
\end{proof}

\begin{prop}\label{cy:sparse-monodromy}
Let $V=R^{d-1}x_*\Q|_U$ and fix $a\in U$. For $s\in U\smallsetminus\{a\}$
let $\epsilon_{a,s}$ be the sign local system of the double cover
of $\PP^1$ branched at $a,s$. The parabolic variation
\[
 P_s=\pr(U\smallsetminus\{a,s\},V\otimes\epsilon_{a,s})
\]
has rank $2d$, is physically rigid as a function of $s$ and has
connected monodromy $\SO(P_s)$.
\end{prop}

\begin{proof}
Lemma~\ref{cy:sparse-fibre} gives $\rk V=d$. To fix the finite
character of the monodromy on the $x$-line, we compute a period
there directly. The comparison with $D_\psi$ alone would
first require a choice of $\psi$ over $x$. Put
$v_q=1-\sum_{i<q}v_i$. A holomorphic volume form on $Y_x$ is
the residue of
\[
  \frac{dv_1\wedge\cdots\wedge dv_{q-1}}
       {v_1\cdots v_q-x/q^q}.
\]
The denominator homogenizes to an anticanonical
member on $Y^0$. At each blowup its simple vanishing along
the centre cancels the Jacobian factor of the blowup. The
form therefore has only the simple pole along the proper
transform before taking its residue.

Fix $\varepsilon>0$ with $(q-1)\varepsilon<1/2$. For
$0<|x|\ll\varepsilon^{q-1}$ integrate over
$|v_1|=\cdots=|v_{q-1}|=\varepsilon$. With the first $q-2$
variables fixed on their circles, exactly one root in
$v_{q-1}$ lies inside the last circle, the root tending to
zero. Taking its residue gives a period on the fibre. Dividing
the original integral by $(2\pi i)^{q-1}$ and expanding on the
torus gives the holomorphic solution
\[
 \sum_{k\ge0}\frac{x^k}{q^{qk}}
 [v_1^k\cdots v_{q-1}^k]\Big(1-\sum_{i<q}v_i\Big)^{-k-1}
  =\sum_{k\ge0}\frac{(qk)!}{(k!)^q q^{qk}}x^k ,
\]
where the square brackets here denote coefficient extraction.
Consecutive coefficients give the differential operator
$\theta^d-x\prod_{j=1}^d(\theta+j/q)$, with $\theta=x\,d/dx$.
Its two lists of exponents $0^{[d]}$ and $(j/q)_{1\le j\le d}$
are disjoint modulo one. Hypergeometric irreducibility
\cite{BH} implies that continuation of this nonzero period
spans the rank-$d$ solution space. The period map from the
dual of $V$ is therefore an isomorphism by dimension, and
the intersection form identifies $V$ with its dual.

The local Jordan forms are $J_d(1)$, a
transvection, and the nontrivial $q$th roots of unity \cite{BH}. The form on $V$ is alternating
and the parabolic cup form on $P_s$ is symmetric.

Choose an affine coordinate $u$ with a simple pole at $a$.
Normalize the sign by taking the square root of $u(x)-u(s)$.
Its meridians in $x$ are $-1$ at $s,a$, so by the parabolic
definition the variation in $s$ is $\MC_{-1}(V)$. The input is
irreducible and has nontrivial local monodromy at three finite
points, so its middle convolution is absolutely irreducible.
For the three finite meridians $g$ the ranks $\rk(g-1)$ are
$d-1,1,d$, and the monodromy at
the new infinity $a$ is trivial before convolution. Thus the
rank is $(d-1)+1+d=2d$ by the convolution formula
\cite[\S1.1 and Proposition~1.2.1]{DR}.
Writing $\zeta_q=\exp(2\pi i/q)$, we obtain the following
forms at the original $0,1,\infty$ and at $a$, respectively,
\[
 J_{d-1}(-1)\oplus 1^{[d+1]},\quad
 (-1)\oplus 1^{[2d-1]},\quad
 \bigoplus_{j=1}^{d}(-\zeta_q^{j})\oplus 1^{[d]},\quad
 J_2(-1)^{\oplus d}.
\]
Changing the choice of square root normalization can twist all
of this by a rank-one sign, without changing connected monodromy.
The centralizer dimensions in the displayed normalization are
$d^2+3d$, $4d^2-4d+2$, $d^2+d$, and $2d^2$. Their sum is
$8d^2+2$, giving rigidity index two. Physical rigidity follows
from the rigidity criterion for an irreducible system on a
punctured line \cite{Katz}.

We compute the connected monodromy directly from these four
matrices. Suppose the Zariski closure permutes the blocks of
an imprimitive decomposition. The blocks have equal dimensions by irreducibility.
They cannot be lines, since an invertible monomial matrix is
semisimple and the first generator is not. The reflection cannot
permute blocks of dimension at least two, since a swap $g$ would
give $\rk(g-1)$ at least that dimension. The final generator also
fixes all blocks, since a cycle of length greater than one forces
more than one eigenvalue. For the first generator a nontrivial
cycle would have length two, as its only eigenvalues are $1,-1$.
On such a pair the Jordan types at these eigenvalues must agree.
Here the $+1$ blocks are all singletons and the $-1$ part consists
of one block of length $d-1>1$, so no such pair occurs. The
product relation now forces the third generator to fix each block.
This contradicts transitivity and proves primitivity.

The connected group is reductive by irreducibility of the full
group. Its restriction to the standard space is isotypic by
primitivity. The irreducible constituent has dimension at least
two, since the unipotent part of the first generator is nontrivial
and belongs to the connected group. If the multiplicity were
greater than one, the full group would preserve the corresponding
tensor decomposition, since it normalizes the matrix algebra
generated by the connected group. An involution $g$ which is a simple
tensor on two spaces of dimension at least two cannot have
$\rk(g-1)=1$, as one sees by rescaling the two factors to
involutions and counting the eigenvalues $-1$. The reflection excludes multiplicity greater
than one. Thus the connected Lie algebra $\mathfrak g$ acts
irreducibly.

Let $r$ span the reflecting line. Decompose $\mathfrak g$
under conjugation by the reflection. Its positive part preserves
$r$ and $r^\perp$, and its negative part has the form $r\wedge M$
for a subspace $M\subset r^\perp$. The positive part preserves
$M$ by taking brackets with $r\wedge M$. The whole Lie algebra
therefore preserves the span of $r$ and $M$. Irreducibility gives
$M=r^\perp$. The brackets of $r\wedge M$ now give
$\bigwedge^2 r^\perp$, proving $\mathfrak g=\mathfrak{so}(P_s)$.
\end{proof}

\subsection{The determinant for base changes of the simplex pencil}
\label{sec:simplex-marked}

We now allow an even number $m\ge2$ of regular branch
values. Let $B\subset U$ be their set, $C_B\to\PP^1$ the double
cover branched at $B$, and $\epsilon_B$ its sign local system.
With $V$ as in Proposition~\ref{cy:sparse-monodromy}, put
\[
 X_{d,B}=Y\times_{\PP^1}C_B,\qquad
 S=U\smallsetminus B,\qquad P_B=\pr(S,V\otimes\epsilon_B),\qquad \ell=md.
\]
The fibre product is smooth since the branch values are regular.
For $B=\{a,s\}$ we recover $X_{a,s}$ and $P_B=P_s$. In this case
$P_s$ is the varying part $W$ of $X_{a,s}$, as will follow from
Lemma~\ref{simplex:comparison} and Theorem~\ref{cy:components-all}.

\begin{thm}\label{simplex:determinant}
For every $B$, $P_B$ has rank $\ell$ and is a nondegenerate summand
of $H^d(X_{d,B},\Q)$ with algebraic projector. Its determinant line
on $X_{d,B}^{\ell}$ is generated by the class of a rational cycle
of codimension $md^2/2$. The remaining cohomology is generated by
algebraic classes and products of such classes with pullbacks from
$H^1(C_B)$. In particular the complement is algebraic for $m=2$.
\end{thm}

The local invariant spaces at $0$ and $1$, of dimensions $1$
and $d-1$, account for the entire kernel of
$H_c^1(S,V\otimes\epsilon_B)\to H^1(S,V\otimes\epsilon_B)$.
These dimensions dictate which parts of the flags we shall
transport when a modification meets either point. We first
identify the parabolic quotient in projective cohomology.

\begin{lem}\label{simplex:comparison}
Let $X=X_{d,B}$, let $X_S$ be its inverse image of $S$,
and use the sign of the covering involution. In
\[
 H_c^d(X_S)^-\longrightarrow H^d(X)^-\longrightarrow H^d(X_S)^-
\]
the second map identifies the image of the first with $P_B$.
This image is nondegenerate and has an algebraic projector.
The orthogonal complement of this image in $H^d(X)^-$, the
invariant part and all other degrees are spanned by algebraic
classes and by products of algebraic classes with pullbacks
from $H^1(C_B)$.
\end{lem}

\begin{proof}
The invariant part comes from $Y$. It is algebraic because the
coordinate stratification of Lemma~\ref{cy:sparse-fibre} gives
algebraic generators, also on the fibres over $0$ and $\infty$.
The strata are open subsets of affine spaces by the
torus description of that lemma. As in the proof of
Proposition~\ref{cy:tree-geometry}, their closures generate
the weight-$(-i)$ part of Borel--Moore homology in degree $i$.
The same holds for the boundaries of the smooth fibres $Y_a$.
In positive even degree the restriction from $Y_a$ to its
interior is zero. Pull it back to the open subset
$\{\prod_i X_i\ne0\}$ of $D_\psi$ in that lemma.
The pure part in this degree comes from the projective Dwork
hypersurface by the weight filtration, hence from hyperplane
powers by weak Lefschetz and duality. They vanish on the torus.
Finite trace gives the assertion on the quotient. Consequently
the even classes of $Y_a$ are generated by $1$ and boundary
cycles, by the Borel--Moore localization sequence. These cycles
extend over $U$, since solving for the primitive torus
coordinate exhibits each horizontal stratum as a product over $U$.
Taking closures gives global classes on $Y$ whose
restrictions span on a general fibre and hence on all smooth
fibres by parallel transport. Thus the even systems are constant.
The only odd system is $V$ by Lemma~\ref{cy:sparse-fibre}.

Put $S^+=S\cup\{1\}$. Over $1$ the fibre has a single
ordinary double point, since on the interior the
only critical point is the barycentre and the Hessian of the
logarithm of the product is nondegenerate on $\sum dv_i=0$.
The local vanishing cohomology has dimension one in degree $d-1$.
The map to it from nearby cohomology is onto, since the local
transvection is nontrivial and variation composed with this map
is monodromy minus the identity. The nearby and vanishing cycle
exact sequence therefore gives the invariant stalk in degree
$d-1$ and unchanged stalks in every other degree. Over $S^+$ the
ordinary direct images of the pencil are thus the sheaf direct
images of the local systems from $S$.

In the anti-invariant part the Leray spectral sequences over $S$
and $S^+$ have only column one, both with and without compact
supports. A branch meridian acts by $-1$, so there are no
sections or dual sections on $S$. Extension by the invariant
stalk at $1$ introduces no sections supported at that point,
and deleting it leaves compact cohomology in degree two
unchanged. Over $S$ the image of compact cohomology in ordinary
cohomology is therefore the parabolic group of the corresponding
coefficient system.
In degree $d$ its dimension is
\[
 (m+1)d-\big(1+(d-1)\big)=md
\]
by the Euler characteristic and the three local Jordan forms.
In odd total degrees $2i+1$ it is
$H^1(C_B)\otimes H^{2i}(Y_a)$, since the even system is
constant and the quotient of $C_B$ has genus zero. In the remaining degrees
it is zero. Restriction from $S^+$ to $S$ is injective on
ordinary column one by the low-degree Leray sequence of the
open immersion.

The kernel of restriction from $X$ in sign $-$ is therefore
supported on the fibres over $0,\infty$ and $B$. At $B$ the
involution fixes the fibre pointwise. At the two ends all
images in projective homology are algebraic by the weight argument
above. By duality the image of compact extension is the
annihilator of the restriction kernel in complementary degree.
In degree $d$ write $\Lambda$ for this kernel. We claim that $\Lambda$ is
nondegenerate. In even
degrees away from $d$, ordinary column one is zero in sign $-$.
Thus $\Lambda$ contains $L H^{d-2}(X)^-$ for an invariant ample class
$L$, and this subspace is nondegenerate by hard Lefschetz.
Its orthogonal complement in $\Lambda$ consists of primitive classes of
type $(d/2,d/2)$ and is definite by the Hodge--Riemann relations.
Hence compact extension identifies its image $\Lambda^\perp$ in sign $-$
with $P_B$, and $\Lambda^\perp$ has an algebraic projector by subtracting
the dual-basis projector for $\Lambda$ from the middle sign part.
In odd degrees the restriction kernels on both sides of duality
vanish. The entire odd cohomology is thus the indicated parabolic
image, realized by cup product with the global cycles above.
To isolate the middle sign degree on the whole variety, one also
subtracts the projectors on the other degrees. In the odd degrees
use pullback of $H^1(C_B)$ followed by cup product with a basis of
the fibre classes. The dual maps use the dual fibre basis and
integration to $C_B$, by the projection formula and the degree
of the fibre intersection. The degree-one projector on a curve
is algebraic. This gives all the required projectors.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{simplex:determinant}]
It remains to construct the determinant. As in
Section~\ref{mk:terminal}, we compute a compact integral in
two ways, first on the space of maps of bundles, then after
ordering the torsion quotient. We work with cyclotomic
coefficients and use localization, finite character projectors
and trace for smooth varieties of equal dimension \cite{CD}.

\paragraph{The space of maps.}
Use the affine coordinate $x$ on the base of the pencil and
put $\Sigma=\{0,1,\infty\}\cup B$. Use residues to frame
$\Omega=\omega_{\PP^1}(\Sigma)\simeq\OO(m+1)$ along $\Sigma$.
Put $\sigma_j=j/q$ for
$1\le j\le d$. In the standard basis of the trivial bundle
$E=\OO^d$ set
\[
  H=\langle e_2,\ldots,e_d\rangle,\qquad v=\sum_{i=1}^d e_i .
\]
Consider maps $T:E\to E\otimes\Omega$ with residues $T_p$.
At zero $T_0$ is lower triangular with first row zero and
remaining diagonal entries nonzero. At one $T_1=v\eta$ for
a row $\eta$ with $\eta(v)=1$. At infinity $T_\infty$ is
upper triangular invertible. At $b\in B$, $T_b$ is invertible.
Denote this space by $\mathcal M$ and its character by
\[
 \KK=\prod_{j=1}^d[(T_\infty)_{jj}]^{-\sigma_j}
                       \prod_{b\in B}[\det T_b]^{1/2}.
\]
The normalization at $1$ fixes the common scalar.
The residues determine the map, subject only to
$\sum_p T_p=0$. The diagonal equations determine $\eta$,
and the off-diagonal equations determine all strict triangular
entries at the two ends. Thus the only constraint on the
diagonals and the matrices at $B$ is
\[
     1+\sum_{i=2}^d (T_0)_{ii}+\sum_{j=1}^d(T_\infty)_{jj}
                          +\sum_{b\in B}\tr T_b=0 .
\]

Fix the diagonal of $T_b$ and integrate in the free entries
of its last column. If the preceding columns are dependent the
determinant vanishes identically, and the invertible locus is
empty. Otherwise expansion in the last column gives a linear
functional with kernel the span of the preceding columns.
Unless this span is the hyperplane of last coordinate zero,
the restriction to the free entries is nonconstant affine,
so its Kummer integral vanishes.
Stratifying by pivot minors gives the relative calculation.
Repetition on the leading block leaves
upper triangular matrices and $m\binom d2$ free entries.
Homogenizing the trace equation introduces one zero label
in addition to the $d-1$ zero labels from $T_0$. Removing them
as in \eqref{mk:two} gives the shift $[-d]$. The remaining
list $A$ consists of $(-\sigma_j)_{j=1}^d$ and $md$ copies
of $1/2$. Thus
\begin{equation}\label{simplex:composite}
 \CC(\mathcal M,\KK)\simeq \LL^{m\binom d2}\otimes\JJ(A)[-d]
       \simeq \LL^{md^2/2+d/2-1}[-d].
\end{equation}
The labels at infinity are not quadratic. Since $-j/q$ and
$-(q-j)/q$ are opposite modulo one and $md$ is even, the
labels in $A$ still fall into opposite pairs. Each pair
except the last contributes $\LL$ by the two-coordinate
calculation in the proof of Corollary~\ref{path:smallorders},
which works for opposite labels of any order. The last pair
gives the unit.

\paragraph{The terminal flags.}
The residue conditions factor $T$ through the locally free
subsheaf $F\subset E\otimes\Omega$ of sections taking values in
$H$ at $0$ and in $\C v$ at $1$. In polynomial frames the
inclusion multiplies the summands of $H\oplus\C v$ by $x-1$
and $x$, respectively. Thus $F\simeq E(m)$ and the flag at
infinity is unchanged. The injection $E\hookrightarrow F$ has
torsion quotient of length $\ell=md$, supported in
$S'=S\cup\{0,1\}$ by invertibility at $B$ and infinity.
Fibrewise injectivity as a map of sheaves gives flatness over $\mathcal M$.
Let $\pi:\widetilde{\mathcal M}\to\mathcal M$ order the quotient by a complete
flag of torsion subsheaves and let $\rho:\widetilde{\mathcal M}\to(S')^\ell$
record the successive supports.

At $0$ we transport the flag
$\langle e_d,\ldots,e_{d-i+1}\rangle$ for $1\le i\le d-1$,
at $1$ the vector $v$, and at infinity the complete flag
$\langle e_1,\ldots,e_i\rangle$. The fibre maps from $F$ to
$E\otimes\Omega$ at $0$ and $1$ are, up to fixed constants,
the projections onto $H$ along $\C v$ and onto $\C v$ along
$H$. Their kernels have dimensions $1$ and $d-1$, respectively.
After projection, the terminal flag at $0$ must be the given
flag in $H$ and the terminal vector at $1$ must equal $v$.
In particular the vector can be any lift of $v$, with no
condition on the rest of the fibre map to $F$ at $1$.
Lemma~\ref{flag:marked-transport} gives unique intermediate
markings even when supports coincide. Conversely, composing
a chain with these terminal conditions recovers a point of
$\mathcal M$ together with the ordering of its quotient.

Use the standard bundles $E_j$ of \cite[\S3]{ZhengDwork}
with the sum vector in place of the sum covector. The frames
are $e_1,\ldots,e_d$ at zero and $e_{j+1},\ldots,e_{j+d}$ at
infinity, with $e_{i+d}=xe_i$. Standardness is open, the
normalization is unique and a nonstandard object has a torus
scaling one graded line at each flag, fixing the marked vector.
These are the dual assertions of \cite[Lemma~3.2]{ZhengDwork}.
Explicitly dualize the flags by annihilators and identify the
dual basis indexed by $i$ with $e_{d+1-i}$ in degree $-j$.
The dual of the frame at infinity, taken in reverse order, then
has indices $1-j,\ldots,d-j$ since $e_{i+d}=xe_i$. In either
convention the two flags are opposite in each equal-degree
block and the lower-degree lines come first in each flag.

Restriction to chains with all intermediate and terminal
marked bundles standard preserves $\rho_!\pi^*\KK$.
Stratify by the position of the first nonstandard
bundle. If it is intermediate, fix the chain up to this bundle,
forgetting its embedding in $F$. Such chains are parametrized by
iterated elementary modifications of $E$, or lower modifications
of its dual, with open conditions on the transported markings.
On the remaining part of the chain act by precomposition with
the stabilizer torus of the first nonstandard bundle.
It preserves the final conditions
because it preserves the transported flag and fixes the vector.
At the terminal stage itself fix only the final lifted markings
on $F$ and act by postcomposition with their stabilizer torus.
It need not preserve the kernels of the two projections, since
only the images of the marked subspaces enter their conditions.
In both cases the torus scales a single graded line of the flag
at infinity, say the $j$th, by its parameter $t$. The character
therefore changes by the nontrivial factor $[t]^{-\sigma_j}$,
up to inversion. The $m$ additional signs multiply to
the trivial character on this torus. For a variety $Z$ with
such a torus action, integrating the action pullback on
$\G_m\times Z$ gives zero by the character and also
$\CC(\G_m)\otimes\CC(Z,\KK)$ by the action isomorphism.
Since $\CC(\G_m)$ contains a shifted unit, $\CC(Z,\KK)=0$. For the relative assertion,
stratify the space of initial chains so that the torus exists
after finite
\'{e}tale base change, using the splitting at the geometric generic
point and spreading out. Finite trace and localization give the
vanishing before base change.

On the standard locus $E_\ell=E(m)$, and the last identification
with $F$ is an upper triangular $g$ with the two projections
prescribed above. Absorb the nonzero residue constants in the
frames. Write $\mu_j=g_{jj}$, $t_j=g_{1j}$.
The flag condition at zero is $g_{ij}=t_j$ for $1<i<j$ and
$\lambda_j=\mu_j-t_j\ne0$ for $j\ge2$. Projection along
$v$ subtracts the first coordinate from every other coordinate.
The vector condition is $\sum t_j=1$ since projection onto
$\C v$ along $H$ is the first coordinate times $v$.
Thus the terminal isomorphisms and their character are given by
\[
          \sum_{j=1}^d\mu_j-\sum_{j=2}^d\lambda_j=1,
       \qquad \mu_j,\lambda_j\ne0,
       \qquad \prod_j[\mu_j]^{-\sigma_j}.
\]
Here $m$ is even, so the extra determinant signs on $g$ cancel.
The same hyperplane integral as in \eqref{simplex:composite}
gives the constant factor
\begin{equation}\label{simplex:exchange}
                       D_\partial=\LL^{d/2-1}[-d].
\end{equation}

\paragraph{The elementary factors.}
A normalized step $E_j\to E_{j+1}$ has columns
$c_i e_i+(1-c_{i+1})e_{i+1}$. Here $c_i$ and $\sigma_i$ have
period $d$, whereas $e_{i+d}=xe_i$.
The two flag conditions bound the periodic index between
$i$ and $i+1$ as in \cite[\S3]{ZhengDwork}, and now
the row sums at one equal one. Put $u_i=c_i/(c_i-1)$.
Invertibility at infinity says $c_i\ne1$ for all $i$, and
at zero we require $c_i\ne0$ only for $i\ge2$. The determinant
vanishes at the support point $x=\prod_i u_i$. In particular
$x=1$ is allowed.
The character is
\[
 \prod_i[1-u_{i+1}]^{\sigma_{i-j}}
                          \prod_{b\in B}[x-b]^{1/2},
\]
since the leading determinant occurs $m$ times at the additional
marks and the infinity diagonal entries are $1-c_{i+1}$.
Denote the resulting compact direct image over $S'$ by $M'_j$.
All the determinant factors multiply under composition. On the common power covers, multiply the chosen roots of each
diagonal entry at infinity and each determinant at $b\in B$
over the elementary steps and the terminal isomorphism. This
gives the corresponding root for the composite, up to a fixed
constant. Finite trace
identifies the specified summands. Since each standard frame is
unique, multiplication of these matrices followed by the map
$g$ gives the inverse to the standard chain parametrization,
also when support points coincide. This proves
\begin{equation}\label{simplex:ordered}
 \rho_!\pi^*\KK\simeq D_\partial\otimes
                       \mathop{\boxtimes}_{j=0}^{\ell-1} M'_j.
\end{equation}

\paragraph{Projection to the simplex.}
On $S$ the elementary systems differ only by coordinate
permutation. Their compact and ordinary coefficient cohomology
agree, concentrated in degree $d-1$ with rank $d$ by
\cite[\S2]{ZhengDwork}. To compare them with $V$ take
$y_i^q=1-u_i$ and $w^2=\prod_{b\in B}(x-b)$. The smooth
$d$-dimensional root cover $Z'_j$ of the elementary space maps to
$X_{d,B}$ by
\[
 f(Z)=\prod_{i=1}^d(1-y_iZ),\qquad
       v_k=f(\zeta_q^{k-1})/q\quad(1\le k\le q),
\]
retaining $w$. $\sum v_k=1$ and
$q^q\prod v_k=\prod_i(1-y_i^q)=x$. These are the coordinates
$v_k=z_k/(-z_0)$ on the affine part of $Y$, which is unchanged
by all the blowups. The map is regular even over $x=0,1$.
Purity for smooth varieties of equal dimension and adjunction
give the trace $\CC(Z'_j)\to h(X_{d,B})$.

On a smooth fibre this is the ordered-roots correspondence
of \cite[Proposition~11.1]{ZhengDwork} on the quotient torus.
To check the normalization without choosing a Dwork parameter,
restrict to the locus where $f$ has degree $d$, as it does on
our source. The ordered roots give the finite symmetric quotient.
In the composite of pullback after trace the sum of permutation
graphs acts on the source. The identity is the only graph
surviving the character projections on both sides, since the
$d$ labels on the $y_i$ are distinct. This equality follows
over distinct roots and on the whole open by finite flatness,
or by the trace on the finite quotient. It computes the composite
from compact source to ordinary source, since the map is proper
over that open of the target. The character comparison on the
source is clean. This gives an injection into the projective
fibre, hence an isomorphism onto $V$ by rank. Over $S$ the sign
projector on $w$ therefore identifies $M'_j|_S$ with
$(V\otimes\epsilon_B)[1-d]$ in Betti realization.
In particular the trace on compact inputs over $S$, composed
with restriction to the inverse image of $S$ in $X_{d,B}$, induces
the parabolic isomorphism of Lemma~\ref{simplex:comparison}.

\paragraph{The determinant.}
Pull back by the proper flag map $\pi$ and use
\eqref{simplex:composite}--\eqref{simplex:ordered}. Cancelling
the invertible factor $D_\partial$ gives a morphism of motives
\[
       \LL^{md^2/2}\longrightarrow
                    \bigotimes_{j=0}^{\ell-1}\CC(S',M'_j).
\]
Lemma~\ref{mk:survive} applies to the map from $\mathcal M$ to the
length-$\ell$ Quot scheme of $F$, with open set $S$.
The ordered space is its flag base change, the composite
integral has one-dimensional Betti realization, the elementary
systems on $S$ are absolutely irreducible and their parabolic
rank is $\ell$. The image in Betti cohomology is therefore spanned
by the extended alternating tensor of compact lifts of a
parabolic basis. Apply the traces just constructed and the
algebraic projector onto $P_B$ in each factor. The result spans
$\det P_B$ since the traces on the parabolic image are
isomorphisms, proportional after the coordinate reorderings by
absolute irreducibility. The resulting morphism between pure
Chow motives is represented by a cycle of codimension $md^2/2$.
The desired line is rational, so extension of scalars of
the rational cycle class map gives the assertion over $\Q$.
\end{proof}

\begin{cor}\label{simplex:all}
Fix all but one of the $m$ branch points at arbitrary distinct
regular values. For a very general position of the last point,
the rational Hodge conjecture holds for all finite products
of the $X_{d,B}$ with $d\ge4$ even, with repetitions allowed.
Here the same set $B$ is used in each dimension. The same
assertion holds when the whole configuration $B$ is very general.
\end{cor}

\begin{proof}
The connected monodromy on each $P_B$ is $\SO(P_B)$.
In the proof of Proposition~\ref{cy:sparse-monodromy}, put
a fixed branch point at infinity and incorporate the other
$m-2$ fixed signs in the input to middle convolution. At the
old finite points the nonidentity blocks are unchanged, with
the ranks completed by identity blocks. The extra finite
signs give $d$ copies of $J_2(1)$ at each point. At infinity
the only eigenvalue remains $-1$, with $d$ blocks of size two
and $(m-2)d$ singletons, by \cite[Proposition~1.2.1]{DR}.
Thus none of the added generators can permute imprimitivity
blocks. The reflection, primitivity and Lie algebra arguments
of that proposition apply unchanged.

For $m\ge4$ the connected monodromy on $H^1(C_B)$ is
$\Sp_{m-2}$. To see this, choose embedded arcs from the moving
point to the fixed branch points intersecting only at the moving
point. Their lifts are simple closed curves spanning homology.
The complement of the tree on the sphere is an open disc, so the
lift of the tree has two discs attached. Each edge has two lifts
and their differences span the cycles of the lifted graph.
Distinct lifted curves meet transversely at the common endpoint.
A loop about the corresponding fixed point acts by the square
of the Picard--Lefschetz transvection, up to the choice of
orientation. Thus the Lie algebra contains the squares of all
these vectors under $\mathfrak{sp}\simeq\Sym^2$. Brackets give
their pairwise symmetric products because the intersections
are nonzero.

The orthogonal Lie algebras for distinct $d$ are simple of type
$D$, of distinct ranks at least four, and none is isomorphic to
$\mathfrak{sp}_{m-2}$ when $m\ge4$. For each finite set of
dimensions, Goursat's lemma applied successively to the Lie
algebras gives the full product. Thus the connected joint
monodromy group is the product of the $\SO(P_B)$ and, when
$m\ge4$, $\Sp_{m-2}$.
At a very general parameter all Hodge tensors are fixed by this
group. Its invariants on the indicated generating spaces are
obtained from pairings and the determinants. These are
algebraic by Lemma~\ref{simplex:comparison}, the curve diagonal
and Theorem~\ref{simplex:determinant}. The cup-product maps in
the lemma have algebraic inverses on their images, so the same
conclusion holds on the varieties. The monodromy for varying
all the branch points contains the one just computed, which
also proves the final assertion.
\end{proof}

\begin{cor}[Twists by rank-one local systems of finite order]\label{simplex:character}
Let $B$ be any set of $m\ge2$ regular values and let
$\beta_b\in\Q/\Z$ be nonzero with $\sum_{b\in B}\beta_b=0$.
Put $L_\beta=\prod_{b\in B}[x-b]^{\beta_b}$ on $S$ and set
$P_\beta=H^1_{\rm par}(S,V\otimes L_\beta)$.
With cyclotomic coefficients there is an algebraic isomorphism
\[
         \det P_\beta\simeq
          \LL^{m\binom d2+1}\otimes
            \JJ\big((\beta_b^{[d]})_{b\in B}\big),
\]
where each entry occurs $d$ times. We realize $P_\beta$ on
the base change of $Y$ by the smooth completion of the connected cyclic
cover associated with $L_\beta$.
\end{cor}

\begin{proof}
The cyclic cover is unramified over the critical values. Project to
the character for $L_\beta$ in its direct image. The proof of
Lemma~\ref{simplex:comparison} applies to this character and its
inverse together. In particular, at a point of $B$ the inertia on
the cohomology of the fibre above each lift is trivial, whereas
the chosen character is nontrivial on inertia. Thus the relevant
projection of the fibre support is zero. For a rational
nondegeneracy argument take all Galois conjugates together before
splitting the characters. Hard Lefschetz and the primitive
definiteness argument apply to their sum, with the pullback of
an ample class from $Y$. The pairings identify the two opposite
character summands as dual up to Tate twist. In odd degrees use
the degree-one projector on the cyclic curve followed by its
character projector.

Replace $1/2$ at $b$ by $\beta_b$ throughout the matrix calculation.
The common determinant characters in the torus action, in the
terminal exchange and in the leading term of each step cancel
because $\sum_b\beta_b=0$. Thus \eqref{simplex:exchange} is
unchanged. In \eqref{simplex:composite} the list consists of the
$d$ infinity labels and $d$ copies of each $\beta_b$.
Deleting the $d/2$ inverse pairs at infinity gives the factor
$\LL^{d/2}$. The map defined by evaluating $f$ at the $q$th roots of unity
now retains the point of the cyclic curve above $x$, and the same trace gives a nonzero map
from the displayed right hand side to the determinant. Its inverse
is induced by the transpose of the opposite-character map and
the perfect pairings on both sides, up to a nonzero scalar.
\end{proof}

\section{The determinant for the three-arm star}\label{sec:starvolume}

Integrating first along the three arms of the star in
\eqref{cy:tree-equation} gives three elliptic local systems on
the central line. To construct the determinant we shall modify
three rank-two bundles in a common direction over a moving
point of that line. Exchanging two successive modifications
produces a term with coefficient $-1$ on the diagonal of the
two supports. This term gives the Clifford relation in
Proposition~\ref{star:cliff}.

We allow any odd number $m\ge1$ of marks on the central line.
Fix three disjoint triples $A_1,A_2,A_3$ and a set $B$ of $m$
further points, all distinct in an affine chart of that line.
Let $Y$ be the double cover
\begin{equation}\label{star:eqY}
 y^2=\prod_{b\in B}(t-b)\prod_{j=1}^3
          \left((x_j-t)\prod_{a\in A_j}(x_j-a)\right)
\end{equation}
on the projective model obtained by the blowups in the proof
of Proposition~\ref{cy:tree-geometry}. These apply for every
odd $m$. For $m=1$ the variety $Y$ is the Calabi--Yau fourfold
$X$ of that proposition. In general the branch has multidegree
$(m+3,4,4,4)$, with the central coordinate first. The blowups
are crepant, so $K_Y$ is the pullback of $\OO((m-1)/2)$ from
the central line and is trivial only for $m=1$. Write
$W=H^4(Y,\Q)^-$ for the negative part under the involution.

\begin{thm}\label{star:volume}
For every such configuration $N=\dim W=20+8m$ and
$\det W$ is generated by the class of an algebraic
cycle of codimension $2N$ on $Y^N$. For the Calabi--Yau
fourfold, $m=1$ and the codimension is $56$.
\end{thm}

\subsection{Identifying the negative part}
Let $T=\PP^1\smallsetminus(B\cup A_1\cup A_2\cup A_3)$, and
let $Y^\circ$ be the inverse image of the original branch
complement over $t\in T$. On $T\smallsetminus\{\infty\}$ write $L_j$ for
the first cohomology of the family of elliptic curves
\[
  w_j^2=(x_j-t)\prod_{a\in A_j}(x_j-a).
\]
At infinity put $u=1/t$. Removing the factor $-1/u$ from
$x_j-t$ leaves $1-u x_j$, whose zero tends to the point at
infinity on the $x_j$-line, disjoint from the other three
branches. The resulting family is smooth there, so each $L_j$
has scalar monodromy $-1$. Since $m$ is odd, the tensor product
\[
 V=L_1\otimes L_2\otimes L_3\otimes
              \left[\prod_{b\in B}(t-b)\right]^{1/2}
\]
extends over infinity. We use $V$ for this extension to $T$.

\begin{lem}\label{star:identification}
Extension of compact supports gives a surjection
\[
 H_c^4(Y^\circ,\Q)^-\simeq H_c^1(T,V)
              \longrightarrow W
\]
inducing an isomorphism $\pr(T,V)\simeq W$. It respects the
cup pairings up to a nonzero rational scalar.
\end{lem}
\begin{proof}
On the full branch complement take the sign local system.
The branch has normal crossings for every $m$. The
equations $x_j-t=0$ through a point are independent, using
reciprocal coordinates at infinity. In each connected cluster
of equal coordinates at most one further equation can occur,
fixing a coordinate at a mark.
Nontrivial monodromy about every branch coordinate makes
the extension across the branch clean. Its compact cohomology
computes the negative summand on the stated resolution.
At a blowup the two old branches cut the exceptional
line in two distinct points with monodromy $-1$ at both.
The sign on their complement has zero compact integral.
This calculation, with the other branch coordinates
unchanged, applies at every step. The complement is affine
because the original branch divisor is ample. Artin
vanishing and cleanness give concentration in degree four.
Over $T$ the compact integral in each $x_j$ gives the
elliptic $H^1$ in degree one. The four ramification
points contribute only to the invariant part. The relative
product therefore gives $V[-3]$, also at infinity by the
smooth local models just described. At $t\in A_j$ two of the four
points come together. On the complement of the three points
the sign has two nontrivial meridians, and compact cohomology
is a single line in degree one. All three factors together
then give dimension four in degree three. Over $B$ the
open fibre is empty. Thus the complement of the part over
$T$ contributes nothing in degree four and localization
gives the asserted surjection. Throughout this section and the
appendix, $\chi$ denotes compactly supported Euler characteristic,
or the alternating sum of Betti dimensions for a complex. Thus
\[
   \dim W=-8\chi(T)-9\cdot4=8(9+m-2)-36=20+8m.
\]
In each fibre the product of the three elliptic pairings
agrees up to a nonzero scalar with the sign pairing, by
finite trace from the product of the covers. The resulting
pairing on $H_c^1(T,V)$ factors through the forgetful map
to $H^1(T,V)$ in one variable. By duality its radical is
exactly the kernel of that map. On the other hand, extension
of compact lifts preserves the cup integral. Surjectivity
and nondegeneracy on $W$ identify the same radical with the
kernel of extension, giving the parabolic isomorphism.
\end{proof}

\subsection{One common modification}

We construct the maps in rational constructible motives
\cite{CD} and prove their relations in Betti cohomology.
As before, $\CC(Z)$ denotes compact direct image to a point.

\subsubsection{The elliptic coefficient}\label{star:ordinary}
Here a \emph{parabolic bundle} consists of a rank-two bundle $F$
on the central line and a line in each fibre over a triple of
distinct points. No weights are used. We call it \emph{standard}
if, after tensoring by a line bundle, it has one of the
following forms.
\begin{itemize}
\item In even degree, $F=\OO^2$ and the three lines are distinct.
\item In odd degree, $F=\OO\oplus\OO(1)$ and each line is the
graph of a slope in the corresponding fibre of $\OO(1)$.
The three slopes are not the values of a section of $\OO(1)$.
\end{itemize}
In either parity the standard triples form a single orbit with
trivial projective stabilizer. In odd degree this follows by
translating the slopes by sections of $\OO(1)$ and then dilating.

Distinguish a point $a_*$ of the triple and fix a frame of
$\det F$ there. Use the displayed splitting types, fixing
frames of any line twist at the marks. In even degree choose
a global basis with this determinant, and let $u,v,w$ span
the marked lines.
Writing $[u,v]$ for the determinant of two columns, take the
sign of the square root of
\[
                     [u,v][v,w][w,u].
\]
The product has degree two in each vector, so its square root
has degree one in each. In odd degree evaluate sections of
$\OO(1)$ at the three points. The resulting subspace has
codimension one. Choose a coordinate on the quotient and take
the sign of the square root of the image of the three slopes.
A shear changes the slopes by a section, and a diagonal change
$(a,b)$ scales their image by $b/a$, equal to $ab$ modulo squares.

Changing the determinant frame by $\kappa$ twists both signs
by $[\kappa]^{1/2}$, since the even bracket product has determinant
weight three. Equivalently, on the standard locus use the
torsor of isomorphisms to a fixed standard model preserving
the determinant frame. There are exactly two such lifts of
the projective normalization. Their central involution acts
by $-1$ on the sign in either parity. In even degree this is
the product of the three vector signs, and in odd degree a
diagonal change $(a,a^{-1})$ acts on the square root by
$a^{-1}$. Denote this coefficient, extended by zero outside
the standard locus, by $\mathcal B(F)$.

Write $F^{+z}$ for the positive elementary modification allowing
a simple pole in the direction $z\in\PP(F_t)$, for $t$ away
from the marks. Transport the flags and tensor the determinant
frame by the section with divisor $t$. On a standard input,
compact integration over $z$ of $\mathcal B(F^{+z})$ is
$\mathcal B(F)$ times a single elliptic factor in cohomological
degree one. Put the three marks at $0,\infty,1$
with $a_*=1$. The factor is the odd cohomology of
\[
              w^2=(t-1)(s-t)s(s-1).
\]
Here $s$ is the slope of the modification direction in the
following frames. In even degree choose slopes $0,\infty,1$ at
these points. In the coordinate $z_0$ on the line
the map on local columns for the modification of slope
$s$ is $(a,b)\mapsto (b-sa,(z_0-t)a)$. The slopes before odd
normalization are $t/s,0,(1-t)/(1-s)$, using the
$\OO(1)$ frame at infinity for the middle entry.
The interpolation residual is
\[
        \frac{1-t}{1-s}-\frac ts=\frac{s-t}{s(1-s)} .
\]
The determinant frame supplies the factor $1-t$ up to a
constant. Starting in odd degree with slopes $0,0,1$ in the
same order, the rows $(z_0-t,0),(-s,1)$ give even slopes
$s/t,0,(1-s)/(1-t)$. Their bracket product, up to sign, is
\[
        \frac{s(1-s)(s-t)}{t^2(1-t)^2}.
\]
Again the frame supplies $1-t$, giving the same character
modulo squares. In either parity the excluded directions are
$0,1,\infty,t$. In the odd input case the high direction
$\infty$ would give splitting difference two. Compact
integration therefore gives a relative motivic identification.
Localization from the four deleted sections to
the complete elliptic double cover is an isomorphism on
the negative summand since the involution fixes every
ramification point. These coordinates also identify the
negative summand with the corresponding one in the
original four-point family, with the determinant twist
computed below.

For a nonstandard bundle the Betti integral vanishes. Write the
bundle up to tensoring by a line bundle as $\OO\oplus\OO(\ell)$ with $\ell\ge0$. If
$\ell\ge2$ a section of $\OO(\ell)$ interpolates all finite slopes, so
a shear makes them zero. The same holds for $\ell=1$ on the
nonstandard locus, since at most two finite slopes remain or all
three interpolate. For $\ell=0$ the flags occupy at most two lines.
In every case a torus fixing the marked lines scales one summand, so its determinant
has nontrivial sign local system. Pulling the integral
back along this torus identifies a constant complex with
its tensor product by that sign, by change of modification
line. Its cohomology must vanish. Thus in families the
one-step Betti integral is the extension by zero from the
standard locus.

\subsubsection{The common parameter space}\label{star:parameters}
Write $A_j=\{a_{j,0},a_{j,\infty},a_j^*\}$ and let $\varphi_j$
carry $a_{j,0},a_{j,\infty},a_j^*$ to $0,\infty,1$ in that
order. Write $L_j^0$ for the elliptic factor just computed,
with distinguished point $a_j^*$. For $x=x_j$ one has
\[
 \begin{aligned}
 &(\varphi_j(t)-1)(\varphi_j(x)-\varphi_j(t))
               \varphi_j(x)(\varphi_j(x)-1)\\
 &\hspace{25mm}=C\frac{(t-a_j^*)(x-t)\prod_{a\in A_j}(x-a)}
              {(t-a_{j,\infty})^2(x-a_{j,\infty})^4}
 \end{aligned}
\]
for a constant $C\ne0$. Taking square roots gives
\[
 L_j^0=L_j\otimes[t-a_j^*]^{1/2}.
\]
Thus the local monodromy of $L_j^0$ is the negative of a
unipotent matrix at $a_j^*$ and unipotent at the other two
points. The frames at the three $a_j^*$
and at $B$ will give precisely the remaining twist.

For $e=0,1$ let $E$ be a rank-two bundle of degree $e$.
We construct three bundles $F_1,F_2,F_3$ from $E$ by positive
elementary modifications.
At each $a\in A_j$ fix an index $k(a)\ne j$ in $\{1,2,3\}$
and choose a line in $E_a$. Keep this line as the flag of
$F_j$ at $a$ and modify $F_{k(a)}$ in that direction at $a$.
At each $b\in B$ choose three ordered, pairwise distinct lines
in $E_b$ and modify each $F_j$ along the corresponding line.
For each bundle the supports are disjoint.

Let $P_e$ parametrize these data up to isomorphism, with all
three parabolic bundles standard. To describe it as a smooth
variety, fix $F_1$ in its unique standard projective frame
and recover $E$ by choosing the inverse directions of the
modifications leading to $F_1$. The points of $A_2\cup A_3$
each contribute one free line, either the inverse direction
or the original flag. Each $b\in B$ contributes one inverse
direction and the two other lines in $E_b$. The remaining
conditions are open in the resulting iterated projective
bundle, so $\dim P_e=6+3m$.

On $P_e$ tensor the three $\mathcal B(F_j)$ with the sign of
the square root of the bracket product at each $b\in B$. For the frames
fix an identification of $\det E$ with $\OO(e)$ and transport
it by the sections of the fixed modifications. A rescaling
occurs with total exponent $3+3m$ modulo squares, which is
even. The remaining ambiguity in lifting a projective
identification with prescribed determinant is $-\id$. This
acts on the product by $(-1)^{3+3m}=1$. Write $\mathcal A_e$
for the descended sign on $P_e$ and $S_e=\CC(P_e,\mathcal A_e)$
for its compact motive.
A rank-one local system has the same compactly supported Euler
characteristic as the constant sheaf. Proposition~\ref{ec:count}
of Appendix~\ref{ec:appendix} therefore gives
\begin{equation}\label{star:euler}
       \chi(S_0)=\chi(S_1)=512(-16)^m
                      =(-1)^m2^{N/2-1}.
\end{equation}
For the Calabi--Yau fourfold both Euler characteristics
are $-8192$. The proof of Theorem~\ref{star:volume} uses only
that $\chi(S_e)/2^{N/2-1}=(-1)^m$ is odd.

\subsection{The Clifford action}
\begin{prop}\label{star:cliff}
There are morphisms of constructible motives
\[
        c_e:D\otimes S_e\longrightarrow S_{1-e},
 \qquad D=\CC(Y^\circ)^-(2)[4].
\]
For $v\in H_c^1(T,V)(2)=H^0(D)$ let $c(v)$ denote the induced
operator on the Betti cohomology of $S_0\oplus S_1$, interchanging
the summands. For the cup pairing $(\, ,\, )$ on compactly supported
cohomology one has
\[
 c(v)c(w)+c(w)c(v)=\lambda\,(v,w)\id
 \qquad(v,w\in H_c^1(T,V)(2))
\]
with a common nonzero scalar $\lambda$.
\end{prop}
\begin{proof}
\emph{Construction of the maps.}
Over $P_e\times T$ modify $F_1,F_2,F_3$ independently at $t$.
Their fibres there are canonically $E_t$, since all fixed
modifications lie outside $T$. Let $X_e$ be the open of the
resulting $\PP(E_t)^3$ on which the three outputs are standard,
and $i:Z_e\hookrightarrow X_e$ its closed locus of coincident
directions. On $Z_e$ the outputs come from one modification
of $E$. Twisting the new common bundle by $\OO(-e)$ gives
a map $q_e:Z_e\to P_{1-e}$.

On $X_e$ the three inclusions identify the fibres at each
$b\in B$ with the original $E_b$. Their determinants all
identify the new common determinant, after the twist, with
$\det E\otimes\OO(t)\otimes\OO(-2e)$. Use a single local
identification of this determinant with $\OO(1-e)$ to form
the product $\mathcal M_e$ of the three output signs and
the bracket signs at $B$. To compare these frames with
those transported by the inclusions, evaluate the determinant
section with divisor $t$ at the marks. This gives the character
\[
              \left[\prod_j(a_j^*-t)\prod_{b\in B}(b-t)\right]^{1/2}.
\]
Each fixed determinant contributes once and each
bracket product three times. A common scalar occurs an even
number of times, so the formula extends over infinity. The
determinants of successive inclusions multiply, making the
transport compatible with composition. In particular
$i^*\mathcal M_e=q_e^*\mathcal A_{1-e}$.

The coordinates of Section~\ref{star:ordinary} identify the
three direction spaces with the three punctured $x_j$-lines.
The displayed character cancels the three extra twists
$[t-a_j^*]^{1/2}$ in the elliptic factors and leaves the sign
at $B$. Thus the direction integrals give
\[
 D\otimes S_e\simeq \CC(X_e,\mathcal M_e)(2)[4].
\]
This isomorphism holds in constructible motives. In the chart
fixing $F_1$ the inverse
modifications identify $\det E$ with a fixed line bundle.
Framing $F_2,F_3$ with their prescribed determinants gives
finite \'etale $\mu_2$-torsors. On these covers the
identification comes from the square-root coordinates above
and finite trace on the product of the covers. Changing a
lift acts through the same sign on the input and output of
each arm, so finite transfer descends the identification.

The map $c_e$ is now restriction along $i$ followed by
smooth trace for $q_e$. In reverse coordinates one
chooses $t$ and a single inverse line, subject to the open
condition that the original three bundles be standard.
In the normalized coordinates of one arm the inverse line has slope
\[
                   \frac{t(s-1)}{s-t}
\]
in either parity. In the even-to-odd case its slope before
normalization is zero. Subtracting the interpolating section
through the first two flags and normalizing the third gives
the displayed expression. In the odd-to-even case the inverse
line has slope infinity before sending the three new slopes
to $0,\infty,1$, with the same result. This involution
permutes the four excluded points. Modifying back along the
inverse line recovers the original bundle up to line twist,
also in families. Thus $q_e$ is smooth of relative dimension
two. Its trace uses exactly the twist $(2)$ and shift $[4]$
in the displayed isomorphism.

\smallskip
\noindent\emph{Exchange on one arm.}
For one bundle let $P$ parametrize two successive modifications
at $s,t\in T$, and let $P'$ parametrize them in the reverse
order. Keep all intermediate and terminal bundles for now.
The spaces are towers of two projective line bundles over
$T^2$ for a fixed input. Both map properly to the space $Q$
retaining only the terminal lattice and the ordered supports
$(s,t)$. In dual coordinates $Q$ is the space of length-two
quotients whose support divisor is $s+t$, and the two maps
forget a flag in the quotient. We call the
endpoint \emph{scalar} if $s=t$ and the new lattice is the
original lattice tensored with $\OO(t)$. These endpoints have
codimension three in $Q$ and their fibres are projective lines.
For coincident supports the quotient is either cyclic
with a unique length-one submodule, or a two-dimensional
residue space. For distinct supports the order determines the
flag. Both maps are therefore small. Their shifted direct
images of the constant sheaf are intermediate extensions
\cite{BBD}, so the closure $\Gamma$ of the graph of exchange
off $s=t$ and its transpose induce mutually inverse maps.

Work in a local frame of the initial bundle. Near a scalar endpoint the images of the two original generators form a
basis of the length-two quotient of the dual lattices.
In this basis the action of a local coordinate minus $s$
is a matrix $A$ on $H=\C^2$ satisfying
\[
                \det A=0,\qquad \tr A=t-s.
\]
Conversely the matrix gives the quotient with its generators.
Eliminating $t$ leaves the ordinary double point $\det A=0$
with $s$ free. In the first order the length-one submodule
is a line $u$ with quotient supported at $s$, so $\im A\subset u$.
In the reverse order the submodule $v$ is supported at $s$,
so $v\subset\ker A$. The resolutions are the total spaces of
$\Hom(H,u)$ and $\Hom(H/v,H)$, and the graph is the total
space of $\Hom(H/v,u)$ over the two projective lines.

On $s=t$ identify the two resolutions by retaining the
intermediate lattice. The restricted exchange is an involution,
since swapping the base coordinates interchanges the graph
and its transpose and acts trivially on this diagonal. The
local model computes the involution on a scalar fibre.
Transversely to the free support coordinate the exceptional divisor of
the graph has normal bundle $\OO(-1,-1)$ and the outgoing line has normal
bundle $\OO(-1)^{\oplus2}$. With hyperplane classes
$h,h'$ on the two lines, the excess quotient thus has
first Chern class $-2h'-(-h-h')=h-h'$. Restricting the
graph pushforward to the outgoing line multiplies by this
class before integration over the first line, by the excess
intersection formula \cite[Theorem~6.3]{FultonIntersection}.
The inputs $1,h$ give $1,-h'$ respectively. Thus the
negative summand is supported precisely on the scalar
endpoints, with fibre $H^2(\PP^1)$.

Now take a standard input $F$ on arm $j$ and tensor the
exchange with the terminal coefficient on $Q$. Integrate
first over the second direction, then over the first. The
one-step formula, including vanishing on nonstandard inputs,
gives in degree two
\[
   \mathcal B(F)\otimes L^0_{j,s}\otimes L^0_{j,t}
   \quad\text{and}\quad
   \mathcal B(F)\otimes L^0_{j,t}\otimes L^0_{j,s}
\]
in the two orders. The frames here are transported by the
two inclusions. These are local systems on all of $T^2$,
and their identifications on $s=t$ use the same one-step
maps. After squaring the local monodromies to remove quadratic
twists, the Legendre monodromy contains two transvections with
distinct fixed lines. The two copies of $\pi_1(T)$ act
independently. Hence the external product is absolutely
irreducible and exchange is a scalar multiple of the swap of
the two factors.

Over $s=t$ the negative summand just computed contributes
exactly one dimension. The scalar endpoint is a single
point for fixed support and the terminal coefficient there
is nonzero since $F(t)$ is standard. Moreover restriction
to the exceptional fibre followed by its top trace is an
isomorphism on this summand, by its support and the stalk
calculation. Over $s=t$ the swap has a $(-1)$-eigenspace of dimension one,
and its negative has a $(-1)$-eigenspace of dimension three. This fixes
the scalar as $+1$ and identifies the exceptional trace
with a nonzero multiple of the alternating pairing.

\smallskip
\noindent\emph{The intersection at coincident supports.}
To compare the two orders after the common-line restriction,
observe that on $T$ every initial $F_j$ is identified with
$E$. Thus all three arms have the same spaces $P,P',Q$ of
local modifications, though the terminal coefficients differ.
Let $C\subset P$ and $C'\subset P'$ lie over the scalar
endpoints, and write $\Delta_P,\Delta_{P'}$ for the small
diagonals. Products here are relative to $P_e\times T^2$
and, on the scalar locus, to $P_e\times T$. We claim that
\begin{equation}\label{star:flop}
       (\Gamma^{\times 3})_*[\Delta_P]=
                 [\Delta_{P'}]-[C'\times_{s=t} C'\times_{s=t} C'] .
\end{equation}
Here the pushforward means refined intersection over the
smooth middle space $P^3$ followed by proper pushforward.
We keep the support of the resulting class in the locus of
chains with a common endpoint. In the local model above,
suppress the smooth parameter $P_e$.

The graph has fibres of dimension two over the support plane.
For $s=t$ the equation on $\Hom(H/v,u)$ is trace zero, giving
the zero section together with the locus $u=v$. In particular
the triple graph over $s=t$ has dimension seven, less than
the dimension eight over the full plane. Proper base change
and relative K\"unneth therefore give the fundamental class of
the triple graph for the three simultaneous exchanges.
The class is fixed over $s\ne t$ and there is no top-dimensional
cycle on its complement. Similarly, for the common endpoint
in \eqref{star:flop}, the intermediate lines are unique away
from the scalar locus. The diagonal has multiplicity one
there. The only other possible support of dimension four is
the product of the three exceptional lines over $s=t$.

To find the latter coefficient fix three pairwise distinct
outgoing lines $v_i$. First equate the incoming lines,
which imposes two independent equations. Over the remaining
free line $u$ the normal bundles for the matrices are given by
\[
   N_0=\Hom(H,u)=\OO(-1)^{\oplus2},\qquad
   \mathscr U_i=\Hom(H/v_i,u)\subset N_0 .
\]
Let $K\subset N_0^{\oplus3}$ be the kernel of the two trace
differences. They are still independent on
$\mathscr U=\bigoplus_i \mathscr U_i$, because the trace on
$\mathscr U_i$ vanishes exactly at $u=v_i$. At least two of
the three trace coordinates can therefore vary freely.
The same rank statement holds before equating the incoming
lines in a neighbourhood of this locus. Thus the two line
equations are transverse. The remaining diagonal equations
take values in the rank-two bundle $K/\Delta N_0$. Their
normal image is the line $K\cap\mathscr U$, since a single
matrix killing all three $v_i$ is zero and hence
$\Delta N_0\cap\mathscr U=0$. In particular the intersection is
clean over this open set of outgoing lines, with the common
incoming line as fibre. As $K+\mathscr U=N_0^{\oplus3}$ the excess
bundle is the line
\[
 \frac{K}{\Delta N_0+(K\cap\mathscr U)}
    \simeq\operatorname{coker}
       \left(N_0\longrightarrow\bigoplus_{i=1}^3 N_0/\mathscr U_i\right).
\]
Restriction identifies $N_0/\mathscr U_i$ with
$\Hom(v_i,u)\simeq\OO(-1)$. Two distinct $v_i$ span $H$,
so the restriction map has constant rank two. Its cokernel
is $\OO(-1)$, by taking determinants. Its first Chern class
therefore integrates over $\PP(H)$ to $-1$. By the excess
intersection formula this is the second coefficient in
\eqref{star:flop}. The open of distinct $v_i$ suffices for
this coefficient, since its complement in the exceptional
product has smaller dimension.

\smallskip
\noindent\emph{Endpoint coefficients.}
The spaces $P$ and $P'$ allow all intermediate bundles,
whereas the maps $c_e$ pass through standard ones. To compare
them, integrate first in the three independent directions of
the second step. If any intermediate bundle is nonstandard,
this integral vanishes by the calculation on one arm and
relative K\"unneth. Extension by zero from the standard
intermediate locus thus induces an isomorphism after integration.
Restriction to the common chains commutes with this open
extension. To see the resulting composition, first equate
the directions of the first step only. On the standard open,
the independent second directions now form the pullback of
$X_{1-e}$ along $q_e:Z_e\to P_{1-e}$. Equating these directions
gives $Z_e\times_{P_{1-e}} Z_{1-e}$. Base change for $q_e$
and transitivity of smooth trace give precisely the composite
of $c_e$ and $c_{1-e}$. We may take the trace on all common
chains after extension by zero. No vanishing for the common
second direction is required.

To keep track of this trace through the exchange, let
$a:P\to Q$ forget the middle lattice over the initial
parameter space $P_e$, let $\delta:Q\to Q^3$ be the small
relative diagonal and put $R=P^3\times_{Q^3}Q$. Write
$p=\dim P_e$ and $r=p+4=\dim P$. The map on constant
coefficients before the final integration is
\[
 R(a^3)_!\one \longrightarrow\delta_!Ra_!\one
       \longrightarrow\delta_!\omega_Q[-2r](-r)
\]
with $\omega_Q$ the dualizing complex. The first arrow
restricts to the small diagonal of chains. The second is
dual to the unit for $a$, using smoothness of $P$.
For $b:R\to Q$ proper base change and adjunction give
\[
\begin{aligned}
 \Hom_{Q^3}(R(a^3)_!\one,\delta_!\omega_Q[-2r](-r))
 &\simeq \Hom_Q(Rb_!\one,\omega_Q[-2r](-r))\\
 &\simeq \Hom_R(\one,\omega_R[-2r](-r)).
\end{aligned}
\]
The last group is Borel--Moore homology in degree $2r$ with
the orientation twist. The composite corresponds to the
fundamental class of $P$ pushed along $\Delta_P:P\to R$.
Precomposing with the exchange from the reverse order to the
first acts on this class by the transposed correspondence,
from $P^3$ to $(P')^3$. Under the same adjunctions the
contraction in the smooth middle space $P^3$ is pullback
along its diagonal with the orientation class, followed by
proper pushforward (the convolution formula, cf.\
\cite[\S8.6]{ChrissGinzburg}). This gives exactly the class of
\eqref{star:flop} on $(P')^3\times_{Q^3}Q$.
Tensor the result with the three terminal
coefficients on $Q^3$. On $Q$ their product, including
the transported signs, is the pullback of the common terminal
coefficient on the open of standard terminals, extended
by zero elsewhere.

On this open write $q$ for the map from $Q$ to $P_e$
recording the terminal data after a line twist of degree
$-1$. Smoothness
of $P_e$ identifies $\omega_Q[-2r](-r)$ here with
$q^!\one[-8](-4)$. Apply
$q^!\one\otimes q^*\mathcal A_e\to q^!\mathcal A_e$ and then
the counit for $q$. By transitivity of trace this agrees
on $P$ with integration over the two successive reverse
modifications. Over the terminal data these are
two choices of support and inverse direction with the
standard initial condition open, a smooth map of relative
dimension four. This accounts for both one-step shifts,
without assuming that $Q$ is smooth or that the terminal
sign extends as a local system across the omitted locus.

Let $M_{s,t}(v,w)$ denote the operator with $v$ at $s$ first
and $w$ at $t$ second, and $M_{t,s}(w,v)$ the reverse
operator. Under exchange the coefficient sheaves are
identified by the swaps of the two factors on the three arms.
The compact external products on the support plane then
differ by $(-1)^{1\cdot1}=-1$ from the two curve degrees.
In both orders the same reordering is used to separate
curve and fibre degrees. Consequently the sum
$M_{s,t}(v,w)+M_{t,s}(w,v)$ is computed by the difference
of the two diagonal classes after exchange. In the order
$(\Gamma^{\times 3})_*[\Delta_P]-[\Delta_{P'}]$, the coefficient
of the product of the three exceptional lines is $-1$ by
\eqref{star:flop}. We include the overall sign from the order
of subtraction in the scalar $\lambda_e$ below.
Integration along each exceptional line gives the nonzero
alternating pairing on the corresponding arm.
The scalar endpoints form $P_e\times T$. The
modification replaces the initial bundle by its twist
by the support point, and at all fixed marks the determinant
frames change by squares. The two maps to $P_e$ agree there.
After the three line integrals the remaining trace along
$s=t$ is the cup pairing on $H_c^1(T,V)(2)$, up to a nonzero
scalar. This scalar is constant on each $P_e$ because the sign
identifications are flat and $P_e$ is a nonempty open subset of
an iterated projective bundle. Write $\lambda_e$ for the
scalar on $P_e$. Choose $v$ with $(v,v)\ne0$, possible by
Lemma~\ref{star:identification}. Then $c(v)^2$ acts on
the $e$th summand by $\lambda_e\,(v,v)/2$. Both summands are
nonzero by \eqref{star:euler}. Computing $c(v)^3$ as
$c(v)c(v)^2$ and as $c(v)^2c(v)$ gives
$\lambda_0=\lambda_1$.
\end{proof}

\subsection{The determinant cycle}
\begin{proof}[Proof of Theorem~\ref{star:volume}]
Compose the maps of Proposition~\ref{star:cliff} $N$ times from
parity zero. Apply the alternating idempotent on the inputs
and take the categorical trace over $S_0$. Constructible
motives over a point are rigid, so this gives a map
$D^{\otimes N}\to\one$. Its Betti realization uses the
supertrace on $H^*(S_0)$.

Lift an orthogonal basis of $W(2)$ to compact cohomology and
rescale over $\C$ so that the resulting operators $c_j$ have
square one. They anticommute in distinct indices, so
alternation yields their ordered product up to sign. Under
antisymmetrization into the Clifford algebra of the lifted
space, this top Clifford word spans the image of the determinant
line. Write $n=N/2$ and $r_{\mathrm{sp}}=2^{n-1}$. The commuting involutions
\[
          J_k=\sqrt{-1}\,c_{2k-1}c_{2k},\qquad 1\le k\le n,
\]
preserve $H^i(S_0)$. For $k\ne l$ the invertible operator
$c_{2k-1}c_{2l-1}$ flips exactly the two eigenvalues
indexed by $k,l$. Hence the joint eigenspaces have equal
dimension for all $r_{\mathrm{sp}}$ sign patterns with a given product.
Call these dimensions $\delta_i^+,\delta_i^-$ according to the product.
The supertrace of the normalized volume $\prod_k J_k$
divided by $r_{\mathrm{sp}}$ is
\[
 \sum_i(-1)^i(\delta_i^+-\delta_i^-)
 \equiv\sum_i(-1)^i(\delta_i^++\delta_i^-)
 =\frac{\chi(S_0)}{r_{\mathrm{sp}}}\equiv1\pmod 2
\]
by \eqref{star:euler}. Thus the categorical trace has nonzero
Betti realization. An input in the radical anticommutes
with the other factors and squares to zero. A word of even
length containing it therefore squares to zero on each
$H^i(S_0)$, so the trace is independent of the lifts.

By smooth purity the map, after applying the negative
projectors, is an element of
\[
   \operatorname{Hom}\left(\CC((Y^\circ)^N)(2N)[4N],\one\right)
                   =\CH^{2N}((Y^\circ)^N)_{\Q}.
\]
Close a representative cycle in $Y^N$ and apply the negative
projector in each factor and the alternating idempotent.
The negative part of $Y$ occurs only in degree four, so the
resulting class belongs to $\det W$ by K\"unneth.
Pairing with compact inputs is unchanged by closure, by
adjunction for the open immersion, and the inputs already
test the indicated projectors. Lemma~\ref{star:identification}
therefore gives a nonzero class on the projective power.
The projectors are rational, and complex scalars entered only
in the test of nonvanishing.
\end{proof}

\section{Determinants on full deformation components}\label{cy:deform}
\subsection{Algebraic cycles along a locally universal family}

We extend the definition of persistence in the introduction to
subspaces. A rational subspace of cohomology is persistent if its
flat continuation remains a Hodge substructure throughout a
full neighbourhood. For a polarized variation this amounts to
persistence of the orthogonal projector as a Hodge class.
We use the full local deformation space of the variety also
for classes and subspaces on its powers, deforming all copies
together. A family is \emph{locally universal} at a point if
its analytic germ represents deformations with a specified
identification of the central fibre.

\begin{lem}\label{cy:spread}
Let $\mathcal X\to B$ be a smooth projective family of
Calabi--Yau $d$-folds, $d\ge4$, over a smooth connected complex
algebraic base. Suppose the Kodaira--Spencer map is an
isomorphism at some $b_0\in B$.
\begin{enumerate}
\item If the rational Hodge conjecture holds on every power of
a very general fibre, every persistent class on every power of
any smooth projective deformation of $\mathcal X_{b_0}$ is
algebraic.
\item If the generalized Hodge conjecture holds on every power
of a very general fibre, each persistent Hodge substructure on
such a power of a deformation has geometric coniveau at least
its Hodge coniveau.
\end{enumerate}
In either case the corresponding conjecture holds on all
powers of a very general member of every full polarized
component in the projective deformation class.
\end{lem}

\begin{proof}
Along a chain of smooth projective families the Hodge numbers
and $c_1(K_X)$ are locally constant. Since $h^{d,0}=1$ and
$c_1(K_X)=0$, a nonzero canonical section cannot vanish.
Its divisor would otherwise have positive degree against an
ample class. Thus $K_X$ remains trivial, $h^0(T_X)=0$ and
$h^1(T_X)=h^{d-1,1}(X)$ is constant. The vanishing of
$H^2(X,\OO_X)$ and $H^1(X,\OO_X)$ gives existence and
uniqueness of the extension of a polarization as a line-bundle
class to nearby deformations.

Choose a sufficiently high power of a relative ample line
bundle near $b_0$ to embed $X\subset\PP^r$ by the complete
linear system with $H^i(X,\OO_X(1))=0$ for $i>0$. Let
$\mathcal H^\circ\subset\operatorname{Hilb}(\PP^r)$ be the open
subscheme of smooth subvarieties with these properties and the
chosen Hilbert polynomial. On the connected component through
the chosen fibre, the restricted Euler sequence and the normal
sequence give
\[
 0\longrightarrow\operatorname{Lie}\operatorname{PGL}_{r+1}
  \longrightarrow H^0(X,N_{X/\mathbb P^r})
  \longrightarrow H^1(X,T_X)\longrightarrow 0 .
\]
The restricted Euler sequence identifies the ambient
vector fields along $X$ with the projective vector fields and
gives $H^1(X,T_{\PP^r}|_X)=0$. Thus the tangent space
$H^0(X,N_{X/\PP^r})$ of $\mathcal H^\circ$ has constant dimension
on this component. The preceding statements about deformations
apply even before smoothness of the component is known, by pulling
the universal family back to normalizations of chains of curves
in its reduction.

Adjoining projective frames to the family near $b_0$ gives a
map to $\mathcal H^\circ$. Its differential is an isomorphism
at a frame over $b_0$, by the exact sequence and the
Kodaira--Spencer hypothesis. Embed the target germ in a smooth
germ of its tangent dimension. The inverse function theorem
applied to the composite shows that the germ of $\mathcal H^\circ$ itself
is smooth. The irreducible component through this point has
the same dimension as the tangent space at every one of its
points, so it is smooth throughout and meets no other component
of $\mathcal H^\circ$. We call this smooth connected open
component a \emph{complete Hilbert chart}.

At each point choose a smooth analytic slice transverse to
the projective orbit. Since $H^0(X,T_X)=0$, the action map
from the product of the identity germ of $\operatorname{PGL}_{r+1}$
and the slice to the chart is an isomorphism of germs by the
exact sequence. For a deformation with the central fibre
identified, extend $\OO_X(1)$ and lift the given basis of
sections, using the higher cohomology vanishing and base change.
This gives a map to the chart. Two such embeddings differ by a
projective change of frame reducing to the identity, since the
line-bundle class extends uniquely. Thus the induced map to the
slice is unique and the slice is locally universal. Any smooth
family with an isomorphic Kodaira--Spencer map at this point
is locally universal there by the inverse function theorem.
This applies in particular at $b_0$.

Let $S$ be such a chart. A rational class which is Hodge on a
germ remains Hodge on the universal cover of $S$. Its image
modulo the relevant Hodge filtration is a holomorphic section
vanishing on an open set. Hence the persistent classes form a
rational local subsystem. In fixed degree its monodromy preserves
both an integral lattice and a positive definite form induced by
a relative polarization, and is therefore finite. Applied to the
endomorphism variation, the same argument shows that the
polarization-orthogonal projector onto a persistent Hodge
substructure has finite orbit. On any chart where it is
single-valued this projector preserves each Hodge bundle.
Its image in that bundle has locally constant rank, so the
Hodge coniveau used in (2) is constant along the chart.

After a connected finite \'etale cover of $S$ the class or
projector in question is consequently global. The pullback of
the framed family has a component dominating this cover, since
the map is locally invertible at a frame over $b_0$. Continue
to denote the cover by $S$.

Fix a persistent class on a power. Products of relative
Hilbert schemes parametrize finite rational combinations of
cycles on that power. The Hilbert polynomials and rational
coefficients give countably many choices. The class of a
universal combination is flat on each connected component,
by flatness of the universal families and compatibility of their
fundamental cycles with restriction to fibres. Thus agreement
with the chosen section holds on entire connected components.
Their images in $S$ are closed by properness. If all were
proper subsets, the hypothesis in (1) would make their inverse
images in the dominant component of the framed family, together
with the inverse images of the exceptional loci in $B$, cover
it by countably many proper closed subsets. This is impossible
over $\C$, so one of the images equals $S$.

For (2), apply relative Hilbert schemes to closed subschemes
of codimension at least the Hodge coniveau $c$ of the fixed
subsystem. On a finite stratification of each parameter space,
the family of ambient varieties with the universal closed set
is topologically locally trivial. Testing the restriction of
the subsystem to the complements is thus constructible.
One such locus has dense image in $S$, by the same countability
argument. Its closure still surjects by projectivity and the
support condition persists there. To see the latter, take a
singular cycle in the limiting complement. Its image is compact. In a local
differentiable trivialization of the ambient family it avoids
all sufficiently nearby supports, since the universal closed
set is proper over the parameter space. Its evaluation against
a local parallel section is zero before and therefore after
the limit. The Hilbert polynomial preserves the dimension bound.

To change polarizations at a common fibre, extend the new
polarization locally on the smooth slice and embed by the
complete linear system of a sufficiently high power. The same tangent argument gives a
complete smooth Hilbert chart for the new polarization.
Its local slice identifies with the old slice by forgetting
the frames. The persistent spaces and the algebraicity or
support conditions therefore agree on the overlap. Saturating
the overlap of the two slices by local projective frames gives
a nonempty analytic open subset of the new Hilbert chart.
By the Baire category theorem, countably many proper closed
algebraic subsets cannot cover this open set. Taking the
Zariski closures of the constructible images in case (2),
we obtain the same dominance argument on the new chart.
On each family in the deformation chain a sufficiently high
power of a relative polarization gives such embeddings over
the bundle of projective frames. This bundle is connected, so
its image lies in a single chart. Iteration carries the
conclusions along the chain.
At a very general point all rational Hodge
classes are persistent by the Hodge locus theorem \cite{CDK}.
The same holds for rational sub-Hodge structures by applying it
to their polarized projectors. The excluded loci are countable
simultaneously for all powers.

Finally consider the coarse moduli space of a full polarized
component. A complete chart dominates it locally at a general
point, since the slice allows all polarized deformations. If
we used a power of the polarization to embed, we may first
remember the original root of the hyperplane class. Such roots
form a finite \'etale cover on the relevant locus, since they
extend uniquely locally and differ by torsion of bounded order
in the Picard group. Restrict to a dense open over which the
resulting map to the component has constant fibre dimension
$f$. For each proper closed
exceptional locus in the chart, its intersection with a general
fibre has dimension less than $f$, by the fibre dimension
theorem. Exclude the closure of the exceptional set of parameters
for each such dimension estimate. Over a remaining point, an
irreducible component of dimension $f$ in the fibre cannot be
covered by countably many closed sets of smaller dimension
over $\C$. We may therefore choose a representative avoiding
all the exceptional loci. The assertions depend only on the
isomorphism class of the fibre. The same argument applies to
products of charts.
\end{proof}

\subsection{Determinants and deformation classes}
For a double cover $X$ of Section~\ref{cy:components}, write
\[
 W=
 \begin{cases}
  H^d(X,\Q)^- & \text{for a path or the three-arm star},\\
  P_{\{a,s\}} & \text{for the simplex pencil with two branch values},
 \end{cases}
 \qquad N=\dim W .
\]
Theorem~\ref{cy:components-all} will show that this $W$ agrees
with the space $W$ of the introduction. In each case $W$ is
nondegenerate and the complementary
cohomology has an algebraic basis, by
Proposition~\ref{cy:tree-geometry} and
Lemma~\ref{simplex:comparison}. Thus Lemma~\ref{det:pairing}
supplies the inverse pairing.

\begin{prop}[The determinant of a double cover]\label{cy:seed}
For every configuration of distinct marks in
Proposition~\ref{cy:tree-geometry} and every pair of distinct
regular branch values of the simplex pencil, $\det W$ is
generated by the class of a rational cycle of codimension
$dN/2$ on $X^N$.
\end{prop}
\begin{proof}
For the path, give every diagonal and every branch fibre the
label $1/2$. The label at infinity is $\delta_i/2$, since
$p_i+\deg_T(i)+\delta_i=4$. Thus the original branch
complement with its sign system is exactly the full complement
of Corollary~\ref{abs:full}. The map from its compact sign
cohomology to the projective negative part is the isomorphism
in the proof of Proposition~\ref{cy:tree-geometry}. Apply
Corollary~\ref{abs:sign}. In particular the computation in
Section~\ref{mk:terminal} for $d=4$ and $K$ the entire path
is the case $N=16$. For a proper interval the extra unramified
fibres at infinity must be restored, which is why we used the
full complement.

For the three-arm star use Theorem~\ref{star:volume} with $m=1$.
For the simplex take $m=2$ in Theorem~\ref{simplex:determinant}.
All three constructions use quadratic branch characters and
do not use the CM theorem.
\end{proof}

\begin{thm}[Powers on the full deformation component]\label{cy:components-all}
Let $X$ be any smooth projective deformation of a variety in
Proposition~\ref{cy:seed}. Every persistent Hodge class on
every power of $X$ is algebraic. The orthogonal complement of the persistent
middle classes is the parallel transport of $W$. Its projector
is algebraic and its determinant is algebraic on $X^N$ in
codimension $dN/2$.

The rational Hodge conjecture holds on every power of a very general
member of every full polarized deformation component so reached.
For such a member the least number of factors needed to generate
all Hodge classes in the sense of Theorem~\ref{det:criterion}
is $N$.
\end{thm}
\begin{proof}
In each family of double covers the Hodge circle acts on
$W(d/2)$ through $\SO(W)$ and fixes the Tate complement.
By Propositions~\ref{cy:tree-monodromy} and~\ref{cy:sparse-monodromy},
moving one mark already gives connected monodromy $\SO(W)$.
The Tate complement has finite monodromy by polarization.
At a very general point the connected monodromy fixes all Hodge
tensors \cite[Proposition~7.5]{DeligneK3}, \cite{CDK}. Consequently
the Hodge tensors are exactly the special orthogonal invariants.
Theorem~\ref{det:criterion} and Proposition~\ref{cy:seed} now
give the Hodge conjecture on every power of this fibre.

By Propositions~\ref{cy:tree-ks} and~\ref{cy:sparse-ks} the
Kodaira--Spencer maps are isomorphisms at every parameter.
Thus these families are locally universal by the proof of
Lemma~\ref{cy:spread}. Apply that lemma on every power.
On the initial variety the entire Tate complement in middle
degree is persistent, since it is a subvariation of middle type
on a locally universal family. Conversely every persistent class
continues to a Hodge class at a very general point. Its
projection to $W$ there is zero, since the standard representation
has no invariant vector. Thus the persistent middle classes
are exactly the Tate complement. This
description transports along the chain, as do its orthogonal
projector and the determinant line. The line is preserved as
a space, although a generator may change sign. All these
persistent classes are algebraic by the lemma. At a very general
point of the new component the Hodge tensors on every power
are exactly the transported persistent tensors. In particular
the transported $\SO(W)$ fixes all of them. The sharp bound
on the number of factors follows from Theorem~\ref{det:criterion}.
\end{proof}

\begin{prop}[The Hodge group and abelian type]\label{cy:nonab}
At a very general point of each full polarized component in
Theorem~\ref{cy:components-all}, the Hodge group of $W$ is
$\SO(W)$. Its Lie algebra has a Hodge component of type
$(d-1,1-d)$ of dimension $h^{d-1,1}(X)>0$. In particular
neither $W$ nor $H^d(X,\Q)$ belongs to the tensor category of
rational Hodge structures generated by the first cohomology
of abelian varieties and Tate structures.
\end{prop}
\begin{proof}
Put $U=W(d/2)$. Its weight is zero and its form identifies
it with its dual. By the proof of Theorem~\ref{cy:components-all}
the Hodge tensors in every tensor power of $U$ are precisely
the $\SO(U)$-invariants. This equality transports with the
persistent tensors, so it holds on each of the full components.
Both the Mumford--Tate group of $U$ and $\SO(U)$ are reductive,
hence determined by their fixed tensors in all mixed tensor
powers. They coincide. Since the weight torus acts trivially
on $U$, this is the Hodge group of $W$.

The form identifies its Lie algebra, as a Hodge structure,
with $(\ext^2 W)(d)$. The only way two first indices in
$[0,d]$ can add to $2d-1$ is to take $d$ and $d-1$.
Consequently
\[
  \mathfrak{so}(W)^{d-1,1-d}
       =\big(W^{d,0}\wedge W^{d-1,1}\big)(d).
\]
The persistent complement is of middle type, so the two factors
have dimensions $1$ and $h^{d-1,1}(X)$ respectively. The
latter is positive by Propositions~\ref{cy:tree-ks}
and~\ref{cy:sparse-ks} and invariance of the Hodge numbers.

If $U$ were of abelian type, its Mumford--Tate group would
be a quotient of that of a finite direct sum of $H^1$'s of
abelian varieties and Tate structures. The Lie algebra of
the latter embeds in the direct sum of the endomorphism
spaces of the individual summands, since their projections
are Hodge tensors. Its first Hodge indices therefore belong
to $\{-1,0,1\}$, as do those of any quotient
\cite[Proposition~7.3]{DeligneK3}. This contradicts $d-1>1$.
Since this category is closed under Tate twists and direct
summands, neither $W$ nor $H^d(X,\Q)$ is of abelian type.
\end{proof}

\begin{cor}[The determinant of the full middle cohomology]\label{cy:voisin}
Let $X$ be any smooth projective deformation in
Theorem~\ref{cy:components-all} and let $b=b_d(X)$. Then
\[
  \ext^b H^d(X,\Q)\ \subset\ H^{db}(X^b,\Q)
\]
is generated by an algebraic cycle of codimension $db/2$.
At a very general point the least $m$ for which this line is
contained in $\mathcal R_m(X)$ is $N$, even when $b>N$.
\end{cor}
\begin{proof}
Write $H^d(X,\Q)=A^d\oplus W$ orthogonally with $A^d$ the
persistent part. Let $a_1,\ldots,a_s$ be an algebraic basis
of $A^d$ and $a_1^\vee,\ldots,a_s^\vee$ its intersection-dual
basis in $A^d$. Both exist by Theorem~\ref{cy:components-all}.
For a generator $\omega$ of $\det W$, form the exterior product
\[
              a_1\wedge\cdots\wedge a_s\wedge\omega.
\]
It spans the stated line. The exterior product here is the
signed sum over shuffles of the external products, since $d$
is even. Conversely, successively contracting with
$a_1^\vee,\ldots,a_s^\vee$ recovers $\omega$. Orthogonality
kills every term in which a dual class meets $W$. Contraction
is cup product against a class on one factor followed by
integration over that factor. Thus for every $m\geq1$ the two
lines belong to $\mathcal R_m(X)$ simultaneously. The sharp
lower bound follows from the reflection in the proof of
Theorem~\ref{det:criterion}.
\end{proof}

\begin{cor}[Independent deformations]\label{cy:mixed}
Choose finitely many of the polarized components above, possibly
of different dimensions and allowing any component to be chosen
more than once. For jointly very general members $(X_i)_i$ of
these components, every Hodge class on $\prod_i X_i^{n_i}$ is a sum of
external products of algebraic classes on the $X_i^{n_i}$,
simultaneously for all $n_i\ge0$. Write $N_i=\dim W_i$ for
the rank belonging to the $i$th component. Allow partial
diagonals only among copies of the same $X_i$. Then the least
$m$ for which classes on products with $\sum_i n_i\le m$
generate the Hodge classes on all these products is
$\max_i N_i$.
\end{cor}
\begin{proof}
Over the product of the initial parameter spaces the fundamental
group is the direct product. The connected monodromy contains the
independent special orthogonal groups even when two ranks agree.
The K\"unneth invariants therefore factor as asserted. On the
product of full local deformation spaces, persistence of a tensor
is preserved under continuation in each variable in turn, by the
identity principle in the proof of Lemma~\ref{cy:spread}. At a
very general point all Hodge classes are persistent. Transport
of the product description gives the upper bound, with algebraic
generators by Theorem~\ref{cy:components-all}. A reflection
on any one factor fixes the operations and every input using
fewer than $N_i$ copies of that variable. Its determinant tensor changes
sign, proving the lower bound.
\end{proof}

\begin{cor}\label{cy:count}
The paths and the simplex pencil with two branch values give
at least $d^2/4+2$ distinct projective deformation classes in
every even dimension $d\ge4$. For the simplex pencil $N=2d$.
For the paths $N\ge2^d$ and the largest rank is the Pell number
\[
 R_d=\frac{(1+\sqrt2)^{d+1}-(1-\sqrt2)^{d+1}}{2\sqrt2}.
\]
In dimension four these six classes have
\[
 (h^{3,1},N)=(2,8),\ (4,16),\ (5,20),\ (6,24),\ (6,25),\ (7,29).
\]
The three-arm star gives a seventh class with $(h^{3,1},N)=(7,28)$.
Theorem~\ref{cy:components-all} applies to all these classes.
\end{cor}

\begin{proof}
Both $h^{d-1,1}$ and $N$ are projective deformation invariants,
the latter by the description of $W$ in
Theorem~\ref{cy:components-all}. For a path let $k=|K|$.
Then $h^{d-1,1}=2d-k$ distinguishes different values of $k$
and separates the paths from the simplex pencil, for which
$h^{d-1,1}=2$.

Let $R_0=1$, $R_1=2$ and $R_{j+1}=2R_j+R_{j-1}$ for $j\ge1$.
For a path on $j$ vertices with all edges allowed, the matching
sum at $z=1$ is $R_j$, by separating the matchings according
to whether they use the first edge. Fix $k\ge2$ and let $a,b$
count the vertices on the two sides of $K$, so $a+b=d-k$.
Deleting the $k-1$ internal edges of $K$ leaves two paths on
$a+1,b+1$ vertices and $k-2$ isolated vertices. Hence
\[
 N=2^{k-2}R_{a+1}R_{b+1}.
\]
If $\alpha=1+\sqrt2$ and
$\beta=1-\sqrt2=-\alpha^{-1}$, the cross terms in
$8R_{a+1}R_{b+1}$ have sum, up to sign,
\[
 (-1)^{b+2}\alpha^{a-b}+(-1)^{a+2}\alpha^{b-a}.
\]
The remaining terms depend only on $a+b$. For fixed sum the
absolute value of this displayed expression is strictly increasing
with $|a-b|$. It is $\alpha^{|a-b|}+\alpha^{-|a-b|}$ for even
sum and $\alpha^{|a-b|}-\alpha^{-|a-b|}$ for odd sum.
Thus distinct unordered pairs have distinct $N$.
For $k=1$ all edges are allowed, giving the maximum $R_d$
by inclusion of matching sets. The empty matching gives
the lower bound $2^d$. The number of distinct pairs for paths is
$1+\sum_{j=0}^{d-2}(\lfloor j/2\rfloor+1)=1+d^2/4$.
For the star every matching has size at most one, so
$N=2^4+3\cdot2^2=28$.
\end{proof}

\begin{exmp}[A determinant on the 169th power]\label{cy:six}
For $d=6$ Corollary~\ref{cy:count} gives ten classes from paths
and one from the simplex pencil. The sixfold in
\eqref{intro:traintrack} corresponds to the case $|K|=1$
of \eqref{cy:tree-equation}, with $K$ the vertex carrying
the mark sent to infinity. Before normalization it has fourteen distinct
external marks, three at either end and two at each of the
four interior vertices. Dividing by simultaneous projective
changes of coordinate leaves eleven parameters. The
Kodaira--Spencer isomorphism gives $h^{5,1}=11$.
All matchings contribute in \eqref{cy:matching}, so
\[
   \sum_{j=0}^6 h^{j,6-j}(W)z^j
   =(1+z)^6+5z(1+z)^4+6z^2(1+z)^2+z^3 .
\]
Evaluation at $1$ gives $64+80+24+1=169$. Hence
Theorem~\ref{cy:components-all} gives a cycle in
$\CH^{507}(X^{169})_\Q$ with nonzero class spanning
$\det W$. At a very general point the class lies outside
$\mathcal R_{168}(X)$, even though its square as an external
tensor is a sum of products of pairings. For the inverse form
$q^{-1}$ and any generator $\omega$ of $\det W$, the tensor
$\omega\otimes\omega$ is proportional to the alternating sum,
over the $169!$ bijections between the two sets of factors, of
the corresponding products of $q^{-1}$. Evaluating the
sum on two ordered bases of covectors gives the determinant of
their mutual pairings, alternating in each basis and nonzero
on dual bases.
\end{exmp}

\subsection{A relative Chow projector for the determinant}

Although a generator of $\det W$ can change sign under
continuation, the corresponding projector descends to the base.
We work with rational relative Chow correspondences modulo
rational equivalence. Write $\LL_S$ for the relative Lefschetz motive, with realization
$\Q(-1)$ in degree two. For a rational representation $\rho$ of
a finite quotient of $\pi_1(S)$, let $\mathcal A_S(\rho)$ denote
the relative Artin motive associated with $\rho$. Concretely,
on a finite \'etale Galois cover trivializing $\rho$ it is a sum
of copies of the unit with the prescribed descent matrices.
It exists as a summand of copies of the motive of the cover,
by the regular representation and averaging.

\begin{cor}\label{cy:chowsplit}
Let $\mathcal X\to S$ be the universal family over a smooth
connected complete Hilbert chart, constructed as in the proof
of Lemma~\ref{cy:spread}, through a variety of
Theorem~\ref{cy:components-all}.
Let $\varepsilon:\pi_1(S)\to\{\pm1\}$ be the character on
$(\det W)(dN/2)$ and take all powers over $S$.
Then $h(\mathcal X^N/S)$ contains a relative Chow summand
\[
          \mathcal A_S(\varepsilon)\otimes\mathbb L_S^{dN/2}
\]
whose realization in every fibre is the determinant line. Its
projector can be taken self-transpose and alternating in
each set of $N$ variables.
\end{cor}

\begin{proof}
Take the connected finite \'etale cover $S'\to S$ corresponding
to $\ker\varepsilon$, of degree at most two. Put $p=dN/2$.
A generator of the trivialized line is represented by a single
cycle $z\in\CH^p(\mathcal X_{S'}^N)_\Q$. The relative Hilbert
argument of Lemma~\ref{cy:spread} gives a tuple of cycles on a
dominant generically finite multisection. Take normalized
pushforward over an open and then closure. Its fibre class
is the chosen flat section everywhere, by smooth proper base
change and restriction of the cycle class. In particular the
fibre class already lies in $\det W$. Apply the alternating
projector to $z$. If $S'\to S$ has degree two, let $\tau$ be
its deck involution, acting on $\mathcal X_{S'}^N$ by base
change, and replace $z$ by $(z-\tau^*z)/2$. This preserves
the class on each fibre because the chosen generator changes
sign under $\tau$. The alternating and descent identities now
hold in Chow.

The intersection form is nondegenerate on the determinant line
since the self-pairing of the unnormalized alternating sum
of a basis tensor is $N!$ times the Gram determinant. Hence for the structure map $f$
over $S'$ we have $f_*(z^2)=\lambda[S']$ with
$\lambda\in\Q^\times$. The relative correspondence
\[
                     \lambda^{-1} z\boxtimes_{S'} z
\]
is idempotent in Chow, by the projection formula. It descends
to $S$ since the signs cancel. Descent uses
finite flat pullback and normalized pushforward, which identify
rational Chow groups downstairs with the invariant groups
upstairs. The inclusion given by $z$ and the retraction given
by $\lambda^{-1}z$ have the sign descent law. This identifies
the summand over $S$.
\end{proof}

\begin{rem}[Persistent classes on all powers]\label{cy:persistent}
Put $\mathcal Z=\mathcal X^m$ over $S$, and
let $\mathbb B_c$ be the local system of persistent rational Hodge classes
in degree $2c$, twisted by $c$. There is a split inclusion of
relative Chow motives
\[
 \bigoplus_{c=0}^{dm}\mathcal A_S(\mathbb B_c)\otimes\mathbb L_S^c
                 \ \longrightarrow\ h(\mathcal Z/S)
\]
realizing the indicated subspaces. At a very general point
its image on realization is the full space of Hodge classes.

The $\mathbb B_c$ have finite monodromy by the same
polarization argument as in Lemma~\ref{cy:spread}. Put $b=dm$.
The intersection pairing between $\mathbb B_c$ and $\mathbb B_{b-c}$ is
perfect. Hard Lefschetz and the primitive decomposition
for a relative ample class preserve persistence, as the
operators are flat and preserve Hodge type up to twist.
On each primitive space the form on persistent Hodge classes
is definite up to sign by the Hodge--Riemann relations.
On a single connected finite \'etale Galois cover trivializing
all the $\mathbb B_c$, lift dual bases to cycles of codimensions
$c$ and $b-c$ as above. With $G$ the deck group, use its left
actions on the spaces of sections and on cycles, by inverse
pullback. Replace each linear lifting map $u$ by
\[
             v\longmapsto |G|^{-1}\sum_{g\in G}g\,u(g^{-1}v).
\]
The averaged lifts are equivariant and have the same fibre
classes because the cycle class map is equivariant. Writing
$\mathcal M$ for the displayed direct sum, descent gives morphisms
$i:\mathcal M\to h(\mathcal Z/S)$ and
$r:h(\mathcal Z/S)\to\mathcal M$.

The component of $ri$ from degree $2c$ to degree $2c'$ is,
on the cover, the matrix of relative intersections pushed
down to the base in codimension $c-c'$. It vanishes for
$c<c'$ and is the identity for $c=c'$, since codimension
zero on the connected cover is detected on one fibre.
Thus $ri-1$ is strictly triangular. Consequently $(ri)^{-1}$
is a finite geometric series and $(ri)^{-1}r$ is a retraction
in relative Chow motives. We do not describe the complement
of $\mathcal M$ in $h(\mathcal Z/S)$.
\end{rem}

\subsection{Mixed products over a common parameter}

Corollary~\ref{cy:mixed} allows the parameters to vary
independently. We next restrict the product to a curve, where
a priori additional Hodge classes could occur.

\begin{thm}\label{cy:onepoint}
In every even dimension $d\ge4$ choose one representative
family for each class counted in Corollary~\ref{cy:count},
including the three-arm star in dimension four. In each path
or star let one finite mark on a leaf vary, and in each simplex
pencil let one of the two regular branch values vary. Use the
same affine coordinate $t$ for all these moving points. The
remaining marks can be fixed arbitrarily, subject to distinctness
within each configuration and regularity for the simplex pencil.

Outside a countable subset of the line, every finite mixed
product of these varieties, with arbitrary repetitions, satisfies
the rational Hodge conjecture. All its Hodge classes are sums
of external products of Hodge classes on powers of the individual
varieties.
\end{thm}
\begin{proof}
Fix finitely many of the families and restrict to their
common smooth open in the $t$-line.
Deleting the additional finitely many points induces a
surjection on each individual fundamental group. In each
middle summand $W_i$ we have connected monodromy $\SO(W_i)$
even with the other marks held fixed, by
Propositions~\ref{cy:tree-monodromy} and~\ref{cy:sparse-monodromy}.
The complementary classes have finite monodromy.
The Lie algebra of the joint group projects onto the simple
orthogonal Lie algebras. Suppose it is a proper subalgebra
of their product. By Goursat's lemma two of the projections
are then related by an isomorphism. The radical projects
to zero in each factor, so the joint Lie algebra is semisimple.
Each simple target is the image of exactly one simple ideal,
and properness forces two targets to come from the same ideal.
Then $N_i=N_j=N$ for some pair $i\ne j$.

Only the four-dimensional simplex pencil has rank eight.
Thus $N>8$ for such a pair, which excludes triality. Write
$d_i,d_j$ for the dimensions of the two varieties.
Every automorphism of $\mathfrak{so}_N$ for $N>8$ preserves
the isomorphism class of its vector representation, by the
Dynkin diagram. After a finite cover making the joint
monodromy connected, the invariant space in
\[
 \Hom(W_i(d_i/2), W_j(d_j/2))
\]
would be a rational line spanned by an isomorphism. By the
theorem of the fixed part \cite[4.1.1--4.1.2]{DeligneII} this line is a
Hodge substructure. The two spaces are geometric
subvariations and one can intersect with the invariant cycles
on the product family, using duality. A rational line of
weight zero has type $(0,0)$. The resulting Hodge isomorphism
forces $d_i=d_j=d$, since the levels are $d_i$ and $d_j$.
It also preserves $h^{d-1,1}$, since the complementary middle
classes all have type $(d/2,d/2)$. Corollary~\ref{cy:count}
distinguishes the chosen families in dimension $d$ by the pair
$(h^{d-1,1},N)$. This contradicts $i\ne j$.

Hence the identity component of the joint monodromy group is
$\prod_i\SO(W_i)$. The algebraic
generators on the individual powers are given by
Proposition~\ref{cy:seed} and the pairings. The K\"unneth
argument now gives the assertion off the exceptional Hodge
loci on the curve. There are countably many finite sublists
and choices of powers. Each contributes only countably many
exceptional values of $t$.
\end{proof}

\begin{rem}
For paths with different $k=|K|$ one can also see the
obstruction directly on the punctured line. Removing the
moving mark leaves the following number of distinct finite
points with nonscalar local monodromy. Their number is
\[
 \sum_i p_i-1=4d-2(d-1)-k-1=2d+1-k.
\]
For each remaining mark at $y$, formula~\eqref{cy:treecost}
gives $0<c_{oy}\leq1/2$ since $m_z\geq2$ at every vertex.
Thus $0<\rk(g_{oy}-1)<N$,
and there are no other finite singularities. The full monodromy
normalizes any graph identifying two Lie algebra projections.
Consequently a loop inducing the identity adjoint action on
one projection would induce the identity on the other. On a
standard orthogonal space this is equivalent to being scalar.
It follows that the two finite sets must agree, which excludes
different $k$. This argument uses the original loops, before
passing to any cover that could kill involutions.
\end{rem}

\Needspace{16\baselineskip}
\part{Sparse equations and the generalized Hodge conjecture}
\section{Monomial relations and complete intersections}
\label{sec:sparse}

The Dwork equation \eqref{intro:dwork} has one parameter after
rescaling the coordinates. For a system of equations we must also
allow multiplication of each equation by a scalar. The remaining
parameters are indexed by relations on the Cayley configuration.

Let $B$ be a smooth projective toric variety with character lattice
$M$ and let $L_1,\ldots,L_r$ be equivariant line bundles on $B$.
In equivariant frames on the dense torus a section
$f=(f_1,\ldots,f_r)$ of $E=\bigoplus_i L_i$ has coordinates
\[
  f_i(x)=\sum_{j\in I_i}a_j x^{m_j},\qquad
  a_j\in\C^\times,\quad m_j\in M .
\]
The exponents in each $I_i$ are distinct. We label terms in
different equations separately and write $I=\coprod_i I_i$.
For the standard basis $e_1,\ldots,e_r$ of $\Z^r$, the
\emph{Cayley configuration} consists of the points $(m_j,e_i)$ for
$j\in I_i$. Its lattice of affine relations is
\begin{equation}\label{eq:sparse:relations}
 \Lambda_I=\left\{\gamma\in\Z^I:
   \sum_{j\in I_i}\gamma_j=0\ \text{for each }i,\qquad
   \sum_{j\in I}\gamma_j m_j=0\right\}.
\end{equation}
This lattice is unchanged under a translation of the exponents
in any one equation.

Suppose that $\Lambda_I\otimes\Q$ has a basis $\Gamma$ with
pairwise disjoint supports. This includes every lattice of rank
at most one. Taking the primitive integral generator on each
of these lines, we obtain a set $\Gamma$ which is
a $\Z$-basis of $\Lambda_I$. On the support
of any $\gamma\in\Gamma$ an integral relation is a rational
multiple of $\gamma$, and primitivity forces the multiplier to
be integral. We normalize the coefficient parameters by
\[
 C_\gamma=\prod_{\gamma_j\ne0}\gamma_j^{\gamma_j},
 \qquad \tau_\gamma=C_\gamma^{-1}\prod_{j\in I}a_j^{\gamma_j}.
\]
Replacing $\gamma$ by $-\gamma$ inverts $\tau_\gamma$ since
$\sum_j\gamma_j=0$. Each primitive vector extends to a lattice
basis on its own support. Thus the map of coefficient tori
$(a_j)_j\mapsto(\tau_\gamma)_{\gamma\in\Gamma}$ is, up to
translation, a split surjection.

\begin{thm}[Disjoint affine relations]\label{thm:sparse}
Fix a finite collection of systems as above, each admitting a
smooth complete intersection of the expected codimension.
At a jointly very general coefficient tuple, the rational Hodge
conjecture holds on every finite product of the resulting
complete intersections, with repetitions.

One may also partition the chosen basis vectors of all the
systems into groups, writing $g(\gamma)$ for the group of
$\gamma$. Prescribe
\[
       \tau_\gamma=c_\gamma u_{g(\gamma)}^{e_\gamma}
       \qquad(c_\gamma\in\C^\times,\ e_\gamma\in\Z\setminus\{0\})
\]
with fixed constants and exponents and one independent variable
$u_g\in\C^\times$ per group. The conclusion holds for jointly very
general values of these variables and the remaining coefficient
coordinates, provided this family meets the smooth locus.
\end{thm}

\begin{proof}
\emph{The Cayley hypersurface.}
For $X=V(f_1,\ldots,f_r)$ consider
\[
 Y=\{(x,[y])\in\PP(E^\vee):y(f(x))=0\},
\]
where the projective bundle parametrizes lines in the dual
fibres. Away from $X$ the fibre derivative is nonzero on $Y$.
Over $X$, the differential of $f$ surjects onto $E|_X$, so its
composition with $y\ne0$ is nonzero there as well. Hence $Y$
is smooth. For the inclusion $\iota$ and projection $p$ in
\[
     Y\xleftarrow{\ \iota\ }\PP(E^\vee|_X)
         \xrightarrow{\ p\ } X
\]
the normal bundle of $\iota$ is the kernel of
$p^*E\to\mathcal O(1)$. Its top Chern class restricts on each
fibre to $(-1)^{r-1}c_1(\mathcal O(1))^{r-1}$. Self-intersection
and integration along the fibres give
\[
  p_*\iota^*\iota_*p^*=(-1)^{r-1}\id .
\]
Thus $\iota_*p^*$ splits $H^j(X)(1-r)$ off
$H^{j+2r-2}(Y)$ by algebraic correspondences. This is the
complete-intersection summand of the Cayley formula
\cite[Corollary~3.4]{JiangProjectivizations}. Taking external
products reduces the proof to products of the $Y$'s.

\emph{The restriction to a torus orbit.}
The projective bundle is toric since \(E\) splits equivariantly.
In a common regular local frame the monomials surviving on an
orbit are those having zero orders of vanishing along the rays of
its cone. Their exponent differences lie in the character lattice
of the orbit, which injects into the character lattice of the dense
torus. Relations of the restricted support are therefore exactly
the original relations supported on the surviving indices. They
are generated by the basis vectors whose entire supports survive.
An orbit with no surviving terms is contained in \(Y\) and
is itself a torus. One surviving term gives the empty stratum.

On every other orbit use the monomial values, including their
coefficients, as projective torus coordinates \([z_j]\). After a
free torus factor is split off, the map to its image is a finite
isogeny followed by translation. Its character map is the
map sending coordinate ratios to differences of exponents, and
the saturation of its image is a direct summand of the character
lattice of the orbit. The translated image is defined by the
equations \(z^\gamma=C_\gamma\tau_\gamma\) for the surviving
relations, and \(Y\) maps to its intersection with \(\sum_j z_j=0\).

Partition the surviving indices into the supports of the
surviving basis vectors and the remaining singletons. For each
block $J$ set $b_J=\sum_{j\in J}z_j$. On a stratum where the
set $\mathcal P$ of blocks with $b_J\ne0$ is fixed, choose an
index $j_J\in J$ for each $J\notin\mathcal P$. The change
of coordinates
\[
   s_J=\begin{cases}
           b_J& J\in\mathcal P,\\
           z_{j_J}&J\notin\mathcal P,
         \end{cases}
   \qquad v_j=z_j/s_J\quad(j\in J)
\]
is reversible, with the $s_J$ defined up to simultaneous scaling.
The equation of the hypersurface now reads
$\sum_{J\in\mathcal P}s_J=0$. Each monomial constraint involves
only the $v_j$ in its own block, since the exponents sum to zero
there. Disjointness of the supports ensures that the constraints
on distinct blocks involve disjoint sets of variables.

A singleton belongs to $\mathcal P$ and contributes a point.
A nonsingleton has at least three indices, since a two-term
relation would equate two exponents in the same equation. For
$J\notin\mathcal P$ we have $\sum_{j\in J}v_j=0$ in the chart
$v_{j_J}=1$. For $J\in\mathcal P$ we have $\sum_{j\in J}v_j=1$.
Adjoining one coordinate $-1$ with exponent zero in the relation
turns the latter equation into a homogeneous sum-zero equation.
The scale variables give a torus if $\mathcal P$ is empty,
no solutions if $|\mathcal P|=1$, and otherwise a product of
a torus and the nonzero-coordinate locus of a projective
hyperplane.

\emph{The finite covering.}
Let $\pi:T'\to T$ be the finite isogeny above, with origins
chosen so that the translation is absorbed. Let $\nu$ be a positive
integer annihilating the kernel of $\pi$. Multiplication by $\nu$ on $T'$ descends to a map
$\rho:T\to T'$ with $\pi\rho=[\nu]_T$. On each normalized block
adjoin $\nu$th roots of the coordinate ratios, and do the same
on the scale factor. The identity
\[
        \frac{z_j}{z_k}=\frac{s_J}{s_{J'}}\,\frac{v_j}{v_k}
                \qquad(j\in J,\ k\in J')
\]
gives roots of all the original ratios. In the ambient projective
torus they lie over the translated image of $T$ under the power
map. Its inverse image is a disjoint union of translates of $T$.
On each translate, choosing an origin over the chosen origin of
the image identifies the power map with $[\nu]_T$. Composing with
$\rho$ gives a lift to $T'$. The translates of this lift by
$\ker\pi$ cover every sheet of the original isogeny. Taking
their disjoint union gives a finite \'etale surjection, since
both covers are finite \'etale over the same base stratum.

Restoring the free torus factor, we have obtained a finite
\'etale cover of each stratum by a disjoint union of products
of tori, open Fermat hypersurfaces and the varieties
\begin{equation}\label{eq:sparse:root-model}
 Z_{\gamma,\nu,\tau}=\left\{[w_j]: w_j\ne0,\quad
 \sum_jw_j^\nu=0,\quad\prod_jw_j^{\nu\gamma_j}=C_\gamma\tau\right\},
\end{equation}
where $\tau=\tau_\gamma$ and the indices run over the block,
including the extra zero exponent in the sum-one case.
In that case a root of the extra coordinate $-1$ can be
fixed once and for all by projective scaling. In particular
the extra coordinate imposes no additional equation on the
other ratios. The nonzero entries of $\gamma$ still have
greatest common divisor one, as required in
\cite[\S21.1]{ZhengDwork}.

\emph{Projective cohomology.}
Compactify each covering stratum by a product of projective
lines, projective Fermat hypersurfaces and the smooth projective
models of \eqref{eq:sparse:root-model} in
\cite[Proposition~21.1]{ZhengDwork}. Denote by \(P_S\) the
projective product for a stratum \(S\) and by \(U_S\) its open
finite cover. At the parameters in the statement all these root
models can be taken on their smooth parameter loci, since each
relation parameter is nonconstant. The closure of the graph of
\(U_S\to S\) in \(P_S\times Y\) restricts over \(S\) to the
original graph, which is closed there by finiteness. Write \(H_j^{\mathrm{BM}}\) for Borel--Moore homology and
\(W_\bullet\) for its weight filtration. The action of the
graph closure, restricted to \(S\), is the composite
\[
 H_j(P_S,\mathbb Q)\longrightarrow
 W_{-j}H_j^{\mathrm{BM}}(U_S,\mathbb Q)\longrightarrow
 W_{-j}H_j^{\mathrm{BM}}(S,\mathbb Q).
\]
The first arrow is surjective by the lowest-weight part of
localization for the projective compactification. Surjectivity
of the second follows from finite transfer and strictness of weights
\cite[Theorem~8.2.4 and Corollary~8.2.5]{DeligneHodgeIII}.
Filter \(Y\) first by closed unions of orbits and then on each
orbit by the number of vanishing block sums. Successive
localization and strictness express \(H_j(Y,\mathbb Q)\)
as an algebraic quotient of \(\bigoplus_S H_j(P_S,\mathbb Q)\).
The graph closure lifts the restriction of a weight
\(-j\) class at each step, and the difference comes from the
closed complement in the same weight. For a possibly singular stratum closure
\(\overline S\) the action is defined by pulling the
Poincar\'e dual class from \(P_S\), capping with the graph class
and pushing properly to \(\overline S\). The final target is
pure because \(Y\) is smooth projective.

By \cite[Proposition~21.1]{ZhengDwork}, the cohomology of the
projective root models is generated via correspondences by Fermat motives and geometric
hypergeometric summands at roots of \(\tau_\gamma\), with Tate
twists and constant Fermat factors. A common power change of each
\(u_g\) labels the finitely many roots and makes their arguments
constants times nonzero integral powers of the new parameters.
The joint statement \cite[Theorem~22.1]{ZhengDwork} applies to
the full rational Galois orbits of the coefficient characters
and gives the rational Hodge conjecture on products of the
projective sources. For the constant Fermat factors this step
uses the CM theorem \cite[Theorem~I]{vHS}. The joint theorem also treats
parameter inversion and coincident spectra. Finite power base
change preserves the very general quantifier.

The external products of these correspondences give a surjection
on the homology of any product of the Cayley hypersurfaces.
Semisimplicity of polarizable rational
Hodge structures lifts any Hodge class to a Hodge class of the
source products, expressed in homology with the corresponding
Tate twists. A cycle representing the lift pushes forward to
the given class. Applying the Cayley retractions proves the
assertion for complete intersections. There are only countably
many products with repetitions, so the exceptional sets can
be excluded at once.
\end{proof}

\begin{cor}[A bound on the number of terms]\label{cor:sparse:terms}
In \(\PP^a\) the theorem applies to a fixed support of at
most \(a+2\) monomials admitting a smooth hypersurface. It also
applies to fixed supports admitting a smooth positive-dimensional
complete intersection of \(r\) equations of degrees at least two
with at most \(a+r+1\) monomials in total. These hypersurfaces
and complete intersections can be used in the same products
at jointly very general coefficients.
\end{cor}

\begin{proof}
For a hypersurface of degree \(n\ge3\), smoothness at
each coordinate vertex forces either \(x_i^n\) or a monomial of
the form \(x_i^{n-1}x_j\) with \(j\ne i\). Choosing one per vertex
gives distinct monomials whose exponent matrix is strictly
row-diagonally dominant because \(n-1>1\). They are affinely
independent, so there is at most one relation when the support
has at most \(a+2\) terms. Hyperplanes and smooth quadrics
have Tate cohomology.

For the complete intersection, if the lattice spanned by
differences of exponents within the equations had rank less
than \(a\), a nontrivial diagonal one-parameter subgroup of
\(\operatorname{PGL}_{a+1}\) would preserve each equation up to
scalar. That group would lie in the projective stabilizer of
the complete intersection. In characteristic zero the stabilizer
is finite by \cite[Theorem~3.1]{BenoistCI}, with the single
quadric treated separately by its Tate cohomology. Therefore
the rank of \(\Lambda_I\) is \(|I|-r-a\), which is at most one
under the given term count.
\end{proof}

\begin{exmp}[Two independent relations on a quartic fourfold]
Consider
\[
 \sum_{i=0}^{5}x_i^4+\lambda x_0^2x_1x_2+\mu x_3^2x_4x_5=0
 \qquad\text{in }\PP^5 .
\]
There are eight monomials, one more than the bound in
Corollary~\ref{cor:sparse:terms}. In each group of three pure
powers and the corresponding mixed term the relation is
$(2,1,1,-4)$. Its normalization gives
$\tau_1=64/\lambda^4$ and $\tau_2=64/\mu^4$ for the two groups.
Rescaling the six coordinates normalizes the pure coefficients
to one, with only fourth roots of unity left to choose. Smoothness
holds on a nonempty open set by the Fermat member.
Theorem~\ref{thm:sparse} therefore gives the Hodge conjecture
for all powers at a jointly very general pair $(\lambda,\mu)$. It
also applies on the diagonal $\lambda=\mu$ at a very general
value, since both parameters then equal $64/\lambda^4$.
\end{exmp}

\section{Clifford multiplication and geometric support}
\label{dwse:o:summary}

For the Dwork pencil $X_{n,\psi}$ in \eqref{intro:dwork}, a
character of the diagonal group $G_n$ is given by a tuple $b=(b_i)\in(\Z/n)^n$
with $\sum b_i=0$, modulo common translation. Write $V_b$ for
its summand in primitive middle cohomology over
$\Q(\zeta_n)$.

In degree eight take $b=(0,0,0,0,1,1,7,7)$, abbreviated
to $00001177$. Then $V_b$ has rank five. At the two real
places of $\Q(\sqrt2)=\Q(\zeta_8)^+$ its first Hodge indices, centred
at three, are
\[
             (-2,-1,0,1,2),\qquad (-1,0,0,0,1).
\]
At each embedding the \emph{width} is the largest first
Hodge index minus the smallest. For $\bigwedge^2V_b$ the
extreme first indices, centred at six, are $-3,3$ at the
first place and $-1,1$ at the second. Its widths are
therefore six and two.
The tensor product over $\Q(\zeta_8)$ of this square with
its conjugate under $\zeta_8\mapsto\zeta_8^3$ therefore
has level eight. Taking the maximum width separately
on each factor would give twelve.

To retain both widths under tensor product we pass to the
rank-four spin representation. For the octic the modification
point $u$ of Section~\ref{octic:plane-modification} and the
parameter $\tau$ of the pencil in Section~\ref{octic:line-modification}
are related to the Dwork parameter by
\[
             1-u^2=\psi^{-8},\qquad \tau=-\frac{1+u}{1-u}.
\]
We work away from $u=0,\pm1,\infty$. The two choices of $u$
give reciprocal values of $\tau$. A flag of a line in a
plane gives the Clifford multiplication of
Theorem~\ref{dwse:o:ho:spin}. Its two projections realize
the spin and vector representations of $\mathrm{Spin}_5$.
For the octic we obtain a split inclusion
\[
        \bigl(\bigwedge\nolimits^2 V_b\bigr)(6)
                  \longrightarrow \End U(\tau).
\]
In the proof of Theorem~\ref{dwse:o:ax25:osquare} we compute
the widths of the weight-three variation $U(\tau)$ as three
and one. The fibres of its pencil are products of curves.
Their Hodge indices give the support bound on products at
both places simultaneously.

We use the comparisons for partial flags, the joint monodromy
theorem and the geometric Clausen comparison of
\cite[\S\S6, 19--20]{ZhengDwork}. The ordinary Hodge conjecture
for octic powers follows from \cite[Corollary~22.2]{ZhengDwork},
which uses the CM theorem \cite{vHS} on the constant factors.
We specify its uses in Section~\ref{dwse:o:ax25:octic}.
For the generalized Hodge conjecture through degree six,
including the $G_n$-invariant summands and the toroidal mirrors
of arbitrary degree, see \cite[Theorems~C and~24.1]{ZhengDwork}. We extend this assertion to
degrees seven and eight in Corollary~\ref{dwse:o:hp25:eight}.

\subsection{Skew duality and two open flag orbits}
Consider the involution $s\mapsto -s$ of a projective line.
Take bundles $\mathcal E$ of rank four equipped with a perfect pairing
$\mathcal E_s\times\mathcal E_{-s}\to\mathcal O$, skew under interchange
of the arguments and pullback by this involution. We denote the pairing
by $\omega$ and its determinant on exterior squares by the same
symbol. On a symplectic fibre we also write $\omega(v\wedge w)$
for $\omega(v,w)$. We give the fibre at $1$ a
complete ordinary flag and the fibre at $\infty$ an isotropic flag
$e\subset L$. For a frame $(e,f)$ of $L$ compatible with this flag, record
the characters of the two changes $e\mapsto l e$, $f\mapsto m f\bmod e$.
For the ordinary flag $F_1\subset F_2\subset F_3$ choose
frames of $F_1$, $\bigwedge^2 F_2$ and the annihilator
of $F_3$ in the opposite fibre.
Denote these scalings by $\alpha,\delta,\beta$, respectively.

For $\theta,\phi,\xi,\upsilon\in\Q/\Z$ the two lists of
exponents in the plane calculation must be disjoint, i.e.
\begin{equation}\label{dwse:o:ho:disjoint}
 \{0,\pm\xi,\pm\upsilon\}\cap
       \{1/2,\pm\theta,\pm\phi\}=\varnothing .
\end{equation}
For the calculation with stabilizers we impose the additional
condition
\begin{equation}\label{dwse:o:reg}
 i\theta+j\phi+k\xi+h\upsilon\notin\Z
\quad (|i|,|j|,|k|,|h|\le 4,\ (i,j)\ne(0,0))
\end{equation}
for integer coefficients. In the proof of
Theorem~\ref{dwse:o:ho:spin} we remove this condition by
varying the characters. In particular it need not hold for
the octic character above.

With the inverse-pullback convention of
Section~\ref{sec:parabolic-det}, the character on $V_b$ is
$(\eta_i)\mapsto\prod_i\eta_i^{b_i}$.
For a unit $h$ modulo $N$ we label the coefficient embedding
by $\iota_h(\zeta_N)=\exp(-2\pi i h/N)$. Thus the eigenvalue
of $g^*$ on $[f]^a$ at $\iota_h$ is $\exp(2\pi iha)$
for the deck transformation $g(y)=\zeta_N y$ on $y^N=f$.
We use the rank-one Kummer local system on the frame torus
\begin{equation}\label{dwse:o:weight}
 [lm]^\theta [m/l]^\phi [\alpha/\beta]^\xi
                  [\alpha\beta/\delta]^\upsilon .
\end{equation}
This system is trivialized at the identity, with its multiplicative
structure. The functions we give below realize its descent with trivial
action of the simultaneous central sign. This choice matters also when a
trivialization involves a square root.

\subsubsection{The underlying bundles}
By splitting on the projective line the degrees are $(a,b,-b,-a)$
with $a\ge b\ge0$. There is an orthogonal splitting into hyperbolic pairs
of opposite nonzero degrees and a constant symplectic bundle. The
maximal positive term is isotropic and paired perfectly with the last
graded term. A splitting of the latter can be made isotropic by subtracting
half its pairing into the first term. Split off this pair and repeat.
In frames we describe independent maps to the two fibres as maps at
$1,-1$ related by inverse transpose and a symplectic map at infinity.

We shall only need splittings with $a+b\le2$. An elementary
modification at $u$ allows a simple pole with residue in a
specified subspace. Skew duality then prescribes the dual
lattice at $-u$.
A pole in a line $v$ on a trivial bundle gives the splitting
$(1,0,0,-1)$, since $v$ is contained in its annihilator. A simple pole in
a plane $H$ gives the trivial bundle if $H$ is symplectic and splitting
$(1,1,-1,-1)$ if it is isotropic. Two poles of elementary length one can
also give a double pole along a jet $v+\epsilon w$, defined modulo $v$ in
the second entry. In this case $h^0(\mathcal E(-1))$ is even. To check
this, a section vanishing at infinity before imposing the shrinkage must be
\[
 c\left(\frac{v}{(s-u)^2}+\frac{w}{s-u}\right)+d\frac v{s-u}.
\]
Pair this section with $v-(s+u)w$ to order two at $-u$. The constant
term first kills $c$ if $\omega(v,w)\ne0$, and the linear term then kills
$d$. Both conditions vanish if $\omega(v,w)=0$. Thus $a+b=h^0(\mathcal E(-1))$ is even after two
successive line modifications at the same point.

The trivial splitting and $(1,0,0,-1)$ are each open with fixed
duality. For the latter the only possible $H^1$ in the infinitesimal
automorphism calculation comes from $\mathcal O(-2)$.
The skew-duality condition on this block selects even Laurent
coefficients in the two-chart calculation, whereas the \v{C}ech
generator $s^{-1}$ is odd. Since taking invariants is exact, the invariant part of this
$H^1$ vanishes. We call the trivial type \emph{even} and the
type $(1,0,0,-1)$ \emph{odd}.

\subsubsection{Even flags}
On the trivial bundle let the ordinary flag be $(v,P,w^\perp)$.
Here $v\subset P$, $w\subset P^\perp$. Suppose first $P$ symplectic.
If $L$ projects isomorphically to $P$, it is the graph of an
anti-isometry to $P^\perp$. The two lines $v,w$ and the line $e$
then give three lines on the same symplectic plane. Pairwise
distinctness gives a single open orbit with stabilizer $\{\pm1\}$
by the action of $\operatorname{SL}_2$ on ordered triples.
Otherwise a torus fixing the at most two lines acts with exponents
$(1,-1)$ or $(-1,1)$ on the isotropic flag at infinity.
If $L$ is not such a graph it is the sum of two lines, one in
each factor. Using in each factor a torus that also preserves $v$ or $w$,
we obtain the simultaneous scalar on these two lines, with
weights $(1,1)$.

When $P$ is Lagrangian, split the two Lagrangians $P,L$ with respect
to a symplectic basis, respecting $e$. In detail, the stabilizer of
$P$ has unipotent radical the symmetric shears from $P^*$ to $P$.
It puts $L$ in the form $(P\cap L)\oplus (P\cap L)^0$,
where the second term is in $P^*$. When the intersection is a
line, the remaining shears can arrange that $e$ lies in one of
these two terms. The scalar torus on $P$ preserves both $v,w$ and
has weights of absolute value one on both graded lines at infinity.
Each of these tori is nontrivial for \eqref{dwse:o:weight} by \eqref{dwse:o:reg}.
On the open orbit write $v,P,w$ also for the ordinary frames,
so that $P$ now denotes a Pl\"ucker vector. The functions
\[
 J=\frac{\omega(P,e\wedge f)}{\omega(P)}, \qquad
 Y=\frac{\omega(v\wedge w,e\wedge f)}{2\omega(v,e)\omega(w,e)}
\]
are units of weights $lm,m/l$. The other two units are
\[
 L_0=\frac{\omega(v,e)}{\omega(w,e)},\qquad
 M_0=\frac{\omega(v\wedge w,e\wedge f)}{2\omega(P,e\wedge f)} .
\]
Their weights are $\alpha/\beta$ and $\alpha\beta/\delta$.
Thus the system on the even orbit is $\mathcal L=[J]^\theta[Y]^\phi[L_0]^\xi[M_0]^\upsilon$.
Condition \eqref{dwse:o:reg} suffices since every ordinary line
exponent in the chosen stabilizers has absolute value at most one
and the wedge exponent has absolute value at most two.

On either splitting $(2,0,0,-2)$ or $(1,1,-1,-1)$ the unipotent
radicals of the degree parabolics at $1$ and $\infty$ can be applied
independently. In the first case the two middle entries of the
last column are quadratic polynomials with values at $\pm1$ and
leading coefficient free. Once they are prescribed, the central
correction has arbitrary even part of degree at most four.
In the second case the free block is $Q(s)$ of degree at most two
with $Q(s)=Q(-s)^t$ in dual coordinates. Its value at $1$ and its
symmetric leading coefficient are independent. Thus both flags can
be made graded simultaneously by parabolic elimination. The torus
scaling the positive degree summand and its dual inversely acts with
weight pair either $(\pm1,0)$, $(0,\pm1)$ or $(\pm1,\pm1)$, as required.

\subsubsection{Odd flags}
Write the graded spaces as $V_+,U_0,V_-$, of dimensions $1,2,1$ in descending
degree, with $U_0$ symplectic. The Levi acts as $(k,T,k^{-1})$ with
$T\in\operatorname{SL}(U_0)$. The lifts of the last column to the middle
are linear polynomials $R(s)$ in an affine frame. Its two values
at $1,-1$ are independent. The middle-to-first entries are determined
by the value at the opposite point and the central correction has free
even part of degree at most two, by the skew pairing. Thus at $1$
we have the full unipotent radical for block sizes $1,2,1$,
and the central entry at infinity is independently adjustable.

Make the ordinary flag graded. It gives an ordering of the three blocks
and a line $D$ in $U_0$. The Levi then preserves $D$.
The open relative position is $V_-,U_0,U_0,V_+$. In every other relative position the stabilizer
also allows a nonzero vector subspace of translations of the last
column into the middle at infinity. A middle entry preceding
$V_-$ allows a last-to-middle shear at $1$. A middle entry following
$V_+$ allows a middle-to-first shear there. At least one occurs, and
the two shears give the two independent inputs to
$(R(1)-R(-1))/2$.

First let the flag at infinity satisfy $e\not\perp V_+$.
Normalize its last component to one. The data after the central shear
are a line $\bar F$ in $U_0$, the projection of $L\cap V_+^\perp$,
and a vector $R$ equal to the graded last lift minus the normalized
$e$, modulo $V_+$. The coefficient on $V_+$ of the lift of $\bar F$
is forced by isotropy. On the open orbit the relative position
is $V_-,U_0,U_0,V_+$, the lines $D$ and $\bar F$ differ, and
$R$ lies on neither line. Transitivity and stabilizer
$\{\pm1\}$ follow by first matching the two lines and then the
two nonzero coordinates of $R$ by $k$ and the remaining torus.
For any other relative position, when the lines differ, a translation can set
one of those two coordinates to zero. If they agree choose a
complement through $R$ when needed. Thus in all remaining cases we
can preserve the data by a torus for which $T$ acts on $\bar F$
by $t$ and $k=t$ or $t^{-1}$, with the sign chosen so that
$kTR=R$. The exponents on the graded lines of the flag have absolute
value one.

When $e\perp V_+$ but $L\not\subset V_+^\perp$, the same description
holds with $e=L\cap V_+^\perp$ and $R$ taken modulo $\bar F$.
Again we can preserve this coset with $k=t^{\pm1}$ and $T$ as above.
Finally $L\subset V_+^\perp$ implies $L=V_+ + \bar F$. Choose $k=t$
so the whole plane scales. This proves the nontriviality assertion
at every boundary point of the odd type as well.

On the odd open orbit write $F=f\bmod e$ using the unique representative
perpendicular to $V_+$, projected to $U_0$. Take $R$ without normalizing
the length of $e$, so it scales with $e$. The two functions are
\[
 J_1=\omega(F,R),\qquad
 Y_1=\frac{\omega(D,F)}{2\omega(D,R)} .
\]
The ratio is independent of the chosen vector on $D$. The splitting
making the open relative position graded is unique modulo the Levi and a
central shear at infinity, so both functions are well defined,
with weights $lm,m/l$.

For the remaining functions use the frame of the negative quotient
$V_-$ at infinity given by $e$, transported to both $1,-1$ using the
fixed coordinates of $\mathcal O(-1)$. Write $d_+,d_-$ for the
negative coordinates of $v,w$ there. Normalize the vector $D$ by
taking the $V_-\otimes U_0$ component of the framed plane at $1$,
using this same trivialization. Thus under the changes of frames
$d_+,d_-,D$ scale by $\alpha/l,\beta/l,\delta/l$, respectively.
Put
\[
 L_1=d_+/d_-,\qquad
 M_1=\frac{d_+d_- J_1}{\omega(D,R)Y_1}.
\]
These are again units and have exactly the two required weights.
In particular the factor $d_+d_-$ has weight $l^{-2}$ at
infinity, which the ratio $J_1/Y_1$ cancels.

\subsection{A plane modification}\label{octic:plane-modification}
Take a four-dimensional symplectic space $A\oplus B$ with symplectic bases
$a,c$ and $b,d$. Use the isotropic flag
\[
 e=c+d,\quad L=\langle e,f\rangle,\qquad f=a-b+c-d
\]
at infinity, and the ordinary flag $F=(a,A,b^\perp)$ at $1$.
We now compute the four units after a plane modification at
$u\notin\{0,\infty,\pm1\}$. In the Kummer local systems we suppress
nonzero scalar factors, which amount to choices of roots at
a fixed parameter.
A symplectic plane $H$ with symplectic projector $P_H$ determines the
matrix $1+((s-u)/(s+u)-1)P_H$. It preserves the pairing between
opposite arguments, as $(s-u)/(s+u)$ inverts under the involution.
At $s=1$ it is $g=1+(\varrho-1)P_H$ with $\varrho=(1-u)/(1+u)$.
We evaluate $J,Y$ at
\[
 (ga,gA,(g^{-1}b)^\perp).
\]
Here $g$ is self-adjoint in the symplectic pairing. Write its block matrix
\[
 g=\begin{pmatrix} \gamma I & N_0\\ \operatorname{adj}N_0&(1+\varrho-\gamma) I\end{pmatrix},
 \qquad N_0=\begin{pmatrix} p&q\\h&k\end{pmatrix},\qquad
 pk-qh=\gamma(1+\varrho-\gamma)-\varrho .
\]
This describes a dense open in the Grassmannian, since the characteristic
relation $(g-1)(g-\varrho)=0$ and the trace fix the multiplicities and the two
eigenspaces are symplectically orthogonal. Set
\[
 S=(1+\varrho)\gamma-\varrho,\quad D=\gamma+k,\quad E=\gamma-p,\quad P=DE,\quad L'=D+E,\quad Z=2\gamma-h .
\]
Then
\[
 SJ=-P+qZ=S+\gamma(2q-L'),\qquad 2PY=2P-ZL' .
\]
We have $\omega(ga,gc)=\gamma^2+\det N_0=S$. The evaluations on $e,f$ of
$ga$, $gc$ and $\varrho g^{-1}b$ are $(D,\gamma-k-h)$, $(-q,q-E)$ and
$(E,-p+h-\gamma)$, respectively. Their determinants give both identities.

Write $M(v)=(1+v)^2/(4v)$, $D_0(v)=-(1-v)^2/(4v)$.
Set $l=D/E$, $m=PY/(SJ)$ and $\lambda=(1+\varrho)^2/(4\varrho)$.
Then
\[
 \frac{S}{\gamma^2}=\frac{M(l)M(m)}{D_0(J)D_0(Y)},\qquad
 \left(1-\frac{2\varrho}{(1+\varrho)\gamma}\right)^2
    =1-\frac{M(l)M(m)}{\lambda D_0(J)D_0(Y)}.                 \tag{P}
\]
To see this, eliminate $q,L'$ by
\[
 ZL'=2P(1-Y),\quad Zq=P+SJ,\quad
 ZS(J-1)=2\gamma(SJ+PY).
\]
Thus $L'^2/P=4M(l)$ gives the first identity. Conversely
$\gamma$ is recovered from the signed square root, then the last equation
determines $Z$, then $P=mSJ/Y$ and the remaining quantities follow
by rational operations, including $D/E=l$.
In particular the plane model is birational, with its four characters,
to (P).

Let $t=\lambda^{-1}=1-u^2$ and set
$t_1=1/M(l)$, $t_2=1/M(m)$, $t_3=D_0(J)$, $t_4=D_0(Y)$ and
$t_5=t/(t_1t_2t_3t_4)$. We adjoin independent square roots
of $1-t_i$ for $i=1,2,5$, and over $t_3,t_4$ take dihedral
covers with rotation characters prescribed on $J,Y$.
This gives two dihedral and three quadratic covers over a
single multiplicative fibre.

The other two units are $L_0=\varrho l$ and $M_0=m/\varrho$ up to
constants.
$\omega(ga\wedge g^{-1}b,e\wedge f)=2DEY/\varrho$, so these are
the units attached to the chosen frames.

Pair $t_1,t_3$ and write $T=t_1t_3$, $z=(l-1)/(l+1)$. Then
$((1-J)z)^2=(1-J)^2+4TJ$. Defining $1-J-2c=(1-J)z$
gives $c(1-J-c)=-TJ$. Thus with $y_1=c,y_2=T/c$,
\[
   J=\frac{1-y_1}{1-y_2},\qquad l=-J y_2/y_1.
\]
The same substitution for $m,Y$ gives $y_3,y_4$. Put $y_5=t_5$.
The plane space is birational to the double cover $\widetilde F$
of the multiplicative fibre
\begin{equation}\label{dwse:o:ho:fibre}
 y_i\in\Gm\setminus\{1\},\qquad \prod_{i=1}^5 y_i=1-u^2,
\end{equation}
adjoining $\sqrt{1-y_5}$. On the negative eigenspace the
coefficient is given downstairs by
\begin{equation}\label{dwse:o:ho:word}
 \prod_{i=1}^5[y_i]^{r_i}[1-y_i]^{s_i-r_i},
 \quad r=(-\xi,\xi,-\upsilon,\upsilon,0),\quad
 s=(\theta,-\theta,\phi,-\phi,1/2).
\end{equation}
We write $V$ for its degree-four cohomology, with the pairing
on the double cover.

\begin{lem}\label{dwse:o:ho:plane}
Under \eqref{dwse:o:ho:disjoint} the cohomology in
\eqref{dwse:o:ho:word} is clean of rank five in degree four and zero
elsewhere. It has an algebraic projector for finite characters.
In an open box of real parameters containing
$(\theta,\phi,\xi,\upsilon)=(3/8,-2/8,1/8,0)$, at rational
points the connected geometric monodromy of $V$ is $\SO_5$
and its Hodge numbers at $\iota_1$ are $(1,1,1,1,1)$.
\end{lem}
\begin{proof}
Compactify the product torus by the coordinate orthant fan
in $\sum\nu_i=0$ with a compatible pulling triangulation.
The rays $e_i-e_j$ are the edges of bipartite graphs directed
from positive to negative coordinates. Any independent set is
a forest and extends to a lattice basis. The fan is projective,
by successive small perturbations of the support function
$\sum|\nu_i|$ at the ordered rays. On each proper orbit the
coordinates of order zero vary independently and the divisors
$y_i=1$ meet normally. In the torus $u\ne0$ excludes the fivefold
intersection. The exponent along a ray is $r_i-s_j$. All the
boundary monodromies are therefore nontrivial. Affineness and
duality give concentration, and inclusion-exclusion gives five.
Adjoin simultaneous roots of $y_i,1-y_i$ of common order.
The finite normalization is smooth since in regular toric charts
one first takes independent roots of toric parameters, then of
the transverse remaining divisors, up to units. The given character
on this model has no boundary stalks. Simultaneously exchanging
$1,2$ and $3,4$ identifies opposite characters.

For the open box choose lifts of the $r_i$ close to those displayed
and lifts of the $s_j$ strictly between $\max r_i-1$ and $\min r_i$.
Then $s_i-r_i\in(-1,0)$ and $r_i-s_j>0$. The product in
\eqref{dwse:o:ho:word}, interpreted as a multivalued function with these
exponents, times the relative logarithmic volume form, gives a
nonzero top form on the smooth cover in the selected or inverse
character. The poles along interior branch divisors have
order less than one and the logarithmic poles at the toric
boundary are reduced by a strictly positive order. The inverse
character is isomorphic by permutation.

The ordered comparison for the multiplicative fibre is
\cite[\S\S13, 19]{ZhengDwork}. The local spectra, up to a simultaneous
sign convention, are the two lists $r,s$, with a reflection at the
third point. By shrinking the box we keep the two disjoint spectra
in disjoint arcs, each of length less than $4/5$. Finite monodromy
is excluded by the Beukers--Heckman interlacing criterion for
simple spectra, and by the companion-matrix Jordan block if either
list has a multiple entry. The irreducible system is self-dual and
primitive. An imprimitive system of prime rank five has a
decomposition into five lines, permuted transitively by the two
monodromy matrices with spectra $r$ and $s$. Their quotient is
a reflection, whose permutation of the lines is trivial or a
transposition. In the first case the two permutations coincide
and are five-cycles. In the second, transitivity forces one of
them to be a five-cycle. If the transposition connects two
cycles of the other permutation, it joins them into one cycle,
and otherwise transitivity already requires a five-cycle.
A monomial five-cycle has five equally spaced eigenvalues.
Neither spectral arc in the box can contain such a list.
Thus the connected group is $\SO_5$ by \cite[Thm.~6.5]{BH}.
The Hodge indices cannot have a gap, by Griffiths transversality
and irreducibility on every finite cover. Both extreme indices
occur by the top form and duality, proving the assertion.
\end{proof}
\subsection{Plane and line modifications and the identity \texorpdfstring{$A'A=-2$}{A'A = -2}}
Keep $u\notin\{0,\pm1,\infty\}$ fixed and assume
\eqref{dwse:o:reg}. In the original rational frame a modification
at $u$ leaves the flags unchanged. Starting with a fixed point
of the even open orbit, let $\mathcal G_u$ be the space of
plane modifications whose endpoint lies in the even open orbit, and $\mathcal Z_u$
the space of chains of two successive line modifications with the same
endpoint condition. Use the character on the endpoint, denoted by
$\mathcal L_{\mathcal G_u},\mathcal L_{\mathcal Z_u}$. We similarly write $B_u$ for the open part
of the first $\mathbb P^3$ for which the intermediate bundle
with flags lies in the odd open orbit. Its coefficient system is
$\mathcal B_u=[J_1]^\theta[Y_1]^\phi[L_1]^\xi[M_1]^\upsilon$. A bar on a coefficient system
will mean the inverse character. We use $H_!$ for the image of
$H_c\to H$.

\begin{prop}\label{dwse:o:pr:chain}
The systems on $\mathcal G_u$ and $B_u$ are clean in the respective Grassmannian
and projective space. There are algebraic maps
\[
 H_!^4(\mathcal G_u,\mathcal L_{\mathcal G_u})(-1)
 \ \xrightarrow{\ A\ }\
 H_!^3(B_u,\mathcal B_u)\otimes
 H_!^3(B_{-u},\overline{\mathcal B}_{-u})
 \ \xrightarrow{\ A'\ }\
 H_!^4(\mathcal G_u,\mathcal L_{\mathcal G_u})(-1)
\]
with $A'A=-2$. In identifying the middle term we allow a constant
one-dimensional coefficient, trivialized by a choice of roots of nonzero
constants.
\end{prop}

\begin{proof}
The clean-extension argument follows the open-orbit method
of Yun \cite{Yun} and the construction of rigid Hecke eigensheaves
used for generalized Kuga--Satake lifts by Patrikis \cite{PatII}. Use flags with frames of the five
specified lines, so scaling acts by a torus. On these frames the
rank-one Kummer local systems transform by \eqref{dwse:o:weight}. On a point admitting a
one-parameter stabilizer on the unframed data with nontrivial restriction
of \eqref{dwse:o:weight}, every complex with that equivariance has zero stalk.
Pullback under this one-parameter group must be constant by
the isomorphisms from the stabilizer, and at the same time is the
stalk times the nontrivial rank-one local system. Apply this to both
extensions of the system from the open orbit. The orbit calculations
give equality of extension by zero and derived direct image at all
the bundle types needed above.

On the stack of bundles with pairing and flags this argument
can be made in smooth charts. Since the splitting degrees are
bounded, one obtains such charts by framing global sections
after a sufficiently positive twist, using the open in the Quot scheme
with locally free quotient, no higher cohomology and the chosen basis
on sections, and adjoining the perfect pairing and the flags.
The changes of frame are smooth. Both extensions pull back under
smooth maps by smooth base change. The spaces of modifications over
either endpoint are Grassmannian bundles, or towers thereof, since the
reverse operation is the same modification at the opposite point. Thus
the maps to the endpoint are smooth and proper before open restrictions.
First restrict to the open \emph{unframed} source orbit, then use
its smooth atlas from a point (its stabilizer is $\{\pm1\}$).
The endpoint map is still smooth. Pull back the full graded frame
torus from the endpoint. Since these framed lines are
unchanged by modification, this gives the fixed-source space times
the five-dimensional torus. Smooth base change applies to this
product. The system there is the external product of the fixed-frame
system and \eqref{dwse:o:weight}, so the external product identity for both
extensions gives cleanness on a fixed frame. This proves cleanness for $\mathcal G_u$,
$\mathcal Z_u$ and $B_u$. We may take the open bound $h^0(\mathcal E(-1))\le2$
for the terminal even objects and the bound one at the middle object.

The proper direct image of the endpoint extension under
the second modification retains the prescribed equivariance.
By the odd stabilizer calculation it has zero stalks outside
$B_u$ on the first projective space, and zero costalks
there by duality. Hence proper base change computes ordinary
cohomology by restriction to the locus where the intermediate
flag lies in the odd open orbit, and compactly supported
cohomology by extension from that locus. Both identifications
are compatible with $H_c\to H$.

Over this locus the space of chains is
$B_u\times B_{-u}$. Use the first step and the reverse of the second
step, normalizing the two even endpoints to the fixed even object.
Conversely identify the two open odd objects, where the only ambiguity
$\{\pm1\}$ acts trivially on lines. The two ratios of the endpoint
functions to the middle functions are then computed on the separate
steps. For example $J_{\rm end}/J_{\rm start}$ is the product of
$J_{\rm mid}/J_{\rm start}$ and the inverse of $J_{\rm mid}/J_{\rm end}$,
where the middle function is $J_1$. The ratios are independent of frames.
This proves the character assertion also for the covers, since we use
Kummer local systems of the functions themselves. The open $B_u$ is affine
by the explicit nonvanishing conditions below. Cleanness, affine
vanishing and duality concentrate its cohomology in degree three.

In the full tower over the first projective space, the locus where the
total modification has only a simple pole is a smooth divisor. Over a
line $v$ the second line must lie in the rank-three quotient of the
original fibre by $v$, inside the modified fibre. The quotient of the
modified fibre by this rank-three subspace is the line $v$ tensored
with the fixed tangent at $u$. Over the even open orbit
the divisor is the flag bundle
\[
 \mathcal G_u\xleftarrow{\ p\ }I=\{(v,H): v\subset H\}
    \xrightarrow{\ i\ } \mathcal Z_u.
\]
The two endpoint systems agree on it. Its normal bundle is
$\operatorname{Hom}(H/v,v)$ times the fixed tangent, hence has degree
$-2$ on the fibres of $p$. On the whole of $\mathcal Z_u$ take $A=i_*p^*$,
$A'=p_*i^*$, using the preceding identification with the
cohomology of $B_u\times B_{-u}$. Properness
and the self-intersection formula give $p_*c_1(N_i)p^*=-2$.
Here the self-intersection is taken on the complete fibres of
$p$, before restricting the intermediate flag to the open orbit.

To realize these maps on smooth projective varieties, extend
the finite Kummer covers by normalization and take equivariant
resolutions. In the chosen character the map from compact to
ordinary cohomology is an isomorphism by cleanness. Extension
with compact supports therefore embeds this space into the
cohomology of the resolution, with restriction as a left inverse.
Close the incidence on the finite covers, apply the character
idempotents and divide by the degrees of the auxiliary covers.
By base change the action on a class extended by zero, followed
by restriction, depends only on the cycle in the product of the
two opens. There the incidence is closed by properness of both
projections of $I$ in the full tower.

For $A$ first use the full tower on the output and then restrict.
For $A'$ extend the compactly supported class from
$B_u\times B_{-u}$ into the full tower. Equivalently use
the correspondence cut out by $I$ over this open. Its
support is closed relative to the product of the opens, and its closure
gives the maps after the indicated extension and restriction.
This proves the composition formula on clean cohomology.
In Theorem~\ref{dwse:o:ho:spin} we shall also determine the
contribution of the boundary on the projective models.
\end{proof}
\subsection{Line modifications}\label{octic:line-modification}
Keep the frames of the plane calculation. Write $a_0=(1+u)/2$,
$b_0=(1-u)/2$. The open line can be normalized as
\[
 v=p a+h c+q b+k d,\qquad p+q=1 .
\]
This uses $\omega(v,e)=1$, necessary for the odd open orbit.
Let $v_A=p a+h c$ and $U_0=\langle v,e\rangle^\perp$.
The modified bundle has positive frame $v/(s-u)$, constant middle
$U_0$ and negative frame $(s+u)e$. At $1$ the ordinary flag has
open relative position precisely when $hk\ne0$, from the first line at $1$
and its dual first line at $-1$. The line $D$ on $U_0$ is represented
by $v_A$ modulo $v$. The vector $F$ is represented by
$f-(p-q-h+k)e$.

The negative lift with open ordinary flag has middle component at $1$
equal to the projection of $-(1+u)a/h$, and at $-1$ equal to the
projection of $-(u-1)b/k$. The leading coefficient of its linear
polynomial is therefore represented by
\[
 R=-a_0 a/h-b_0 b/k-e\pmod v .
\]
This verifies the sign of the reverse modification. The pairings give
\begin{align*}
 \omega(v_A,F)&=2pq-qh-pk,&\omega(v_A,R)&=a_0-p,\\
 Y_1&=\frac{2pq-qh-pk}{2(a_0-p)},&
 J_1&=a_0\frac{2q+h-k}{h}+b_0\frac{-2p+h-k}{k}.
\end{align*}
Thus the open is affine in $p,h,k$ with $hk(a_0-p)$, $Y_1$, $J_1$
nonzero.

The two new units, up to constants depending only on $u$, are
\[
                 L_1=h/k,\qquad M_1=\frac{hkJ_1}{(a_0-p)Y_1}.
\]
The negative coordinates are proportional to $h,k$, by
pairing with the positive line. The contraction of $a\wedge c$ by
that same pairing is, up to a constant, $p a+h c$.

\subsubsection{A common pencil for both line factors}
Set $P=p/q$, $h=p h'$, $k=q k'$ and put
\[
 R'=\frac{h'}{2-k'},\quad S'=\frac{k'}{2-h'},\quad
 X=PR',\qquad Z=P/S'.
\]
These are birational coordinates since
$h'=2R'(1-S')/(1-R'S')$, $k'=2S'(1-R')/(1-R'S')$.
Substitution gives
\begin{align*}
 J_1&=u+a_0/X-b_0 Z,&
 Y_1&=\frac{(P-X)(Z-P)}{(1+P)(a_0-b_0P)(Z-X)},\\
 h/k&=\frac{X(Z-P)}{P-X},&
 M_1&\sim\frac{XJ_1}{Z-X},
\end{align*}
where $\sim$ denotes equality up to a nonzero scalar. The graph
$J_1=0$ is the graph of a homography fixing the two poles
$-1,a_0/b_0$ of $Y_1$ in $P$. Send those poles to $0,\infty$
by $d(v)=a_0(1+v)/(a_0-b_0v)$ and write
\[
 \tau=-a_0/b_0,\qquad x=d(X),\qquad t x=d(Z),\qquad s x=d(P).
\]
The graph becomes $t=\tau$. In these coordinates the middle character factors as
$\mathcal S\mathcal X\mathcal D$, where
\begin{align}
 \mathcal S &=[s-1]^{\phi-\xi}[t-s]^{\phi+\xi}
                   [s]^{-\phi}[t-1]^{-\phi},\label{dwse:o:ho:s}\\
 \mathcal X &=[x]^\theta[x-1]^{-\theta+\xi}
             [1-xt/\tau]^{-\theta-\xi}[\tau-t]^\theta,\label{dwse:o:ho:x}\\
 \mathcal D &=[(\tau-t)/(t-1)]^\upsilon.\label{dwse:o:ho:d}
\end{align}
Substitution gives $L_1\sim (x-1)(t-s)/((s-1)(1-xt/\tau))$ and
$M_1\sim(\tau-t)/(t-1)$. Here $s$ is a new fibre coordinate.
Let $B(\tau)$ be the threefold over
$t\in\PP^1\setminus\{0,1,\tau,\infty\}$ whose fibre over $t$
is the product of the $s$-line punctured at $\{0,1,t,\infty\}$
and the $x$-line punctured at $\{0,1,\tau/t,\infty\}$.
Write $\mathcal B=\mathcal S\mathcal X\mathcal D$ and
$U(\tau)=H_!^3(B(\tau),\mathcal B)$.

\begin{lem}\label{dwse:o:ho:line}
Under \eqref{dwse:o:ho:disjoint} the space $U(\tau)$ has rank
four and an algebraic projector. These
claims on ranks, including ranks of the compact-to-ordinary maps,
hold also for complex rank-one characters with the corresponding
exclusions.
\end{lem}
\begin{proof}
Each punctured line has clean cohomology of rank two in degree one,
by the four local exponents. On the base we have a rank-four
system in degree two. Before the twist \eqref{dwse:o:ho:d} the local exponents
of the two rank-two systems are
\[
\begin{array}{c|cccc}
 &0&1&\tau&\infty\\\hline
 \mathcal S&0,\xi&\pm\phi&0,0&0,-\xi\\
 \mathcal X&0,-\xi&0,0&\pm\theta&0,\xi
\end{array}
\]
For instance when the punctures $0,t$ meet, the outside exponent
for $\mathcal S$ is zero and putting $s=t v$ on the inside gives
$\xi$. At infinity the finite part has exponent $-\xi$ and the
part with $s/t$ fixed has exponent zero. The other entries follow
by the same rescaling, or inversion $x\mapsto1/x$ with the
new moving point $t/\tau$. In any two-point collision with
sum of exponents integral the repeated eigenvalue has a single
Jordan block. After separating the two pairs by inserting a
rational component, each component has a rank-one system with two
nontrivial punctures and trivial monodromy at the node. Away from
the node the twice punctured spheres have zero cohomology. The
vanishing circle maps injectively to the cohomology, with the
dual vanishing functional surjective, by the gluing sequence. A
single twist about that circle acts by the transvection pairing
with it, as is seen by cutting transverse arcs at the circle.
Equivalently this is the rank-two hypergeometric monodromy formula.

Consequently there are no fixed vectors at $1,\tau$ after twisting.
At $0,\infty$ the dimension of invariants is two, including when
$\xi=0$, since a tensor product of two single unipotent blocks
of size two has two blocks. Thus both compact and ordinary
cohomology of the threefold are concentrated in degree three
of rank eight. Passage to the image subtracts four by the
boundary exact sequence.

For finite characters take a smooth equivariant projective model
with normal crossings boundary. In the specified character degrees
zero and one vanish, since they inject into open cohomology.
Degree two is supported on divisors, and degree four is algebraic
by hard Lefschetz. Invert their intersection matrix to remove them.
Degree three is primitive for an invariant ample class. In the sum
of all conjugate characters the kernel of restriction there is thus
nondegenerate. It is the sum of Gysin images of $H^1$ of boundary
surfaces, by localization and weights. For each boundary surface
$S$ choose a smooth ample curve $D\subset S$. Weak Lefschetz
embeds $H^1(S)$ in $H^1(D)$. This embedding has a Hodge
retraction by polarizability, represented by a divisor on
$D\times S$ by K\"unneth and the Lefschetz $(1,1)$ theorem. Compose
this retraction with the Gysin map from $S$ to the threefold
and apply the character projector. This gives a surjection
from the sum of the $H^1(D)(-1)$ onto the boundary kernel.
Split its kernel and invert the pulled-back form on a
complement, using divisors on products of curves. Subtracting this
projector gives the asserted summand. Its space is the orthogonal
complement of the boundary kernel, which by duality equals the image
of compactly supported classes on the projective model. In particular
a compactly supported class dying on ordinary cohomology dies on
this model as well.
\end{proof}

\subsection{Algebraic Clifford multiplication}
\label{dwse:o:ho:sp}
The two pencils at opposite modifications are isomorphic, up to
constant coefficients. The change $u\mapsto-u$ replaces $\tau$ by
$1/\tau$. Inverting $s,x,t$ simultaneously multiplies the expressions
\eqref{dwse:o:ho:s}, \eqref{dwse:o:ho:x} by $[t]^{-\xi}$ and $[t]^\xi$,
respectively, up to constants. The expression \eqref{dwse:o:ho:d} changes
only by a constant. Their product is preserved, so ordinary duality pairs the
factors furnished by the forward and reverse steps.

\begin{thm}\label{dwse:o:ho:spin}
For all rational parameters satisfying \eqref{dwse:o:ho:disjoint}
the plane-line incidence induces an algebraic map
\[
  C:V(2)\longrightarrow\End U(\tau).
\]
With the coefficients normalized in the proof it satisfies
$C^\dagger C=-2\,\id$, where the dagger uses the correspondence at
the inverse character and Poincar\'e duality. Moreover
\[
 \tr C(v)=0,\qquad C(v)C(w)+C(w)C(v)
             =\tfrac12\tr(C(v)C(w))\,1.
\]
The trace form $q(v,w)=\tr(C(v)C(w))/4$ is nondegenerate.
In particular there is a decomposition by algebraic correspondences
\[
       \End U(\tau)\simeq
       \Q(0)\oplus V(2)\oplus \bigwedge\nolimits^2\!\bigl(V(2)\bigr)
\]
over the coefficient field. Here the last term is the exterior
square of the weight-zero object $V(2)$. The assertions are on
a nonempty open of the $u$-line after finite base change, and
specialize wherever both projective realizations and their projectors
extend smoothly.
\end{thm}

\begin{proof}
\emph{The incidence correspondence.}
Take the flag $v\subset H$ of
Proposition~\ref{dwse:o:pr:chain} over $B_u\times B_{-u}$. Map its plane birationally to $\widetilde F$
by the coordinates of \eqref{dwse:o:ho:fibre} and its two lines to the
two pencils identified above. The flag variety has dimension five.
Each projection is dominant. Both line projections are
dominant before imposing the dense open conditions on the irreducible flag divisor, by the
flag-bundle descriptions in either direction. The three
inverse images of the open orbits meet by irreducibility. Take the closure
of this image with the generic multiplicity in $\widetilde F\times B(\tau)^2$.
The four units used upstairs on $\widetilde F$ are the ratios of the respective
units on the two line spaces, up to constants. This holds on the
whole cycle since all functions are units there. Absorb each constant
into the corresponding plane unit. For a fixed $u$ this convention
is independent of the four characters, and we take reciprocal
trivializations for inverse characters.

Put $\chi=(\theta,\phi,\xi,\upsilon)$ and use subscripts for
coefficients. Integration on this cycle is a trilinear pairing
\begin{equation}\label{dwse:o:ho:int}
 H_c^4(\widetilde F)_\chi^-\ \otimes\
 H_c^3(B(\tau))_{-\chi}\ \otimes\
 H_c^3(B(\tau))_\chi\longrightarrow\C.
\end{equation}
Write the four equalities on the incidence as
$f_i=g_i/h_i$, with $f_i$ the plane units and $g_i,h_i$ the units
on the second and third spaces, respectively. They trivialize
the exterior product of the three local systems. Integrate
the compactly supported classes against the Borel--Moore class.
For characters of denominator dividing $N$, take the $N$th
root covers of these units. For each equality use the closed
condition $f_i^{1/N}h_i^{1/N}=g_i^{1/N}$ on the incidence
in the product of the covers, with the roots as coordinates.
The product character is trivial on the deck group preserving
these conditions. Its descent is the specified trivialization
on the incidence. The normalized trace over this finite
cover is therefore the displayed pairing, and its projective
closure is an algebraic cycle. Lemma~\ref{dwse:o:ho:line}
shows directly that the pairing kills the kernels
of passage to ordinary cohomology. On the projective closure
in the finite covers, extension by zero leaves the integral
unchanged and annihilates each such kernel.
The same construction with the projectors gives the required
algebraic map on the images. The sign in duality on the two
threefolds is the product sign in the displayed order. Explicitly if $P(a,b)=\int a\cup b$
on opposite characters, then $a\boxtimes b$ paired with
$b'\boxtimes a'$ gives $P(a,b')P(a',b)$, since the two signs
cancel. Integration on any auxiliary root cover is divided by
its degree over the specified space.

\emph{The pairing for general exponents.}
Start at rational parameters in the box of Lemma~\ref{dwse:o:ho:plane}
satisfying \eqref{dwse:o:reg}. The open $B_u$ is affine and
the system $\mathcal B_u$ clean. Its degree-three cohomology
has rank four. The
calculation of its Euler characteristic does not use the character.
Over $p\ne a_0$, $l'=k/h\ne0$, two extra points are removed
from $h\in\Gm$ by the equations
\[
 2pq-h(q+pl')=0,\qquad
 (u-a_0 l'+b_0/l')h+2(a_0q-b_0p/l')=0 .
\]
The first removes a graph over $p\ne0,1,a_0$, $l'\ne0,-q/p$,
of Euler characteristic two. For the second the slope vanishes
at $1,-b_0/a_0$, with nonzero constant on the base there.
Elsewhere $p=a_0,a_0l'/(a_0l'+b_0)$ are two distinct exclusions,
again giving two. At the first root the left side of the
second equation is $2(a_0-p)/(q+pl')$, hence nonzero.
The total Euler characteristic is $-4$.

The graph of the plane parametrization injects $V$ into the
clean cohomology of $\mathcal G_u$. It preserves a nonzero top form and the
restriction of such a form to the open cannot vanish, by purity.
Irreducibility gives injectivity. By Proposition~\ref{dwse:o:pr:chain}
the rank-five representation therefore occurs in the product of
the two original four-dimensional line systems. Since the connected
algebraic monodromy group of this joint polarizable variation
is semisimple, a simple ideal of its Lie algebra maps onto
$\mathfrak{so}_5$. This ideal acts nontrivially on at least one
of the two line systems, necessarily through the four-dimensional
spin representation. It must then act in
the same way on the other line system, since the vector
representation does not occur in copies of the spin module.
The scalar centralizer excludes further semisimple factors on
either. The centred Hodge gradings on the two spin systems are
therefore the spin gradings for the same grading on $V$.
By normality in the generic Mumford--Tate group the Hodge action normalizes the monodromy Lie algebra and
the connected action on this simple ideal is inner. For vector
weights $2,1,0,-1,-2$ the spin weights are
$(\pm2\pm1)/2$. Effectivity in degree three forces Hodge indices
$3,2,1,0$ on each line system. The same argument for a birational
graph with a top form now identifies these two systems with the
rank-four parabolic spaces of Lemma~\ref{dwse:o:ho:line}.

To compute \eqref{dwse:o:ho:int} with these comparisons, take the
composition of the projective graphs with the incidence
over $B_u\times B_{-u}$. Its difference from the image cycle is supported on
proper closed subsets of individual factors. This follows by
localization on the product of the three isomorphism opens,
shrinking them first so all inverse images under the resolved
graphs are there. Each correction evaluates to zero because
restriction to a lower-dimensional resolution kills the top
form, hence the entire irreducible variation after spreading
over a finite cover of the parameter curve. For the same reason
one can project to clean cohomology at intermediate steps.
The boundary kernels are orthogonal to the compactly supported
images, and there is no map into the boundary kernels from
these full-level irreducible variations. Here the projection
on the intermediate plane model is used only in cohomology.
Write $\Delta$ for the comparison from $V$ to the clean plane
space, and $\Xi$ for the product of the comparisons from the
two clean line spaces to the two parabolic images. The
birational graphs followed by their transposes have scalar
one on the indicated parts, since the maps on top forms are
inverse on the isomorphism opens. Thus $\Delta^\dagger\Delta=\id$ and
$\Xi^\dagger\Xi=\id$. For $\Delta$ this computation uses the pairing
on the double cover $\widetilde F$ itself. The negative eigenspace is an
orthogonal summand for opposite characters, so projecting back
to it introduces no further factor of two. On the clean spaces
the transpose of $i_*p^*$ is $p_*i^*$ by the projection formula.
With the Tate twists understood, Proposition~\ref{dwse:o:pr:chain}
therefore gives
\[
 C^\dagger C=\Delta^\dagger A' \Xi^\dagger\Xi A \Delta
             =\Delta^\dagger A'A \Delta=-2\,\id .
\]
In the endomorphisms of a four-dimensional spin representation
the vector representation occurs once, by the Clifford description
or $\mathfrak{so}_5=\mathfrak{sp}_4$. The image is traceless.
The anticommutator of two vectors is scalar because the
trace-free symmetric square of the vector representation,
of dimension fourteen, does not occur.
Also $C$ and the map at the inverse character, after exchanging
plane coordinates as in Lemma~\ref{dwse:o:ho:plane} and identifying
endomorphisms by transpose, are proportional as linear maps.
This uses no choice of an algebraic symplectic form on $U$.

\emph{Specializing the four characters.}
Fix a common very general $u$ for these countably many computations.
On the complex torus of the four multiplicative characters, delete
only the divisors in \eqref{dwse:o:ho:disjoint}. The bundles in
\eqref{dwse:o:ho:int}, their images in ordinary cohomology and the
operations on them (pairings, ratios of units,
coordinate permutations and the integral) vary
algebraically on this open torus subset. Triangulate
compactifications of these fixed spaces compatibly with the
cycle and boundary. With fibre identifications by paths the finite
cochain matrices for extension by zero, and the transports used
in cup products and in the trivialization on the cycle, have
Laurent monomial entries or finite sums of them. One can take
the universal local systems of the four units for this purpose.
All cohomology and image ranks are constant by
Lemmas~\ref{dwse:o:ho:plane} and~\ref{dwse:o:ho:line}. Thus descent to the
parabolic images, the transpose identity, vanishing of trace,
the displayed quadratic identity, and the vanishing of the
two-by-two minors expressing proportionality are identities of
regular maps. The rational characters in the real box satisfying
\eqref{dwse:o:reg} are Zariski dense. A smaller open box
avoids all the finitely many forbidden relations, and in each
coordinate its roots of unity form an infinite set. This proves
the identities on the entire open.

Both maps being compared are injective by the transpose identities.
Hence proportionality, together with the perfect duality on $V$,
forces the trace form on the image to be nondegenerate.
The map on the exterior square is $v\wedge w\mapsto
[C(v),C(w)]/2$. In a $q$-orthogonal basis the ten
products $C(v_i)C(v_j)$ for $i<j$ are orthogonal for trace,
with nonzero squares. They are orthogonal to the scalars and
vectors. Conjugation by a suitable generator negates
any product of one to four distinct basis elements.
This proves the decomposition. Its inverse is algebraic, by
transpose with the trace pairing and inversion of the form on
$V$. For the latter the form differs from the identified duality
by a nonzero scalar. All operations for rational characters
use algebraic coefficients and the correspondences spread over
a nonempty open. Specialization of projective cycles gives the
last assertion.
\end{proof}

\subsection{Hodge intervals and products}
\label{dwse:o:hp25:interval}

Let $K$ be a CM field containing the character values, enlarging
the coefficient field if necessary. In the interval calculations
the index $u$ denotes a coefficient embedding, independent of
the choice of modification point in the preceding construction.
For $u:K\hookrightarrow\C$ put $T_u=T\otimes_{K,u}\C$ and
$\bar u(a)=\overline{u(a)}$. On a cyclotomic field we abbreviate
$\iota_u$ to $u$. Conjugate embeddings then have labels $u,-u$.
For a nonzero pure $K$-Hodge structure $T$ of weight $j$ write
\[
 \begin{aligned}
 p_u^-&=\min\{p:T_u^{p,j-p}\ne0\},&
 p_u^+&=\max\{p:T_u^{p,j-p}\ne0\},\\
 I_u(T)&=[p_u^-,p_u^+],&
 w_u(T)&=p_u^+-p_u^-,\qquad z_u(T)=p_u^-+p_u^+-j .
 \end{aligned}
\]
The \emph{width} $w_u$ is the length of the interval
$I_u(T)$ of first Hodge indices $p$. Since $p-q=2p-j$,
the interval of Hodge differences is
\[
       [2p_u^--j,2p_u^+-j]=[z_u-w_u,z_u+w_u].
\]
Its centre is $z_u$ and its length is $2w_u$. By Hodge
symmetry $w_{\bar u}=w_u$ and $z_{\bar u}=-z_u$. The level of the
rational structure obtained by taking all conjugates is
\[
        \ell(T)=\max_u\bigl(w_u(T)+|z_u(T)|\bigr).
 \tag{\ref{dwse:o:hp25:interval}.1}
\]
Interior Hodge indices need not fill the interval.

Both endpoints add under $\otimes_K$ at each embedding. A
one-dimensional factor translates the interval, and a Tate
twist leaves $w_u$ and $z_u$ unchanged. Let a product of connected simple groups, normalized by
the Hodge cocharacter, act irreducibly on each factor.
The same endpoint formula holds on the Cartan component,
the irreducible constituent whose highest weight is the sum
of the highest weights. Choose a common dominant
chamber for its inner action. The tensors of highest and of
lowest weight vectors both belong to the Cartan component,
and the scalar action translates their indices equally.

\begin{lem}\label{dwse:o:hp25:exact}
Let $X$ be smooth projective of dimension $b+d$. On a dense
open $Y\subset X$ let $f:Y\to B$ be smooth projective of relative
dimension $d$, with $B$ smooth of dimension $b$. Let
$T\subset H^{b+d}(X,K)$ be a simple $K$-Hodge structure with a
nonzero $(b+d,0)$ part at some embedding $u_0$.
Suppose the restriction of $T$ to $Y$ lies in the image of
a relative projector whose only nonzero fibre cohomology is
a variation $F$ in degree $d$. Assume $B$ connected and let
$I_u(F)$ denote the interval at any point of $B$. Then
\[
 I_u(T)\subseteq [0,b]+I_u(F).
\]
At any embedding with $w_u(T)=b+w_u(F)$ the two intervals
therefore coincide.
\end{lem}

\begin{proof}
The kernel of restriction to $Y$ is supported on the
boundary, so it has no $(b+d,0)$ part. By simplicity $T$
therefore injects under restriction. Conversely the
restriction of $T$ to the boundary itself is zero.
The weight-$(b+d)$ cohomology of a proper variety of dimension
less than $b+d$ has no $(b+d,0)$ part, by proper smooth
cohomological descent. Thus $T$ lifts to compact supports
and maps into the image of
\[
              H_c^b(B,F)\longrightarrow H^b(B,F).
\]
The projector selects a single row in each Leray spectral sequence.

Choose a smooth projective compactification of $B$. The map
above factors through intersection cohomology with coefficients
in $F$, by the canonical maps to and from the intermediate
extension. Fix $u$ and put $\beta=p_u^+(F)$. With the convention
of left $\mathcal D$-modules the filtered module $\mathcal M$
of the intermediate extension has $F_{-\beta-1}\mathcal M=0$ on
the open, hence everywhere. A section vanishing on the open
would generate a submodule supported on the boundary, contrary
to strict support. This argument applies to the $u$-summand
after extension of scalars. In degree $j$ of the unshifted
de Rham complex, $F^p$ uses $F_{j-p}\mathcal M$. For $p>\beta+b$
this is zero in every degree $0\le j\le b$. Strictness of
projective direct image gives the upper bound. The upper bound
at $\bar u$ gives the lower bound at $u$ by conjugation and
purity. For the extension and direct image results see
\cite{SaitoMHM} and \cite[\S1]{SaitoGuide}.
\end{proof}

Suppose the equality in Lemma~\ref{dwse:o:hp25:exact}
holds at all embeddings for each $T_i$ in a finite family.
Let $L$ be a CM line incorporating all Tate twists. Then
\[
 \ell\left(L\otimes_K\bigotimes_i T_i\right)
   = \sum_i b_i+\ell\left(L\otimes_K\bigotimes_i F_i\right).
 \tag{\ref{dwse:o:hp25:interval}.2}
\]
Adding $[0,b_i]$ to $I_u(F_i)$ increases the width by
$b_i$. The weight also increases by $b_i$, so the centre of
the Hodge differences is unchanged. We take the maximum only after adding
the widths and the signed centres at each embedding. We may
replace the left side by the level of any summand with the
same extremes, in particular the Cartan component. On the right
we use the full tensor of the fibres, even when some of their
monodromy groups coincide.
\subsection{From supports on the fibres to supports on the product}
\label{dwse:o:ax25:spread}

For a summand of $H^j(X)$ we say that a support has level
at most $m$ if its codimension is at least $(j-m)/2$.
A \emph{split source of dimension $m$} means a smooth projective
$m$-fold from whose middle cohomology the summand is obtained,
up to Tate twist, by a correspondence with an algebraic section.
Such a source gives support of level at most $m$ by projecting
the correspondence to $X$. A supported projector is a
degree-zero correspondence inducing the given Betti projector
and supported in the prescribed codimension on the target.
We work over a common number field $E$ and take all
simultaneous conjugates for the rational assertion.

\begin{prop}\label{dwse:o:ax25:spreadprop}
For $1\le i\le r$ let $X_i$ be smooth projective of dimension $b_i+d_i$. Let $P_i$ be an algebraic Betti projector onto
$M_i\subset H^{b_i+d_i}(X_i,E)$, zero in other degrees.
Assume that $M_i$ is simple as an $E$-Hodge structure and has
a nonzero $(b_i+d_i,0)$ part at some embedding, which may depend
on $i$. It suffices to take a direct sum of such structures.
Suppose $X_i$ contains a dense open $Y_i$ smooth projective
over a smooth connected base $B_i$ of dimension $b_i$, with
fibres of dimension $d_i$.

On $Y_i/B_i$ take a relative algebraic idempotent $Q_i$ whose
fibre cohomology is concentrated in degree $d_i$, with image
local system $F_i$. Assume that restriction of $M_i$ to $Y_i$
lands in the image of $Q_i$. For instance, $Q_i$ may project onto
a deck character, in which case $F_i$ may include a rank-one
local system of finite order from the base.

One may include a constant smooth projective factor $Z_0$ with
an algebraically projected summand $L\subset H^v(Z_0,E)$ in
one degree, for instance a CM line. Put $B=\prod B_i$,
$Y=(\prod Y_i)\times Z_0$, $F=(\boxtimes F_i)\otimes L$ and
$M=(\bigotimes M_i)\otimes L$. If on very general fibres
$Y_z$ there are degree-zero algebraic correspondences
supported in codimension at least $c$ on the target and
acting as the identity on $F_z$ after projection to $F_z$,
then $M$ has a projector with the same support bound on
$(\prod X_i)\times Z_0$.
\end{prop}

\begin{proof}
We may take $X_i$ over a projective completion of $B_i$ by
resolving the graph of the rational map, with the resolution
unchanged over $Y_i$. $Y_i$ is proper over $B_i$, so
its graph is closed over $B_i$. Pull back the summand and
use proper pushforward as left inverse. More generally a
generically finite projective change of model works by the
degree formula with normalized pushforward.

We use throughout that composing a supported correspondence
with degree-zero correspondences between smooth projective
varieties preserves the support bound. On the target side
move the second correspondence to meet the product of the
first support with the new target properly. Its intersection
there projects to a subset of codimension at least $c$.
Equivalently one can factor the supported cycle through
resolutions of its supports by lifting cycles with rational
coefficients and compose on the resolutions. The same argument
for a correspondence of degree $a$ increases the bound by $a$.

Write $j_i:Y_i\hookrightarrow X_i$. In degree $b_i+d_i$ the
kernel of $j_i^*$ has Hodge coniveau at least one by purity
and a stratification of the boundary. The image of this
kernel under $P_i$ is an $E$-Hodge substructure of $M_i$,
so it is zero by the top-form assumption. Conversely the
restriction of $M_i$ to the cohomology of the proper boundary
is zero. The target has no $(b_i+d_i,0)$ part, by a proper smooth
hyperresolution and the dimension bound. Each simple summand
would have to inject if it mapped nontrivially. The exact
sequence for the pair therefore places $M_i$ injectively in
the image of compactly supported cohomology of $Y_i$ in
ordinary cohomology. Applying $Q_i$ to the lifts is allowed.
Properness of the family and concentration identify this image
on the projected part with
\[
       \im\big(H_c^{b_i}(B_i,F_i)\longrightarrow
                          H^{b_i}(B_i,F_i)\big).
\]
By K\"unneth the product projector $P$ onto $M$ annihilates
the entire kernel of restriction to $Y$ in its degree.
The kernel on a tensor product of vector spaces is
the sum of the kernels in the individual positions, and $P$
annihilates the other K\"unneth degrees.

Put $D=\sum d_i+\dim Z_0$ and $q=\sum d_i+v$.
Let $f:Y\to B$ and let $Q$ be the exterior product of the
relative projectors, including that on $Z_0$. Its direct image
summand is $F[-q]$. For this statement idempotence on the
derived direct image suffices. A fixed Betti projector on $Z_0$
has this property because complexes of vector spaces split
over a field. The relative cycles act by pullback, cup product
and proper trace, on both compact and ordinary cohomology.

Spread a supported correspondence by the relative Hilbert
schemes of its cycles and their target supports. The support
condition is imposed by incidence. On smooth parameter strata
the cohomological identities are identities of locally constant
maps. There are countably many choices of schemes and
coefficients, so a dominating stratum works. Take a generically
finite multisection, push forward and divide by its degree.
Closure in $Y\times_B Y$ gives a cycle $T$ of codimension $D$
whose target support still has codimension at least $c$.
One can take the closure of the generic support as well.
The relative action of $QTQ$ on $F$ is the identity everywhere
by local constancy on $B$. It is also the identity on the
projected direct image, since endomorphisms of $F[-q]$ are
endomorphisms of the local system. In particular it acts as
the identity on the indicated compact-to-ordinary image.

Close $Q,T$ separately in the full product of projective
models. All these closures lie over the diagonal of the
completed base, and over $B$ their two projections are proper.
The induced actions on ordinary cohomology commute with
restriction by proper base change. Thus
\[
                    P\,\overline Q\,\overline T\,
                        \overline Q\,P
\]
acts as $P$, since the error before the last projection
restricts to zero. The support bound for $\overline T$
survives both closure and composition. This proves the claim.
\end{proof}
\subsection{Exterior powers and their Fermat factors}
\label{dwse:o:sx25:columns}

In the flag calculation write $\rho=\rk V_b$ and retain
$n$ for the degree of the Dwork hypersurface.
Cancel common entries, with multiplicity, in the two lists
\[
                (b_1,\ldots,b_n),\qquad (0,1,\ldots,n-1).
\]
Call the resulting lists $R$ and $S$. Thus $R$ records the
excess multiplicities and $S$ the missing residues. By
\cite[\S23]{ZhengDwork} one has $\rho=|R|=|S|$. We omit the
zero summands. Translation of $b$ translates both lists.
A unit $u$ modulo $n$ acts on all entries at once under
Galois conjugacy. Permuting coordinates generally gives
a different character, identified with the first by an
automorphism of the hypersurface.

When an exponent is given as a residue, we divide it by
$n$ in a Kummer or Jacobi character. For ordered lists
$R=(r_i)$, $S=(s_i)$ let $E_{R,S}(t)$ denote the clean
character summand in degree $\rho-1$ on
\[
       x_i\ne0,1,\qquad \prod_i x_i=t,\qquad
       \prod_i [x_i]^{r_i}[1-x_i]^{s_i-r_i}.
\]
Here $t\ne0,1$ and the exponents in the display are in
$\Q/\Z$. For the Dwork comparison $t=\psi^{-n}$.
For a nonempty zero-sum list $I$ of nonzero exponents let
$\mathcal J(I)$ be the projective Fermat line of $I$ twisted
by $(-1)$, so that its weight is $|I|$. Put
$\mathcal J(\varnothing)=\Q$. In the notation of
Section~\ref{path:flags}, for $I\ne\varnothing$ this means
$\mathcal J(I)=H^{|I|-2}(\JJ(I))(-1)$. The twist makes the
weight additive under concatenation of zero-sum lists.
These are the conventions of
\cite[\S\S19, 21--23]{ZhengDwork}.

By a \emph{column} of height $k$, after the corresponding Young diagram, we mean the exterior power
$\bigwedge^k V_b$, or the indicated irreducible constituent
when the group preserves a form. For the moment take
$n=p$ an odd prime and $d=p-2$. Then $\sum R=\sum S$
in $\mathbb F_p$.
Choose arbitrary orderings $r_i,s_i$ indexed by $\mathbb Z/\rho$.
For $1\le k\le \rho$ put
\[
 I_k=\coprod_{j=0}^{k-1}\{r_i-s_{i-j}\mid i\in\mathbb Z/\rho\},
 \qquad m_k=k(\rho-k),\qquad c_k=\binom{k}{2}.
\]
Each of the $k$ rows has sum zero. Comparing the $k$ steps
of the partial flag separately gives the following Fermat
factor for the column.

\begin{prop}\label{dwse:o:sx25:flag}
For $\psi\ne0$, $\psi^p\ne1$, let $Y_k$ be the smooth projective
model of the finite cover of an open in $\operatorname{Gr}(k,\rho)$
given by the final marked modification of
\cite[Theorem~6.1]{ZhengDwork}. Then $\bigwedge^k V_b$ is a direct summand by
algebraic correspondences of
\[
 H^{m_k}(Y_k)\otimes
 \mathcal J(I_k)\left(k\rho-k(p-1)/2-c_k\right).
 \tag{\ref{dwse:o:sx25:flag}.1}
\]
The statement uses ordinary exterior powers on Betti realization.
For products of such columns concatenate the lists $I_k$ before
deleting inverse pairs. If the joint list is stable under negation,
the product has a split source of dimension $\sum m_k$ on every smooth
nonzero fibre. Its geometric coniveau is at least
$\sum (kd-m_k)/2$, also at the Fermat parameter.
\end{prop}

\begin{proof}
Write $E_j$ for the ordered system with pairs $(r_i,s_{i-j})$.
These are the constant and leading graded entries of the
$j$th elementary modification, matched cyclically.
By \cite[Theorem~6.1]{ZhengDwork} there is a retract of
$H^{m_k}(Y_k)(-c_k)$ whose image in $\bigotimes_{0\le j<k} E_j$
is the alternating part after the comparison lines have been
removed. The incidence is the flag of the $k$-plane in the
quotient lattice, with the graded roots matched.
The ordered comparison for the Dwork character
\cite[\S\S21, 23]{ZhengDwork}
gives algebraic isomorphisms
\[
 V_b\simeq E_j\otimes
 \mathcal J\big((1/2)^{\sqcup(p-1)},I_{j+1}\setminus I_j\big)(\rho),
 \qquad I_0=\varnothing .
\]
To see why these comparisons give the same alternating subspace,
trivialize the constant lines as local systems after a common
finite base change. The two identifications of any step with the
initial step then differ by a scalar. The connected geometric
group acting on the latter is $\mathrm{SL}_{\rho}$ or
$\mathrm{Sp}_{\rho}$ in the standard representation by \cite{ZhengDwork},
since primality excludes a translation period and the meridian at
one is a transvection. This scalar comparison concerns flat maps on
the smooth parameter locus and therefore holds also at its special
points. Tensor the retract with the comparison lines. The Fermat
join concatenates the lists and each inverse pair contributes
$\mathbb Q(-1)$ by algebraic correspondences. This proves the formula,
including its twist. In particular
$m_k+k\rho-2(k\rho-k(p-1)/2-c_k)=kd$.

The same join applies across columns. After cancellation the
correspondence from the product of the $Y_k$ has codimension its
source dimension plus the asserted coniveau. Composing with its
algebraic splitting gives a representative of the Betti projector
with this target support. For the special fibre at zero one may use
the relative character and alternating projectors on the smooth
Dwork pencil. Over a finite extension of its generic point the
supported projector and this relative projector agree in cohomology.
Spread the two cycles to the normalization of a parameter curve
and specialize. Proper smooth base change preserves the equality
of classes, and the flat closures of the generic target supports
keep their dimension bounds. The same argument uses a curve
through the indicated point and meeting the open set of definition
for several parameters. Taking coefficient traces preserves the
bound, using a finite union of the conjugate supports.
\end{proof}

\subsection{Simultaneous four-point curves in a short flag}
\label{dwse:o:sx25:sections}

In the notation of Section~\ref{dwse:o:sx25:columns}, let $1\le k<\rho$
and $t=\psi^{-p}$. A \emph{short flag} here consists of the first $k$ successive
modifications of \cite[Theorem~6.1]{ZhengDwork}. The final
plane and its graded roots give the cover used to define
$Y_k$ in Proposition~\ref{dwse:o:sx25:flag}. The formulas
below apply to arbitrary disjoint lists of rational exponents,
without the condition on their sums.
In this subsection the $r_i,s_i$ are exponents in $\Q/\Z$.

Represent a point of $\operatorname{Gr}(k,\rho)$ by a row of column
vectors $v_1,\ldots,v_{\rho}$ of length $k$, up to common left
multiplication by $\operatorname{GL}_k$. Put
\[
 v_{i+\rho}=t^{-1}v_i,\qquad
 w_i=\frac{\sum_{a=i}^{i+\rho-1}v_a}{1-t^{-1}},\qquad
 v_i=w_i-w_{i+1}.
\]
The $w_i$ have the same periodicity and are equally valid coordinates.
Write
\[
 P_i=\det(v_{i-k+1},\ldots,v_i),\qquad
 D_i=\det(w_{i-k+1},\ldots,w_i).
\]
Indices on the exponents are cyclic. Shifting a determinant index
by $\rho$ changes the determinant by a fixed power of $t$, so we
suppress scalar Kummer lines in the parameter. At any fixed
parameter they amount to choices of roots of constants.

By a four-point character we mean a rank-one Kummer local
system on a punctured $\PP^1$ with exactly four nontrivial
local monodromies.

\begin{prop}\label{dwse:o:sx25:lines}
The final-plane cover for a short flag, in its specified character,
can be replaced by the cyclic cover with character
\begin{equation}\label{dwse:o:sx25:cyclic}
     \prod_{i=1}^{\rho}
       [P_i]^{s_{i+1-k}-r_i}
       [D_i]^{r_i-s_{i-k}} .
\end{equation}
Let $J$ be any subset of $\mathbb Z/\rho$ with no two cyclic neighbours.
There is a rational projection of the Grassmannian with general
fibre birational to $\prod_{j\in J}\mathbb P^1$. On this fibre
the character is the exterior product of four-point characters,
one on each line, with respective ordered lists
\begin{equation}\label{dwse:o:sx25:square}
       \left(s_j-r_j,\ r_j-s_{j-k},\ s_{j-k}-r_{j-1},\
                    r_{j-1}-s_j\right).
\end{equation}
The remaining character is pulled back from the base of the
projection. In particular up to $\lfloor \rho/2\rfloor$ four-point
curves can be used simultaneously for any $k$, including the
middle column. The four branch points of each section are
distinct on a dense open.
\end{prop}
\begin{proof}
A final marked modification $B_0\to B_k$ of the type in \cite{ZhengDwork}
has matrix entries $m_{ia}$ in the periodic frames $e_{i+\rho}=z e_i$,
where $i-k\le a\le i$, $m_{i+\rho,a+\rho}=m_{ia}$.
The covector condition at $1$ is $\sum_i m_{ia}=1$.
Represent the kernel at $z=t$ by the $k$ rows of
$(v_1,\ldots,v_{\rho})$. The kernel equations are
$\sum_a m_{ia}v_a=0$ in the indicated periodic convention.
For general $v$ expand
\[
             w_i=\sum_{a=i-k+1}^i c_{ia}v_a
\]
and extend $c_{ia}$ by zero outside this range. Then
\[
           m_{ia}=c_{ia}-c_{i-1,a}+\delta_{i-1,a}
\]
solves both conditions, by $w_{i-1}-w_i=v_{i-1}$ and
telescoping. Cramer's rule gives
\[
             m_{ii}=D_i/P_i,\qquad
             m_{i,i-k}=(-1)^k D_i/P_{i-1}.
\]
Here $D_i=\det(v_{i-k+1},\ldots,v_{i-1},w_i)$.
For $k\ge2$ replace $w_{i-1}$ by $w_i$ in the determinant
involving $v_{i-1}$, and for $k=1$ use
$1-w_{i-1}/v_{i-1}=-w_i/v_{i-1}$.
All these ratios are units on the open where the $2\rho$ minors
are nonzero. The resulting map is invertible at both marked ends
and its determinant has degree $k$ with order at least $k$ at $t$.
It is thus the minuscule modification with this kernel.
It is unique by the normalization of the marked terminal bundle
in \cite{ZhengDwork}. Equivalently each row is determined up to scale by
the kernel and the resulting matrix at $1$ is invertible,
so the covector fixes the row scales. The graded factors are
$m_{ii}$ at zero and $m_{i,i-k}$ at infinity with label $i-k$.
Multiplying their characters gives \eqref{dwse:o:sx25:cyclic}.

To compare projective models, take the full open of
standard terminal bundles in \cite[\S6]{ZhengDwork}.
There the graded entries are units and matching the product of
their chosen powers gives a finite quotient of the graded-root
cover. The label on this quotient pulls back to the specified
label. Normalized trace and pullback on these finite covers
therefore compose to the identity on this character.
The partial-flag proof applies with this quotient throughout.
Over either open elementary-step product the closed
minuscule locus maps regularly to that quotient, so the incidence
and its transpose compute this same finite average after
projection. Universal restriction for the elementary-step
products in \cite{ZhengDwork} tests the composite. Thus for the source one may
compactify the quotient over the full standard open. The displayed
coordinates describe its function field.

For $j\in J$ apply the change
\[
       w_j\longmapsto w_{j+1}+a_j(w_j-w_{j+1}),
                     \qquad a_j\in\mathbb G_m ,
\]
to every translate of that index with the same multiplier.
These changes commute since the indices are nonadjacent.
They give a split torus action with a rational section on a
dense open. In the basis of slots $v_j$ for $j\in J$ and $w_i$
for $i\notin J$ only the $v_j$ scale. For each such $j$ take
the ratio of two generic $k$-minors differing by exchange of
$v_j$ for one fixed unscaled slot. It transforms by $a_j$ alone.
Fixing all these ratios to one provides the section.

Consider first one index $j$, writing $a=a_j$.
On $v$ the operation sends $v_j$ to $a v_j$ and
$v_{j-1}$ to $v_{j-1}+(1-a)v_j$.
Every $P_i$ containing $v_j$ scales by $a$, and the only
other changing minor is $P_{j-1}$, affine linear in $a$.
Every $D_i$ containing both $w_j,w_{j+1}$ scales by $a$,
and the only other changing minor is $D_j$, also affine linear.
A different action therefore scales each of these two exceptional
minors by a monomial or fixes it. The linear factors separate
for all $j\in J$.

Both linear polynomials have nonzero constant and leading terms
generically, because $k<\rho$ and respectively the $v$ and $w$
coordinates are free. For $k\ge2$, reduce modulo
$v_{j-k+1},\ldots,v_{j-2}$ to a two-plane. Vanishing of
$P_{j-1}(a)$ there means that
$v_{j-1}+(1-a)v_j$ is proportional to $v_{j-k}$.
For $D_j(a)$ the test vector is $w_{j-1}$ in place of
$v_{j-k}$. The two test vectors are independent by
$D_{j-1}\ne0$ and $v_{j-1},v_j$ by $P_j\ne0$.
For $k=1$ the two functions sum to $w_{j-1}\ne0$.
The roots are thus different.

At zero the exponent is
\[
 \sum_{i=j}^{j+k-1}(s_{i+1-k}-r_i)
       +\sum_{i=j+1}^{j+k-1}(r_i-s_{i-k})=s_j-r_j .
\]
The next two entries of \eqref{dwse:o:sx25:square} occur at the roots
of $D_j(a)$ and $P_{j-1}(a)$ respectively. At infinity take
minus the sum. This proves all assertions.
\end{proof}
\subsection{A product pencil and descent from conductor sixteen}
\label{dwse:o:ax25:op}

For a Kummer or hypergeometric system we use \emph{conductor}
for the least common denominator of its local exponents.
For the two rank-three systems of conductor eight with
projective triangle group of type $(2,4,8)$, the geometric
Clausen comparison of \cite[\S20]{ZhengDwork} uses curves of
conductor sixteen. We shall descend the corresponding
trace-zero endomorphism spaces to $\Q(\zeta_8)$. The first
step is to tensor a four-point character with two
three-point characters and realize the result on a curve.

\subsubsection{An interval calculation on a toric surface}

Take three smooth projective cyclic covers of $\PP^1$ of conductor dividing
$N$. Choose on each marked line a coordinate $x_i$ with two of the
marks at zero and infinity. On the $i$th line write $a_i$ for
the nonzero label at zero and $a_{ij}$ for the nonzero labels at
distinct $c_{ij}\in\C^\times$. The label at infinity is also
nonzero. Denote the degree-one summands for the indicated characters
by $T_i$ over $K=\Q(\zeta_N)$. We allow the full disjoint unions if
the root equations are disconnected. Write $[a]$ for the least
nonnegative residue modulo $N$.

\begin{lem}\label{dwse:o:ax25:opl}
Suppose that for each unit $u$ modulo $N$ the three open
intervals
\[
     \left(-u a_i,\ -u a_i+\sum_j (N-[u a_{ij}])\right),
                      \qquad 1\le i\le3 ,
\]
have empty common intersection in $\mathbb R/N\Z$.
Then $(T_1\otimes_K T_2\otimes_K T_3)(1)$ has a split algebraic
realization in degree one on curves.
\end{lem}

\begin{proof}
Use the pencil $x_1x_2x_3=t$ on the product. Resolve its graph
equivariantly. On a smooth general fibre a holomorphic eigenform of
degree two for the character multiplied by $u$ must on the open torus
have the form
\[
 R\prod_i x_i^{[u a_i]/N}
  \prod_{i,j}(x_i-c_{ij})^{[u a_{ij}]/N-1}
             d\log x_1\wedge d\log x_2 .
\]
One can work with the full covering algebra of the torus function
field, so each character has multiplicity one over that field.
Here $R$ is a Laurent polynomial. The exponents at the
nonzero finite marks are the smallest allowed by regularity
in codimension one, and no pole is allowed elsewhere on the torus.
Distinct marked curves on this torus have no common component.

For $i\ne l$ use the boundary divisor at $x_i=0,x_l=\infty$ where
the third coordinate is a general unit. It occurs in the smooth
toric closure of $x_1x_2x_3=t$ in $(\PP^1)^3$.
The pulled-back logarithmic volume has a simple pole
along a divisor above this one, also after ramification.
For a monomial $x^m$ of $R$, regularity therefore requires
\[
        \beta_i>\beta_l-\kappa_l,\qquad \beta_i=Nm_i+[u a_i],\qquad
        \kappa_i=\sum_j(N-[u a_{ij}]).
\]
These inequalities hold for each monomial. Work modulo the common
exponent $(1,1,1)$ and combine terms before taking valuations.
Terms of equal order then restrict after division by a uniformizer
power to distinct powers of the remaining coordinate, so the
lowest order cannot cancel. The same strict inequality with
$i=l$ follows from $\kappa_i>0$, since otherwise a factor has no
first cohomology with this character. Hence there would be a
real $z$ with $\beta_i-\kappa_i<z<\beta_i$ for all $i$. Its negative modulo
$N$ contradicts the interval hypothesis.

The entire rational character orbit on the fibre in degree two
is consequently of type $(1,1)$, hence generated by divisors.
We include the passage to the product. Over a smooth affine part
of the pencil spread a basis of these divisors after a finite
cover and shrinking, by relative Hilbert schemes. Their classes
give a frame on this cover, so cupping the divisor classes
with degree-one classes on the covering base and tracing back
lifts the projected $H^1(R^2)$ in the Leray sequence. For the
projected $H^0(R^3)$ cup with an invariant relative ample
divisor. This identifies $R^1$ with $R^3$ up to twist, and
sections of $R^1$ lift to degree one by Leray on the affine
base. All these lifts have divisor support. The omitted fibres
also have divisor support. Push down the resolution and take the
deck projectors to obtain coniveau one on the specified tensor
in the product.

On a smooth projective threefold the image in degree three of
cohomology supported on a divisor is generated by the Gysin maps
from degree one of resolutions of the divisor components. This
follows by duality and proper descent on homology in its pure
weight, or by the weight spectral sequence of a log resolution.
Thus after projection the tensor is a quotient of degree-one
groups. These are split quotients of curve groups, by hyperplane
section and divisors on products. Polarized adjoints split
the resulting surjection. The polarizations here are those of
curves and their tensor products, with adjoint character given
by the inverse label. If $f$ is the surjection, $ff^*$ is
invertible on the target and its inverse there is a polynomial
in $ff^*$. All these maps are algebraic.
\end{proof}

\subsubsection{The conductor-sixteen comparison}

Take $K=\Q(\zeta_{16})$ and $K_0=\Q(\zeta_8)$. Let $U_{16}$
be the degree-one eigenspace with labels $(1,3,5,7)$ in
sixteenths at any four distinct marks. Let $L,L'$ be the
three-point lines
with labels $(2,4,10)$ and $(6,11,15)$. Take zero and infinity
in the three rows respectively at
$(3,5),(10,4),(11,6)$. The intervals in Lemma~\ref{dwse:o:ax25:opl}
are as follows, with endpoints in the circle of circumference
sixteen. A star denotes the whole circle.
\[
\begin{array}{c|ccc}
 u&U_{16}&L&L'\\\hline
1& * &(6,20)&(5,6)\\
3& * &(2,12)&(15,18)\\
5& * &(14,20)&(9,14)\\
7& * &(10,12)&(3,10)\\
9& (5,13)&(6,20)&(13,22)\\
11&(15,23)&(2,12)&(7,18)\\
13&(9,17)&(14,20)&(1,14)\\
15&(3,11)&(10,12)&(11,26)
\end{array}
\]
The three intervals in each row have empty intersection.
Lemma~\ref{dwse:o:ax25:opl} therefore gives a split source of
dimension one for $\mathbb B=(U_{16}\otimes_K L\otimes_K L')(1)$.
For $r$ marks with nonzero labels $a_j/N$, the dimension of
the holomorphic eigenspace is
\[
                 r-1-\sum_j\{ua_j/N\}.
\]
A differential on the line has a factor of order
$\{ua_j/N\}-1$ at each mark, leaving a polynomial of degree
at most $r-2-\sum_j\{ua_j/N\}$ if infinity is unmarked.
Thus the pairs $(h^{1,0},h^{0,1})$ for $\mathbb B$ at $1,3,5,7$
are $(2,0),(1,1),(1,1),(0,2)$, respectively. They are
unchanged on replacing $u$ by $u+8$.

\begin{prop}\label{dwse:o:ax25:opdesc}
There is a rank-two polarizable weight-one $K_0$-structure $\mathbb B_0$
on an abelian fourfold with $\mathbb B=\mathbb B_0\otimes_{K_0}K$.
The identifications and the comparison
\[
          \End_{K,0}(U_{16})
              \simeq\End_{K_0,0}(\mathbb B_0)
                                    \otimes_{K_0}K
\]
are algebraic, with $\End_{K,0}$ denoting $K$-linear endomorphisms of trace zero.
The binary Hermitian space of $\mathbb B_0$ has one definite and one
indefinite place, and its associated quaternion algebra over
$\Q(\sqrt2)$ is ramified only at the definite place and the
prime over two.
\end{prop}

\begin{proof}
Write $\sigma$ for the automorphism $\zeta_{16}\mapsto
\zeta_{16}^{9}$ generating
$\mathrm{Gal}(K/K_0)$. Multiplication by seven on the exponents
of $U_{16}$ is a double transposition of the four marks. It is induced
by a fractional linear involution of the base with a lift to
the cyclic cover. The quotient of the pulled-back defining
function by the seventh power of the old one has divisor divisible
by sixteen on $\PP^1$. Thus the lift identifies $U_{16}$ with its conjugate under
$\zeta_{16}\mapsto\zeta_{16}^7$ by an algebraic map.
Since $\sigma=-7$, polarization gives
\[
          U_{16}^\sigma\simeq U_{16}^\vee(-1)
                \simeq U_{16}\otimes(\det U_{16})^{-1}(-1).
\]
It follows that $\mathbb B^\sigma\simeq \mathbb B\otimes D$ for a
one-dimensional $K$-Hodge structure $D$ of weight zero.
At every place $\mathbb B^\sigma$ and $\mathbb B$ have the same Hodge
indices, so $D$ is of type $(0,0)$ everywhere. Use a
$K$-basis of $D$ to get a semilinear Hodge map $T$ on $\mathbb B$.

For the norm calculation take integral cohomology on the cyclic cover of $\PP^1$, extend scalars to $\Z[\zeta_{16},1/2]$ and project
by the primitive label. The polarization, exterior duality,
and the lift of the double transposition are perfect
identifications there. Wedge the two basis vectors of $U_{16}$ to
trivialize its determinant and take bases of the three-point
lines. These bases may be taken integral and invertible away
from two. On the character part the punctured line
computes compact curve cohomology by the nontrivial local
inertias. Its cellular complex in degrees zero and one is a
single column with entries $1-\zeta_{16}^{a_j}$ on a bouquet
of circles, each entry a unit away from two. Thus all indicated
modules are free over this ring. With these choices $T$ is an
isomorphism on the lattice away from two.

To see that $T^2$ is scalar, vary the four points in a
family after marking them and choosing the lift. The line
chosen bases are locally flat and determinant monodromy
is finite, since the rank-two family is hypergeometric with
finite local determinants. Its connected group is $\SL_2$,
by \cite{ZhengDwork}, or by the two pure braid matrices of a four-point
curve, since there is an indefinite place and the two
generating projective orders can be taken greater than two.
Thus $T^2$ is scalar by Schur's lemma, also at special points
by local constancy. Write $T^2=\lambda$. Commuting with $T$
gives $\lambda\in K_0^\times$, a unit away from two.
This is a norm from $K$ at every prime away from two by
unramifiedness, and at the complex places. There is only
one place over two, so reciprocity and the Hasse norm theorem
give $\lambda=N_{K/K_0}(c)$. Replace $T$ by $c^{-1}T$ and
take invariants. The resulting $\mathbb B_0$ has the asserted
signatures. The weight-one summand and its comparison are
algebraic by the Lefschetz $(1,1)$ theorem for abelian varieties.
The trace-zero endomorphism comparison uses only tensoring
with a line and cancelling the line by its dual, with the
algebraic comparisons of Lemma~\ref{dwse:o:ax25:opl} on both sides.

It remains to determine the ramification of the quaternion
algebra. Choose the
polarization on $\mathbb B$ from the tensor factors, average with
its transform under the normalized $T$, and restrict to $\mathbb B_0$.
Averaging preserves the projective Hermitian form. The
two forms agree up to a scalar at each embedding by invariance
under the same irreducible connected monodromy, and their sum
is polarizing. On the two-dimensional $K_0$-space a Hermitian
matrix $H$ gives the semilinear map
$v\mapsto JH\bar v$, where $J$ is the standard alternating
matrix (use the convention $v^tH\bar w$). Its square is
$-\det H$, giving the quaternion algebra
$(K_0/\Q(\sqrt2),-\det H)$. On extending scalars to $K$ we can
take complex conjugation on $K$ for the bar, and the
$\sigma$-descent is the normalized $T$. The projective
classes of both maps have matrices integral and invertible
away from two in the bases used above. $H$ there is
projectively the original perfect pairing on $U_{16}$, and the
normalizing scalar of $T$ does not enter the projective action.
The extension $K/F$ for $F=\Q(\sqrt2)$ is biquadratic.
At a finite place $v\nmid2$ of $F$, the extension is unramified.
At a place $v$ nonsplit in $K_0/F$, the Frobenius in $K/F$
is either $-1$ or $7$. In either case the completion of $K$
equals the completion of $K_0$. For Frobenius $-1$ we take
the projective conjugate-linear map described above, and
for $7$ we compose it with the $\sigma$-descent. In the
descended basis these give the same local map with the
nontrivial field involution. In both cases one may choose
an integral invertible matrix for its projective class.
The square scalar is a unit and hence a local norm. Thus the
quaternion algebra splits at $v$. At split $v$ it splits
automatically. At the real places the signatures give the
asserted forms and reciprocity determines the place over two.
\end{proof}

For the octic the rank-three pairs of lists $(012,357)$ and
$(024,567)$ in eighths give, under the geometric Clausen
comparison \cite[\S20]{ZhengDwork}, the rank-two pairs
$(02,37)$ and $(04,57)$ in sixteenths. Both have four-point
labels $(9,3,5,15)$ up to order. Multiplication by eleven
gives $(3,1,7,5)$ modulo sixteen, the labels of $U_{16}$. Thus
the trace-zero endomorphism spaces in both comparisons
are obtained over $K_0$, with the constant lines and Tate
twists of the Clausen comparison kept separately.

\subsubsection{The two places together}

\begin{prop}\label{dwse:o:ax25:o8curves}
Take any collection of degree-one eigenspaces of four-point
covers of conductor dividing eight and descended factors from
Proposition~\ref{dwse:o:ax25:opdesc}. Allow all three-point lines of the
same conductors, their products, duals and twists. Any tensor
over $K_0$ of these factors has a split algebraic realization,
up to twist, in the middle degree of a smooth projective
variety of dimension its level.
\end{prop}

\begin{proof}
Represent the two real places by $1,3$. Call a rank-two
factor \emph{indefinite} at a place if both weight-one types
occur there. Otherwise its Hermitian form is definite and we
call the common difference $p-q$ its sign. A factor definite
at both places is a sum of two lines, since every $K_0$-line
in it is a Hodge substructure.
Every sign pair is a CM type and all four occur on three-point
lines, as is seen from $(1,1,6),(2,2,4)$ and their negatives.
Weight-one identifications of these lines are algebraic by the
Lefschetz $(1,1)$ theorem. Up to twists, products of lines with zero
differences pair off. The signs are the two vectors $(1,1)$,
$(1,-1)$ and their opposites. In particular a product with
differences $e,f$ has a split source of dimension
$\max(|e|,|f|)$, since that many sign pairs suffice and the
parities agree.

A factor indefinite at a single place has a binary Hermitian space
over $K_0$ with the same ramification as in
Proposition~\ref{dwse:o:ax25:opdesc}. For four-point eigenspaces
this follows directly from the integral argument there. All
local character idempotents are integral away from two, and
the different and an imaginary trace multiplier are units
there. A factor defined over a smaller conductor cannot have
exactly one indefinite place. Thus at nonsplit unramified finite
places the negative Hermitian determinant is a norm. Reciprocity
gives the ramification at two. The binary spaces with this
fixed indefinite place and the same sign at the definite place are similar.
Diagonalization gives a scalar times
$\langle1,-d\rangle$, and equality of the quaternion algebras
means the ratio of the $d$'s is a norm. At the indefinite place
one can interchange the axes if needed. Equivalently the
quaternion norm gives a similitude for any scalar positive
at the definite place, by the Hasse--Schilling norm theorem.

Each such factor is realized, up to isogeny, by
any four-point family with the same signature. Its period
domain is a disk and variation of the cross-ratio has open
image somewhere, since the two opposite holomorphic forms
at the indefinite place multiply to a nonzero quadratic differential
with at most simple poles on the marked line. The infinitesimal
period formula pairs it with variation of the marks. Rational
points of the special unitary group are dense at that real
place by the Cayley transform of elements of trace zero in
the quaternion algebra. Translating a given period into the
open image proves the claim. This argument also gives the
algebraic comparison by the Lefschetz $(1,1)$ theorem.

For complementary indefinite places use the first two rows in
the following display and a three-point line in the third.
Zero and infinity are the first two entries.
\[
                  (1,5,1,1),\quad(1,5,5,5),\quad(3,7,6).
\]
At $u=1,3$ the second and third intervals of
Lemma~\ref{dwse:o:ax25:opl} are disjoint, and at $u=5,7$ the first
and third are disjoint. Thus the pair, after a line and twist,
is realized in degree one. It has both types at both places.
To change the sign at a definite place, use $T\simeq T^\vee\otimes\det T$
and the polarization. The determinant is a product of
three-point lines with twists, by the two-step determinant
comparison of \cite{ZhengDwork}, splitting the Jacobi list by inserting
opposite entries. The same holds for the descended factor by
the preceding period identification.

A factor indefinite at both places contributes one to both
widths and zero to both centres. The same holds for each
pair with complementary indefinite places after the preceding
construction. Separate these factors and absorb their
line corrections into the product of the remaining lines.

Suppose $m$ rank-two factors remain, all indefinite at the same
place. Let $e,f$ be the centres of their tensor with the
remaining lines at the indefinite and definite places, respectively.
Its level is $\max(m+|e|,|f|)$. Choose the $m$ signs at
the definite place so that their sum $\Sigma$ is as close to $f$
as possible. The residual line has differences $e,f-\Sigma$.
If $|f|>m$, then $|f-\Sigma|=|f|-m$. Otherwise $|f-\Sigma|\le1$,
and in case of inequality $\Sigma\ne f$ the integer $e$ is odd
by weight parity. Thus the dimension furnished by the
$m$ curves and the residual line is
\[
       m+\max(|e|,|f-\Sigma|)=\max(m+|e|,|f|).
\]
The dualities, tensor products and comparisons used throughout
admit algebraic inverses on their images.
\end{proof}
\section{The octic Dwork sixfold}
\label{dwse:o:ax25:octic}

Write $X_\psi=X_{8,\psi}$ and $t=\psi^{-8}$ for $\psi\ne0$.
We retain $K_0=\Q(\zeta_8)$ from Section~\ref{dwse:o:ax25:op}
and extend it when necessary to define correspondences.
The character comparisons and joint monodromy are those of
\cite[\S\S19--23]{ZhengDwork}. When each octic parameter
occurs once, we treat the constant factors by inverse
pairs and the Lefschetz $(1,1)$ theorem. For arbitrary
powers we also use \cite[Corollary~22.2]{ZhengDwork},
whose proof in degree eight uses the CM theorem \cite{vHS}.

Throughout this section the tuple of distinct parameter
values is jointly very general. Kang's result
\cite[Corollary~4.2]{Kang} on Fermat hypersurfaces of
dimension at most six assumes degree at most four.
Our argument does not address additional Hodge
substructures at the Fermat point of the octic pencil.

\begin{thm}\label{dwse:o:ax25:octindep}
For every $r\ge1$ let $X_{\psi_1},\ldots,X_{\psi_r}$ be
octic sixfolds at jointly very general complex parameters.
The generalized Hodge conjecture holds on their product,
with each $\psi_i$ used once. The assertion concerns the
whole cohomology, including the non-invariant characters.
One may include primitive diagonal-invariant summands of
arbitrary degrees at additional parameters, with the whole
tuple of distinct values jointly very general. All repetitions
of these additional summands are allowed. The proof does
not use the CM theorem.
\end{thm}

Each nonconstant character contributes the standard local
system $V_b$. Repeating an octic parameter brings in higher
exterior powers as well. We prove the support bound for
each product of the columns listed below, their duals and
the determinant lines, including both halves of an orthogonal
middle exterior power. The same bound holds on its Cartan
component. In each assertion we take all simultaneous
coefficient conjugates. Theorem~\ref{dwse:o:ax25:osquare}
will give the result for arbitrary powers.

\subsection{The calculation of the intervals}\label{octic:intervals}

Let $R,S$ be the two lists of Section~\ref{dwse:o:sx25:columns}
and $\rho=\rk V_b=|R|=|S|$. Number the orbits of octic characters under
coordinate permutation and Galois conjugacy in lexicographic
order of their least sorted representatives, allowing common
translation. A star means that a reflection $x\mapsto a-x$
preserves both multisets. The order of the digits in $R,S$
specifies a flag. Each entry gives the height $k$ of a column,
its widths $w=(w_1,w_3)$, and the centres
$z_{\rm fib}=(z_{{\rm fib},1},z_{{\rm fib},3})$ of the tensor
of the four-point factors on the fibre of the flag projection.
The first column of Table~\ref{tab:octic-flags} records the
orbit number. A single orbit may require different orderings
at heights one and two. For orbits $9,12,23$ the table gives
only height one. We compute their exterior-square widths
below and construct the corresponding supports separately.

\begin{table}[htbp]
\centering
\caption{Octic characters treated by flag projections.
The two places are ordered as $1,3$.}\label{tab:octic-flags}
\small
\[
\begin{array}{c|c|cc|cc}
 \#& k&R&S&w&z_{\rm fib}\\ \hline
2^*&1&00000&23456&(4,4)&(0, 0)\\
2^*&2&00000&23456&(6,6)&(0, 0)\\
3^*&1&00000&13457&(4,4)&(0, 0)\\
3^*&2&00000&13457&(6,6)&(0, 0)\\
4^*&1&000004&123567&(4,4)&(1, 1)\\
4^*&2&126357&000040&(6,6)&(2, 2)\\
5&1&00001&24573&(4,3)&(0, -1)\\
5&2&00001&24537&(6,5)&(0, -1)\\
6&1&0000&3467&(3,3)&(0, 0)\\
6&2&0000&3467&(4,4)&(0, 0)\\
7&1&0000&2567&(3,3)&(0, 0)\\
7&2&0000&2567&(4,4)&(0, 0)\\
8&1&00002&13675&(3,3)&(1, 1)\\
8&2&00002&13657&(5,5)&(1, 1)\\
9&1&00101&23476&(4,2)&(0, 0)\\
10&1&0001&3567&(3,2)&(0, 1)\\
10&2&3567&0010&(4,2)&(0, 0)\\
11&1&00103&24657&(3,3)&(1, -1)\\
11&2&00103&24657&(5,5)&(1, -1)\\
12^*&1&00107&23456&(4,2)&(0, 0)\\
13&1&0002&4675&(3,2)&(0, 1)\\
13&2&0002&4657&(4,3)&(0, 1)\\
14^*&1&000&345&(2,2)&(0, 0)\\
15^*&1&000&246&(2,2)&(0, 0)\\
16^*&1&0004&2356&(2,2)&(1, -1)\\
17&1&000&237&(2,2)&(0, 0)\\
18^*&1&000222&134675&(4,4)&(1, 1)\\
18^*&2&002022&134657&(6,6)&(2, 2)\\
19^*&1&00206&31547&(2,2)&(2, 2)\\
\end{array}
\qquad
\begin{array}{c|c|cc|cc}
 \#& k&R&S&w&z_{\rm fib}\\ \hline
20^*&1&0004&1357&(2,2)&(1, 1)\\
22&1&0011&4567&(3,2)&(0, -1)\\
22&2&0011&4567&(4,2)&(0, -2)\\
23^*&1&00122&34675&(4,2)&(0, 0)\\
24&1&001&364&(2,1)&(0, 1)\\
25&1&0016&3457&(2,2)&(1, 1)\\
25&2&0016&3475&(3,2)&(1, 2)\\
26&1&001&256&(2,1)&(0, -1)\\
27&1&001&247&(2,2)&(0, 0)\\
28&1&0014&2357&(2,2)&(1, 1)\\
29&1&0015&2376&(2,2)&(1, 1)\\
30&1&002&365&(2,1)&(0, 1)\\
31&1&002&347&(2,2)&(0, 0)\\
32&1&00&57&(1,1)&(0, 0)\\
33&1&004&367&(1,1)&(1, 1)\\
34^*&1&0044&2567&(2,2)&(1, -1)\\
34^*&2&0044&2567&(2,2)&(2, -2)\\
35^*&1&0066&2347&(2,2)&(1, 1)\\
35^*&2&0066&3274&(2,2)&(2, 2)\\
36^*&1&0022&1357&(2,2)&(1, 1)\\
36^*&2&0022&1357&(2,2)&(2, 2)\\
37^*&1&00244&31567&(2,2)&(2, 2)\\
40^*&1&0125&3467&(2,2)&(1, 1)\\
41&1&013&457&(2,2)&(0, 0)\\
42&1&01&67&(1,0)&(0, 1)\\
43^*&1&0134&2567&(2,2)&(1, 1)\\
43^*&2&0134&2567&(2,2)&(2, 0)\\
\end{array}
\]
\end{table}

For $k=2$ in rows $4,10$ of Table~\ref{tab:octic-flags}
the displayed lists are interchanged. Negate each entry in
these two lines, keeping the order of the digits, and use
$1/t$ in the flag. The substitution $x\mapsto1/x$ replaces
$(r,s)$ by $(-s,-r)$, leaves $s-r$ unchanged and inverts the
product parameter. Since it introduces only a constant Kummer
factor, each step still compares with the original standard
representation. In calculating Hodge indices of
$V_b$ we always use the lists of height one.

The tuple $b$ is recovered by adjoining to $R$ the complement
of $S$ in the height-one lists. Table~\ref{tab:octic-other}
gives the ten remaining orbits.

\begin{table}[htbp]
\centering
\caption{Octic characters treated separately in
Section~\ref{octic:standards}.}\label{tab:octic-other}
\[
\begin{array}{c|cc|l}
\#&R&S&\text{description}\\ \hline
1&0000000&1234567&\text{diagonal invariants}\\
21&000444&123567&\text{induction from degree four}\\
38&012&456&\text{Clausen comparison}\\
39&012&357&\text{Clausen comparison}\\
44&024&567&\text{Clausen comparison}\\
45&0&4&\text{finite monodromy}\\
46&04&35&\text{finite monodromy}\\
47&06&37&\text{finite monodromy}\\
48&04&26&\text{finite monodromy}\\
49&0246&1357&\text{finite monodromy}
\end{array}
\]
\end{table}

To see that the tables are exhaustive, write $[x]$ for the
least nonnegative residue modulo eight. Every orbit has a
representative with $b_1=0$. For $0\le b_2\le\cdots\le b_7\le7$
the last entry is forced to be $b_8=[-\sum_{i<8}b_i]$.
The least representatives are precisely those with $b_8\ge b_7$
and
\[
            b\le_{\rm lex}\operatorname{sort}(u(b-a))
\]
for each entry $a$ of $b$ and each odd unit $u$. A
lexicographic minimum contains zero, so these translations
suffice. This gives the $49$ orbits in Tables~\ref{tab:octic-flags}
and~\ref{tab:octic-other}. Equality for some $a$ and $u=-1$
gives the stars in Table~\ref{tab:octic-flags}. Only rows $21,48,49$ are
invariant under translation by four. This detects every
nontrivial period, since every nonzero subgroup contains four.

For Table~\ref{tab:octic-flags} retain $m_k=k(\rho-k)$ and
$c_k=\binom{k}{2}$ from Section~\ref{dwse:o:sx25:columns}.
Put $m=\lfloor\rho/2\rfloor$
and $J=\{0,2,\ldots,2m-2\}$. Number the entries of each
list starting at zero. By \eqref{dwse:o:sx25:square} the
four-point exponents for $j\in J$, in eighths, form the list
\[
         q_j=(s_j-r_j,r_j-s_{j-k},
                         s_{j-k}-r_{j-1},r_{j-1}-s_j).
\]
For $u=1,3$ the first Hodge indices of $V_b$ in increasing
order are
\[
     h=\operatorname{sort}\left(
          7-\tfrac18\sum_i[u(b_i-y)]\ :\ y\in S\right).
\]
The admissible shifts at the Fermat point are exactly
the $y\in S$. By the residue description \cite{GriffithsRes},
a shift of residue sum eight gives a holomorphic form.
The dimensions remain constant on the smooth pencil.
Let $M_k^+$ and $M_k^-$ be the sums of the largest and
smallest $k$ entries of $h$, respectively. Then
$w_u=M_k^+-M_k^-$ and $z_u=M_k^++M_k^--6k$. If $d_{j,u}$ denotes the centre of the
$j$th four-point factor, its width is $1-|d_{j,u}|$.
The orderings in Table~\ref{tab:octic-flags} give
\begin{equation}\label{octic:flag-identities}
\begin{aligned}
   w_u &= m_k-\sum_{j\in J}|d_{j,u}|,
   &d_{j,u}&=2-\tfrac18\sum_{a\in q_j}[ua],\\
   z_u &= z_{{\rm fib},u}
          +\tfrac14\sum_{i=0}^{\rho-1}\sum_{l=0}^{k-1}
                         (4-[u(r_i-s_{i-l})]),
   &z_{{\rm fib},u}&=\sum_{j\in J}d_{j,u},\\
   m_k&=\max_{v=1,3}(w_v+|z_{{\rm fib},v}|).
\end{aligned}
\end{equation}
For instance, in row $37$ the two four-point lists are
$3131$ and $3113$. Both are definite of positive sign at
both places. Thus $z_{\rm fib}=(2,2)$, whereas the first
indices $h=(2,3,3,3,4)$ give $w=(2,2)$ and $z=(0,0)$.
Before the Fermat correction the four-dimensional model
has interval $[2,4]$ at both embeddings and hence a top form.
The correction cancels the centre, giving level two.

\Needspace{14\baselineskip}
\paragraph{Dimensions at each coniveau.}\label{octic:dimensions}
For each of the $49$ rows let $\mathscr O_b$ be the set of
\emph{distinct sorted tuples} obtained by translating $b$ by
any residue and multiplying by any unit modulo eight. Denote
the multiplicity of the residue $j$ in $\tau$ by $e_j(\tau)$. The
dimension contributed by this row to primitive $H^6$ is
\[
             \frac{|S|}{8}
             \sum_{\tau\in\mathscr O_b}
             \frac{8!}{\prod_{j=0}^7 e_j(\tau)!}.
\]
The multinomial coefficient restores the ordered tuples.
Translation acts freely on ordered tuples, even when the
sorted tuple has a period. Each resulting character has
multiplicity $|S|$, the number of admissible shifts at the
Fermat point. To compute Hodge coniveau take the minimum first
index in the displayed formula for $h$ over all four units.
Equivalently, take the minimum of $\min h$ and $6-\max h$
over the two representatives $1,3$. Grouping the rows gives
\[
\begin{array}{c|rrrr|r}
 \text{Hodge coniveau}&0&1&2&3&\text{Total}\\ \hline
 \text{Number of rows}&1&15&28&5&49\\
 \text{Dimension}&7&76\,244&571\,270&73\,080&720\,601
\end{array}
\]
As an example, row~12 has representative $00001177$,
with index lists $(1,2,3,4,5)$ and $(2,3,3,3,4)$. Its
coniveau is one. On taking the second exterior power the
two widths are $(5+4)-(1+2)=6$ and $(4+3)-(2+3)=2$.
Row~23 has the same two lists of indices and hence the same
widths $(6,2)$. In row~9 the second list is $(2,2,3,3,4)$,
giving widths $(6,3)$. For these three exterior squares the
projection of Proposition~\ref{dwse:o:sx25:lines} has base
dimension $6-2=4$, already larger than the width at place~$3$.
For rows~9 and~23 we use other flag projections in
Section~\ref{dwse:o:ax25:ofive}. For row~12 we use Clifford
multiplication in Section~\ref{dwse:o:ax25:osummary}.

\subsection{Supports for the columns in the flag table}
\label{octic:table-support}

For the columns of Table~\ref{tab:octic-flags}, the proof of
Proposition~\ref{dwse:o:sx25:flag} applies with the Fermat list
\[
              I_k\sqcup(1/2)^{\sqcup7k}
\]
and twist $k\rho-c_k$. Here
$\sum_i(r_i-s_i)=1/2$ in $\Q/\Z$ after division by eight.
The seven halves in each step restore the zero-sum condition
and contribute zero to the Hodge difference. The weight of
the resulting tensor is
$m_k+k\rho+7k-2(k\rho-c_k)=6k$. The ordered
comparisons act between standard moving systems with
irreducible connected monodromy, which gives the scalar
compatibility used for the flag. In this table the connected
groups are $\SL_{\rho}$ or $\SO_{\rho}$ by \cite[\S20]{ZhengDwork}.
The pairs have no translation period, the local monodromy at $t=1$
is a reflection and positive width at some embedding excludes
strict interlacing at every embedding. In particular
the connected group in the two-dimensional rows is
$\SL_2$. The orthogonal rank-four middle columns are the
sum of their two simple halves. The indices of $V_b$ are $2334$ in these cases. Consequently both halves have
the same two extremes as the whole exterior square.
For $\SO_6$ the second column is irreducible.

By the Fermat calculation the double sum in the formula
for $z_u$ is the Hodge difference of the Fermat line.
Removing this line and its Tate twist leaves an effective
summand of weight $m_k$ with centre $z_{{\rm fib},u}$ and
width $w_u$. Since $w_u+|z_{{\rm fib},u}|=m_k$ at some
place, either that embedding or its conjugate has a top
form on each simple summand of the $m_k$-dimensional model. Simplicity follows at
a very general parameter from irreducibility under the connected
monodromy, using the very general monodromy lemma of \cite{ZhengDwork}.
For a split column we apply the top-form test to both
summands and use the entire column. When separating the two
halves on powers we use algebraicity of the Hodge projectors
by \cite[Corollary~22.2]{ZhengDwork}. This is one use of
the CM theorem in Theorem~\ref{dwse:o:ax25:osquare}.

Proposition~\ref{dwse:o:sx25:lines} gives a projection with base
dimension $m_k-m$ and $m$ four-point curves in the fibre.
The character on the base alone contributes weight zero.
One may use the independent root covers of all the linear
factors, together with roots of the base units. They dominate the cyclic quotient on a dense open and
the projected comparison there is finite trace and
pullback. Graph closures and normalized transposes give the
comparison on the indicated projective summand by the
top-form test in Proposition~\ref{dwse:o:ax25:spreadprop}. In
detail, the cyclic quotient on this open is given by
multiplying powers of the chosen roots. Including the
constant choices of roots accounts for any disconnected
covers. Each compactified four-point curve is smooth proper
over a dense open of the base and has the specified character
only in degree one, since all four labels are nonzero.
The relative projector is the product of the deck projectors
and the finite character on the base. By the first identity in \eqref{octic:flag-identities},
adding $[0,m_k-m]$ to the Hodge intervals of these fibres
gives exactly the required intervals. This
also follows from Lemma~\ref{dwse:o:hp25:exact}, using the top
form at one embedding in its proof.

Apply Proposition~\ref{dwse:o:ax25:o8curves} to the product of all
four-point factors and the constant lines from the comparisons.
All Fermat lists split into three-point lines by the Fermat
join, inserting inverse pairs if necessary. The level of the tensor product is the sum of the base
dimensions and the level of the tensor on the fibres,
since the K\"unneth intervals add at each place before the
maximum is taken. Proposition~\ref{dwse:o:ax25:spreadprop} now supplies
the supported projector. Passing through the split comparisons
with their Tate shifts gives the claimed support on the
original product. The same applies to dual columns by
polarization and the determinant, and to the Cartan component
by equality of its extremal indices with those of the tensor product.

\subsection{The remaining standard representations}
\label{octic:standards}

Row $1$ is the diagonal-invariant system of
\cite[\S24.1]{ZhengDwork}. In row $21$ both lists have
period four. By \cite[Lemma~19.2]{ZhengDwork} $V_b$ splits, up to a Fermat line and twist, into the two quartic
systems with lists $000,123$ in fourths at $y=\pm\psi^{-4}$.
Their groups are independent, since the nontrivial local monodromies
above $y=1$ occur at disjoint sets of parameters. Both
systems have width two at every embedding. The character
$(0,0,0,0,4,4,4,4)$ has Hodge indices $2,2,3,3,4,4$ at both
places, while each quartic system has indices $0,1,2$.
Thus the correcting line has zero Hodge difference at both
places. Its conductor divides eight, so the Fermat join and
Proposition~\ref{dwse:o:ax25:o8curves} identify it algebraically
with a Tate twist.
Rows $45$--$49$ have finite monodromy by strict interlacing
at both places. In each row the finite system has one
nontrivial eigenvalue at $t=1$, namely $-1$. Its interior
list is a single half. The comparison of \cite[\S13]{ZhengDwork}
with its Artin fibre $A$ gives
\[
 V_b\simeq A\otimes\mathcal J((1/2)^{\sqcup8})(1)
            \simeq A(-3).
\]
The seven halves from the octic and the half from the finite
system cancel in four inverse pairs. This deals with all
five rows of level zero using only point classes and Tate twists.

For rows $38,39,44$ use the geometric Clausen comparison
\cite[\S20.1]{ZhengDwork}. In row $38$ the underlying
rank-two system has lists $01,67$ in eighths, whose
symmetric-square lists are $012,456$. Proposition~\ref{dwse:o:ax25:opdesc}
gives the descent for the other two systems.
In the pairing order of \cite[\S20.1]{ZhengDwork}, the lists
of differences $r_i-s_i$ in eighths for rows $38,39,44$ are
$(2,6,4),(1,7,4),(1,7,4)$, respectively. With the seven
halves each is a union of inverse pairs. The additional
factor in the Clausen comparison is a rank-one Kummer local
system of finite order in $t$, trivialized at a fixed
parameter by choosing roots. Thus after the descent the
only constant corrections are Tate twists. At each embedding
the trace-zero endomorphisms have the same extreme Hodge
indices as the entire endomorphism space. At a definite place
both intervals consist of a single point. We can therefore
construct the support on the full product of the rank-two
systems and their duals and then project to trace zero.

In Theorem~\ref{dwse:o:ax25:octindep}, each octic
parameter supplies at most one moving standard
representation in each K\"unneth component
with fixed labels. Its connected geometric representation
is irreducible, after splitting row $21$ as above. The
groups act independently by taking loops in individual
parameter directions. A rational Hodge substructure at
a jointly very general tuple is stable under that connected
group. Its projection to any one such constituent is
therefore zero or the full constituent, and the same
holds for the simultaneous conjugates. Thus each nonzero
projected orbit has level at most the level of the given
substructure. The established supports on the projected
orbits suffice after summing and taking conjugates.
The ambient Tate factors are supplied by hyperplanes.
Additional diagonal-invariant powers at the other
parameters are treated by the invariant columns of
\cite[\S24.1]{ZhengDwork}. Their widths do not depend on
the embedding and their centres vanish. The Cartan decomposition and the algebraic
projectors there give exactly the same projection argument.
These additional summands require no appeal to the CM
theorem by \cite[Theorem~24.1]{ZhengDwork}. The weight-one
CM identifications in Section~\ref{dwse:o:ax25:op}
use only the Lefschetz $(1,1)$ theorem. This proves
Theorem~\ref{dwse:o:ax25:octindep}.
\subsection{Rank-five and rank-four characters from K3 surfaces}
\label{dwse:o:ax25:ok3}

In rows $20$ and $37$ the exterior square has level two,
while the flag varieties have dimensions four and six,
respectively. We realize $V_b(2)$ for row~20 on a double plane
and for row~37 on an elliptic K3 surface. For both surfaces
the relevant quadratic space contains two hyperbolic planes.

\begin{lem}\label{dwse:o:ax25:k3split}
Let a rational Hodge summand $T$ of a projective K3 surface
contain the period line and have signature $(2,r-2)$ for
$r=4$ or $5$. If it contains two hyperbolic planes over $\Q$,
the summand $(\bigwedge^2T)(1)$ is realized in degree two
on abelian varieties by algebraic correspondences with
algebraic inverses on their images.
\end{lem}

\begin{proof}
In rank four this is \cite[Lemma~24.7]{ZhengDwork}.
In rank five write the form as two hyperbolic planes and a
negative line. Choose a positive integer $d$ giving the square
class $-4d$ of that line. In the exterior square of a rational
four-space with integral basis take the primitive complement
of an alternating form of type $(1,d)$, using exterior product
as the symmetric pairing. This complement has two hyperbolic
planes and a line of square $-2d$, by pairing the exterior
basis elements. Double the pairing to get the prescribed $T$.
Transport the period to this model. Since the period has square zero, it is
decomposable. Its positive pairing with its conjugate makes
the corresponding two-plane transverse to its conjugate.
They define a weight-one Hodge structure and the alternating
form has type $(1,1)$. It is a polarization after a possible
sign change. In complex coordinates the square of this real
form is a positive multiple of the period times its conjugate,
so its Hermitian matrix has positive determinant.
This gives a polarized abelian surface $A$.

Use its Kummer surface. The quotient after blowing up the
sixteen fixed points gives on the primitive part precisely
the doubled pairing. The period-preserving rational isometry
between the two subspaces extends by Witt's theorem to a
Hodge isometry of the rational K3 lattices. The complements
are algebraic by the Lefschetz $(1,1)$ theorem. Buskin's theorem \cite{Buskin} gives
the comparison and its inverse as in \cite{ZhengDwork}.
For $H_A=H^1(A)$ the derived action gives an isomorphism
\[
  \Sym^2H_A(1)\simeq\mathfrak{sp}(H_A)
         \longrightarrow \mathfrak{so}(\bigwedge^2_0H_A)
          \simeq\big(\bigwedge^2(\bigwedge^2_0H_A)\big)(2).
\]
The middle map is nonzero, has simple source and both sides
have dimension ten. It differentiates the exterior square,
so it uses only permutations, contractions, and the
polarization and its inverse. These are algebraic by the
diagonal, divisors and the inverse polarization isogeny.
The inverse is obtained from the transpose for the trace
forms, divided by a nonzero scalar. This proves the statement
using degree two of $A^2$.
\end{proof}

\begin{prop}\label{dwse:o:ax25:k3columns}
For rows $20$ and $37$ the second column has a split source of
dimension two at very general parameters. It has both Hodge
extremes there at every embedding after the Tate correction.
These columns can be added without restriction to the products
in Section~\ref{octic:table-support}. For row $19$ the second
column has support of level four, again compatible with these
products.
\end{prop}

\begin{proof}
For $19$ the indices are $22344$ at both places. Its second
column has width four, equal to that of two copies of the
standard representation. Use the tensor-square support and the exterior
projector.

\paragraph{Row $20$.}
The lists $0004,1357$ in eighths have signed difference
$2C_1+C_2+C_4-C_8$, where $C_j$ denotes the full list of
$j$th roots. The gamma model in \cite{ZhengDwork} for $(1,1,2,4,-8)$,
up to the constant comparison, is
\[
          x+y+p+q=1,\qquad xyp^2q^4=c t,
           \qquad c=2^2 4^4/8^8,\qquad t=\psi^{-8}.
\]
Here the gamma model and the octic have only halves in their
interior lists, so the correction is Tate. Put $b=pq$ and
$u=(x-y)pq^2$. This gives the open double plane
\[
          u^2=F^2-4ct,\qquad F=b(q-q^2-b).
\]
The two branch cubics, homogenized with $z$,
are $F=\pm 2\sqrt{ct}\, z^3$. They are smooth. On $z=1$
the only critical point with nonzero value is
$(b,q)=(1/8,1/2)$, giving $t=1$. At infinity the two
points are $[b:q:z]=[0:1:0]$ and $[1:0:0]$.
The partial derivatives in $b$ and $z$, respectively,
are nonzero there. The two cubics meet with multiplicities
three and six, since $z$ has orders one and two on $F=0$
at these points. The double plane therefore has rational
double points of types $A_5,A_{11}$. Its resolution is a
K3 surface by the double-cover formula.
As in the gamma comparison of \cite{ZhengDwork}, restriction modulo boundary
divisors in degree two identifies the rank-four summand $T$
and contains the period line. The boundary span is nondegenerate
by the line at infinity and the Hodge index theorem, giving
the algebraic projector by the inverse intersection matrix.

On $T$ let $A$ be the local monodromy at zero and $B$
the inverse of the local monodromy at infinity. At zero
the two Jordan sizes are three and one. The square of
$\log(A^2)$ has a nonzero isotropic image.
At infinity $B$ has characteristic polynomial $X^4+1$.
Thus $B-B^{-1}$ is skew-adjoint of determinant four,
so the determinant of the symmetric form is a square
by passing to the associated alternating form.
Splitting off a hyperbolic plane through the isotropic line
leaves a binary form of determinant $-1$ modulo squares.
It is therefore another hyperbolic plane.
Lemma~\ref{dwse:o:ax25:k3split} now applies.

\paragraph{Row $37$.}
The lists are $00244,13567$ in eighths. In the notation of
the comparison without suspension \cite[\S35.4]{ZhengDwork},
let $V$ be the direct sum of three finite systems on the multiplicative line. The first
two are pushforwards of $[1-v]^{1/4}$ and $[1-v]^{3/4}$
under $v\mapsto v^2$. The last is
$[u]^{1/4}[1-u]^{1/2}$. Each has a single vanishing direction
at one, and their respective lists for the monodromy
at zero and inverse monodromy at infinity
are
\[
                  (04,15),\qquad(04,37),\qquad(2,6).
\]
All entries are disjoint across the two ends. Thus their
projected determinant product $T_V(t)$ has rank five and
weight two. The replacement of the octic summand by $T_V(t)$
has only a Tate correction. The new interior list
$(1/4,3/4,1/2)$ pairs against the seven halves by cancellation.
By the direct-sum shuffle in \cite{ZhengDwork} each of the three
factors occurs once. Ordering them gives the surface
\[
        v^2 w^2 u=t,\qquad
        [1-v]^{1/4}[1-w]^{3/4}[u]^{1/4}[1-u]^{1/2}.
\]
The finite pushforwards record the two independent
square roots, and projecting the shuffled object on this
order and summing its translates compose to a nonzero scalar
on the projected summand. With $x=vw$ the coefficient is,
up to a constant in $t$,
\[
            [1-v]^{1/4}[1-w]^{3/4}
                          [x(x^2-t)]^{1/2}.
\]
In particular the curve variation over $x$ is the ordered
rank-two $E_{00;13}(x)$, with lists in fourths, times the
displayed quadratic twist.

This rank-two variation is compared to
\[
                Y^2=X(X^2+2X+x)
\]
in degree one by algebraic correspondences compatible with
the twist. The discriminant and $c_4$ of this Weierstrass
model are $64x^2(1-x)$ and $16(4-3x)$.
The fibres at zero, one and infinity have types
$I_2,I_1,\mathrm{III}^*$, respectively, by the minimal
Weierstrass charts. Their rank-two monodromies have the
given end lists and a transvection at one. The lists are
disjoint, hence rigidity gives an isomorphism of local systems.
The four-point character of the ordered product is indefinite at
each embedding, by its unipotent monodromy or by the four
exponents. The line of intertwiners has type $(0,0)$ by
the fixed-part theorem. The isomorphism cannot
translate the equal extreme indices. The same is true
at conjugate labels. The Lefschetz $(1,1)$ theorem on products of curves
therefore supplies both directions. Spread the divisors over
the $x$-line by a multisection and trace, since a fixed
intertwiner gives a single-valued section. Equivalently one
can first work on a finite cover carrying the chosen divisors
and average the intertwiner identity. Tensoring with the
quadratic character on both sides is algebraic by the graphs
on its double cover and the sign projector.

The corresponding elliptic surface over the $x$-line has
fibres $I_2^*,I_1,\mathrm{III},I_0^*,I_0^*$ at
$0,1,\infty,\sqrt t,-\sqrt t$. The twist changes
the reduction at the four places where $x(x^2-t)$ has odd valuation. Its Euler characteristic is $8+1+3+6+6=24$.
It has a section, so the canonical bundle and irregularity
formulas for an elliptic surface over $\PP^1$ give a K3
surface. Let $T$ be the orthogonal complement of the fibre,
zero section and nonidentity fibre components. This is a
rational algebraic direct summand of rank
$22-2-6-1-4-4=5$.
It contains the period. It identifies with the parabolic
cohomology of the twisted elliptic system. For instance
restrict to the affine smooth locus of the fibration.
The image in $H^0(R^2)$ is zero by the fibre pairing, and
both restriction and the lifting to compact supports are
controlled by the removed fibre components. Specifically the
restriction kernel is generated by the classes of those
components. Orthogonality to every component permits a lift
to compact supports. On degree one of the fibres one
may use the relative projectors from the section. Thus
restriction gives an injection into the compact-to-ordinary
image on the base. Its dimension is five, by the rank drops
$2,1,2,2,2$ with neither invariants nor coinvariants.

To extend this comparison to the projective summands,
observe that at a very general $t$ the rank-five
$T_V(t)$ is simple and contains the top and bottom types
at all embeddings, by \cite{ZhengDwork} and the indices $23334$.
On the ordered surface use a smooth projective model
of the family of compact curves over a dense affine open of
the $x$-line. Graph closure of the open identification with
the ordered product and its normalized inverse compare the
specified summand by the top-form boundary test, including
the deck projections. By the same test and the one-row
Leray calculation in Proposition~\ref{dwse:o:ax25:spreadprop} its
restriction injects into the compact-to-ordinary image with
the indicated rank-two coefficient. This image has dimension
five by the preceding calculation. The two curve comparisons
therefore identify the two parabolic images. Close the
relative cycles over the base diagonal and compose on
the two sides with the respective projectors. Restriction commutes with the actions because
both projections are proper over the common open. On the
ordered side the projector kills any boundary error by
the top-form test. On the elliptic side it kills it by
the definition of $T$. This proves the algebraic comparison
and its inverse. The constructions spread on a parameter
open after finite base change.

Finally the rank-five rational local system in this K3 family
has the monodromy of $T_V$ after a common finite base change.
The same restriction and curve comparisons are
relative. At zero the original lists give Jordan sizes
$2,2,1$, with the two double blocks at exponents $0,1/2$.
The unipotent logarithm after finite base change has square
zero and rank two. It is skew for the K3 pairing, so its
image is a rational isotropic plane. This gives the two
hyperbolic planes needed for Lemma~\ref{dwse:o:ax25:k3split}.
For either K3 comparison the resulting second column has
both extreme types in degree two at every embedding.
It therefore adds two to the width at each embedding and
leaves the centre unchanged. The supported projectors combine
by exterior product.
\end{proof}
\subsection{Exterior squares and fibres of the multiplication map}
\label{dwse:o:ax25:otorus}

On the square of a cyclic cover of a two-dimensional torus,
coordinatewise multiplication is invariant under exchange of
the two factors. We shall bound the exponents of a holomorphic
form on a general fibre to prove that the involution acts
trivially on such forms. For a Laurent polynomial $G$ define
$\delta_v(G)$ as the difference between the largest and smallest
values of $\langle v,m\rangle$ on its monomials $z^m$.

\begin{lem}\label{dwse:o:ax25:torsquare}
Let $X$ be a smooth projective model of the cyclic cover
obtained by adjoining a root of a rational function on a
two-dimensional torus. Suppose the chosen character on
coordinates $z_1,z_2$ has the form
\[
    [z_1]^a[z_2]^b\prod_i[G_i(z_1,z_2)]^{\alpha_i}
\]
with $a,b,\alpha_i\in\Q$, $\alpha_i$ nonintegral and $\prod G_i$
square-free on the torus. For each primitive conjugate $u$
suppose there is a finite set of primitive integral directions
$v$ for which the simultaneous inequalities
\[
    |\langle v,m\rangle|<
                \sum_i (1-\{u \alpha_i\}) \delta_v(G_i)
\]
admit no nonzero $m\in\Z^2$. For each primitive conjugate of
the character, the exterior square of its degree-two
summand has geometric coniveau at least one on $X^2$.
The same support assertion holds for a split subspace of this
summand.
\end{lem}

\begin{proof}
Work over the two-parameter family
$z_1z'_1=p_1$, $z_2z'_2=p_2$ on the product. Resolve its
graph equivariantly. On a general smooth fibre, a holomorphic
two-form in the indicated character on both factors has
the expression
\[
    D(z)\,(z_1z'_1)^{ua}(z_2z'_2)^{ub}
    \prod_i \big(G_i(z)G_i(z')\big)^{\{u \alpha_i\}-1}
                  d\log z_1\wedge d\log z_2 .
\]
On the torus function field one may take the two
chosen root functions, each divided by its branch polynomial.
Their product gives the indicated prefactor and is symmetric.
This argument also works on the full root algebra if the
general fibre is disconnected. The two branch sets on the
torus have no common component for general $p$. Regularity at
the generic points of all divisors there implies that $D$ is
a Laurent polynomial.

At a toric valuation $v$ of the $z$-torus, the two logarithms
give a logarithmic volume, also after ramification. The product
$G_i(z)G_i(p/z)$ has valuation minus the width $\delta_v(G_i)$ in
that direction. Thus for each monomial $z^m$ of $D$ one must
have
\[
               \langle v,m\rangle+\sum_i (1-\{u \alpha_i\})\delta_v(G_i)>0.
\]
Take a toric subdivision containing the specified primitive
directions and their negatives, and use a common resolution.
Distinct leading monomials on a toric divisor cannot cancel
identically. Applying the inequality to $v$ and $-v$ gives the
absolute-value bound in the hypothesis, hence $m=0$.
A holomorphic eigenform is therefore invariant
under the swap, since both logarithmic differentials change
sign. This holds simultaneously for all primitive conjugates.
The projected anti-invariant degree two of each general fibre
is consequently generated by divisors.

To pass to degree four resolve also over a smooth affine open
of the parameter surface and write $R^j$ for the fibre
cohomology there. Use the deck and swap projector, taking
the full rational orbit. The term $H^2(R^2)$ has divisor
support after the same finite-base-change and spread argument
as in Lemma~\ref{dwse:o:ax25:opl}. The terms $H^1(R^3)$ and
$H^0(R^4)$ are supplied by cup product with a relative
invariant ample class and its square, using hard Lefschetz
and degeneration of the Leray spectral sequence for smooth
projective morphisms. On the associated
graded of Leray these are the isomorphisms from $H^1(R^1)$
and $H^0(R^0)$, and classes there lift to the total space.
All terms of base degree greater than two vanish by affineness.
Subtracting supported lifts along the filtration gives
divisor support on the open. The omitted boundary also has
divisor support. Pushing down the resolution and using the
K\"unneth projector of the product recovers the asserted
support, since swapping two degree-two factors has positive
cohomological sign. For the K\"unneth projection one may use
the algebraic projectors of a smooth projective surface.
\end{proof}

\begin{rem}
It suffices that the right side of the inequality in
Lemma~\ref{dwse:o:ax25:torsquare} be at most one in two
independent directions. For a character $[G]^{1/2}$ this
holds if $\delta_v(G)\le2$ in both directions. For
$[G/H]^\alpha$ with $\alpha\notin\Z$ it suffices that
$\delta_v(G),\delta_v(H)\le1$ in both directions, since
the two coefficients in the bound add to one.
\end{rem}

\begin{prop}\label{dwse:o:ax25:osqrt}
The second columns of rows $16$ and $40$, including both
orthogonal halves, have supports of level two. They may
be included in the products of Section~\ref{octic:table-support}.
\end{prop}

\begin{proof}
For $16$ use the induced pair $04,26$ in eighths. The
pushforward of $[1-u]^{1/2}$ by squaring has these spectra.
Pair the remaining entries as $(0,3)$ and $(0,5)$.
As for row $37$ the comparison without suspension of \cite{ZhengDwork}
now has only a Tate correction, since its interior list
is $(4,3,5)$ in eighths. The ordered surface is obtained
by taking an eighth root of
\[
         (1-u)^4(1-v)^3(1-t/(u^2v))^5 .
\]
Put $\mathcal R=(v-t/u^2)/(v(1-v))$.
For the root coordinate $z$, set $\kappa=z/(1-v)$ and
$\omega=\kappa^5/((1-u)^2\mathcal R^3)$. Thus
\[
       \kappa^8=(1-u)^4\mathcal R^5,\qquad \omega^8=(1-u)^4\mathcal R .
\]
This is a birational substitution, since five is a unit
modulo eight. Write $s=\omega^2/(1-u)$, so $s^4=\mathcal R$.
The two roots of the quadratic in $v$ are separated by
\[
       Y=\frac{u(2s^4v+1-s^4)}{s^2},
       \qquad Y^2=u^2(s^2-s^{-2})^2+4t .
\]
Choose $c^2=t$ and put
$q=(Y+u(s^2-s^{-2}))/(2c)$, $r=q/s^2$, $Z=s^4$.
The new torus coordinates are $Z,r$. Substitution gives
\[
 u=c\,\frac{Zr-1/r}{Z-1},\qquad
           \omega^8=Z\left(\frac{Z(1-cr)-(1-c/r)}{Z-1}\right)^4 .
\]
Conversely $\omega,u$ recover $s$ and then $q,Y,v$.
The deck action fixes $Z,r$ and changes its primitive
label by a unit. Up to a rational square in the expression
under the square root, the branch polynomial of
Lemma~\ref{dwse:o:ax25:torsquare} is
\[
                 G=(Z-1)\big(Z(1-cr)-(1-c/r)\big).
\]
Both coordinate widths are two and $G$ is square-free
for $t\ne0,1$.

For $40$ take the induced pair $15,37$ in eighths,
the pushforward of $[u]^{1/4}[1-u]^{1/2}$ under squaring.
The remaining pairings are $0,4$ and $2,6$.
The interior list is three halves. Their ordered product
has character
\[
     [u]^{1/4}[1-u]^{1/2}
     [1-v]^{1/2}[t/(u^2v)]^{1/4}[1-t/(u^2v)]^{1/2}.
\]
With $V=uv$ the fourth power, modulo fourth powers and
constants, is
\[
                   V\big((1-u)(u-V)(uV-t)\big)^2.
\]
Choose coordinates $\eta=u-1,V$, so the first factor $1-u$
is monomial. The remaining branch polynomial
$G=(\eta+1-V)((\eta+1)V-t)$ has both coordinate widths two
and is square-free.

In both cases the projected ordered surface gives the
normalized representation $V_b(2)$ with Hodge indices $0,1,1,2$ at every
place. The shuffle and ordered comparison are as for
row $37$. Graphs on dense opens are sufficient on these
representations by the boundary argument of
Proposition~\ref{dwse:o:ax25:spreadprop}. In particular one
may take the cyclic quotient of the full cover by the kernel
of the character before using these coordinates. On the open
the two maps are pullback and normalized trace, and the
projector kills the boundary contribution on the compact model. Apply Lemma~\ref{dwse:o:ax25:torsquare} and transfer the
support by the projected correspondence. Each half of
the second column has both extremal types after twisting.
The resulting level two therefore combines additively
with every other level in the product assertion.
\end{proof}

\begin{prop}\label{dwse:o:ax25:o29}
The second column of row $29$ also has support of level two
and can be included in the same products.
\end{prop}
\begin{proof}
Use the root cover of the gamma model in \cite{ZhengDwork} with
\[
       \gamma=(1,1,2,-2,-2),\qquad
       \alpha=(0,0,2,-4,-6)/8 .
\]
The exponents sum to zero modulo one. Solving
$\gamma_i z=\alpha_i$ at each end gives $0015,2367$ in
eighths with no cancellation. The interior list consists
of three halves. The nonboundary summand thus gives the
representation $V_b(2)$ of weight two, with all comparisons
algebraic. In the torus take coordinates
\[
                 x+y+v=1+w,\qquad xyv^2=tw^2/4,
                      \qquad [v]^{1/4}[w]^{-3/4}.
\]
Put $c^2=t/4$, $U=cw/v$, $B=x/U$. Then $y=U/B$ and
\[
               v=\frac{1-U(B+B^{-1})}{1-U/c}.
\]
The character becomes, up to a constant,
\[
        [U]^{1/4}\big[(1-U/c)(1-U(B+B^{-1}))\big]^{1/2}.
\]
The polynomial has widths two and two. The representation $V_b(2)$ has both extreme degree-two types at all places.
Thus the same top-form graph comparison and
Lemma~\ref{dwse:o:ax25:torsquare} apply, and its second column
has both extreme differences in level two.
\end{proof}

\begin{prop}\label{dwse:o:ax25:o28}
The second column of row $28$ has support of level two,
compatible with the products of Section~\ref{octic:table-support}.
\end{prop}

\begin{proof}
Use the finite rank-two system with lists $04,37$ in eighths,
the pushforward of $[1-x]^{6/8}$ by squaring. At zero its
exponents are $0,1/2$. For the inverse monodromy at infinity
they solve $2a=6/8$ in $\Q/\Z$. At one only the sheet
through $x=1$ contributes a nontrivial exponent.
Pair the remaining entries as $(0,5)$ and $(1,2)$.
Let $V'$ be the direct sum of the rank-two system and the
two rank-one systems from these pairs. In the notation of
\cite[\S\S21, 23, 35.4]{ZhengDwork}, let $T'=T_{V'}(t)$ be the
summand of the threefold multiplicative product obtained by
alternating the three local vanishing-cycle factors.
Its end lists are $0014,2357$ and its interior list is
$(6,5,1)$ in eighths.
Each summand has rank drop one at $t=1$, so no rescaling
of $t$ is needed. The comparison without suspension
\cite[\S\S21, 23, 35.4]{ZhengDwork}, from the octic to this
product, reads
\[
 T'\simeq V_b\otimes\mathcal J(6,5,1,4^{\sqcup7})(7).
\]
Here the common list of differences $r_i-s_i$ cancels
against its negative, and negation fixes each half.
Of the seven halves in the
octic list, six cancel in pairs.
The list $(6,5,1,4)$ has residue sum sixteen at both $1$ and
$3$, so the correction is Tate. Inserting $5,3$ splits
it into the three-point lists $(6,5,5)$ and $(3,1,4)$ with
opposite signs at both places. Their product is algebraically
Tate by Proposition~\ref{dwse:o:ax25:o8curves}. Thus
$T'\simeq V_b(2)$, since the Fermat line before twisting
has weight ten.

In the determinant of the three vanishing directions only
the six orderings using each direction once occur. As in row
$37$, projection to one ordering gives a split inclusion into
the cohomology of the ordered surface. The retraction is the
sum over the six orderings with the signs of the determinant
projection, normalized to be the identity on $T'$. On that
surface set $z=t/(x^2y)$. The eighth power of the root
coordinate is
\[
 (1-x)^6(1-y)^5 z(1-z)
       =t x^{-4}y^{-2}(1-x)^6(1-y)^5(x^2y-t).
\]
On the common open we may take independent eighth
roots of $1-x,1-y,z,1-z$ and multiply them with powers
$6,5,1,1$. This realizes the cyclic cover as the quotient by
the kernel of the corresponding surjective map
$\mu_8^4\to\mu_8$. Pullback of trace is the sum over this
kernel, hence $8^3$ times the identity on the chosen character.
On the projective models the same normalized composite acts
as the identity after projection to $T'$. The error restricts
to zero, and the kernel of restriction consists of divisor
classes, killed by the projection since $T'$ is simple with
a top form at a very general parameter.
The three nonmonomial factors are reduced and pairwise
coprime on the torus. In directions $(1,0),(0,1),(1,-2)$
their width triples are $(1,0,2),(0,1,1),(1,2,0)$,
respectively. For $m=(a,b)$ put
$c_j=8-[uj]$ for $j=6,5,1$. Multiplying the strict
inequalities in Lemma~\ref{dwse:o:ax25:torsquare} by eight gives
\[
 8|a|<c_6+2c_1,\qquad 8|b|<c_5+c_1,\qquad
 8|a-2b|<c_6+2c_5 .
\]
The right sides are
\[
\begin{array}{c|rrr}
 u&c_6+2c_1&c_5+c_1&c_6+2c_5\\ \hline
 1&16&10&8\\
 3&16&6&8\\
 5&8&10&16\\
 7&8&6&16
\end{array}
\]
The third direction is essential for this argument. For $u=1$
the first two inequalities alone would still allow $(1,0)$.
In the first two rows the third inequality forces $a=2b$
and the first gives $|a|<2$. In the last two
$a=0$ and $|2b|<2$. Thus only the constant monomial can
occur at any embedding. As in
Proposition~\ref{dwse:o:ax25:osqrt}, $V_b(2)$ has
indices $0,1,1,2$ everywhere, so the open comparisons
suffice and the supported second column has both extremes
at every embedding.
\end{proof}
\subsection{Three four-point curves with a common pair of exponents}
\label{dwse:o:ax25:othree}

For the middle exterior powers in rows $4,18$ we need three
four-point factors definite at both places. The projection of
Proposition~\ref{dwse:o:sx25:lines} uses different pairs of
endpoint exponents. By fixing the cross-ratios of two four-point curves
we obtain a third curve involving the same pair.

\begin{lem}\label{dwse:o:ax25:three}
On $\Gr(3,6)$ in the cyclic model of
Proposition~\ref{dwse:o:sx25:lines}, there is a rational projection
to a six-dimensional base with generic fibre birational to
a product of three lines. Up to a factor from the base,
the character is the product of the four-point characters
\[
 \left(s_0-r_i,\ r_i-s_3,\ s_3-r_j,\ r_j-s_0\right),
      \qquad (i,j)=(0,5),(2,3),(1,4).
\]
In particular the pair $s_0,s_3$ is used three times.
\end{lem}

\begin{proof}
Use indices starting at zero and write $T=t^{-1}$ so that
$w_6=T w_0$. On the dense chart of the four retained vectors put
\[
\begin{split}
 w_1&=(L,A,0),\quad w_2=(L,A-1,0),\\
 w_4&=(1,0,B),\quad w_5=(1,0,B-1).
\end{split}
\]
Use $w_1-w_2,w_4-w_5$ as second and third basis
vectors. The first is on the line common to the two planes
and its scale is determined by $w_4$. Put
\[
 w_0=w_1+\lambda(x,-A,z),\qquad
 w_3=w_4+\mu(y,\omega,-B).
\]
These give the first two line coordinates $\lambda,\mu$.
To keep their nonconstant branch points fixed, put
\[
 c=T^{-1}-L,\qquad d=L-1,\qquad
 P=d-ay,\quad Q=c-bx,\qquad
 z=B(a-1)x/P,\quad \omega=A(b-1)y/Q .
\]
This is an invertible rational change from $z,\omega$ to $a,b$.
Use as base coordinates $a,b$ and
\[
         \xi=x+L,\qquad \eta=(y+1)/L,\qquad
         U=LB/P,\qquad V=A/Q .
\]
The third line has coordinate $L$. We have
\[
 x=\xi-L,\quad y=\eta L-1,\quad
 P=(1-a\eta)L+a-1,\quad Q=T^{-1}-b\xi+(b-1)L
\]
and these recover all the original variables rationally.

Up to nonzero base factors the minors are
\[
\begin{array}{c|cccccc}
 i&0&1&2&3&4&5\\ \hline
 D_i &Q(1-\lambda)&\lambda Q&\lambda x&
          P(1-\mu)&\mu P&\mu y\\
 P_i &\lambda Q&\lambda x&\lambda x(a-\mu)&
          \mu P&\mu y&\mu y(b-\lambda).
\end{array}
\]
For example $P_2$ is proportional to
$\lambda Bx(d-y)(\mu-a)/P$ and $P_5$ to
$\mu Ay(c-x)(b-\lambda)/Q$. For the mixed entries the
four remaining factors after removing the factors
$\lambda A,\lambda x,\mu BL,\mu y$ from $D_1,P_1,D_4,P_4$
respectively are, up to constants,
\[
\begin{split}
 &U\big(\xi(1-a\eta)+a-1\big)-\xi,\qquad
             U\big(1-a\eta+T(a-1)\big)-1,\\
 &V\big(\eta(T^{-1}-b\xi)+b-1\big)-\eta,\qquad
             V\big(T^{-1}-b\xi+b-1\big)-1 .
\end{split}
\]
In particular none depends on $L$. The four linear polynomials
$x,Q,y,P$ in $L$ have distinct roots generically. For example
the roots of $P,Q$ vary nontrivially and independently with
$a,b$ when $\xi,\eta$ are fixed and general.
Insert the two rows of minors in \eqref{dwse:o:sx25:cyclic}.
At $x,Q,y,P$ the exponents are respectively
$s_0-r_1,r_1-s_3,s_3-r_4,r_4-s_0$. The other two lists
are obtained at $0,1,b,\infty$ for $\lambda$ and
$a,\infty,0,1$ for $\mu$, up to permutation.
\end{proof}

\begin{prop}\label{dwse:o:ax25:o63}
For rows $4,18$ both halves of the third column admit
supports of level six, compatible with all the products
in Section~\ref{octic:table-support}.
\end{prop}

\begin{proof}
The required orderings and four-point lists, in eighths, are
\[
\begin{array}{c|cc|ccc|c}
   &R&S&(0,5)&(2,3)&(1,4)&z_{\rm fib}\\ \hline
 4&123567&400000&3113&1331&2222&(3,1)\\
18&000222&134567&1331&1331&1331&(3,3).
\end{array}
\]
Here the lists of the first row are interchanged and the
parameter inverted, so the calculation is for the conjugate
of the original row, which suffices. All four-point entries
are unordered. The Hodge differences of the correcting
Fermat factors are $(-3,-1)$ and $(-3,-3)$, respectively,
by the formula in \eqref{octic:flag-identities}. For example in
the first row the three occurrences matched with the unique
four are $1,2,3$. All three are less than four, and after
multiplication by three only the middle one crosses four.
At both places the original first indices are $123345$.
Each half of the middle column has width six and centre
zero, since the last torus coordinate has Hodge exponent
zero. The Grassmannian source of each half therefore
has a top form at one embedding. Apply the product argument
of Section~\ref{octic:table-support}, using Lemma~\ref{dwse:o:ax25:three}.
Since all three factors are definite at both places, the
fibre interval including the correcting line has width zero
and centre zero. The base supplies the full width six.
\end{proof}
\subsection{Two projections of a flag for rank five}
\label{dwse:o:ax25:ofive}

In rows $9$ and $23$ the second exterior power has width six
at place~$1$, equal to $\dim\Gr(2,5)$. At place~$3$ the widths are three and two, respectively. In row $9$
we construct a projection with three four-point curves in the
fibre. In row $23$ the fibre is a product of two Appell surfaces.

\subsubsection{A third four-point curve after two linear projections}

\begin{prop}\label{dwse:o:ax25:o9}
The second column of row $9$ can be included in the products
of Section~\ref{octic:table-support} with widths $(6,3)$.
\end{prop}

\begin{proof}
For height two take $(R,S)=(00101,24367)$ in eighths.
This flag ordering differs from the one for height one
in Table~\ref{tab:octic-flags}. Write $T=t^{-1}$
for the multiplier in $w_{i+5}=Tw_i$. Use $w_1,w_3$
as basis and write
\[
 w_4=(A,B),\qquad w_0=w_1+\lambda(r-1,Br/A),\qquad
                   w_2=w_3+\mu(s,-1).
\]
Keep the roots $a,b$ of $P_4$ and $P_1/\lambda$
as functions of $\lambda,\mu$, respectively. Put
$X=A/r$, $u=(r-1)A/(Br)$. Explicitly
\[
 a=\frac{A/T+B-1}{r+B-1},\qquad b=\frac{1+u}{s+u}.
\]
The inverse change is
\[
\begin{gathered}
 q=T(a-1)X+Ta u-Xu,\qquad
 B=X(X-T)/q,\\
 r=T(a-1)(X+u)/q,\qquad
 A=Xr,\qquad s=(1+(1-b)u)/b.
\end{gathered}
\]
Use $a,b,u$ as base and $\lambda,\mu,X$ as fibre variables.
Put $H=Ta s-X(s+T(a-1))$. Omitting only nonzero base
factors gives
{\small\setlength{\arraycolsep}{4pt}
\[
\begin{array}{c|ccccc}
i&0&1&2&3&4\\ \hline
D_i&(1-\lambda)X(X-T)/q&\lambda (X-T)/q&
 1-\mu&\mu &X(X+u)/q\\
P_i&\lambda(X-T)^2/q&\lambda(b-\mu)(X-T)/q&
 \mu&\mu(X+u)H/q&(\lambda-a)(X-T)(X+u)/q.
\end{array}
\]}
For instance $s(1-B)-A=(X+u)H/q$.
In \eqref{dwse:o:sx25:cyclic} both $X$ and $X-T$ cancel
modulo eighth powers. The three four-point lists are
\[
        (2,2,5,7),\qquad (2,7,2,5),\qquad(1,6,6,3)
\]
with the last at infinity, $X+u,q,H$. These points are
generically distinct. All three factors are indefinite at place~$1$, and the signs at place~$3$ are $-,-,+$.
The Fermat correction is Tate since each difference list
has residue sum twenty at both places. The flag has a
top form at place~$1$. The argument of
Section~\ref{octic:table-support} with these three curves now applies.
\end{proof}

\subsubsection{A geometric comparison for two Appell characters}

The fibration $J_7$ of Clingher, Doran and Malmendier
\cite[arXiv version, \S4.2.4]{ClingherDoranMalmendier}
gives a geometric form of the multivariate Clausen identity.
We retain the one-dimensional factor in the correspondence,
since it changes the Hodge indices at place~$3$.

For a pair of general marks $A,B$ off zero and one let
\[
  [X(X-1)]^\alpha [(z-A)(z-B)]^\beta[X-z]^\gamma
  \tag{\ref{dwse:o:ax25:ofive}.1}
\]
be a character on a plane. In this subsection the triples
$(\alpha,\beta,\gamma)$ are $(5,5,2)/8$ and $(2,3,7)/8$.
We work on dense opens and allow a finite extension of the
base field for the parameters $A,B$, but not for the variable $z$.

\begin{lem}\label{dwse:o:ax25:bailey}
In the relative degree one over $z$ of the root curve
of \textup{(\ref{dwse:o:ax25:ofive}.1)}, one can replace its
character by the character
\[
       [Y]^{-\gamma}
       [Y^2+2(1-2z)Y+1]^{-\beta}[(z-A)(z-B)]^\beta
        \tag{\ref{dwse:o:ax25:ofive}.2}
\]
times a constant line $D$ of weight zero, by cycles in
both directions. The Hodge differences of $D$ at $1,3$
are $(0,-2)$ for the first triple and $(0,0)$ for the second. The surface
\textup{(\ref{dwse:o:ax25:ofive}.2)} admits an equivariant dominant
generically finite map from a product of two four-point
curves with opposite lists. Up to order one list is
\[
                (-\gamma,-\beta,-\beta,\gamma+2\beta).
\]
\end{lem}
\begin{proof}
Remove the common base character. Call the two relative
degree-one systems $E,F$, both of rank two. Their spectra
at zero and one in exponent notation are $(0,\alpha+\gamma)$,
and at infinity they are $(-\gamma,-2\alpha-\gamma)$.
For $E$ these follow by separating the colliding pair
at zero and one and by using $X$ and $X/z$ at infinity.
For $F$ the two roots at zero or one collide with separation
of order $1/2$. On the separating component the cover has
scalar $z^{-\beta}$ near zero, and the two branch points
are interchanged by the sign of the square root. On the
three-point line of this component the interchange acts
by $-1$ with the cover coordinate fixed, since the quotient
under the square of the centred coordinate has only
two marked points. This gives $1/2-\beta=\alpha+\gamma$
modulo one. The calculation at one is the same. At infinity
the charts $Yz$ and $Y/z$ give the powers $z^\gamma$
and $z^{-\gamma-2\beta}$, and $-\gamma-2\beta$
equals $2\alpha+\gamma$ modulo one. In all these
separations the two three-point eigenspaces account
for both dimensions, since the label at the separating
node is nonzero. This also follows by cutting the marked
sphere along the separating circle and using vanishing of
the cohomology of the circle with that nontrivial character.

The spectra determine a unique irreducible system in these
two cases. A rank-one constituent is impossible by the
sum of any choice of the three exponents. Diagonalize the
first monodromy. The traces of the second and of the
product determine the two diagonal entries of the second
matrix. The determinant fixes the product of its two
off-diagonal entries, both nonzero by irreducibility.
This proves uniqueness over the coefficient field.
The fixed-part theorem gives the line
$D=\operatorname{Hom}_{\rm flat}(F,E)$ its constant Hodge
structure and evaluation identifies $E$ with $F\otimes D$.
A nonzero map in this line has a single type at
each embedding and is invertible. At place~$1$ both
degree-one systems have both types. At the second the
four-point lists in the first triple are
$(7,7,6,4)$ for $E$ and $(2,1,1,4)$ for $F$ after
multiplying by three. In the second triple the lists
are $(6,6,5,7)$ and $(3,7,7,7)$ respectively. This gives
the stated differences.

For the second triple the line $D$ is trivial as a Hodge
line and the comparison is algebraic by the Lefschetz $(1,1)$ theorem
on products of curves. For the first triple realize $D$ by
$(\det F_*)^\vee(-1)$ at any fixed smooth argument $*$.
It has the prescribed differences. The determinant
of a four-point eigenspace at any argument has a split
comparison with a Fermat line up to twist by the full
two-step flag in \cite{ZhengDwork}. Thus the identifications of the
lines $\det F$ with $\det F_*$ at a point are algebraic.
They are lines over the coefficient field so it suffices
to have one nonzero identification. Pointwise the
weight-one structure $F\otimes D$ is therefore algebraically
identified with $F^\vee(-1)$. Now use the Lefschetz $(1,1)$ theorem
again. For either triple spread the specified flat maps
and their inverses by the relative Hilbert schemes over a
dense open. A multisection followed by normalized trace
keeps the prescribed maps, since they are single-valued
in $z$. Tensoring back by the same finite base character
is implemented on the corresponding root cover by its deck
projector. Thus the comparison has no additional varying
character.

For the last assertion choose $\kappa^2=M_1 M_2$ such that
\[
    4\kappa A=M_1+M_2+2\kappa,\qquad 4\kappa B=M_1 M_2+1+2\kappa .
\]
One first solves $4\kappa B=(\kappa+1)^2$ and then the quadratic with
product $\kappa^2$ and sum $4\kappa A-2\kappa$. Our assumptions give
$M_1,M_2\notin\{0,1\}$ and $M_1\ne M_2$. Use coordinates $p,q$
on two lines and put
\[
      U=\frac{(q-M_2)(p-q)}{(q-1)(M_2 p-q)},\qquad
      z=\frac{BU-A}{U-1},\qquad Y=\frac{M_2 p}{\kappa q}.
\]
The map is generically finite, since fixing $p/q$ leaves $U$
a nonconstant fractional linear function of $q$. Moreover
\[
 \begin{aligned}
 Y^2+2(1-2z)Y+1
    &=\frac{(p-q)(p-M_1)(M_2 p-q)}{M_1 q^2(p-1)},\\
 \frac{(z-A)(z-B)}{Y^2+2(1-2z)Y+1}
    &=\frac{M_1(M_1-1)^2}{16\kappa^2}
                   \frac{(q-1)(q-M_2)}{(p-1)(p-M_1)} .
 \end{aligned}
\]
These identities follow by substitution using
$U-1=(M_2-1)q(1-p)/((q-1)(M_2 p-q))$.
The pullback of the character separates as
\[
    [p]^{-\gamma}[(p-1)(p-M_1)]^{-\beta}
           [q]^\gamma[(q-1)(q-M_2)]^\beta .
\]
Thus multiplication of the roots on the two curves gives
the announced map and normalized trace is a left inverse
on the open.
\end{proof}

\begin{prop}\label{dwse:o:ax25:o23}
The second column of row $23$ can be included in the products
of Section~\ref{octic:table-support} with widths $(6,2)$.
\end{prop}
\begin{proof}
At height two choose $(R,S)=(10202,37546)$ in eighths.
This flag ordering differs from the one for height one
in Table~\ref{tab:octic-flags}. With indices
starting at zero take the chart
\[
 w_0=(t,0),\quad w_1=(t-\lambda B,B),\quad
 w_2=(C,1-\sigma C),\quad w_3=(0,1),\quad w_4=(x,y).
\]
The base coordinates are $\lambda,\sigma$. The remaining
coordinates give a product of two surfaces after passing to
the character. To verify this put
\[
       e=\lambda\sigma-1,\qquad B_*=(t\sigma-1)/e,\quad
                       C_*=(\lambda-t)/e .
\]
Up to base factors the minors are
\[
\begin{array}{c|ccccc}
 i&0&1&2&3&4\\ \hline
 D_i&y&B&t-t\sigma C-\lambda B+eBC&C&x\\
 P_i&B(1-x-\lambda y)&B(C-C_*)&C(B-B_*)&C(1-y-\sigma x)&1-x-y .
\end{array}
\]
For $x'=x/(1-x-y)$ and $y'=y/(1-x-y)$ the lines
\[
 x',\quad1+(1-\sigma)x',\quad
 y',\quad1+(1-\lambda)y',\quad1+x'+y',\quad\infty
\]
have labels $5,5,5,5,2,2$ by \eqref{dwse:o:sx25:cyclic}.
For $u'=1/(B-B_*)$, $v'=1/(C-C_*)$ the lines
\[
  u',\quad 1+B_*u',\quad v',\quad1+C_*v',\quad
                      e-u'-tv',\quad\infty
\]
have labels $2,2,3,3,7,7$.
$D_2=(e-u'-tv')/(u'v')$ up to the constant factor.
Separate affine changes on the two axes identify each
display with \textup{(\ref{dwse:o:ax25:ofive}.1)}. For example map
the first pair to $0,1$ and choose the new second coordinate
to read the fifth line as the difference of the coordinates.
The two marks $A,B$ obtained from the second pair are
distinct from each other and from zero and one for general
base coordinates. In the second chart this uses $t\ne0,1$.

To apply Lemma~\ref{dwse:o:ax25:bailey} on the projective
summand, first observe that the correcting Fermat line
in the column formula has differences $(0,2)$, since
the total residue sums in the two rows of $I_2$ are
forty and thirty-two at the respective places. Remove that
line and the Tate shift. The resulting simple summand in
degree six has a top form at place~$1$. Pass to the
product of the two independent root covers on an open
using the character projection. The cover of the product
obtained by multiplying roots is their finite quotient
and the comparisons extend by graph closure on this
summand by the boundary argument of
Proposition~\ref{dwse:o:ax25:spreadprop}.

First project over the four-dimensional base retaining
$\lambda,\sigma$ and the two $z$-coordinates of the Appell
charts. Over a dense open only the relative degree-one
systems on the two curves are relevant. The two-sided
comparisons replace them by the new curves times the
two constant lines of Lemma~\ref{dwse:o:ax25:bailey}. These are
fixed comparisons over the $z$-line with a common scalar
character on both sides, hence they apply also over this
larger base. Resolve the new total space over a projective
completion of that base. Closing the relative maps and
projecting back to the old summand gives a composite equal
to the identity, since on the open the relative systems
each occur in only one cohomological degree. The error before
projection is in the restriction kernel. This is exactly
the boundary argument of
Proposition~\ref{dwse:o:ax25:spreadprop}. Factoring out the fixed
lines on the new model amounts to tensoring the resulting
inclusion and left inverse with the dual lines and cancelling
each pair by algebraic evaluation and coevaluation.
We obtain a split simple summand of degree six there with a
top form at place~$1$, as both lines have type $(0,0)$
at that place.

Now use the generically finite maps of the lemma over
the original two-dimensional base, with a finite cover
of this base for choices of constants. On a dense open the
composite of pullback and normalized trace is the identity,
so their closures give a split inclusion by the same
top-form argument. The images are in the product of the
specified curve characters, by equivariance. Each
individual deck transformation acts on the product of the
roots by the stated character. A base character alone
does not change this conclusion. The resulting four curves
are all indefinite at place~$1$, all definite at place~$3$,
with opposite signs in pairs. The two extra lines together
with the correcting Fermat factor have zero differences at
both places. Thus the two units from the base and the
four curves give the exact intervals at both places.
Proposition~\ref{dwse:o:ax25:o8curves} and the product argument of
Section~\ref{octic:table-support} finish the proof.
\end{proof}
\subsection{Arbitrary powers of the octic}
\label{dwse:o:ax25:osummary}

The following table locates the higher columns not covered by
Table~\ref{tab:octic-flags}. We list only $2\le k\le\rho/2$, since the others
follow by duality and the determinant. The diagonal-invariant,
induced and finite systems were treated in
Section~\ref{octic:standards}.
\[
\begin{array}{c|c|l}
 \text{rows}& k & \text{construction}\\ \hline
 19,20,37&2&\text{Proposition~\ref{dwse:o:ax25:k3columns}}\\
 16,40&2&\text{Proposition~\ref{dwse:o:ax25:osqrt}}\\
 28,29&2&\text{Propositions~\ref{dwse:o:ax25:o28}, \ref{dwse:o:ax25:o29}}\\
 4,18&3&\text{Proposition~\ref{dwse:o:ax25:o63}}\\
 9,23&2&\text{Propositions~\ref{dwse:o:ax25:o9}, \ref{dwse:o:ax25:o23}}\\
 12&2&\text{Clifford multiplication, Theorem~\ref{dwse:o:ho:spin}}
\end{array}
\]

\begin{thm}\label{dwse:o:ax25:osquare}
Let $\psi_1,\ldots,\psi_r$ be the distinct parameter values
of a finite product of octic sixfolds. Suppose the tuple of
values is jointly very general. All repetitions are allowed.
The generalized Hodge conjecture holds on
$\prod_{i=1}^r X_{\psi_i}^{m_i}$ for all $m_i\ge1$.
The proof uses the CM theorem through
\cite[Corollary~22.2]{ZhengDwork}.
\end{thm}

\begin{proof}
\emph{The simple constituents.}
We use joint monodromy and the algebraic comparisons,
including the determinant and Clausen comparisons, of
\cite[\S\S19--23]{ZhengDwork}. For the algebraicity of Hodge
tensors on the original powers we use
\cite[Corollary~22.2]{ZhengDwork}, whose proof in degree eight
uses the CM theorem. At distinct parameter values the groups
act independently. For one parameter, equal-rank comparisons
come from simultaneous translation and duality.
Within the octic tables before taking unit orbits, translation
of both lists is translation of $b$, hence the same
character. Negation corresponds to the dual by the
polarization. The two systems induced in row $21$ have
different singular sets from each noninduced system and
hence are independent of them. The only remaining possible
identifications involve the rank-three symmetric square
of a rank-two system. Use this rank-two system in both places,
as in Section~\ref{octic:standards}.

After these identifications the tensor products involve only
standard modules, duals and constant lines. In the special
linear case the line adjustments consist of determinants
and Tate twists. Determinants have the Fermat comparisons
of the full flag and their conductor divides eight.
The orthogonal standard representations can be used as they stand, since
their determinant has only the middle type everywhere.
In the rank-three comparisons of Section~\ref{octic:standards}
the constant corrections are Tate by the explicit
inverse pairs there. In particular the conductor-sixteen
rank-two factors of rows~39 and~44 enter through their
trace-zero endomorphism spaces, which descend to $K_0$
by Proposition~\ref{dwse:o:ax25:opdesc}. Hence the factors
used to construct supports are those of
Proposition~\ref{dwse:o:ax25:o8curves}. The comparisons and
their inverses are algebraic over a common coefficient field.
On powers we use the Hodge conjecture
\cite[Corollary~22.2]{ZhengDwork} to realize the Hodge
projectors and the maps between isomorphic copies of a
constituent in the original octic powers.

For each irreducible constituent take the Cartan component of
the corresponding highest weight, retaining the required powers of the
determinant. In type $A$ use the ordinary columns and their
duals. In odd orthogonal rank use the exterior columns through
$\lfloor\rho/2\rfloor$. In even orthogonal rank $2r$ use the
columns through $r-1$ and both halves at $r$. For
dominant integral coordinates
$\lambda_1\ge\cdots\ge\lambda_{r-1}\ge|\lambda_r|$ one
subtracts $|\lambda_r|$ copies of the last column of the
appropriate sign and expands the remaining partition by
columns. This includes $r=2$. In each case the copy of the
Cartan component is enough, since the pairings, permutations,
determinant tensors and dualities give all the required intertwiners.
For a binary constituent use the symmetric power and its
determinant correction. For a binary system used only
through its ternary module one can equivalently use the
Cartan power of the latter.

After removing the scalar on each standard representation the Hodge
circle acts through the connected group. For the special
linear group this amounts to subtracting the mean of the
exponents and one may pass to a finite covering of the
circle. In each tensor product the scalar part is the same on
all copies, including multiplicity spaces, of any fixed
irreducible constituent. The largest and smallest Hodge
indices on a Cartan component add separately. This follows
by evaluating the highest weight on the dominant
representative of the cocharacter, and the lowest weight
by the opposite representative. In even orthogonal rank
the last standard torus coordinate has Hodge exponent zero
in every row here, so the two halves give identical
extremes. At a very general point take any rational Hodge
substructure. It is stable under connected monodromy.
Its nonzero projections to the labelled isotypic pieces
therefore have the full Hodge interval of the constituent
in question, and likewise for all simultaneous conjugates.
In particular the Hodge level is at least the maximum
width of each column used to form the Cartan component, regardless
of the scalar adjustments.

\emph{The second exterior power in row $12$.}
It remains to construct the second column of row~12
with widths $(6,2)$. Its standard representation is the
one considered at the beginning of Section~\ref{dwse:o:summary}.
In the plane construction take
$(\theta,\phi,\xi,\upsilon)=(3,-2,1,0)/8$ and choose
the point $s_0$ (denoted by $u$ in
Section~\ref{octic:plane-modification}) on the double cover
$1-s_0^2=t=\psi^{-8}$. Then \eqref{dwse:o:ho:word}
is the ordered system with lists
$(71000,35624)$ in eighths. The differences $s-r$ have residues
$4,4,6,2,4$. In the ordered comparison of \cite{ZhengDwork}
the list $r-s$ together with the seven halves consists of
six inverse pairs. Thus $V_b\simeq V(-6)(5)=V(-1)$,
where $V$ is the plane system. In particular
$V_b(3)\simeq V(2)$. The parameters violate
\eqref{dwse:o:reg}, but satisfy \eqref{dwse:o:ho:disjoint}.
The transpose identity of Theorem~\ref{dwse:o:ho:spin}
therefore still gives a split injection on the vector
representation, and the commutator gives one on
$\big(\bigwedge^2 V_b\big)(6)$ into $U\otimes U^\vee$.

To see the spin grading at these particular exponents, take
the connected monodromy of the joint variation. By
Lemma~\ref{dwse:o:ho:plane} a simple ideal maps onto
$\mathfrak{so}_5$ on $V$. It acts nontrivially on $U$ by
the injection into $\End U$. Since $\dim U=4$, this action
is the irreducible spin representation. The same holds at
the conjugate embedding by scalar extension. Hence $U$ is
simple at a very general parameter. The centred vector
weights at the two places are $(2,1,0,-1,-2)$ and
$(1,0,0,0,-1)$. By the normalizer argument in the proof
of Theorem~\ref{dwse:o:ho:spin} the respective centred spin
weights are $(3,1,-1,-3)/2$ and $(1,1,-1,-1)/2$.
Consequently $\End U$ and the twisted column both have
widths $(6,2)$ and centres zero.

On the open pencil the two compactified curve factors
of \eqref{dwse:o:ho:s} and \eqref{dwse:o:ho:x} have labels
\[
          (-3,-1,2,2),\qquad (-2,-4,3,3)
                      \quad\text{in eighths}.
\]
The sums of least positive residues are both sixteen at
place~$1$ and are twenty-four and eight at place~$3$. Thus both factors are
indefinite at place~$1$ and definite of opposite types at place~$3$. Their tensor has first-index intervals $[0,2]$
and $[1,1]$. The threefolds realizing
$U$ and $U^\vee(-3)$ each have a one-dimensional base.
At place~$1$ the width of $U$ is three, so effectivity
in degree three gives a top form. The same holds for
$U^\vee(-3)$, realized by the inverse character.

In applying Lemma~\ref{dwse:o:ho:line} one can take the root
covers of the two curve factors separately, including the
scalar factors in their defining functions. Their compactified
product is smooth projective over the punctured base.
Over the common open the product character is the pullback
of the original character under multiplication of roots.
Normalized trace is inverse there on the projected parts.
The four local exponents on each curve are nonzero, so
adding the marked points changes no projected cohomology
by the local calculation on a punctured disc. Thus the
image of compact in ordinary cohomology defining $U$ is
unchanged. Compactify the product also over the missing
base points and resolve away from the smooth open family.
The projector of Lemma~\ref{dwse:o:ho:line} on this model
restricts to classes in the indicated relative character,
which occurs only in degree two on the fibres. The widths
of $U$ are exactly one more than the fibre widths, so
Lemma~\ref{dwse:o:hp25:exact} gives $[0,3]$ and $[1,2]$
for its two intervals. This verifies the hypotheses of
Proposition~\ref{dwse:o:ax25:spreadprop} for each of the two
character factors. The conjugate column exchanges the places.

\emph{Products.}
For each occurrence of this exterior square use the indicated
endomorphism space. The extrema of the resulting tensor product equal
those of its desired Cartan component at every embedding. The
rank-two factors and the lines combine in arbitrary products by
Proposition~\ref{dwse:o:ax25:o8curves}. All remaining columns
either have the exact intervals of the flag calculation or
have centre zero and geometric supports of level equal to
their common width at all places. Apply
Proposition~\ref{dwse:o:ax25:spreadprop} to the factors with
fibre descriptions, accounting for Tate twists. Take exterior
products with the supports for the remaining constant-width
columns, whose levels add at every place. Finally project to
the required constituents. An algebraic correspondence
of degree $a$, moved to meet the source support properly,
carries coniveau $c$ into coniveau $c+a$. For the exterior squares of
Section~\ref{dwse:o:ax25:otorus} we need only the support
of the classes. Taking the finite union of supports for all the nonzero projected
parts proves the theorem.
\end{proof}

\section{The septic fivefold and mixed products}
\begin{thm}\label{dwse:o:hp25:main}
Let $X$ be a finite product of Dwork hypersurfaces of degrees
three through seven. The factors may be grouped, with a common
parameter in each group and the tuple of parameters jointly
very general. All repetitions are allowed. The generalized Hodge
conjecture holds on $X^m$ for every $m\geq1$. One may also
include primitive diagonal-invariant summands of Dwork
hypersurfaces of any degree $n\geq3$, with the same convention
on parameters. The proof does not use the CM theorem.
\end{thm}

Let $V=V_b$ be the rank-four septic standard representation
with $b=0001166$. Its first Hodge indices are $1,2,3,4$ at one
place and $2,2,3,3$ at the other two. Let $V'$ be a conjugate
whose width is three at a different place. Then $V\otimes_K V'$,
where $K=\Q(\zeta_7)$, has
widths $4,4,2$ in some order and centre zero everywhere.
It has level four in degree ten, so the required coniveau
is three. Taking the product of the individual supports
gives only codimension two. We shall obtain the extra
codimension by combining the curve factors in the flags.

\subsection{Combining four-point curves in conductor seven}
\label{dwse:o:hp25:curves}

Let $F=K^+$ be the maximal real subfield of $K$. Tensor products
of labelled summands are over $K$. A \emph{CM line} here is a
rank-one $K$-Hodge structure obtained from the degree-one
characters of three-point covers of conductor seven by
tensor products, duals and Tate twists.

\begin{prop}\label{dwse:o:hp25:curvesprop}
Let $W_j$ be degree-one eigenspaces of cyclic covers of
$\PP^1$ of degree seven, with four branch points and
nontrivial character at each of them. The configurations
are arbitrary and may repeat. For any CM line $L$ the tensor
\[
                     L\otimes\bigotimes_j W_j
\]
admits a split source of dimension equal to its level.
Finite sums of sources are allowed.
\end{prop}

\subsubsection{Signs and periods}
Represent the three pairs of embeddings by $1,2,4$. For a
character with four nonzero exponents $c_j/7$ of sum zero
modulo one, the holomorphic dimension is $3-\sum_j\{uc_j/7\}$
at $u$. As in conductor eight, we call the place indefinite
when this dimension is one. At a definite place we record
the common Hodge difference, $1$ or $-1$. If there is a
definite place, the exponents up to multiplication by a unit
and permutation are
\[
                 A=(1,1,1,4),\qquad B=(1,1,2,3).
\]
Choosing the holomorphic embedding at a definite
place reduces the question to partitions of seven into four
positive parts. The only other partition is $(1,2,2,2)$,
a multiple of $A$. Write $A_i$ for a character indefinite only
at $i$ and $B_i$ for one definite only at $i$, with
$i\in\{1,2,4\}$. Thus $A$ is of type $A_4$ and $B$ of
type $B_1$. A character indefinite everywhere already has the
required width on its own curve.

All eight sign vectors occur on three-point lines. The lists
$(1,2,4)$ and $u(1,1,5)$ for $u=1,2,4$, together with
their negatives, suffice. Moreover, tensor products of these
lines with the same Hodge types at all embeddings are
algebraically isomorphic. Join the first list to the negative
of the second, retaining the Tate twists. If $m_j$ is the
multiplicity of $j$ in this list, the vanishing Hodge
differences say that $(m_j-m_{-j})_{j=1,2,4}$ belongs to
the kernel of
\[
                    \begin{pmatrix}5&3&-1\\3&-1&5\\-1&5&3\end{pmatrix}.
\]
The determinant is $-196$. All entries therefore pair off,
and the inverse-pair correspondences of \cite{ZhengDwork}
give the comparison and its inverse. Any weight-one $K$-line
on a curve with the same signs as one of these lines is
isomorphic to it by the Lefschetz $(1,1)$ theorem. In particular we
can prescribe even changes of the Hodge differences at two
places while fixing the third, uniquely up to $K^\times$
for a given weight.

We shall use the independence of the connected $\SL_2$
groups for independently varying cross-ratios. With one
mark at infinity let $a,b,c$ denote the local multipliers
at the other three. In a basis of consecutive twisted
differences the two pure braid generators act, up to scalar,
by
\[
   \begin{pmatrix}ab&1-c\\0&1\end{pmatrix},\quad
   \begin{pmatrix}1&0\\b(1-a)&bc\end{pmatrix}.
\]
The space of twisted cycles on the three based loops is
the kernel of $(a-1,b-1,c-1)$. The first braid conjugates
the first two loops by their product. By the twisted
concatenation rule its difference from the identity on
chains is the column $(b-1,1-a,0)^t$ times the row
$(a,-1,0)$. The second braid has the shifted formula.
The two image columns form the stated basis. The determinant
for a common fixed vector is
\[
      (1-ab)(1-bc)-b(1-a)(1-c)=(1-b)(1-abc)\ne0.
\]
Neither image line is invariant under the other braid,
so the two generators have no common eigenline. At an indefinite embedding
the invariant Hermitian form is indefinite, excluding a
finite irreducible image by uniqueness up to scalar. Neither
generator has projective order two, so they cannot preserve
an unordered pair of lines. Since the determinants have
finite order, the connected group is $\SL_2$. Conjugation
gives this group at every embedding, and loops in separate
parameter coordinates give the individual factors.

For a square-free cubic $f$ write $V_a(f)$ for the
degree-one eigenspace with exponent $a$ on $y^N=f(x)$,
where $Na\in\Z$. For $N=14$ we have $\Q(\zeta_{14})=K$.
The lifts of $1,2,4$ to units modulo fourteen are $1,9,11$.
The formula for the holomorphic dimension gives the
following centres, with a zero at the indefinite place.
\[
 \begin{array}{c|rrr}
 a&1&2&4\\ \hline
 1/14&1&0&-1\\
 4/7&0&1&1\\
 -1/7&-1&-1&0
 \end{array}
\]

After relabelling to give the same indefinite place, the three
binary Hermitian spaces are similar over $F$. Here one takes
the rational summand of primitive characters of order $7$ or
$14$, with its $K$-action. The cup form is the trace of
$\sqrt{-7}$ times a Hermitian form, since the adjoint of the
deck action is its inverse. Choose the sign of the square
root so that the holomorphic line at the indefinite embedding
is positive. Away from $2,7$ the primitive
projector is integral and self-adjoint on the unimodular
lattice. The different and $\sqrt{-7}$ are units there, so
trace duality gives a unimodular Hermitian lattice. At a
nonsplit unramified place its determinant is therefore a unit
in a local basis, and its negative is a norm. The primes over
two split in $K/F$, since two has order three modulo seven.
The associated quaternion algebra $(K/F,-\det)$ ramifies at
the two definite real places, so reciprocity gives splitting
at the sole place over seven. Thus the negative determinants
have the same class modulo norms, by the local-global
principle for the quaternion algebras and the cyclic algebra
norm criterion. To see the similarity directly, choose a
first vector of positive norm at the indefinite place by weak
approximation. Divide the form by its norm and diagonalize
to $(1,-d)$. The resulting $d$ is the negative determinant
modulo norms. Rescaling the second vector identifies the
normalized forms, with positive similarity multiplier at the
indefinite place.

For a fixed signature each family realizes every period in
the corresponding disk up to isogeny. The opposite
holomorphic eigenforms at the indefinite place multiply to a
nonzero invariant quadratic differential with at most simple
poles downstairs at the four marks. A pole of order
two downstairs would still give a pole after pullback.
These quadratic differentials form the one-dimensional
cotangent space to the moduli of four marked points.
By the infinitesimal period formula the product therefore
pairs nontrivially with variation of the cross-ratio.
One may compute the pairing off the branch
points, where trace multiplies the downstairs pairing by
the degree. The period map thus has open image somewhere.
The $F$-points of the unitary group are dense in its real
group at the indefinite place. The Cayley transform
$X\mapsto (1-X)(1+X)^{-1}$ on skew-adjoint matrices gives
a rational chart, and we may approximate in the underlying
$F$-vector space. This real group is transitive on the disk
of positive lines. Thus a rational isometry can move any
desired period into the open image. At a definite place the
Hodge subspace is already determined by its sign. Choosing
a rational orthogonal basis with the first vector positive
at the indefinite place gives in
particular a specialization split into two $K$-lines with
opposite signs at the indefinite place. The comparisons in degree
one are algebraic by the Lefschetz $(1,1)$ theorem.

\subsubsection{One indefinite place}
For arbitrary square-free cubics $f,g,h$, consider
\[
   \left(V_{1/14}(f)\otimes V_{4/7}(g)\otimes V_{-1/7}(h)\right)(1).
   \tag{\ref{dwse:o:hp25:curves}.1}
\]
To realize this tensor on curves put $b=1/14$, $N=14$ and
consider the pencil
\[
                t=\frac{f(x)g(y)}{h(z)^2}.
\]
On the product of the three \(N\)-th root curves with
root coordinates \(y_1,y_2,y_3\), put
\[
    c=\frac{y_1y_2}{y_3^2},\qquad
    v=y_1^{N/2},\qquad w=y_2^{N/2}.
\]
Thus \(c^N=t\). Over the \(c\)-line we have the surfaces
\begin{equation}\label{dwse:o:wide22:ellpair}
          v^2=f(x),\qquad w^2=g(y),\qquad
                    h(z)=\frac{vw}{c^{N/2}} .
\end{equation}
On the open where the three polynomials are finite and
nonzero this is the finite \'{e}tale quotient for the map
\[
   \mu_N^3\longrightarrow\mu_N\times\mu_2,\qquad
    (e_1,e_2,e_3)\longmapsto(e_1e_2e_3^{-2},e_2^{N/2}).
\]
For fixed $c,v,w$ choose $y_2$ with
$y_2^{N/2}=w$ and any $N$-th root $y_3$ of $h(z)$.
Then $y_1=cy_3^2/y_2$ satisfies $y_1^{N/2}=v$. This gives
one orbit of the kernel. The character $(Nb,1)$ pulls back
to exponents $(1,8,-2)/14$. On the quotient an element
$(\gamma,\epsilon)$ sends $(c,v,w)$ to
$(\gamma c,\gamma^{N/2}\epsilon v,\epsilon w)$. Thus the
character on a fibre is odd under $(v,w)\mapsto(-v,-w)$.

For general \(c\) the affine surface in
\eqref{dwse:o:wide22:ellpair}, now allowing zero factors, is
smooth. Zero is a regular value of \(h\), and
away from zero a singularity requires nonzero critical
values of all three maps \(v,w,h\), a finite condition
on \(c\). We take equivariant smooth projective models
over an affine open of the \(c\)-line by resolution and
shrinking. On the affine surface a regular two-form is
of the form
\[
       \left(\sum_{m=0}^2 P_m(x,v,y,w)z^m\right)
                 \frac{dx}{v}\wedge\frac{dy}{w}\frac1{h'(z)} .
\]
By the residue description of the canonical bundle,
the expression with the denominator is understood by
residue also at a zero of \(h'\). Each \(P_m\) is regular
on the product of the two affine elliptic curves.

At infinity of the first elliptic curve, with the second
coordinate general, \(v\) has pole order three. The three
roots in \(z\) have simple poles with three distinct leading
coefficients, by the equation after multiplication by
the cube of a local parameter. The derivative \(h'(z)\)
has pole order two. Thus \(P_m\) has pole order at most
\(2-m\). The leading terms of highest pole order
would otherwise give a polynomial of degree at most two
vanishing on three distinct coefficients. The same
argument applies on the second elliptic curve. Functions
of pole order at most two on the respective curves are
spanned by \(1,x\) and \(1,y\). Thus each $P_m$ lies in
the span of $1,x,y,xy$, by the two bounds and K\"unneth.
Every form extending to the smooth projective surface is
even, since the two elliptic differentials both change sign.
The rational odd part of the second cohomology has neither
$(2,0)$ nor $(0,2)$ part, so is generated by divisor classes
by the Lefschetz theorem on $(1,1)$ classes.

Over the smooth affine part of the $c$-line the two Leray
terms in degree three are $H^0(R^3)$ and $H^1(R^2)$, where
$R^i$ refers to the smooth projective family of surfaces.
There are no higher columns on an affine curve. Cupping
with an invariant relative very ample class identifies $R^1$
with $R^3$ up to twist, and sections of $R^1$ lift by Leray
over the affine curve. Their products with the ample class
lift $H^0(R^3)$ with divisor support. For the odd part of
$H^1(R^2)$ spread a basis of odd divisor classes on a very
general fibre by the relative Hilbert scheme. After a finite
cover and shrinking they form a basis throughout. Each of the finitely many Hilbert components needed dominates
the base by very generality, so we may take common finite
\'etale multisections on a smaller open and project the
divisors to the odd part. The pulled-back odd $R^2$ is now
constant. Cup products of the relative divisor classes with
degree-one classes on the covering base lift its entire
$H^1$ term. Trace divided by the degree recovers the original
classes. All these lifts have divisor support, and the omitted
fibres are divisors as well.

On the original product the quotient graph and its transpose
give the finite group norm on the common open. Thus the same
support bound holds for the indicated tensor, since the error
is supported on the omitted divisors. As in
Lemma~\ref{dwse:o:ax25:opl}, resolutions of the divisors,
hyperplane sections and algebraic inverse Lefschetz in degree
one give a surjection from curves. The tensor projector and
polarized adjoints split it.

At each place the two definite signs in the table cancel.
Start with an arbitrary $A_i$ as the second row, after
simultaneous Galois conjugation. This is possible since its
three equal exponents can be any nonzero multiple of $4/7$,
and we may put the exceptional exponent at infinity.
Specialize the first and third rows to split structures and
select one line in each. At $i$ these lines cancel in Hodge
difference. At each of the other two places one of the
selected lines cancels the definite sign of $A_i$ and the
other has either sign, independently. Both selected lines,
including the one of conductor fourteen, are algebraically
identified with three-point lines of conductor seven by the
Lefschetz $(1,1)$ theorem.

The split source just constructed for
\textup{(\ref{dwse:o:hp25:curves}.1)} now puts this adjusted
$A_i$ in degree one on curves. Tensoring by the two lines
with twist $(1)$ preserves its binary Hermitian similarity
class, since the line form contributes a scalar in $F^\times$.
Choose the signs prescribed by the desired row of the table.
The similarity and period argument identifies the adjusted
structure with a member of that row. This last comparison is
again between summands of degree one on curves, so is algebraic
by the Lefschetz $(1,1)$ theorem. In particular three factors $A_i$ with distinct
indefinite places admit a common degree-one realization of centre
zero, up to a line and twist. For two distinct indefinite places,
specializing the third factor to a line allows either sign
at the remaining place. For a single indefinite place the two
other signs can be chosen independently.

\subsubsection{Pairs and triples of four-point characters}
We now construct a degree-one realization of $A_i\otimes B_i$
and a degree-two realization of $B_1\otimes B_2\otimes B_4$,
each up to a line and twist. The centres of the resulting
tensors are zero at all places.

Identify the marked lines with a common projective line up
to simultaneous reparametrization. We impose coincidences
between marks with opposite exponents on different lines,
leaving the exponents $1,1,2,2,4,4$. For each of $1,2,4$
form the monic quadratic with roots the two corresponding
marks. We require these three quadratics to belong to one
pencil. This gives a map from the fibre product of the
covers to the three-point curve $E:w^7=v(v-1)^4$.

For the triple take $B,4B,2B$ as the three rows of
exponents. Choose the coordinate $u$ on the common line
so that the three coincidences occur at $\infty,0,1$.
The table gives the preimages of the marks with their
exponents in parentheses.
\[
\begin{array}{c|ccc|cc}
       &\infty&0&1&\multicolumn{2}{c}{\text{remaining marks}}\\ \hline
1 &(3)& &(1)& a\ (1)& b\ (2)\\
2 &(4)&(5)& & c\ (1)& d\ (4)\\
3 & &(2)&(6)& e\ (2)& f\ (4).
\end{array}
\]
All other points are distinct and disjoint from the three
common ones. Let $q_1,q_2,q_3$ be
the three quadratic polynomials
\[
           q_1=(u-a)(u-c),\qquad q_2=(u-b)(u-e),\qquad
           q_3=(u-d)(u-f).
\]
We impose \(q_1+\alpha q_2+\beta q_3=0\). For fixed configurations
each row retains one free parameter after imposing the three
coincidences. The pencil condition cuts out a surface,
and evaluation from the universal line to the three base
lines has full rank at a general point of this surface.
To prove both assertions, consider the configuration
\[
             (a,b,c,d,e,f)=(2,3,5,8,4,-1),\qquad
                         10q_1-9q_2-q_3=0 .
\]
At fixed cross-ratios the velocities in the three rows are
respectively
\[
                z_1(u-1),\qquad z_2 u,\qquad z_3u(u-1).
\]
These are the infinitesimal automorphisms of the parameter
line fixing the indicated pairs of common marks. In the
displayed example the three quadratics span the pencil
generated by \(u^2-7u\) and \(1\). The test for their
first variation to remain dependent is therefore
\[
  10\,\delta(a+c)-9\,\delta(b+e)-\delta(d+f)
                     =-8z_1+42z_2-110z_3=0.
\]
It is nontrivial, giving relative smoothness and dimension
two over the configurations. The evaluations of a basis of
these two motions in the normal space to the diagonal, with
determinant \(J(u)\), are independent for general \(u\).
Failure would require
\[
            -\frac8{u-1}+\frac{42}u-\frac{110}{u(u-1)}=0
\]
identically, by equating the three displayed velocities.
Reversing their signs for motion of the parametrizations
rather than of the marks has no effect on this test.

Pull back the three curves to the common line and normalize
their fibre product. This gives a smooth family of projective
curves over the open incidence surface. Locally near each
common branch section, after taking seventh roots of units,
the normalization is a disjoint union of charts obtained
by adjoining one seventh root of a local equation of the
section, since the ramification indices are seven. This also
gives the assertion for single marks. Use the eigencoordinates
\(y_i\) whose seventh powers have the exponents in the table.
After choosing constants locally their product satisfies
\[
              (y_1y_2y_3)^7 = H_0^7 q_1 q_2^2 q_3^4 ,
\]
where \(H_0\) is the homogeneous cubic vanishing at the
three common marks. The constants and their seventh roots
can be chosen on a finite cover, \'{e}tale after shrinking.
Thus on the normalization the morphism to \(E\) is given by
\[
          v=-q_1/(\alpha q_2),\qquad
          w=\kappa\,\frac{y_1y_2y_3}{H_0 q_2},\qquad
                       \kappa^7=-\beta^4/\alpha^5 .
\]
Regularity again follows from normality and finiteness over
the \(v\)-line.

For the trace, take in each row the holomorphic differential
given by its eigencoordinate times a polynomial times the
base differential, divided by the product of the four
linear factors, taken once. The polynomial has degree one
in the first row and zero in the others, since the sums
of the exponents divided by seven are \(1,2,2\).
Call the first polynomial \(H\). Contract the exterior
product with the two tangent motions. In the parameter
coordinate, taking the ratio to the pullback of
\(w\,dv/(v(v-1))\) gives a nonzero constant times
\[
                      \frac{H J}{H_0(q_1'q_2-q_1q_2')}.
\]
The three coincident factors occur twice in the
denominator of the exterior product and once in the formula
for \(w\). The coordinate changes on the base lines are
accounted for by the normal determinant, choosing the
coordinates at the given point of the incidence so that
the three parametrizations are the identity. The ratio
has the same value on all sheets over a given \(u\) for
fixed \(w\). At a general \(v\) choose \(H\) to vanish
at one of the two points of the parameter line over \(v\).
The other has \(J\ne0\), giving a nonzero trace.

For the pair take the exponent lists $4A$ and $B$, with
the opposite labels $4,3$ at infinity. Place the two fours at
$\pm1$, the two ones at $\pm3$ and the two twos at $2,-2$,
with $2$ in the first row. Fix the first parametrization.
Translating the second row varies the three root sums with
velocities $0,2,1$ in the order $\pm1,\pm3,\pm2$. These
velocities are not affine in $1,9,4$, proving transversality
to the pencil condition. The remaining nonzero motion and
variation of $u$ give full evaluation rank at a general point.
Here $H_0$ is linear and the second row has the free linear
numerator. In this case the pencil is generated by $u^2,1$
and $v$ is a projectivity in $u^2$. The remaining motion is
a nonzero affine vector field in the second row, so its
normal determinant is nonzero at a general $u$. Taking the
numerator to vanish at only one of $u,-u$ gives a nonzero
trace as before.

\emph{The correspondence.}
Let $r=2$ or $3$ be the number of curves.
Take a smooth projective compactification of the
parameter space after the finite choices above, and
the closure of the family of graphs in its product
with the \(r\) curves and \(E\). This gives a map from
the indicated part of degree \(r+1\) of the latter
product to degree \(r-1\) of the parameter space,
using the dual of the chosen three-point line.
The trace calculated above pairs nontrivially with
the conjugate differential on \(E\). On the
open parameter space the fibre integral is obtained
by tracing the contracted holomorphic differential
and pairing on \(E\). This is nonzero since the trace
is in the specified one-dimensional holomorphic
eigenspace. Equivalently resolve the graph and use
pushforward of holomorphic forms followed by this
pairing. Thus the map is nonzero.

Over the space of independently varying marks each
rank-two local system in this calculation has connected
monodromy \(\operatorname{SL}_2\), as checked above.
The external tensor is irreducible also after finite
base change. Spread the compactified correspondence
over such a base change and shrink to a smooth projective
family. This is possible by choosing the component of
the incidence through the transverse point and resolving
its closure over the configuration base. A general
fibrewise graph then has the nonzero trace just computed.
It follows that the transpose on the opposite labels,
projected to the tensor, surjects at general parameters.
First split the surjection on the general fibre. In
degrees one and two the
Lefschetz adjoints on the smooth projective parameter
space are algebraic, by the curve case and the
decomposition of a surface into the ample direction
and its primitive part. The target is polarized by
the tensor of the curve polarizations with algebraic
inverse. Composition with the adjoint and polynomial
inversion therefore gives a section.

For specialization choose an algebraic curve through
the desired configuration with general point in this
open. Normalize and take the necessary finite base
change. Write \(\mathcal X\) for the smooth projective
family of products of curves over the resulting smooth
base curve, and take a projective model \(\mathcal S\)
of the intermediate varieties of dimension \(r-1\).
By resolution we may suppose the total space smooth
with special fibre \(\sum m_j S_j\) supported on smooth
components. Close the two correspondences on the relative
products, and compose over \(\mathcal S\). Its restriction
to the special fibre of \(\mathcal X\times\mathcal X\)
over the base is the sum, with coefficients \(m_j\), of
the compositions of the refined restrictions through
the \(S_j\). The relative triple product is
smooth, being smooth over \(\mathcal S\). Intersect its
two pulled-back classes with the fibre divisor before
proper projection. The formula follows by linearity
in that divisor and the projection formula on each
smooth component. The action of the composition on
the special product still equals the projector by
smooth proper base change. This gives a split realization
through smooth projective varieties of dimension
\(r-1\), hence the asserted coniveau at every point.

Galois conjugation by $2$ cycles the three places. In the
pair $4A,B$ both definite signs of $4A$ and the remaining
definite sign of $B$ are positive. In the triple each place
likewise has exactly one positive definite sign. The
three-point character of $E$ has signs $(+,+,+)$, since
its exponents $(1,4,2)$ are permuted by doubling. Thus
tensoring with the conjugate character used in the trace
centres each realization at zero. For $B_i$ one
can also absorb duality into a line, since its determinant
is the Fermat surface character with the four given labels.
On the square of the curve take the quotient by
opposite deck scalings and interchange. The product of the
two root coordinates defines the character on this quotient.
Over $\Sym^2\PP^1$ its branch consists of the four lines of
pairs containing a specified mark. They are in general
position, so a Fermat surface dominates the cover. The
interchange gives the exterior square on degree one by the
cohomological sign. The finite quotient maps identify the
projected spaces by cleanness, since the four lines meet
normally and all local characters are nontrivial. A partial
sum of two labels is nonzero because $B_i$ has a definite
place. The Fermat join at this sum realizes the determinant
as a product of two three-point lines. The identity
$B_i^\vee\simeq B_i\otimes(\det B_i)^\vee$ and the curve
pairing therefore allow either sign of the definite place
up to a line and twist. This supplies independent sign
changes even when the prescribed $B_i$ occur with repetitions.

\begin{proof}[Proof of Proposition~\ref{dwse:o:hp25:curvesprop}]
Let $R_i$ count the factors indefinite at $i$, and let $z_i$
be the centre at $i$ of the entire tensor, including $L$.
Put
\[
       R=\max_i R_i,\qquad d=\max_i(R_i+|z_i|).
\]
We first group the factors so that the sum of the source
dimensions is $R$, up to line corrections.

Separate the factors indefinite everywhere and as many pairs
$A_i\otimes B_i$ as possible. Each contributes one at every
place. If any $A_i$ remain, group together the first
occurrence of each $A_i$, then the second occurrences, and
so on. Each group has a degree-one realization. Keep the
remaining $B_i$ separately. At a place with the most
remaining $A_i$, every remaining $B$ is indefinite. Thus the
sum of the dimensions is $R$. If no $A_i$ remain, take as
many triples $B_1\otimes B_2\otimes B_4$ as possible, each
of dimension two. All factors left over are indefinite at a
place where the number of $B_i$ was smallest. Again the
sum is $R$.

At each place $i$ the difference $R-R_i$ counts the
curve sources in this grouping with no indefinite
factor there. The pairs and triples with zero centre
contribute their full source dimensions at every place.
An incomplete group of $A$'s contributes one free sign at
each missing place, and a single $B_i$ contributes one at
$i$. These signs can all be chosen independently, by the
curve comparisons and duality above. By weight parity
$z_i\equiv d-R_i\pmod2$, and $|z_i|\le d-R_i$. Write
$z_i$ as a sum of $d-R_i$ signs. Assign $R-R_i$ of them
to the groups just constructed. The remaining $d-R$ signs
at each place are realized by $d-R$ three-point lines,
since all eight sign vectors occur. The inverse-pair
calculation identifies the resulting line with the required
correction up to twist. Explicitly, if the grouped sources
use a total line factor $L'$ in place of $L$, the added
three-point lines have the same Hodge differences as
$L\otimes(L')^\vee$ at every embedding. Their weights
agree after a Tate twist. This gives a split source of dimension
$d$ for the full tensor, including repetitions.
\end{proof}

\subsection{A conic bundle for three exponents}
\label{dwse:o:am24:conicsec}

The rank-three septic standard representation $V_b$ with
$b=0011255$ has width one
at all places. The ordered comparison gives a surface and
a constant Fermat curve. We combine their two characters
on a threefold before projecting to either eigenspace. The
resulting conic bundle gives the required curve source.

Let $R=(r_1,r_2,r_3)$ be rational exponents modulo one
of sum zero. Suppose $S=-2R$, with the two lists disjoint.
Use the pairing $r_i\leftrightarrow -2r_i$, so $3r_i\ne0$.
For $t\ne0,1$ the degree-two summand $E_{R,S}(t)$ of
Section~\ref{dwse:o:sx25:columns} has character
\[
       \prod_i [u_i]^{r_i}[u_i-1]^{-3r_i},
       \qquad \prod_{i=1}^3 u_i=t,\quad u_i\ne0,1.
\]
Let $J_0$ be the degree-one Fermat curve character
$\prod_i[v_i]^{3r_i}$ on the line $v_1+v_2+v_3=0$ in
the projective torus. Thus $\mathcal J(3R)=J_0(-1)$.

\begin{thm}\label{dwse:o:am24:conic}
For every such $t$ the projector on
$E_{R,S}(t)\otimes J_0$ factors in homological motives
through $H^1$ of smooth projective curves twisted by
$(-1)$. The curves may be taken to be the normalizations
of finite covers of the components of the discriminant curve
of an explicit conic bundle over $\PP^2$, together with
exceptional curves of a resolution. The conclusion holds likewise upon
exchanging the lists and changing both signs.
\end{thm}

\begin{proof}
The product character on the threefold is
\[
               \prod_i \left[
                       u_i\frac{v_i^3}{(u_i-1)^3}\right]^{r_i}.
\]
Write $\tau^3=t$. In $\PP^2_a\times\PP^2_b$ consider
the equation
\begin{equation}\label{dwse:o:am24:coniceq}
         \sum_{i=1}^3 b_i
                   (a_i^2-\tau^{-1}a_j a_k)=0 ,
          \qquad \{i,j,k\}=\{1,2,3\}.
\end{equation}
On the open of nonzero coordinates and nonzero
parentheses the map
\[
           u_i=\frac{\tau a_i^2}{a_j a_k},
       \qquad v_i=b_i(a_i^2-\tau^{-1}a_j a_k)
\]
is finite \'etale of degree three. The two
ratios of the $a_i$ are determined by the torus
isogeny with exponent matrix
$\left(\begin{smallmatrix}2&-1\\-1&2\end{smallmatrix}\right)$
for $u_1,u_2$, and then the $v_i$ recover $[b]$.
A simultaneous cancellation gives
\[
     u_i\frac{v_i^3}{(u_i-1)^3}
          =\tau^{-2}(a_1a_2a_3)^2 b_i^3 .
\]
The common factor drops out by $\sum r_i=0$.
Consequently the entire character comes from $[b]$.

Take $b_i=c_i^{\nu}$ for a common denominator $\nu$ of
the $r_i$. Write $Z$ for the resulting projective
hypersurface and $B=\PP^2_c$. The map
$\pi:Z\to B$ is a flat conic bundle since the three
quadratic forms in \eqref{dwse:o:am24:coniceq} are linearly
independent. Its discriminant is the pullback of
\[
             (4t-1)b_1b_2b_3-
                        \tau\sum b_i^3=0 .
\]
The total space is smooth. Above the torus a singular
point would make all three quadratic forms zero, which
forces $t=1$ by multiplication, since no $a_i$ can then
vanish. On each coordinate line the discriminant has
simple intersections away from the vertices, and misses
the vertices. Its pullback there is still transverse
in the coordinate along that line. At a rank-two
conic a nonzero discriminant derivative gives a
nonzero derivative of the equation at the singular
point of the conic. A rank-one conic would make the
discriminant singular. These observations prove
smoothness also on the coordinate boundary. The
discriminant in the torus can have crossings, since
$(4t-1)^3-27t=(t-1)(8t+1)^2$. The argument below also
applies at these crossings.

Let $\Delta\subset B$ denote the reduced discriminant,
$B^\circ=B-\Delta$, and $Z^\circ=\pi^{-1}B^\circ$.
Over $B^\circ$ the hyperplane class of the conic,
divided by two, and the unit give the two relative
cohomology groups. Thus the restriction from $H^3(Z)$
to $H^3(Z^\circ)$ vanishes. By Leray--Hirsch the target is
\[
        H^3(B^\circ)\oplus H^1(B^\circ)(-1)
\]
and its weight-three part is zero since the corresponding
groups of $B$ vanish. Therefore $H^3(Z)$ comes by
Gysin from resolutions of the components over
$\Delta$, by localization and purity of the image.
Each such surface is ruled over the normalization
of a component of the space of lines in the singular
fibres. Generically it is a line over that
field, and the general discriminant point is of rank
two. No divisor lies over a point. Hence the sources
are $H^1$ of the indicated curves. These Gysin maps
have algebraic right inverses on their image when the
image is the whole $H^3(Z)$. For example take the
orthogonal complement of the kernel on the source
for its curve polarization. Its projector is algebraic
by Lefschetz $(1,1)$ on products of curves. The
transpose under the perfect degree-three intersection
pairing and the curve forms, followed by inversion on
this complement, gives the desired right inverse.
Inversion on a finite-dimensional space is polynomial
in the invertible operator.

It remains to split $E_{R,S}(t)\otimes J_0$ off
$H^3(Z)$. On the original product open $U$ let
$\mathcal L_{\mathrm{prod}}$ denote the external product of
the two character local systems defining $E_{R,S}(t)$ and $J_0$. On the smaller open $Z^*$ with
all required coordinates and parentheses nonzero,
$f:Z^*\to U$ is finite \'etale and $f^*\mathcal L_{\mathrm{prod}}$
has the algebraic trivialization above. Use
\[
 H^3_c(U,\mathcal L_{\mathrm{prod}})\longrightarrow H^3_c(Z^*)
 \longrightarrow H^3(Z)\longrightarrow H^3(Z^*)
 \longrightarrow H^3(U,\mathcal L_{\mathrm{prod}}).
\]
By finite trace the composite is $3\nu^2$ times the
natural map from compactly supported to ordinary cohomology. The latter map is an isomorphism by
the clean calculation of \cite{ZhengDwork} and the nonzero
Fermat characters. Both maps between projective
summands are algebraic. On the Kummer covers the
chosen trivialization gives the character projection
of a finite correspondence in the fibre product
over $U$. Take its closure. It meets either open
only over the other, by finiteness over $U$. The maps
through compact supports in the forward direction
and through ordinary restriction in the reverse
direction are consequently induced by this closure
and its dual on the clean summands. One can use
the image of compact cohomology on the source root
model and project off the boundary as in \cite{ZhengDwork}.
This proves the splitting with the stated
normalization. For the reversed lists use inversion
on all $u_i$, which preserves the list of differences
and replaces $t$ by $t^{-1}$.
\end{proof}

More generally, for $s$ entries of sum zero, take
$S=-(s-1)R$ and $\tau^s=t$. Write $A=\prod a_i$.
Then
\[
 u_i=\tau a_i^s/A,\qquad
 v_i=b_i(a_i^{s-1}-\tau^{-1} A/a_i),\qquad
 u_i(v_i/(u_i-1))^s=\tau^{1-s}A^{s-1}b_i^s.
\]
The fibre has degree $s-1$ in $\PP^{s-1}$. For three
entries its singular fibres split into lines, which
is the step used above.
\subsection{The fundamental representations for the septic}
\label{dwse:o:hp25:septic}

Return to the lists $R,S$ of
Section~\ref{dwse:o:sx25:columns}, now with $p=7$.
Write $s=|S|=\dim_K V_b$. For $\SL_s$ the fundamental
representations are $\bigwedge^k V_b$, $1\le k<s$. We call
them \emph{columns} after the corresponding Young diagrams. For $k>s/2$ use
\[
  \bigwedge^k V_b\simeq
     \left(\bigwedge^{s-k} V_b\right)^\vee\otimes\det V_b.
\]
For $\Sp_s$ take the primitive part of $\bigwedge^k V_b$
for $1\le k\le s/2$. The determinant and the other Fermat
factors in the comparisons are products of three-point
lines and Tate powers. One can separate off minimal
zero-sum sublists, cancel inverse pairs and apply the Fermat
join successively at nonzero partial sums.

\begin{prop}\label{dwse:o:hp25:column}
At a very general parameter every column is, up to a CM line
and by split algebraic correspondences, a simple summand $T$
of the middle cohomology of a smooth projective $n$-fold,
with $I_u(T)=[0,n]$ at some embedding. One of the following
holds.
\begin{enumerate}
\item The interval is $[0,n]$ at every embedding. In forming
products of the families one may keep $T$ as a constant factor.
\item A dense open of the $n$-fold admits a smooth projective
morphism to a base of dimension $b_0$. The restriction of $T$
lies in the image of a relative projector. On a general fibre
the projector selects a tensor product $W$ of four-point
characters of conductor seven, possibly twisted by a rank-one
local system of finite order. The empty tensor is allowed. At
every embedding $I_u(T)=[0,b_0]+I_u(W)$.
\end{enumerate}
\end{prop}

\begin{proof}
For the width calculation it is convenient to use the second
indices of $V_b$. At $u$ these are
\[
     \sum_{i=1}^7\{u(b_i-y)/7\}-1,\qquad y\in S .
\]
The first index at $u$ is five minus the displayed
number, by the Fermat residue calculation and constancy on
the smooth pencil. Order the second indices as
$d_1\le\cdots\le d_s$ and put
\[
                  w(k)=\sum_{i=1}^k(d_{s+1-i}-d_i).
\]
This gives the width of the exterior power, also on the
primitive symplectic column since the extremal vectors are
isotropic wedges. Conjugation leaves the width unchanged.
In both tables each triple of widths is listed in the order
$u=1,2,4$ of Section~\ref{dwse:o:hp25:curves}. The last
entry is unchanged on replacing $4$ by $3$, since
$3\equiv-4\pmod 7$. The representatives $b$ are taken
modulo translation, multiplication by a unit and permutation.
\[
\begin{array}{c|r|ccc}
 b&s&w(1)&w(2)&w(3)\\\hline
0000000&6&555&888&999\\
0000016&4&333&444&\\
0000115&4&322&433&\\
0001114&4&331&442&\\
0001166&4&311&422&\\
0000124&3&222&&\\
0001123&3&211&&\\
0011255&3&111&&\\
0001256,\ 0011246,\ 0011345&2&111&&
\end{array}
\]
As in the octic enumeration, the representatives are
determined by $0\le c_1\le\cdots\le c_5\le6$. Form
$b=(0,c_1,\ldots,c_5,[-\sum c_i])$, with least residue
modulo seven, and require the last entry to be at least
$c_5$. The table consists of the tuples minimal among
the sorted $u(b-a)$, for $a$ an entry and $1\le u\le6$,
omitting the all-distinct tuple since $s=0$.

Put $m=k(s-k)$. Proposition~\ref{dwse:o:sx25:flag} gives
a summand in dimension $m$ upon tensoring the injection and
retraction with the dual of the Fermat line and applying
evaluation and coevaluation. For a symplectic column the
primitive projector is a polynomial in contraction followed
by insertion of the inverse form. The geometric comparisons in
\cite[\S22]{ZhengDwork} give both maps algebraically without
using the Hodge conjecture for the constant factors.
Alternatively one can apply Lemma~\ref{am24:primetate},
whose proof by inverse pairs is independent of this section.
The resulting summand is
simple over $K$, since the original column is absolutely
irreducible under connected geometric monodromy and the
latter lies in the Hodge group at very general points.
Tensoring by a line preserves simplicity.

If $w(k)=m$ at all places, the interval is $[0,m]$ at
every embedding. For $b=0011255$ the lists are
$R=(0,1,5)$ and $S=(3,4,6)$. Translating both by $-2$
gives $R=(5,6,3)$ and, after reordering, $S=(4,2,1)=-2R$.
Thus $\sum R=0$ and the Fermat factor for $k=1$ is
$\mathcal J(3R)=J_0(-1)$. Since $s=(p-1)/2=3$, the
twist in Proposition~\ref{dwse:o:sx25:flag} is zero. Hence
$V_b\simeq(E_{R,S}(t)\otimes J_0)(-1)$, up to a rank-one local system
of finite order on the parameter line. Theorem~\ref{dwse:o:am24:conic}
gives a split source in degree one, with full interval at
every embedding.

For the other columns use the projections of
Proposition~\ref{dwse:o:sx25:lines}. We index $R,S$ cyclically
starting at one. The set $J$ records the chosen nonconsecutive
indices of the projection. Their four-point exponents are given by
\eqref{dwse:o:sx25:square}, and the last column gives the
sums of the four-point widths.
\[
\begin{array}{c|c|cc|c|cc|c}
 b&k&R&S&J&\multicolumn{2}{c|}{\text{four-point lists}}&\sum w\\\hline
0000115&1&0100&3426&2&3533&&100\\
       &2&0100&2364&2&2444&&100\\
0001114&1&0101&2356&24&2624&5351&220\\
       &2&0101&2356&24&2264&5531&220\\
0001166&1&0106&4523&24&4442&4424&200\\
       &2&0106&2354&24&2444&5333&200\\
0001123&1&010&456&2&4442&&100
\end{array}
\]
Here $24$ denotes $\{2,4\}$. A four-point list has width
one exactly when its least positive residues after multiplication
by $u$ sum to fourteen. In each row, adding $b_0=m-|J|$
to all three entries of the last column gives $w(k)$ in
the first table. In particular at $u=1$ the width is $m$,
so the summand in degree $m$ contains a top form.

On the generic projection fibre take the indicated cover of
each four-point line and adjoin a seventh root of the remaining
base function. Multiplying the roots gives a finite \'etale
quotient on the common open, with pullback character the
product character. Compactify each four-point cover by its
smooth curve and shrink the base so that the family, including
the finite base cover, is smooth and projective. Take an
equivariant projective resolution unchanged over this family.
The deck idempotents give the relative projector. Each
four-point character occurs only in degree one and the finite
factor only in degree zero.

As in Section~\ref{octic:table-support}, the graph closure
and normalized transpose give a split comparison from the
original flag. On the common open the composite with the
new deck projector is the identity by finite trace. Its
error on the original projective model is killed by the
projector onto $T$ by the boundary argument of
Proposition~\ref{dwse:o:ax25:spreadprop}. Using the new deck
projector on both sides gives the prescribed restriction.
The equalities of widths therefore give the equalities of
intervals by Lemma~\ref{dwse:o:hp25:exact}. For a dual
column use the opposite character and the middle-dimensional
pairing, retaining the Tate and determinant factors.
\end{proof}

\subsection{Supports on products through degree seven}
\label{dwse:o:hp25:products}

\begin{proof}[Proof of Theorem~\ref{dwse:o:hp25:main}]
\emph{The septic.}
Let $H$ be the connected geometric monodromy group on
the primitive character spaces. By \cite[\S20]{ZhengDwork}
each nonzero $V_b$ carries the standard representation of
$\SL_s$ or $\Sp_s$, and these actions are independent up to
repetitions and dualities. Over $K$ each tensor product of
characters decomposes by algebraic correspondences into
copies of
\[
                       D_\lambda\otimes L ,
             \tag{\ref{dwse:o:hp25:products}.1}
\]
where $D_\lambda$ is the Cartan component of highest weight
$\lambda$ in a product of columns, and $L$ is a CM line as in
Proposition~\ref{dwse:o:hp25:curvesprop}.

The full flag gives the determinant of the standard
representation of the special linear group with its Fermat
character. Comparison with the opposite system gives
the symplectic pairing and its inverse with the corresponding
similitude line. The six additional half characters in the
monomial comparison cancel in pairs, so all these lines
have conductor dividing seven. By the first fundamental
theorems the determinants, pairings and permutations generate
the $H$-intertwiners \cite{Weyl}. Equivalently, we may
decompose first for the general linear and symplectic
similitude groups and keep the powers of the determinant
and similitude in $L$. The Cartan component occurs once in
the chosen column product. A change of basis over $K$ in
each multiplicity space now gives the asserted splitting.

For a fixed copy replace its columns by the summands of
Proposition~\ref{dwse:o:hp25:column}, including the new line
factors in $L$. Set aside for the moment the factors with
interval $[0,n]$ at every place. For each remaining $T_i$
let $n_i$ be its degree, $b_i$ the dimension of its base and
$W_i$ the projected fibre. By
\textup{(\ref{dwse:o:hp25:interval}.2)} the level is
\[
                   \sum_i b_i+\ell\left(L\otimes\bigotimes_i W_i\right).
\]
Realize $L$, up to Tate twist, in degree $v$ on a product of
$v$ three-point curves, using the negative exponents for
duals. Proposition~\ref{dwse:o:hp25:curvesprop} gives a fibre
projector supported on the target in codimension
\[
     c=\frac{v+\sum_i(n_i-b_i)-\ell(L\otimes\bigotimes_i W_i)}2 .
\]
A finite rank-one local system is constant on a fixed fibre.
Proposition~\ref{dwse:o:ax25:spreadprop} gives the same
codimension on the total space, which is exactly half the
difference between its degree $v+\sum_i n_i$ and its level.
If there are no varying families this follows directly from
the line calculation. Restoring each factor with full interval
adds its degree to the level. Transport by the inverse
comparisons, the Cartan projection and the Tate shifts gives
the required coniveau on \textup{(\ref{dwse:o:hp25:products}.1)}.

Now let $M$ be any rational Hodge substructure in a fixed
degree. At a very general point $M$ is stable under $H$ by
\cite[Lemma~1.3]{ZhengDwork}. Its projection to any copy in
\textup{(\ref{dwse:o:hp25:products}.1)} after extension to $K$
is either zero or surjective, by absolute irreducibility.
In the latter case the projection is surjective at every
simultaneous embedding, since $M$ is rational. Thus the
level of each copy with nonzero projection is at most that
of $M$. The union of the corresponding supports works for
$M$, even if it is embedded diagonally in several copies.
Vanishing on the complement descends to rational coefficients.

\emph{The additional factors.}
By \cite[Theorem~24.1 and Proposition~24.5]{ZhengDwork},
the remaining tensors decompose into summands with extreme
differences $\pm m$ at every embedding and geometric support
of level $m$, each multiplied by a power of a character of a
fixed CM elliptic curve of conductor dividing six or its
conjugate. The same description holds for the primitive diagonal-invariant
summands in arbitrary degrees. No new factor shares a simple ideal
with the non-invariant septic systems, by joint monodromy
\cite[\S20]{ZhengDwork}. In particular at a primitive seventh
root the septic has a nontrivial projective transvection,
whereas the pencils in degrees three through six are smooth
there. For an invariant column in degree seven we use the
same standard representation as above.

The fields $\Q(\zeta_3)$ and $\Q(\zeta_7)$ are linearly
disjoint. After cancelling opposite elliptic factors,
we may therefore attain the largest positive difference
for the septic and the positive extreme for the elliptic
factor at the same embedding. The levels add, so the products
of the supports have the required codimension. The projection
argument for $M$ applies over the compositum.
The lower-degree and mirror results used here are independent
of the CM theorem by \cite[Theorem~24.1]{ZhengDwork}.
For the septic, Proposition~\ref{dwse:o:hp25:curvesprop} and
the determinant calculation above give the required
correspondences directly.
\end{proof}

\subsection{Mixed products through degree eight}

\begin{cor}\label{dwse:o:hp25:eight}
The generalized Hodge conjecture holds on every finite product
of Dwork hypersurfaces of degrees three through eight. One may
also include primitive diagonal-invariant summands or the
toroidal mirrors of \cite[Theorem~24.1]{ZhengDwork} in any
degree $n\geq3$. The factors may be grouped, with a common
parameter in each group and the tuple of parameters jointly
very general. All repetitions are allowed.
\end{cor}
\begin{proof}
By \cite[\S20]{ZhengDwork}, at independent parameters
loops in individual coordinates give the product
of the connected monodromy groups. At a common parameter
we identify equivalent standard representations and their duals, including
a rank-two system occurring both on its own and through its
rank-three symmetric square, before taking Cartan components. For different unreduced degrees
the local adjoint monodromies have different singular sets
after the respective power substitutions. The induced octic
row~$21$ in Section~\ref{octic:standards} is the sum of
the two invariant quartic standard representations with
arguments $\pm\psi^{-4}$ in the quartic coordinate. At a
common parameter the first of these coincides with any
quartic invariant system already present. The two quartic systems have distinct nontrivial
local adjoint monodromies, so they are independent of one
another. The Tate shift and the constant endpoints of these
rank-three standard representations are as in Section~\ref{octic:standards}. An invariant column in any
degree already on the list uses the same standard representation.

For each projected product the degrees through six have
endpoints symmetric about the middle after extracting
the constant characters of conductor dividing six, by
\cite{ZhengDwork}.
All remaining variation of the endpoints for the septic
and octic products factors respectively through embeddings
of $\Q(\zeta_7)$ and $\Q(\zeta_8)$, by the column proofs
of Theorems~\ref{dwse:o:hp25:main} and~\ref{dwse:o:ax25:osquare}. The
conductor-sixteen comparison in
Proposition~\ref{dwse:o:ax25:opdesc} preserves the endpoints
of the trace-zero endomorphism space. Since $3,7,8$ are
pairwise coprime, the three fields $\Q(\zeta_3)$, $\Q(\zeta_7)$
and $\Q(\zeta_8)$ are jointly linearly disjoint. Thus the embeddings at
which the largest positive Hodge differences occur can
be chosen simultaneously. The levels of these three
projected products add. Taking the products of their
supports gives the required codimension. As in the proof
for the septic, a nonzero projection of a rational
substructure surjects on the absolute simple component
and its conjugates at a very general point. Taking the
union of the resulting supports and descending proves
the assertion for the hypersurfaces and the primitive
summands. The mirror comparison of \cite{ZhengDwork}
gives the primitive diagonal-invariant motive and algebraic
Tate summands. Taking products with these summands transports
the supports to the specified toroidal mirrors.
For arbitrary repetitions in degree eight this argument uses
the CM theorem through Theorem~\ref{dwse:o:ax25:osquare} and
\cite[Corollary~22.2]{ZhengDwork}.
\end{proof}

\section{The last coniveau step for products of Dwork hypersurfaces}
\label{am24:prime}

For a smooth projective variety $X$, let $L_1H^{2c+1}(X)$ be the
largest rational Hodge substructure of $H^{2c+1}(X)$ of level
at most one. In degree $2c+1$ the last possibly nonzero step
of the geometric coniveau filtration is $N^c$. On the Hodge
side this corresponds to $L_1$, since a structure of weight
$2c+1$ has Hodge coniveau at least $c$ precisely when its twist
by $c$ has only the types $(1,0)$ and $(0,1)$.

\begin{thm}\label{am24:levelone}
Let $X$ be a finite product of Dwork hypersurfaces of prime
degrees $n\geq3$. The factors may be grouped, with a common
parameter in each group and the tuple of parameters jointly
very general. All repetitions are allowed. For every $c\geq0$,
\[
               N^cH^{2c+1}(X)=L_1H^{2c+1}(X).
\]
Every rational summand of $L_1H^{2c+1}(X)(c)$ is realized
in degree one on a smooth projective curve by algebraic
correspondences in both directions. Its projector lifts to
a Chow projector whose image is isomorphic to the degree-one
motive of an abelian variety. Before twisting, the corresponding
summand of $h(X)$ has the additional twist $(-c)$.
\end{thm}

For the part on which connected geometric monodromy acts
nontrivially we use the ordered comparisons and joint monodromy
of \cite[\S\S19--23]{ZhengDwork}. A standard representation
of width one at every embedding has rank at most three
(Lemma~\ref{am24:standardone}). To prove this we compare the
partial sums of the multiplicity differences of the two lists
with those obtained by doubling the residues. The CM theorem
enters only for the constant part of level one, in realizing
a Hodge map from a CM abelian variety to a product of Fermat
motives. The Chow assertion uses \cite[Theorem~A]{ZhengDwork}.

\subsection{A bound for cyclic walks of small range}

For a cyclic sequence of steps of sum zero, the \emph{range}
is the difference between the largest and smallest partial
sums. It is independent of the starting point.

\begin{lem}\label{cert24:twostep}
Let $p$ be an odd prime and $e:\mathbb F_p\to\mathbb Z$
satisfy
\[
        \sum_x e(x)=0\quad\text{in }\Z,\qquad
        \sum_x x e(x)=0\quad\text{in }\mathbb F_p.
\] For every $u\in\mathbb F_p^\times$
suppose the cyclic walk with steps $e(u^{-1}x)$, in the order of
increasing $x$, has range at most two. Then
\[
  \sum_x |e(x)|\leq\sum_x e(x)^2\leq 6.
\]
In particular $\sum_{e(x)>0}e(x)=-\sum_{e(x)<0}e(x)\le3$.
In case of equality every nonzero step is $1$ or $-1$.
\end{lem}
\begin{proof}
Write $F_u(x)-F_u(x-1)=e(u^{-1}x)$ and normalize $F_u$ to have
mean zero. An integral primitive exists since $\sum_x e(x)=0$.
Its sum is zero modulo $p$ by summation by parts against $x$ and
the first moment condition. The normalized primitive is therefore
integral. By the range condition it takes values in $\{-1,0,1\}$.
The identity
\[
 F_{2u}(z)=F_u(z/2)+F_u((z-1)/2)
\]
follows by taking the difference at $z$ and $z-1$. The
middle terms cancel, leaving
$F_u(z/2)-F_u(z/2-1)=e((2u)^{-1}z)$, and both sides
have mean zero. Here division is in $\mathbb F_p$. If $a,b,a+b\in\{-1,0,1\}$ then
$a^2+b^2+(a+b)^2\leq 2$. Averaging over $u,z$ thus gives
$3A\leq 2$ for $A=\mathbb E_{u,z}F_u(z)^2$.

Put $B=\sum_x e(x)^2$. For $0\leq j<p$,
\[
 \mathbb E_{u,z}\big(F_u(z+j)-F_u(z)\big)^2
 =\frac{jB}{p}-\frac{j(j-1)B}{p(p-1)}
 =\frac{j(p-j)B}{p(p-1)}.
\]
In the sum of $j$ consecutive steps any two different
positions give a uniform ordered pair of distinct indices of $e$,
since the affine group is sharply doubly transitive. Averaging
over $j$ gives $2A=(p+1)B/(6p)$. Hence $B\leq 8p/(p+1)<8$.
Since $B\equiv\sum_x e(x)\pmod 2$, the assertion follows.
\end{proof}

\subsection{Triples of residues and empty lattice $4$-simplices}
\label{ar24:triples}

\begin{thm}\label{ar24:tripleclass}
Let $p\geq7$ be prime. Let $R,S$ be disjoint three-element
subsets of $\mathbb F_p$ with the same sum. Regard membership in
$R$ and $S$ as the two colours of the six vertices. For each $u\ne0$
put steps $+1$ at $uR$ and $-1$ at $uS$ on the circle of residues.
The range of the partial sums is at most two for every $u$
if and only if one of the following holds.
\begin{enumerate}
\item After subtracting the common mean, one triple is $-2$
times the other. We call this the \emph{doubling relation}.
\item $p=23$ and up to an affine change and exchanging the colours,
\[
                     R=\{0,1,3\},\qquad S=\{2,7,18\}.
\]
\end{enumerate}
\end{thm}

\begin{proof}
At a vertex $v$ of the first colour form the five entries
\[
 T_v=(v-r)_{r\in R\setminus\{v\}}\ \sqcup\ (s-v)_{s\in S}.
\]
Exchange the colours at a vertex of the second colour. The entries
are nonzero and sum to zero in the field. We claim that the range
condition is equivalent to
\[
              \sum_{t\in T_v}\{ut/p\}\in\{2,3\}
           \quad\text{for all }v,\ u\ne0 .
\]
The function
$\sum_R\{x-ur/p\}-\sum_S\{x-us/p\}$ on the unit circle
has integral values and mean zero. Its jumps are the negatives
of the steps. Its one-sided values at a first-colour vertex
are the indicated sum minus $2$ and minus $3$. The analogous
assertion at a second-colour vertex applies to the negative function.
A nonconstant integral step function of mean zero and range at most
two takes values in $\{-1,0,1\}$.

This is precisely emptiness of the four-simplex with barycentric
generator $T_v/p$. In the hyperplane $\sum x_i=1$ use the standard
simplex with lattice induced from $\mathbb Z^5+\mathbb Z T_v/p$.
Its normalized volume is $p$. A further point of the simplex would
have fractional parts summing to one. Conversely fractional parts summing to one produce such a point.
Negating the generator excludes the value four as well. We apply \cite[Theorems~1.6 and~1.9 and Table~1]{IVSimplices}.
For a prime $p>419$ every such list either has an opposite pair,
has the form
\[
                  (a,-2a,b,-2b,a+b),                         \tag{T}
\]
or is proportional to a row of their Table 1, up to ordering.
The nonprimitive families have composite volume.

\emph{The sporadic lists for $p>419$.}
We first exclude the $29$ rows of Table~1 of \cite{IVSimplices}.
The three finite enumerations in this proof were performed
by computer. We give their full loop ranges, rejection rules
and intermediate counts below. The interval calculation uses
rational endpoints and all other tests use integer arithmetic.

For each list select two
entries $x,y$ for the first colour and form
\[
          R=(0,-x,-y),\qquad S=(\text{three remaining entries}).
\]
This suffices for every ordering, since the two colours may be
exchanged, the selected vertex translated to zero, and both triples
multiplied by the same nonzero scalar.
For each of the $29\cdot10$ choices arising from the table over
the integers there is an open interval of length at least $1/105$
of real multipliers $w$ such that all three $\{ws\}$ lie in
one gap between the $\{wr\}$. To verify this, sort the distinct
fractions $i/|x'-y'|$ in $[0,1]$ over pairs of distinct entries of
$R\cup S$. For each successive pair of fractions, form its
midpoint $w$ and keep the interval precisely when the three
integers
\[
        \#\{r\in R:\{wr\}<\{ws\}\},\qquad s\in S,
\]
coincide. Since $0\in R$, the possible crossings of $0$ are
among the breakpoints. The cyclic order is therefore constant
between consecutive fractions, and the midpoint decides the
whole interval. The minimum, over the $290$ choices, of the
largest retained length is $1/105$.
Such an interval contains some $u/p$ for $p>419$, a contradiction.

\emph{The two remaining families for $p>419$.}
Suppose every vertex has an opposite pair in its list.
In mean-zero coordinates this says that each nonzero $v$ sends
$-2v$ into the opposite colour. An opposite pair from different
parts of $T_v$ would violate disjointness, the two entries from
the first part force $3v=0$, and two from the second force the
remaining vertex there to be $-2v$. Hence multiplication by
$-2$ has a nonzero orbit of length at most six, impossible for
$p>419$.

At a vertex without opposite entries the list must therefore
be of type (T). For a zero-sum list $D$ of five entries let
$P(D)$ mean that either two entries sum to zero or two
disjoint ordered pairs $(c,d)$ each satisfy $2c+d=0$.
In the latter case the fifth entry is determined by the
zero sum, giving precisely (T). With $a,b$ indeterminates
and $x,y$ in their displayed order in (T), the equations
certifying $P(T_{-x})$ do not hold as polynomial identities
in nine of the ten selections, the only exception being
$\{x,y\}=\{-2a,-2b\}$. This small check can be made at
$(a,b)=(1,100)$ since all tested linear forms have coefficients
of absolute value at most $12$. The exception already gives
$R=\{0,2a,2b\}$, $S=\{a,b,a+b\}$, the desired relation.
In each other case some nonzero linear form with coefficients
of absolute value at most $12$ must vanish modulo $p$.
For a relation $Aa+Bb=0$ we have $B\ne0$ since
$a\ne0$, so $(a,b)$ is proportional to $(B,-A)$. After
scaling we may take $1\le a\le12$, $|b|\le12$,
$\gcd(a,b)=1$. The six vertices have absolute value at most
$24$, the entries of their lists at most $48$, and the
expressions $2c+d$ at most $144$. Thus all the tests may
be performed over the integers.
For each $a=1,\ldots,12$ and $b=-12,\ldots,12$ with
$\gcd(a,b)=1$, take each of the ten pairs of positions in
\textup{(T)} in their displayed order. Discard repeated
vertices and either doubling relation
$S=\sum_{r\in R} r-2R$ or $R=\sum_{s\in S}s-2S$.
Of the $1576$ remaining choices none passes $P(T_v)$ at
all six vertices. To evaluate $P(D)$, first test the ten
unordered pairs of positions for zero sum. If none succeeds,
form the set of ordered pairs $(i,j)$ with $i\ne j$ and
$2D_i+D_j=0$, and test whether two such pairs have disjoint
sets of indices.

\emph{Primes $7\le p\le419$.}
An affine change sends two elements of the first triple
to zero and one. Thus all normalized pairs have the form
\[
 R=(0,1,a),\qquad S=(b,c,d),\qquad d=[1+a-b-c]_p ,
\]
where $[\,\cdot\,]_p$ is the least nonnegative residue,
$2\le a<p$, $2\le b<c<d<p$ and $a\notin S$.
For each prime in the stated range, loop over $a$, then
$b,c$ with $2\le b<c<p$, compute $d$ and retain the tuple
exactly when the displayed restrictions hold. At this stage
we count normalized pairs, with no further quotient by affine
symmetries. For each retained tuple test $1\le u\le(p-1)/2$
until the first failure, if any. Negating
$u$ reverses the circle and preserves the range. If
$l<h$ are the ordered residues of $u,ua$ and $m,M$
are the smallest and largest residues of $uS$, range
three is equivalent to
\[
       M<l,\qquad\text{or}\qquad l<m\le M<h,
              \qquad\text{or}\qquad h<m .
\]
These are the three ways in which all of $uS$
can lie in one gap of $uR$. Of the $201\,138\,728$
normalized pairs, $29\,442$ avoid these conditions for
every $u$. Count the two orientations of the
doubling relation separately by comparing $S$ with
$\sum_{r\in R}r-2R$ and $R$ with $\sum_{s\in S}s-2S$
as sets modulo $p$. Each orientation
accounts for $14\,716$ pairs, with two in common. The
remaining twelve are precisely the normalized forms of
the displayed pair at $23$, with either colour first.
To check the last comparison, take the displayed pair and
its reverse and apply $z\mapsto(z-r)/(r'-r)$ for each
ordered pair $r\ne r'$ of first-colour vertices. Sorting
both triples gives twelve distinct normalized pairs, all
among the survivors and satisfying neither doubling relation.

\emph{The converse.}
When the doubling relation holds, vertices of one
colour have opposite pairs, which suffice for the fractional
part test. At any vertex of the other colour the configuration
after translation is $R=(0,2a,2b)$, $S=(a,b,a+b)$ up to
exchange, giving (T). Its sum of fractional parts for a
multiplier is
\[
      2+\lfloor 2A\rfloor+\lfloor 2B\rfloor-\lfloor A+B\rfloor,
      \qquad A=\{ua/p\},\quad B=\{ub/p\},
\]
which is two or three. For the exceptional pair at $23$
the preceding gap test gives range at most two.
\end{proof}

\subsection{Curve correspondences from the Fine interior}
\label{cert24:emptysection}

The conic bundle of Section~\ref{dwse:o:am24:conicsec}
applies to the doubling triples. To include the exceptional
pair at $23$, we write the product with the Fermat curve
as a toric hypersurface. Integral affine forms on its six
exponents will show that the Fine interior of the Newton
polytope is empty, uniformly in the parameter.

Let $R=(r_i)$ and $S=(s_i)$ be disjoint triples in
$\mathbb Q/\mathbb Z$ with equal sums. Use any matching of the
indices, and write
\[
 U_t=\{u_1u_2u_3=t,\ u_i\ne 0,1\},\qquad
 V=\{[v_1:v_2:v_3]\mid \textstyle\sum v_i=0,\ v_i\ne0\}
\]
for $t\in\mathbb C-\{0,1\}$. Consider the two Kummer characters
\[
 \mathcal L=\prod_i [u_i]^{r_i}[u_i-1]^{s_i-r_i},\qquad
 \mathcal J_0=\prod_i [v_i]^{r_i-s_i}.
\]
Equality of the sums makes $\mathcal J_0$ a character on $V$,
the line $\sum v_i=0$ with its three intersections with the
coordinate lines removed. Denote the
associated degree-one Fermat curve character by $J_0$ and the
clean degree-two summand for $\mathcal L$ by $E_{R,S}(t)$.
Over a common cyclotomic coefficient field put
\[
                        M_t=E_{R,S}(t)\otimes J_0 .
\]

\begin{thm}\label{cert24:empty}
The projector on $M_t$ factors in homological motives through
a sum of $H^1(C)(-1)$ for smooth projective curves $C$ in each
of the following cases.
\begin{enumerate}
\item Up to reordering or exchanging the lists,
$s_i=\sum_j r_j-2r_i$.
\item Up to a common translation, multiplication by a unit
modulo $23$, reordering and exchange,
\[
                 R=(0,1,3)/23,\qquad S=(2,7,18)/23.
\]
\end{enumerate}
More generally, the same factorization holds if there are
$\ell>0$ nonconstant rows
$(a_1,a_2,a_3,b_1,b_2,b_3)$ of nonnegative integers satisfying
\[
   \sum_i a_i=\sum_i b_i,\qquad
   \sum_i a_i r_i=\sum_i b_i s_i\quad\text{in }\mathbb Q/\mathbb Z
\]
such that all six column sums equal the same integer $h<\ell$.
Rows may be repeated.
\end{thm}
\begin{proof}
Put $x_i=u_i v_i/(u_i-1)$ and $y_i=v_i/(u_i-1)$.
In the four-dimensional torus torsor
\[
       \prod x_i=t\prod y_i,\qquad
       [x_1:x_2:x_3:y_1:y_2:y_3]\in\mathbb P^5,
       \qquad \prod x_i y_i\ne0,
\]
the open set of $\sum x_i-\sum y_i=0$ where $x_i\ne y_i$
for each $i$ is isomorphic to $U_t\times V$. The inverse
is $u_i=x_i/y_i$, $v_i=x_i-y_i$.
The product character becomes
$\prod_i [x_i]^{r_i}[y_i]^{-s_i}$.
Pass to the connected finite torus cover killing this character,
after choosing an origin on the torsor. Explicitly the old
character lattice is
\[
 \Lambda=\ker\big(\mathbb Z^6\xrightarrow{\sum}\mathbb Z\big)/
                  \mathbb Z(1,1,1,-1,-1,-1).
\]
Enlarge $\Lambda$ by the class of $(R,-S)$ using rational lifts with
total sum zero. Different lifts give the same overlattice.
The cocharacters of the cover are exactly the integral rows
satisfying the two displayed equalities modulo constant rows.

Divide $\sum x_i-\sum y_i$ by $y_3$ and let $P$ denote its
Newton polytope on this cover. The sole affine dependence of
its exponents is the product relation, involving all six.
Hence $P$ has dimension four, and every proper face has
affinely independent monomials. The full equation is smooth on
the torus, since a singularity would require all six homogeneous
coordinates to coincide, forcing $t=1$. This also proves
nondegeneracy on the cover, as the torus map is \'etale.
The hypersurface is irreducible. For example its compactification
on a smooth projective toric refinement of the normal fan is
smooth by nondegeneracy and connected by vanishing for a nef
and big divisor, applied to the sequence of its ideal sheaf.

The Fine interior consists of the points of $P$ at integral
distance at least one from every integral supporting hyperplane.
Each row in the theorem gives an affine functional with the
six indicated values, by adding back the value at $y_3$.
On the Fine interior it would be at least one, since its minimum
is nonnegative and its linear part is integral and nonzero.
The sum of the $\ell$ affine functionals takes the common
value $h$ at all six vertices and hence throughout $P$.
Any point in the Fine interior would give $h\ge\ell$. In the first case
use the three rows with $a_i=2$, $b_j=b_k=1$ for
$\{i,j,k\}=\{1,2,3\}$ and all other entries zero.
Here $2r_i=s_j+s_k$, and all column sums are two.
In the second case use the rows and multiplicities
\[
 \begin{array}{ccc|ccc|c}
 a_1&a_2&a_3&b_1&b_2&b_3&\text{multiplicity}\\ \hline
 0&0&3&0&2&1&1\\
 0&1&1&2&0&0&3\\
 0&2&0&0&1&1&2\\
 3&0&1&0&0&4&1\\
 4&0&0&1&3&0&1
 \end{array}
\]
whose column sums are seven for eight rows.
The row conditions are unchanged under simultaneous translation
or multiplication by a unit, and reordering permutes the corresponding columns.

By \cite[Corollary~5.6]{BatyrevFine}, the smooth projective
model $Z$ of this toric hypersurface has negative Kodaira
dimension. The characterization of uniruled threefolds in
\cite[p.~203, Theorem]{MiyaokaThreefold} therefore implies
that $Z$ is uniruled.

Choose a dominant generically finite rational map
$B\times\mathbb P^1\dashrightarrow Z$ with $B$ a smooth
projective surface, and resolve it by smooth blowups.
Pullback and pushforward divided by the degree split $H^3(Z)$
off the third cohomology of the resulting threefold. The
blowup formula adds only $H^1$ of curves twisted by $(-1)$ in
this degree. The original groups are $H^3(B)$ and $H^1(B)(-1)$.
Both are summands of $H^1(D)(-1)$ for a smooth very ample
curve $D$ on $B$. Restriction followed by Gysin is
Lefschetz, whose inverse on $H^3(B)$ is represented, by duality,
by a class of type $(1,1)$ in $H^1(B)\otimes H^1(B)$. The
Lefschetz $(1,1)$ theorem makes it algebraic. All the splittings just used
are by correspondences.

It remains to split $M_t$ off $H^3(Z)$.
On $U_t$ use the compactification of the two-torus with rays
$e_i-e_j$ in the lattice of triples of sum zero. Along these
rays the residues of $\mathcal L$ are $r_i-s_j$.
The three curves $u_i=1$ meet the boundary transversely,
away from its corners, and have no triple intersection since
$t\ne1$. Their residues are $s_i-r_i$. All residues are
nonzero, including those of $\mathcal J_0$ on the projective line.
Consequently the character parts are clean, since the local
cohomology of a punctured polydisc with one nontrivial scalar
monodromy vanishes. In particular the map from compact to
ordinary cohomology on the product character is an isomorphism.

Take the product $X^*$ of the separate finite root covers of
$U_t$ and $V$ with the indicated characters, and compactify
equivariantly by a product $X$ of a smooth surface and a smooth
curve. The image of compact cohomology on the clean summand
is an algebraic direct summand of $H^3(X)$. To see this on
the surface, the kernel of ordinary restriction in degree two
is spanned by boundary divisors. Within the desired character
and its dual this kernel pairs perfectly, since it is orthogonal
to an invariant ample class and Hodge index applies. Its
orthogonal projector is given by divisor products and the inverse
intersection matrix. Its complement in the character part is
the compact image by duality. One can use the usual algebraic
K\"unneth projectors for a surface and a curve. The curve assertion
is immediate in degree one.

Over $U_t\times V$ the open $Z^*$ in the torus cover is the
cyclic quotient of $X^*$ by the kernel of the product character.
This follows from the character identity above and the
connectedness of the cyclic cover. The closure of the
graph of $X^*\to Z^*$ and its transpose give correspondences
between the compactifications. By finiteness the graph
closure meets either open only over the other. Thus, starting
with the compact lift on $X^*$ and restricting at the end to
$X^*$, this composition acts by trace followed by pullback,
hence by the degree on the chosen character. Projecting at
both ends recovers that multiple of the identity on $M_t$,
since ordinary restriction there is injective. This embeds
$M_t$ with an algebraic retraction through $H^3(Z)$ and completes
the proof.
\end{proof}

\subsection{The standard representations of width one}

For an odd prime $p$ take $V_b,R,S$ as in
Section~\ref{dwse:o:sx25:columns}, and put $s=|R|=|S|>0$.
The two lists have equal sums modulo $p$. As for the septic,
we use the second Hodge indices. At $\iota_u$ they are
\[
             \sum_i\{(ub_i-y)/p\}-1,\qquad y\in uS .
\]
This follows from the residue description at the Fermat point
\cite{GriffithsRes} and constancy on the smooth pencil.
The first indices are their complements in $p-2$.

Write $\epsilon=\mathbf1_R-\mathbf1_S$ with
multiplicities. For each $u$ the width is one less than the range of
the walk with steps $\epsilon(u^{-1}x)$. To see this, subtract
the sum over a complete set of residues from the fractional
part formula. The remaining function of $z\in\mathbb R/p\Z$
\[
 F(z)=\sum_{x=0}^{p-1}\epsilon(u^{-1}x)\{(x-z)/p\}
\]
has jumps $+\epsilon(u^{-1}x)$ at $x$. It is constant
on the gaps, integral by equality of the two sums, and of
mean zero. At $y\in uS$ the second Hodge index equals
$(p-3)/2+F(y^-)$, since the complete sum is $(p-1)/2$.
The values $F(y^-)$ occur immediately before the unit
downward jumps. Their maximum is $\max F$ and their minimum
is $\min F+1$, as claimed. A nonconstant integral step
function of mean zero assumes both positive and negative
values, so the width is positive. When the range is two
the indices are exactly $(p-3)/2$ and $(p-1)/2$.

The two lists have no common nontrivial translation
period, by primality. In odd degree the pseudoreflection
in the local monodromy is a transvection. Thus the
connected geometric standard group is $\SL_s$ or
$\Sp_s$ and the representation is irreducible,
by the joint monodromy calculation of \cite{ZhengDwork}.
A multiset of length one is excluded by the sum
condition.

\begin{lem}\label{am24:standardone}
Suppose $V_b$ has width one at every embedding. Then
$s=2$ or $s=3$. In rank three
the only possibilities are the doubling triples and
the configuration at $23$ in Theorem~\ref{ar24:tripleclass}.
For every smooth nonzero parameter the entire orbit
of each such $V_b$ is a summand of curve cohomology
twisted by $(-(p-3)/2)$, via algebraic correspondences.
\end{lem}

\begin{proof}
Since $\sum_x|\epsilon(x)|=2s$, Lemma~\ref{cert24:twostep}
gives $s\le3$. If $s=3$ all six entries are distinct,
so $p\ge7$ and Theorem~\ref{ar24:tripleclass} applies.
The ordered comparison of \cite[\S\S21, 23]{ZhengDwork},
as used in Proposition~\ref{dwse:o:sx25:flag}, gives
\[
   V_b\simeq E_{R,S}(\psi^{-p})\otimes
           \mathcal J((1/2)^{\sqcup(p-1)},G)(s),
              \qquad G=(r_i-s_i)_i .
\]
Here $(r_i,s_i)$ is any pairing of the endpoints in
$\Q/\Z$, after division by $p$. The monomial relation
is $(1,\ldots,1,-p)$.
The polynomial $x^p-x$ has simple zeros at the positive
end and the single pole at the negative end. Its critical
points solve $p x^{p-1}=1$, and the corresponding critical
values $-(p-1)x/p$ are distinct and nonzero. The $p-1$
interior characters are therefore halves, which pair off
under the Fermat join. The dimension of the varying part
is already $s$, the full rank at the Fermat point.

For $s=2$ the two entries of $G$ also pair off.
The ordered model is a curve and its total twist is
$2-(p-1)/2-1=-(p-3)/2$. For $s=3$ let $J_0$ denote
the degree-one Fermat curve character for $G$. Then
$\mathcal J(G)=J_0(-1)$ and the comparison gives
$(E_{R,S}\otimes J_0)(-(p-5)/2)$. A common translation
of the lists changes the coefficient only by a scalar
character of the parameter. Theorem~\ref{cert24:empty}
realizes $E_{R,S}\otimes J_0$ in $H^1$ of curves with
twist $(-1)$ in both rank-three cases. Thus the total
twist is again $(-(p-3)/2)$.
For rational descent let $f,g$ be the two correspondences
from and to the full curve sources with $fg$ the character
projector, absorbing all source projectors in these maps.
Express $f=\sum_i e_i f_i$, $g=\sum_j e_j g_j$ over a
rational basis of a common coefficient field. Taking the
coefficient trace of $fg$ gives
$\sum_{i,j}\Tr(e_i e_j)f_i g_j$, which factors through
a sum of the same curve sources over $\Q$. Dividing by the
size of the stabilizer gives the orbit projector.
\end{proof}

\subsection{Hodge classes on products of prime degrees}

For the moving part of a level-one summand we shall need
ordinary Hodge classes on the product of $X$ with the
hypersurfaces carrying its standard representations.
In prime degrees the Fermat factors of
\cite[\S22]{ZhengDwork} can be treated by inverse pairs.

\begin{lem}\label{am24:primetate}
Let $X$ be a product of Dwork hypersurfaces of prime degrees
$n\geq3$, with a common parameter in each group of factors
and the tuple of parameters jointly very general. All
repetitions are allowed. The rational Hodge conjecture holds
on $X$ without using the CM theorem.
The geometric comparisons of \cite{ZhengDwork} and the
inverse-pair cycles suffice.
\end{lem}

\begin{proof}
The invariant calculation of \cite{ZhengDwork} uses Fermat lists
of denominator $p$ on the factors of degree $p$.
The ordered product comparisons pair differences
of endpoints of this denominator, besides inverse
pairs of interior characters. Sorting the spectra
uses differences with the same denominator.
Primality excludes induction from a power map. The determinant
uses the full table of differences and the
comparison with the dual uses opposite lists.
There are no nonconstant orthogonal factors in odd
degree. Two different primes cannot share a simple
factor, since a nontrivial unipotent in the adjoint action
at a primitive root of one prime acts trivially for the other. The same independence holds on independent
parameter axes. Consequently only products of such
lists and Tate twists are needed.

The maps onto the geometric invariant spaces are
algebraic by \cite{ZhengDwork}. Lift the rational Hodge class to
the Fermat sources by semisimplicity. Every nonzero
coefficient projection of this lift has nonzero
conjugates at all embeddings.
On a Tate product of character lines write $m_{p,j}$
for the multiplicity of $j/p$ in the joined lists,
using inverse lists for duals. At every coefficient
embedding vanishing of the Hodge difference gives
\[
         \sum_{p,j} m_{p,j}\left(\{u_p j/p\}-1/2\right)=0,
                 \quad u_p\in\mathbb F_p^\times .
\]
By the Chinese remainder theorem the $u_p$ vary independently.
Averaging over the units for every prime except $p$ leaves
only the summands for $p$, since every other factor has
mean zero. For each odd
multiplicative character of $\mathbb F_p^\times$
the Fourier coefficient of $j\mapsto j/p-1/2$
is nonzero by nonvanishing of the first generalized
Bernoulli number for an odd primitive character,
or by the functional equation and Dirichlet
nonvanishing at one. Thus $m_{p,j}=m_{p,-j}$.
The Fermat joins give algebraic generators.
\end{proof}

\subsection{The moving and constant parts of level one}

\begin{proof}[Proof of Theorem~\ref{am24:levelone}]
At a jointly very general tuple the connected geometric
monodromy group $H$ is normal in the Mumford--Tate group.
Since $H$ is reductive, it is the stabilizer of
a finite collection of invariant tensors. The $H$-fixed
tensor spaces are of CM type by \cite[\S22]{ZhengDwork}.
Hence the quotient acts faithfully on a sum of CM structures
and is a torus. As $H$ is semisimple, it is the derived
group. Its factors are standard
special linear or symplectic, with the identifications
in the joint monodromy theorem. In particular they
are independent up to repetitions and duals.

Choose a nonconstant complex constituent of a
rational level-one summand. On a special linear
factor order the second Hodge indices of the standard
representation as $d_1\le\cdots\le d_s$. A column of height
$1\le j<s$ has width
\[
                \sum_{i=1}^j(d_{s+1-i}-d_i).
\]
Replacing $j$ by $\min(j,s-j)$ leaves this sum unchanged.
It is therefore at least $d_s-d_1$. For the symplectic factor the
same expression holds for the primitive column
of height $j\le s/2$ since the extremal weight
vectors are isotropic wedges. Widths add under
addition of highest weights, by the highest and
lowest weight formula, and across independent
factors. A central character only translates
the indices.

Each nonconstant factor has positive width at every
embedding. Hence only one factor, and on that factor
only one fundamental weight, can occur. Moreover
its standard representation must have width one at every embedding.
Rationality supplies every conjugate of the
factor and its weight, and the widths are tested on
all these constituents in the same Hodge structure.
One can also see this by applying the coefficient
conjugates of the central idempotents for the simple
ideals in $\operatorname{Lie}H$. By
Lemma~\ref{am24:standardone} we are in rank two or
three, so the constituent is the standard representation
or its dual, up to a central character.

Twist the level-one summand to weight one and denote by $P$
its summand with no $H$-invariants. Let $U$ be the sum of
the Galois orbits of standard representations just found,
also twisted to weight one. Polarization accounts for the
dual types. Evaluation is surjective,
\[
                 U\otimes\Hom_H(U,P)\longrightarrow P .
\]
By normality the multiplicity space is a Hodge structure.
Each nonzero homogeneous intertwiner is injective on
at least one irreducible standard summand of $U_\C$.
Such a summand has both Hodge
indices $0,1$, so a translation preserving the
allowed interval must be zero. Thus the multiplicity space
has type $(0,0)$. Lemma~\ref{am24:primetate}
therefore makes a basis of these intertwiners
algebraic on the original products. Apply
Lemma~\ref{am24:standardone} to the source.

For the constant part the algebraic maps of
\cite[\S22]{ZhengDwork} give a surjection from a sum of
Fermat sources with Tate twists onto the invariant space.
After twisting, the required summand is a polarizable rational
Hodge structure of CM type concentrated in bidegrees $(1,0)$ and $(0,1)$.
A lattice and a polarization give an abelian variety $A$ with
this $H^1$ by the Riemann bilinear relations. Its Mumford--Tate
group is a torus, so $A$ is of CM type. For the corresponding
realization in arbitrary effective weights see
\cite[Theorem~3]{Abdulali}.

By semisimplicity the inclusion of $H^1(A)$ lifts to the
Fermat sources. To apply the CM theorem, split each Fermat
list into minimal zero-sum lists.
An inverse pair gives a Tate line, and successive joins at
nonzero partial sums realize each longer list as a tensor
of three-point curve characters with twists. These are
algebraic comparisons in both directions. Including the
coefficient conjugates as above gives rational summands of
products of CM Jacobians, since the maps between a curve
and its Jacobian in degree one are algebraic. Now
\cite[Theorem~I]{vHS} on the products of these Jacobians
with $A$ makes the lifted map algebraic. Pushing forward
realizes the inclusion by correspondences.
For a smooth complete intersection curve $C\subset A$,
weak Lefschetz gives a surjection from its Jacobian to $A$.
Complete reducibility splits this surjection up to isogeny,
giving a source in $H^1(C)$.

For either part,
a correspondence from $H^1(C)$ to $H^{2c+1}(X)(c)$
has codimension $c+1$ on $C\times X$ and hence
image supported in codimension at least $c$ on $X$.
Purity gives the other inclusion.

Finally any rational Hodge projector onto the chosen
part with Hodge complement is algebraic by
Lemma~\ref{am24:primetate}. A surjection from curve
motives splits in homological motives. The
adjoint uses the polarizations, algebraic on $X$ by
the same lemma and on curves by duality. For a
surjection $f$, the endomorphism $ff^\dagger$ is
invertible and its inverse is a rational polynomial
in it. A degree-one summand of curves is the
degree-one motive of an abelian variety up to isogeny.
Both sides are Kimura finite-dimensional by
\cite[Theorem~A]{ZhengDwork} and finite-dimensionality
for curves. By nilpotence \cite[Proposition~7.5]{Kimura} the projector lifts
to a Chow projector. Lifting the two inverse maps then
gives composites differing from the identity by nilpotent
endomorphisms. Inverting these by finite geometric series
gives the claimed Chow isomorphism.
\end{proof}

\clearpage
\appendix
\section{Euler characteristics of the parameter spaces for the three-arm star}\label{ec:appendix}

We compute the compactly supported Euler characteristics
$\chi(P_e)$ of the parameter spaces $P_e$ of
Section~\ref{star:parameters}. The calculation is independent
of the sign local system and works for any $m\ge0$. Keep the
three disjoint triples $A_1,A_2,A_3$ and the set $B$ of $m$
further points. At $a\in A_j$ the marked line is a flag of
$F_j$ and determines a modification of $F_{k(a)}$, with
$k(a)\ne j$. Each $b\in B$ carries three distinct directions,
one for each bundle. We call the points of $B$ central marks.

Let $e\in\{0,1\}$ be the parity of the degree of the common
rank-two bundle $E$, taken up to tensoring by a line bundle.
For a triple $J$ let $f_J$ be the indicator of the standard
locus of parabolic bundles defined in Section~\ref{star:ordinary}.
In even degree $f_J=1$ precisely when the bundle is trivial
after tensoring by a line bundle and the three lines are
distinct in that trivialization. In odd degree $f_J=1$ precisely
when the bundle can be put in the form $\OO\oplus\OO(1)$
and the three slopes are finite and fail interpolation by a
section of $\OO(1)$. For an integer-valued constructible
function $f$ put $\int f\,d\chi=\sum_n n\chi(f^{-1}(n))$. Then
\[
  \mathcal I_e=\chi(P_e)
       =\int f_{A_1}(F_1)f_{A_2}(F_2)f_{A_3}(F_3)\,d\chi ,
\]
where the integral is over isomorphism classes as described below.

\begin{prop}\label{ec:count}
For every configuration of distinct marks, every choice of
$k(a)$ and every $m\ge0$ one has
\[
             \mathcal I_0=\mathcal I_1=512(-16)^m .
\]
\end{prop}

\subsection{Integration and changes of frame}

For a line $v\subset E_p$ the positive modification $E^{+v}$
allows a simple pole in direction $v$. Its inverse direction is
the image of $E_p\to E^{+v}_p$. Modifying again in this direction
gives $E(p)$. Write $w_p$ for the operation on parabolic bundles
which also replaces the flag at $p$ by the inverse direction.
It preserves the other markings and is involutive up to twist.
For a set $S$ of marked points, let $E[S]$ denote the simultaneous
positive modification along the specified lines. Locally, if
the first basis vector spans the flag and $u$ is a uniformizer,
the new basis is $u^{-1}e_1,e_2$. The inverse line is spanned
by $e_2$, which proves the assertion about $w_p^2$.

To integrate a product containing a standard indicator, fix
the corresponding bundle and its three flags in the unique
standard projective frame of their parity. Reverse the
modifications leading to that bundle, keeping the inverse
directions as variables. The resulting chart has one point
per isomorphism class since the projective stabilizer of the
standard triple is trivial. If two factors are standard, the
change of chart is piecewise algebraic. The number of
modifications bounds the possible splitting types. On each
splitting stratum choose frames by evaluation of sections
and apply the unique projective normalization of the flags.
The two charts therefore give the same Euler characteristic.

We integrate sums of such products term by term. In integrating
a line variable we fix a frame using a factor independent of
that line. Its unrestricted range is then the whole projective
line, even after changing $E$ by a marked modification.

\subsection{Identities for the standard locus}\label{ec:indicators}

For a set $I$ of at least three marks put
\begin{equation}\label{ec:newflag}
      f_I=\prod_{p\in I\smallsetminus J}(1+w_p) f_J,\qquad
                    J\subset I,\quad |J|=3,
\end{equation}
where $w_p$ acts by pullback. The factors commute because
their supports are disjoint. Each summand is a standard
indicator evaluated on a modified bundle.

\begin{lem}\label{ec:identities}
The expression \eqref{ec:newflag} is independent of $J$,
is invariant under each $w_p$ at its marks, and has
zero integral in any one flag when the bundle and the other
flags are fixed. For $t\notin I$ one has
\[
           \int_{\PP(E_t)} f_I(E^{+v})\,d\chi(v)=-2 f_I(E).
\]
\end{lem}
\begin{proof}
Write $E=\OO\oplus\OO(h)$ up to twist, with $h\ge0$.
When $h>0$ we call $\OO(h)$ the high summand. In an affine
coordinate containing the marks, write $z_j$ for the slope
of the flag at $p_j$, with value $\infty$ on the high summand.

We record the effect of modifying at $p$ in slope $z$.
For $h=0$ we may first make all slopes finite by a common
change of basis. The rows $(-z,1),(x-p,0)$ in the base
coordinate $x$ give the splitting $\OO\oplus\OO(1)$,
with inverse slope zero and other slopes
\[
                        \frac{p_j-p}{z_j-z}.
\]
For $h\ge1$ a high direction increases $h$ by one. For a
finite direction take a polynomial $P$ of degree at most $h$
with $P(p)=z$. The rows $(x-p,0),(-P,1)$ give a map to
$\OO(1)\oplus\OO(h)$ with determinant vanishing simply at
$p$ and kernel there the chosen line. Its inverse direction
is the second summand, and the other slopes become
\[
                        \frac{z_j-P(p_j)}{p_j-p}.
\]
High flags stay in the second summand.

First let $|I|=3$. If two flags are fixed, the third ranges on
the standard locus over a projective line minus two points
in even degree, or an affine line minus one point in odd degree,
unless the locus is empty. In all cases the integral is zero.
For $h=0$ the three flags after modification have finite slopes
exactly when both other slopes differ from $z$. In that case interpolation
through the inverse slope zero holds exactly when those
two slopes coincide. Thus $w_p$ takes standard even triples
to standard odd ones and detects every failure of the condition
for $h=0$. Conversely a standard odd triple has
a finite direction at $p$, so its modification has equal
summand degrees.
As $w_p^2=1$ up to twist, this proves invariance in all cases.

For a modification at an unmarked point $t$ with $h=0$, let the three slopes be distinct. In addition to these
three slopes one must exclude one further direction,
the value at $t$ of the unique projectivity through
the three flags. After avoiding the three slopes,
interpolation by an affine polynomial $L$ says
$z_j=z+(p_j-t)/L(p_j)$. For distinct slopes this defines
a nonconstant projectivity taking $t$ to $z$. Conversely
if $g$ is that projectivity and $g(t)=z$, then
$(x-t)/(g(x)-z)$ is affine. A change of basis as above
handles directions at infinity. With only one repeated
pair the displayed fractional expression can be neither
constant nor injective on the three marks, so interpolation
is impossible. This leaves two excluded slopes. With all
slopes equal interpolation always holds when the new slopes
are finite, and the remaining direction gives a high flag.
For $h=2$ only directions transverse to the high line can
yield the required odd splitting type. A high flag prevents the
triple from being standard. Otherwise interpolation of the new slopes by
$L$ says that $P(x)+(x-t)L(x)$ is the quadratic of degree
at most two through the three flags. This excludes exactly
one prescribed value of $P(t)$ on the affine line of
directions, again giving integral zero.

For $h=1$ only finite directions yield equal summand degrees.
Two finite slopes become equal precisely when $P(t)$ is the
value at $t$ of the affine interpolant through the pair.
For three finite noninterpolating slopes the three pairwise
interpolants are distinct, and any two already agree at
their shared mark. Their values at $t$ therefore exclude
three distinct directions on the affine line, leaving Euler
characteristic $-2$. Interpolation gives one forbidden value.
With a single high flag and two transverse ones there
is also only one forbidden value. Larger splitting
differences and repeated high flags give zero.
This proves the unmarked integral for triples.

For $|I|=4$ we check that $(1+w_p)f_{I\smallsetminus\{p\}}$ is independent
of the choice of $p$.
\begin{itemize}
\item For $h=0$ and four distinct slopes the first term is
one. The second vanishes exactly when the four slopes
come from a projectivity, by the unmarked test with $t=p$.
With a single repeated pair, exactly one term survives,
the first if $p$ belongs to the pair and the second otherwise.
For all further coincidences both terms vanish.
\item For $h=1$ with four finite slopes the first term
tests failure of interpolation away from $p$. The second
tests that no interpolating triple contains $p$, by the pair
test above. Two interpolating triples would have two common
marks and hence the same interpolant. The sum is therefore
$2,1,0$ as the number of interpolating triples is $0,1,4$.
With one high flag, only the term omitting that flag can
survive if it is at $p$, and only the modified term otherwise.
In both cases the sum is one exactly when the three finite
slopes fail interpolation. With more high flags it vanishes.
\item For $h=2$ only the modified term can contribute.
The quadratic test gives one exactly for four transverse
flags failing quadratic interpolation. Larger splitting
differences give zero.
\end{itemize}
This proves independence under replacement of one member of
the triple, hence under all changes of $J$. The unmarked
integral extends to any $I$ term by term in \eqref{ec:newflag},
since the modifications commute with the one at $t$. To
integrate a flag at $p\in I$ for $|I|>3$, write
$f_I=(1+w_p)f_{I\smallsetminus\{p\}}$. The two terms give
$2f_{I\smallsetminus\{p\}}$ and $-2f_{I\smallsetminus\{p\}}$, respectively. The same
expression gives marked invariance by $w_p^2=1$.
\end{proof}

\subsection{Reduction to six marked points}

First suppose $B=\varnothing$. For $p\in A_j$, changing the
common bundle by $w_p$ leaves $f_{A_j}(F_j)$ unchanged, by
Lemma~\ref{ec:identities} applied after the other modifications
of $F_j$. The bundle previously modified at $p$ now needs no
modification there. The third bundle acquires the inverse
modification. Thus the change of frame interchanges the two
possible choices of $k(p)$ and reverses the parity of $E$.
For the previously unmodified third bundle, the
second modification at $p$ gives $E(p)$ up to the other
fixed modifications. Away from $p$ this twist carries all
flags to their old positions.
It suffices to compute both parities for the choice
\[
  k|_{A_1}=2,\qquad k|_{A_2}=3,\qquad k|_{A_3}=2 .
\]

For any set $T$ disjoint from $A_1$ with $|T|\ge3$, put
\begin{equation}\label{ec:int}
 c_e(T)=\int f_{A_1}(E)\,f_{A_1\cup T}(E)\,f_T(E)\,d\chi .
\end{equation}
We claim that $\mathcal I_e=c_e(A_2\cup A_3)$ for the above
choice. In \eqref{ec:newflag} take $J=A_2$ for the middle
factor and $J=A_3$ for the last. The terms of the integrand are
\[
    f_{A_1}(E)\,f_{A_2}(E[S])\,f_{A_3}(E[R]),\qquad
                   S\subset A_1\cup A_3,\quad R\subset A_2 .
\]
If a point of $A_3$ is missing from $S$ or a point of $A_2$
from $R$, its flag occurs only once. Fix the frame using the
first factor and integrate that flag to get zero. If a point
of $A_1$ is missing from $S$, use the frame of the second factor
to obtain the same vanishing. Only the term with
$S=A_1\cup A_3$ and $R=A_2$ remains.

For a new point $p$ expand the last two factors of
$c_e(T\cup\{p\})$ by $1+w_p$. Using $f_{A_1}$ to fix the
frame, the term with neither modification gives $2c_e(T)$
and the two terms with one modification each give $-2c_e(T)$.
When both are modified, reverse the common modification at $p$.
The last two factors now have their unmodified values in parity
$1-e$, and the first is evaluated after modification in the
inverse direction. Expand $f_T$ from any triple in $T$ and
fix the frame with the resulting standard indicator in each
summand. The inverse direction is free, so its integral in
the first factor gives $-2c_{1-e}(T)$. Summing gives
\begin{equation}\label{ec:rec}
        c_e(T\cup\{p\})=-2\big(c_e(T)+c_{1-e}(T)\big).
\end{equation}

It remains to evaluate $c_e(A_2)$ for $e=0,1$. Expand
$f_{A_1\cup A_2}$ starting from $f_{A_1}$. Each point of
$A_2$ omitted from the modifying set occurs only in $f_{A_2}$
and gives zero upon integration in the frame of the first factor.
Hence
\begin{equation}\label{ec:base}
  c_e(A_2)=\int f_{A_1}(E)\,f_{A_2}(E)\,f_{A_1}(E[A_2])\,d\chi .
\end{equation}
Choose a coordinate $z$ with all six marks finite and write
\[
 A_1=\{a_i\}_{i=1}^3,\quad A_2=\{b_j\}_{j=1}^3,\qquad
 Q_1(z)=\prod_i(z-a_i),\quad Q_2(z)=\prod_j(z-b_j).
\]

\subsection{Six marked points in even degree}\label{ec:even}

In \eqref{ec:base} fix $E=\OO^2$ and normalize the slopes at $A_1$ to
$a_i$. The three distinct slopes at $A_2$ are $g(b_j)$
for a unique projectivity
\[
  g(z)=\frac{\alpha z+\beta}{\gamma z+\delta},
 \qquad \ell(z)=\gamma z^2+(\delta-\alpha)z-\beta .
\]
Thus the roots of the homogenization of $\ell$ are the
fixed points of $g$, counted with multiplicity whenever
$g\ne\id$. Up to twist $E[A_2]$ is the negative modification
at the lines over $A_2$, i.e.\ the subsheaf of sections
taking values in those lines. It has degree $-3$ and no
sections, so it is
$\OO(-1)\oplus\OO(-2)$. Its high line at every other
point is given by $g$, since the two linear forms of
$g$ give a section after twisting by one.
Consequently $f_{A_1}(E[A_2])=1$ requires $\ell(a_i)\ne0$
for every $i$. The remaining noninterpolation test
is that no nonzero pair $q(z),r(z)$ of polynomials of
degrees at most two takes values in the six lines at
their marks. Such a pair would be a section of the negative
modification twisted by two and satisfying the three
extra flag conditions at $A_1$. In the splitting
$\OO\oplus\OO(1)$ a section of the high summand would
have to vanish at all three marks and hence be zero.
Every other section has a nonzero constant first coordinate,
so after division by this constant it interpolates the
three slopes. Conversely any interpolant gives such a section.

The equations at $A_1$ are exactly
$r=zq-q_2 Q_1$, with $q_2$ the quadratic coefficient
of $q$. The equations at $A_2$ become
\[
        \ell(b_j)q(b_j)
               =q_2 Q_1(b_j)(\gamma b_j+\delta).
\]
The three $q(b_j)$ are coordinates on the space of $q$.
Lagrange interpolation gives $q_2=\sum_j q(b_j)/Q_2'(b_j)$.
The displayed equations thus have diagonal matrix
$\operatorname{diag}(\ell(b_j))$ minus a rank-at-most-one
matrix. Expanding its determinant by columns, noninterpolation
is equivalent to
\begin{equation}\label{ec:delta}
 \Delta=\prod_j\ell(b_j)
    -\sum_j \frac{Q_1(b_j)}{Q_2'(b_j)}
           (\gamma b_j+\delta)\prod_{i\ne j}\ell(b_i)\ne0 .
\end{equation}
The determinant expansion remains valid when an
evaluation $\ell(b_j)$ is zero.

Allow singular matrices for the moment. The linear projection
$[\alpha:\beta:\gamma:\delta]\mapsto[\ell]$ from $\PP^3$ to
$\PP^2$ is defined above the open set $U$ given by
$\prod_i\ell(a_i)\ne0$.
The three evaluations at $A_1$ are independent linear
forms, so $U\simeq\G_m^2$. The inverse image $Z$ is an affine line bundle
over $U$, with affine coordinate $\delta$ after normalizing
one value of $\ell$. Thus $\chi(Z)=0$. A projective
rank-one matrix $M=y\varphi$ is determined by its image
and kernel. The fixed-point quadratic is, up to sign,
$\det(v,Mv)=\varphi(v)\det(v,y)$ in homogeneous coordinates
$v=(z,1)$. Its two roots are therefore exactly these lines,
with multiplicity. The divisor $D_0$ of singular matrices in
$Z$ is therefore $(\PP^1\smallsetminus A_1)^2$, of Euler characteristic one.

In \eqref{ec:delta} the coefficient of $\delta$ vanishes
on the conic
\[
       C:\quad\sum_j\frac{Q_1(b_j)}{Q_2'(b_j)}
                          \prod_{i\ne j}\ell(b_i)=0 .
\]
In the independent coordinates $\ell(b_j)$ all three
cross coefficients are nonzero and all square terms
vanish, so $C$ is smooth. It contains the three
quadratics with roots at two different points of $A_2$.
It also contains the three quadratics with roots at two
different points of $A_1$, because $Q_1/\ell$ is then
linear and the sum of its three evaluations divided by
$Q_2'(b_j)$ vanishes. Each of the three deleted lines
$\ell(a_i)=0$ therefore meets the conic at precisely
the two indicated points on it. We obtain
$\chi(C\cap U)=2-3=-1$.

Over a point of $C\cap U$ the polynomial $\Delta$ in
$\delta$ is constant. To test whether it vanishes,
consider a singular matrix in the fibre, which exists
since its determinant is monic quadratic in $\delta$.
On $D_0$ we claim $\Delta=0$ exactly when the kernel
belongs to $A_2$. If it does, one of the three equations
at $A_2$ is void, giving a nontrivial solution. Otherwise
the three conditions at $A_2$ require membership in the
constant image line. The pair $q,r$ must then take
values in this line identically, since the degrees
are at most two. The image is off $A_1$, so the pair
vanishes at all three points of $A_1$ and is zero.
This proves the claim. For distinct roots of $\ell$
the two singular matrices have the two possible
kernels, by interchanging image and kernel. Hence
identical vanishing on the fibre requires both roots
in $A_2$. A double root at a single point of $A_2$ cannot
be on $C$, since only one evaluation $\ell(b_j)$ vanishes.
Conversely, for each pair in $A_2$ two factors $\ell(b_j)$
vanish, so every term of \eqref{ec:delta} is zero. These
are exactly the three fibres of identical vanishing.

Write $D_1=\{\Delta=0\}\subset Z$. There is one point
in each fibre off $C$, so that
\[
 \chi(D_1)=\chi(U)-\chi(C\cap U)+3=4,\qquad
 \chi(D_0\cap D_1)=3\chi(\PP^1\smallsetminus A_1)=-3 .
\]
By inclusion-exclusion, \eqref{ec:base} now gives
\[
               c_0(A_2)=\chi(Z)-\chi(D_0)-\chi(D_1)+\chi(D_0\cap D_1)
               =0-1-4-3=-8 .
\]

\subsection{Six marked points in odd degree}

Use $E=\OO\oplus\OO(1)$ with finite slopes $a_i^2$
at $A_1$. These are standard. At $A_2$ the standard
slopes are $P(b_j)$ for a unique quadratic $P$ of
leading coefficient $\lambda\ne0$. The negative modification
at $A_2$ has degree $-2$ and no section by noninterpolation.
It is thus $\OO(-1)^2$, and we must test distinctness
of the three lines at $A_1$ in its trivial twist by one.

A section of that twist is a pair $f,g$ of degrees at
most one and two, with
\[
            g=P f-\lambda f_1 Q_2 ,
\]
where $f_1$ denotes the coefficient of $z$ in $f$.
In particular $f=f_0+f_1z$ parametrizes all sections.
Membership in the line at $a_i$ becomes
\[
        u_i(f_0+a_i f_1)=f_1,\qquad
        u_i=\frac{P(a_i)-a_i^2}{\lambda Q_2(a_i)} .
\]
The evaluation map from sections to each fibre is an
isomorphism because the twist is trivial. Thus the three
lines have coordinates $w_i=f_0/f_1=1/u_i-a_i$ on the
projective line of sections, with $w_i=\infty$ when
$u_i=0$. Put $\gamma_i=Q_2(a_i)/Q_1'(a_i)$.
Interpolation of $P-z^2$ gives
\[
                     1-\sum_i \gamma_i u_i=1/\lambda .
\]
Conversely this recovers $\lambda$ and hence $P$ from any
$u\in\C^3$ outside the hyperplane $H:\sum_i \gamma_i u_i=1$.

In the whole affine space the $w_i$ range independently
over $\PP^1\smallsetminus\{-a_i\}$. Each partial diagonal
$\Delta_{ij}=\{w_i=w_j\}$ has Euler characteristic zero,
since the common coordinate avoids two points. The small diagonal avoids three points and
has Euler characteristic $-1$. Thus the Euler
characteristic of the pairwise distinct locus is
\[
              1-3\cdot0+2\cdot(-1)=-1 .
\]
Each $H\cap\Delta_{ij}$ has Euler characteristic zero,
since the common value avoids two points and the last
coordinate of $u$ is determined uniquely. On the small diagonal one needs
\[
         \sum_i\frac{\gamma_i}{w+a_i}=1.
\]
The partial fraction expansion
\[
  \frac{Q_2(z)}{Q_1(z)}=1+\sum_i\frac{\gamma_i}{z-a_i}
\]
identifies this condition with $Q_2(-w)=0$. It has exactly three solutions, all allowed,
and infinity is not a solution. Therefore the part of
$H$ with pairwise distinct lines has Euler characteristic
$1+2\cdot3=7$. Removing it gives
\[
                          c_1(A_2)=-1-7=-8 .
\]

\subsection{Distinct directions and central marks}\label{ec:distinct}

\begin{proof}[Proof of Proposition~\ref{ec:count}]
Since $c_0(A_2)=c_1(A_2)=-8$, adjoining the three points of
$A_3$ by \eqref{ec:rec} gives
\[
        c_0(A_2\cup A_3)=c_1(A_2\cup A_3)=(-4)^3(-8)=512 .
\]
Changing any $k(a)$ reverses the parity of the common bundle.
The two values coincide, proving the assertion for $m=0$.

Write $\mathcal I_e(m)$ for the integral with $m$ central
marks and add one more. For the three new directions $v_i$,
impose distinctness by inclusion-exclusion on the partial
diagonals $\{v_i=v_j\}$. Without restrictions, integrating in each direction
gives a factor $-2$ by Lemma~\ref{ec:identities}. At each
integration either of the other two bundles supplies a frame.
The contribution is therefore $-8\mathcal I_e(m)$.

On a partial diagonal integrate first in the remaining direction,
giving $-2$. Reverse the common modification of the pair and
integrate the inverse direction in the third bundle, using
either bundle of the pair for the frame. This gives another
factor $-2$ and reverses the parity, so each partial diagonal
contributes $4\mathcal I_{1-e}(m)$ before subtraction.
On the small diagonal reversal also reverses parity and
leaves one free inverse line of Euler characteristic two.
The three pairwise intersections of partial diagonals and
their triple intersection all equal this small diagonal,
so its coefficient is $3-1=2$. Thus
\[
 \mathcal I_e(m+1)
  =-8\mathcal I_e(m)-12\mathcal I_{1-e}(m)+4\mathcal I_{1-e}(m)
  =-8\bigl(\mathcal I_e(m)+\mathcal I_{1-e}(m)\bigr).
\]
The two equal values are therefore multiplied by $-16$ at
each additional mark.
\end{proof}

\Needspace{12\baselineskip}
\section*{AI use disclosure}
Generative AI assisted with the development, drafting and revision of
this manuscript and with checks of selected proof steps and computations.

\phantomsection

\end{document}